\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.2cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{booktabs,tabularx,array,float}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{groupplots,fillbetween}
\usetikzlibrary{calc,arrows.meta}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[colorlinks=true,linkcolor=blue!55!black,
  citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\allowdisplaybreaks[2]

\definecolor{itblue}{HTML}{1F4E79}
\definecolor{cbOrange}{HTML}{D55E00}
\definecolor{cbGreen}{HTML}{009E73}
\definecolor{cbPurple}{HTML}{CC79A7}
\definecolor{cbSky}{HTML}{56B4E9}
\pgfplotsset{
  paperstyle/.style={
    tick label style={font=\footnotesize},
    label style={font=\small},
    title style={font=\small},
    legend style={font=\footnotesize, draw=black!25, fill=white,
      fill opacity=0.92, text opacity=1},
    grid=major, grid style={black!8},
    axis line style={black!70},
    every axis plot/.append style={line join=round},
  },
}

\hypersetup{
  pdftitle={Zero-Delay Vector Gaussian Joint Source-Channel Coding: Affine
    Optimality, Exact Low-SNR Scaling, and Certified Separation from OPTA},
  pdfauthor={Mian Huang, Xueqin Wang},
  pdfsubject={IEEE Transactions on Information Theory --- Zero-Delay Joint Source-Channel Coding},
  pdfkeywords={joint source-channel coding, zero-delay coding, bandwidth expansion,
    bandwidth compression, vector Gaussian JSCC, Shannon OPTA, Goblick problem,
    Borel encoder existence, non-optimality of linear coding, non-perturbative
    low-SNR asymptotics, parity-breaking bifurcation, Borel isomorphism,
    planar packing, Renyi-Neyman-Pearson duality, elimination geometry, ball arithmetic}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}

\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cV}{\mathcal V}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\MMSE}{\operatorname{MMSE}}
\newcommand{\mmse}{\operatorname{mmse}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\erf}{\operatorname{erf}}
\newcommand{\erfc}{\operatorname{erfc}}
\newcommand{\vertset}{\operatorname{vert}}
\newcommand{\He}{\operatorname{He}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\title{\bfseries Zero-Delay Vector Gaussian Joint Source--Channel Coding: Affine
Optimality, Exact Low-SNR Scaling, and Certified Separation from OPTA}
\author{Mian Huang\thanks{Mian Huang is with the Multimoon Lab, Singapore.
  Email: \href{mailto:mhuang5865@gmail.com}{mhuang5865@gmail.com}.}
  \and Xueqin Wang\thanks{Xueqin Wang is with the Department of Statistics and
  Finance, School of Management, University of Science and Technology of China,
  Hefei, China. Email: \href{mailto:wangxq20@ustc.edu.cn}{wangxq20@ustc.edu.cn}.}}
\date{November 17, 2026}

\begin{document}
\maketitle

\begin{abstract}
When does a single use of a vector Gaussian channel admit an optimal affine
encoder? For a Gaussian source with positive-definite covariance, white Gaussian
noise, and a total transmit-energy constraint, we show that an affine encoder
minimizes mean-square error over all Borel encoders exactly when it attains
Shannon's separation limit (OPTA). Whenever this condition fails, allocating a
small amount of energy to a rare source event improves on the best affine code.
A two-dimensional example gives a counterexample to Corollary~8 of Akyol et al.\
(2014) for matched dimensions and anisotropic source covariance.

For a standard Gaussian source, let $P$ be the SNR per real channel use and
$\Delta(P)$ the gain in per-symbol distortion over the best affine code.
In $1{:}2$ bandwidth expansion and $2{:}1$ compression, $\Delta(P)>0$ for every
$P>0$, yet $\ln(1/\Delta(P))\sim c\ln(1/P)/P^2$ as $P\downarrow0$.
The constant is $1$ in expansion and $4$ in compression. In total transmit
energy, both constants equal $4$. A deterministic Borel encoder attains the
optimum, and unequal dimensions give a strict gap above OPTA for isotropic
sources. At $0$~dB, a coset-strip converse for expansion and a
R\'enyi--Neyman--Pearson converse for compression, paired with explicit
encoders, give the respective certified distortion intervals
$[0.2606,\,0.3243]$ and $[0.7077,\,0.7499985]$.
\end{abstract}

\section{Introduction}
\label{sec:intro}

A scalar Gaussian source can be transmitted optimally in one use of a matched
Gaussian channel by scaling the source sample. What survives of this result when
a single encoder must distribute energy across several coordinates? Two questions
arise even for standard Gaussian sources. Can a nonlinear encoder improve on the
best affine code at arbitrarily low SNR? If it can, how small is the gain? We
first characterize affine optimality for arbitrary source covariance, then
determine the size of the gain in the two smallest cases of dimension mismatch.

\subsection{Problem Formulation}

Let $\mathbf X \sim \gamma_{\mathbf X} := \mathcal N(0, R_{\mathbf X})$ be an
$m$-dimensional real Gaussian source ($m \ge 1$) with positive-definite covariance
$R_{\mathbf X} \succ 0$ of ordered eigenvalues $\sigma_1^2 \ge \sigma_2^2 \ge \dots
\ge \sigma_m^2 > 0$, and let $\mathbf Z \sim \gamma_n := \mathcal N(0, I_n)$ be an
independent $n$-dimensional standard Gaussian channel noise vector ($n \ge 1$) with
density $\varphi_n(\mathbf z) = (2\pi)^{-n/2}e^{-\norm{\mathbf z}_2^2/2}$ (writing
$\varphi := \varphi_1$, $\Phi(x) := \int_{-\infty}^x \varphi(t)\,dt$, and $Q(x) :=
1 - \Phi(x) = \frac{1}{2}\erfc(x/\sqrt{2})$). A \emph{zero-delay} (single-shot,
unit-blocklength) $m{:}n$ joint source--channel code consists of a Borel measurable
encoder $f:\R^m\to\R^n$ and a Borel measurable decoder $\mathbf g:\R^n\to\R^m$
subject to the average transmit energy constraint
\begin{equation}\label{eq:power}
  \E\!\left[\norm{f(\mathbf X)}_2^2\right] \;\le\; P_T \;:=\; n P,
  \qquad\Longleftrightarrow\qquad
  \frac{1}{n}\,\E\!\left[\norm{f(\mathbf X)}_2^2\right] \;\le\; P,
\end{equation}
where $P > 0$ is the channel signal-to-noise ratio ($\mathrm{CSNR}$) per real
channel use and $P_T = nP$ is total transmit energy. For any Borel encoder $f$,
minimum mean-square error (MMSE) estimation is achieved $\mathrm{Leb}_n$-a.e.\ by
the Bayes posterior mean $\mathbf g_f^\star(\mathbf y) := \E[\mathbf X \mid
f(\mathbf X) + \mathbf Z = \mathbf y]$, defining the reduced trace distortion and
optimal distortion--energy curve
\begin{align}\label{eq:D_star}
  D_{\mathrm{vec}}(f)
  &\;:=\; \inf_{\mathbf g:\R^n\to\R^m}\E\!\left[\norm{\mathbf X -
    \mathbf g\bigl(f(\mathbf X)+\mathbf Z\bigr)}_2^2\right]
  \;=\; \E\!\left[\norm{\mathbf X - \E\bigl[\mathbf X \mid
    f(\mathbf X)+\mathbf Z\bigr]}_2^2\right], \nonumber\\
  D_{\mathrm{vec}}^\star(P_T)
  &\;:=\; \inf_{\E[\norm{f(\mathbf X)}_2^2] \le P_T} D_{\mathrm{vec}}(f).
\end{align}

On an isotropic unit-variance source $R_{\mathbf X} = I_m$ ($\mathbf X \sim
\gamma_m$), we normalize per source symbol via $D_{m:n}(f) := \frac{1}{m}
D_{\mathrm{vec}}(f)$ and $D_{m:n}^\star(P) := \frac{1}{m}D_{\mathrm{vec}}^\star(nP)$
(abbreviating $D(f) := D_{1:2}(f)$ and $D^\star(P) := D_{1:2}^\star(P)$ for planar
bandwidth expansion). Across all $P > 0$, $D_{m:n}^\star(P)$ is bracketed by two
elementary benchmarks:
\begin{enumerate}
  \item \textbf{Shannon's infinite-blocklength separation limit (OPTA):} Equating
    the Gaussian rate--distortion function $\frac{m}{2}\ln(1/D)$
    to the capacity of $n$ AWGN channel uses, $\frac{n}{2}\ln(1+P)$, yields the
    \emph{Optimal Performance Theoretically Attainable}
    \cite{Shannon1949,Goblick1965}
    \begin{equation}\label{eq:opta_lin}
      D_{\mathrm{OPTA},m:n}(P) \;=\; \frac{1}{(1+P)^{n/m}},
      \quad
      D_{\mathrm{OPTA},1:2}(P) \;=\; \frac{1}{(1+P)^2},
      \quad
      D_{\mathrm{OPTA},2:1}(P) \;=\; \frac{1}{\sqrt{1+P}}.
    \end{equation}
  \item \textbf{Optimal uncoded affine (linear) transmission:} Every affine map
    $f(\mathbf x) = A\mathbf x + \mathbf b$ ($A \in \R^{n\times m}$, $\tr(AA^\top)
    + \norm{\mathbf b}_2^2 \le nP$) has $\rank(A) \le \min(m,n)$. When $m \le n$,
    equal energy allocation $\norm{A\mathbf e_i}_2^2 = \frac{n}{m}P$ along $m$
    orthogonal channel directions leaves $n-m$ channel coordinates idle; when
    $m \ge n$, projecting onto $n$ orthogonal source coordinates at per-channel
    power $P$ discards an $(m-n)$-dimensional source nullspace:
    \begin{equation}\label{eq:d_lin}
      D_{\mathrm{lin},m:n}(P) =
      \begin{cases}
        \bigl(1 + \frac{n}{m}P\bigr)^{-1}, & m \le n,\\[3pt]
        1 - \frac{n}{m}\frac{P}{1+P}, & m \ge n,
      \end{cases}
      \quad
      D_{\mathrm{lin},1:2}(P) = \frac{1}{1+2P},
      \quad
      D_{\mathrm{lin},2:1}(P) = \frac{2+P}{2(1+P)}.
    \end{equation}
\end{enumerate}
When $m = n$ on an isotropic source, $D_{\mathrm{OPTA},m:m}(P) =
D_{\mathrm{lin},m:m}(P) = (1+P)^{-1}$, so uncoded orthogonal scaling is globally
optimal at every SNR \cite{Goblick1965,GastparRimoldiVetterli2003}. Whenever
$m \ne n$ and $P > 0$, however, $D_{\mathrm{OPTA},m:n}(P) < D_{\mathrm{lin},m:n}(P)$
strictly. At the unit-SNR benchmark $P = 1$ ($\mathrm{CSNR}=0\ \mathrm{dB}$), the
elementary brackets $[D_{\mathrm{OPTA}}, D_{\mathrm{lin}}]$ are
$[\frac{1}{4}, \frac{1}{3}]$ for $1{:}2$ expansion and
$[\frac{1}{\sqrt{2}}, \frac{3}{4}] \approx [0.7071, 0.75]$ for $2{:}1$ compression.
Where $D^\star$ lies inside these brackets is the subject of this paper.

\subsection{Background and Open Questions}

Shannon \cite{Shannon1949} and Kotel'nikov \cite{Kotelnikov1959} observed geometrically
that $1{:}n$ bandwidth expansion embeds the source line as a curved locus in $\R^n$
whose local stretch improves weak-noise resolution until non-adjacent folds pass
within the noise sphere and trigger threshold errors, while $m{:}1$ bandwidth
compression folds $\R^m$ across switching sheets onto a one-dimensional signal line.
Goblick \cite{Goblick1965} posed the quantitative gap between zero-delay nonlinear
mappings and $D_{\mathrm{OPTA}}$ as a benchmark problem. Subsequent work developed
converses based on binary and multiple hypothesis testing, sphere packing, and
finite-blocklength information densities
\cite{ZivZakai1969,Ziv1970,BelliniTartara1974,ChazanZakaiZiv1975,Burnashev1985,
KostinaVerdu2012,KostinaVerdu2013,IngberLeibowitzZamirFeder2008,
TridenskiZamirIngber2015}; constructive schemes such as Archimedean double spirals
and modulo-lattice codes \cite{ReznicFederZamir2006,HeklandFloorRamstad2009};
variational necessary conditions and deterministic-annealing designs
\cite{AkyolRose2012,AkyolViswanathaRoseRamstad2014,MehmetogluAkyolRose2015}; and
energy--distortion tradeoffs in the low-SNR (wideband) regime
\cite{Verdu2002,KokenGunduzTuncel2017}.

The distinction between stationarity and global optimality is particularly
important in the vector problem. For matched dimensions, Akyol et al.\
\cite[Corollary~8, p.~7481]{AkyolViswanathaRoseRamstad2014} assert optimality of
linear mappings for every Gaussian source covariance, noise covariance, and
power budget. Theorem~\ref{thm:vector_iff} gives the exact criterion for white
noise. The quadratic code following the theorem exhibits the failure of the
unrestricted claim using only Gaussian moments.

Dimension mismatch raises two further difficulties. A sequence of deterministic
encoders can converge weakly to a randomized encoder, so ruling out equality
for each individual code does not by itself give a strict gap at the infimum.
Even after establishing a gap, its size can be hard to detect. A perturbation
supported far out in a Gaussian tail can improve distortion while leaving every
coefficient in the low-SNR expansion of the optimum unchanged.

\subsection{Main Results and Organization}

The two main results are the criterion for affine optimality
(Theorem~\ref{thm:vector_iff}) and the logarithmic asymptotics of the gain over
the best affine code (Theorems~\ref{thm:ls_converse}
and~\ref{thm:ls_constructive}). The following results place them in context.
\begin{enumerate}
  \item \textbf{Existence and strict separation (Section~\ref{sec:foundations}).}
    For all $(m,n)$, $R_{\mathbf X}\succ 0$, and $P_T > 0$, relaxing to randomized
    encoders costs nothing, $D_{\mathrm{vec}}^\star(P_T)$ is attained by a
    deterministic Borel encoder of linear growth, every randomized encoder is
    strictly suboptimal, and minimizing sequences are strongly precompact in $L^2$.
    For isotropic sources, $D_{m:n}^\star(P) > (1+P)^{-n/m}$ whenever $m \ne n$.
  \item \textbf{Affine optimality (Section~\ref{sec:affine_lowsnr}).} Affine coding
    is globally optimal if and only if $m \ge n$, $\sigma_1=\dots=\sigma_n=:\sigma$,
    and, when $m>n$, $\sigma_{n+1}^2 \le \sigma^2/(1+P_T/n)$. Equivalently, the best affine code attains
    OPTA. On isotropic sources with $m \ne n$, polynomial encoders beat
    $D_{\mathrm{lin}}$ at every $P > 0$.
  \item \textbf{Exact low-SNR law (Section~\ref{sec:affine_lowsnr}).} As
    $P \downarrow 0$, $\frac{P^2}{\ln(1/P)}\ln\frac{1}{D_{\mathrm{lin}}-D^\star}$
    tends to $1$ for $1{:}2$ and to $4$ for $2{:}1$; in total transmit energy
    $E$ both constants equal $4$. Hence $D^\star(P) = D_{\mathrm{lin}}(P) + O(P^N)$
    for every $N$, although $D^\star(P) < D_{\mathrm{lin}}(P)$ at every $P > 0$.
  \item \textbf{Local theory (Section~\ref{sec:spectral_cap}).} In total energy
    $E$, the second variations of $1{:}2$ and $2{:}1$ share the stability factor
    $1-(k+1)(\frac{E}{1+E})^k$ and the critical energy $E_c = 1$. At criticality,
    however, $1{:}2$ has a supercritical normal form $+\frac{1}{8}\varepsilon^4$,
    whereas $2{:}1$ has an exactly vanishing quartic term and a subcritical
    $-\frac{1}{12}s^6$. In $1{:}2$, every capacity-saturating encoder has higher distortion than
    the affine optimum. In $2{:}1$, some capacity-saturating encoders improve on
    that optimum for every $P>1$.
  \item \textbf{Certified moderate-SNR brackets
    (Sections~\ref{sec:mod_1to2}--\ref{sec:mod_2to1}, Fig.~\ref{fig:brackets}).}
    $D_{1:2}^\star(P) > (1+P)^{-2}$ on $[\frac{3}{4},\frac{6}{5}]$ and
    $D_{1:2}^\star(1) \in [0.26062993,\, 0.32429903]$;
    $D_{2:1}^\star(P) > (1+P)^{-1/2}$ on $(P_-,\frac{51}{50}] \supset
    [\frac{49}{50},\frac{51}{50}]$ and $D_{2:1}^\star(1) \in [0.70779783,\,
    0.74999845]$.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{groupplot}[
  paperstyle,
  group style={group size=2 by 1, horizontal sep=1.75cm},
  scale only axis, width=0.375\linewidth, height=4.9cm,
  xmin=-3.5, xmax=10.5, ymin=-0.04, ymax=1.12,
  xtick={-2,0,2,4,6,8,10}, ytick={0,0.2,0.4,0.6,0.8,1},
  xlabel={$\mathrm{CSNR} = 10\log_{10}P$ (dB)},
]
\nextgroupplot[
  title={(a) $1{:}2$ bandwidth expansion},
  ylabel={normalized distortion $\eta(P)$},
  legend to name=bracketsleg, legend columns=3,
  legend style={/tikz/every even column/.append style={column sep=0.45cm}},
]
\addplot[black!55, thick, domain=-3.5:10.5, samples=2] {1};
\addlegendentry{linear coding ($\eta=1$)}
\addplot[black, thick, densely dashed, domain=-3.5:10.5, samples=2] {0};
\addlegendentry{OPTA ($\eta=0$)}
\addplot[itblue, thick, fill=itblue!22, area legend] coordinates {
(-1.3360,0) (-1.3331,0.00077) (-1.3243,0.00307) (-1.3097,0.00682) (-1.2895,0.01195)
(-1.2637,0.01830) (-1.2327,0.02573) (-1.1966,0.03405) (-1.1558,0.04307)
(-1.1105,0.05256) (-1.0611,0.06231) (-1.0079,0.07212) (-0.9513,0.08177)
(-0.8916,0.09107) (-0.8294,0.09984) (-0.7648,0.10792) (-0.6984,0.11517)
(-0.6305,0.12148) (-0.5615,0.12676) (-0.4917,0.13093) (-0.4214,0.13396)
(-0.3511,0.13581) (-0.2810,0.13649) (-0.2114,0.13602) (-0.1426,0.13443)
(-0.0749,0.13176) (-0.0085,0.12810) (0.0564,0.12351) (0.1194,0.11809)
(0.1805,0.11194) (0.2395,0.10516) (0.2961,0.09785) (0.3502,0.09015)
(0.4016,0.08216) (0.4503,0.07401) (0.4961,0.06580) (0.5389,0.05767)
(0.5786,0.04971) (0.6152,0.04204) (0.6485,0.03477) (0.6784,0.02798)
(0.7050,0.02177) (0.7281,0.01622) (0.7477,0.01139) (0.7639,0.00736)
(0.7764,0.00417) (0.7854,0.00186) (0.7908,0.00047) (0.7926,0)
} -- cycle;
\addlegendentry{certified converse}
\addplot[only marks, mark=*, mark size=2.1pt, cbOrange] coordinates {
(-2.2185,0.9924) (-1.2494,0.9558) (0,0.8916) (0.7918,0.8473) (3.0103,0.7257)
(6.9897,0.5696) (10,0.5169)};
\addlegendentry{certified UB, parity-breaking}
\addplot[only marks, mark=square, mark size=2.1pt, thick, cbPurple] coordinates {
(-1.2494,0.9987) (0,0.9684) (0.7918,0.9377) (3.0103,0.8223) (6.9897,0.6091)
(10,0.5169)};
\addlegendentry{certified UB, $\Z_2$-odd}
\addlegendimage{only marks, mark=triangle*, mark size=2.6pt, cbGreen}
\addlegendentry{capacity-saturating ($2{:}1$)}
\draw[black!60, thick, {Bar[width=4pt]}-{Bar[width=4pt]}]
  (axis cs:0,0.1276) -- (axis cs:0,0.8916)
  node[pos=0.42, right, font=\scriptsize, black!75] {$D_{1:2}^\star(1)$};
\nextgroupplot[title={(b) $2{:}1$ bandwidth compression}]
\addplot[black!55, thick, domain=-3.5:10.5, samples=2] {1};
\addplot[black, thick, densely dashed, domain=-3.5:10.5, samples=2] {0};
\addplot[only marks, mark=*, mark size=2.1pt, cbOrange] coordinates {
(0,0.99996) (0.7918,0.9618) (1.7609,0.9022) (3.0103,0.8282) (6.9897,0.6892)
(10,0.6496)};
\addplot[only marks, mark=square, mark size=2.1pt, thick, cbPurple] coordinates {
(1.7609,0.9927) (3.0103,0.9561) (6.9897,0.8258) (10,0.7791)};
\addplot[only marks, mark=triangle*, mark size=2.6pt, cbGreen] coordinates {
(0.7918,0.9942) (1.7609,0.9027) (3.0103,0.7630) (6.9897,0.4460) (10,0.3258)};
\addplot[itblue, thick, fill=itblue!22] coordinates {
(-0.15671,0) (-0.14626,0.00118) (-0.12650,0.00338) (-0.10822,0.00536)
(-0.09142,0.00714) (-0.07608,0.00873) (-0.06218,0.01014) (-0.04971,0.01138)
(-0.03865,0.01246) (-0.02900,0.01339) (-0.02074,0.01418) (-0.01387,0.01482)
(-0.00839,0.01534) (-0.00428,0.01572) (-0.00154,0.01597) (0,0.01611) (0,0)
} -- cycle;
\end{groupplot}
\begin{axis}[
  paperstyle, at={(group c2r1.south west)}, anchor=south west,
  xshift=0.95cm, yshift=1.15cm, scale only axis, width=3.25cm, height=1.55cm,
  xmin=-0.18, xmax=0.10, ymin=0, ymax=0.019,
  xtick={-0.15,-0.1,-0.05,0,0.05}, ytick={0,0.005,0.01,0.015},
  xticklabels={$-0.15$,,$-0.05$,,$0.05$},
  scaled y ticks=false, scaled x ticks=false,
  xticklabel style={font=\tiny, /pgf/number format/fixed},
  yticklabel style={font=\tiny, /pgf/number format/fixed,
    /pgf/number format/precision=3},
  axis background/.style={fill=white},
  title={\scriptsize zoom: certified $2{:}1$ converse},
]
\addplot[itblue, thick, fill=itblue!22] coordinates {
(-0.15671,0) (-0.14626,0.00118) (-0.13619,0.00231) (-0.12650,0.00338)
(-0.11717,0.00440) (-0.10822,0.00536) (-0.09964,0.00628) (-0.09142,0.00714)
(-0.08357,0.00796) (-0.07608,0.00873) (-0.06895,0.00945) (-0.06218,0.01014)
(-0.05577,0.01078) (-0.04971,0.01138) (-0.04400,0.01194) (-0.03865,0.01246)
(-0.03365,0.01295) (-0.02900,0.01339) (-0.02470,0.01380) (-0.02074,0.01418)
(-0.01714,0.01452) (-0.01387,0.01482) (-0.01096,0.01510) (-0.00839,0.01534)
(-0.00616,0.01554) (-0.00428,0.01572) (-0.00274,0.01586) (-0.00154,0.01597)
(-0.00068,0.01605) (-0.00017,0.01610) (0,0.01611) (0,0)
} -- cycle;
\addplot[itblue, thick, fill=itblue!22] coordinates {
(0,0) (0,0.00593) (0.00362,0.00629) (0.00723,0.00665) (0.01084,0.00700)
(0.01445,0.00736) (0.01806,0.00771) (0.02166,0.00805) (0.02526,0.00840)
(0.02886,0.00875) (0.03245,0.00909) (0.03604,0.00943) (0.03963,0.00977)
(0.04321,0.01010) (0.04321,0)
} -- cycle;
\addplot[itblue, thick, fill=itblue!22] coordinates {
(0.04321,0) (0.04321,0.00702) (0.04680,0.00737) (0.05037,0.00772)
(0.05395,0.00807) (0.05752,0.00841) (0.06109,0.00876) (0.06466,0.00910)
(0.06822,0.00944) (0.07179,0.00978) (0.07534,0.01012) (0.07890,0.01045)
(0.08245,0.01078) (0.08600,0.01111) (0.08600,0)
} -- cycle;
\end{axis}
\node[anchor=north] at ($(group c1r1.south)!0.5!(group c2r1.south)+(0,-1.0cm)$)
  {\pgfplotslegendfromname{bracketsleg}};
\end{tikzpicture}
\caption{Where $D^\star$ lies between OPTA and linear coding. The vertical axis is
the normalized distortion
$\eta(P) := \frac{D - D_{\mathrm{OPTA}}(P)}{D_{\mathrm{lin}}(P) - D_{\mathrm{OPTA}}(P)}$,
so that OPTA maps to $0$ and the best affine code to $1$. Markers are the
certified upper bounds of Tables~\ref{tab:master_snr}
and~\ref{tab:master_2to1_snr}; shaded regions are excluded by the certified
converses of Theorems~\ref{thm:main_interval} and~\ref{thm:c21_converse_interval}.
In (a), the bar marks the certified bracket for $D_{1:2}^\star(1)$;
the infimum of $\eta$ over capacity-saturating maps is $(1+2P)/P>2$
(Theorem~\ref{thm:cap_catastrophe}). In (b), the converse is too thin to see at full
scale and is magnified in the inset; it is a sawtooth because each of the three
dual anchors $P_0 \in \{1, \frac{101}{100}, \frac{51}{50}\}$ certifies only
$P \le P_0$. The certified upper bounds from the tail pulses in
Tables~\ref{tab:ls_1to2} and~\ref{tab:ls_2to1} are visually indistinguishable
from $\eta=1$ at this scale.}
\label{fig:brackets}
\end{figure}

At $0$~dB the certified interval still covers about $76\%$ of the original
OPTA-to-affine interval in expansion and $98\%$ in compression
(Fig.~\ref{fig:brackets}). For compression, the explicit lower bound exceeds OPTA by about
$0.000691$, while the best certified upper bound improves on the affine code
by about $0.00000155$.

Sections~\ref{sec:foundations}--\ref{sec:mod_2to1} present the results.
The corresponding proofs appear in Appendices~\ref{app:sec2}--\ref{app:sec6}.
Section~\ref{sec:synthesis} discusses open problems and the verification files.

\section{Existence, Determinism, and Strict Separation from OPTA}
\label{sec:foundations}

\subsection{Relaxation and Deterministic Attainment}

Because the space of deterministic Borel encoders $f:\R^m\to\R^n$ under
$\E\norm{f(\mathbf X)}_2^2 \le P_T$ is neither convex nor weakly closed, variational
analysis begins on its Young-measure relaxation, as in classical existence
arguments for Witsenhausen's counterexample and related stochastic-control problems
\cite{Witsenhausen1968,YukselLinder2012,WuVerdu2011}. Let $\cM_{m:n}(P_T) := \{\mu \in
\cP(\R^m\times\R^n) : \mu_{\mathbf X} = \gamma_{\mathbf X},\ \Lambda(\mu) :=
\int\norm{\mathbf v}_2^2\,d\mu \le P_T\}$ denote the space of randomized encoder
couplings, and let $\cG_{m:n}(P_T) := \{\mu_f := (\mathrm{id},f)_\#\gamma_{\mathbf X}
: f:\R^m\to\R^n\text{ Borel},\ \E\norm{f(\mathbf X)}_2^2 \le P_T\} \subseteq
\cM_{m:n}(P_T)$ denote the subset of deterministic Borel graphs. For $(\mathbf X,
\mathbf V) \sim \mu$ independent of $\mathbf Z \sim \mathcal N(0,I_n)$ and
$\mathbf Y := \mathbf V + \mathbf Z$, smoothing by the Gaussian kernel $\varphi_n$
creates an everywhere-positive output density $p_\mu(\mathbf y) :=
\int\varphi_n(\mathbf y-\mathbf v)\,d\mu > 0$, posterior numerator
$\mathbf m_\mu(\mathbf y) := \int\mathbf x\,\varphi_n(\mathbf y-\mathbf v)\,d\mu$,
Bayes decoder $\mathbf g_\mu(\mathbf y) := \mathbf m_\mu(\mathbf y)/p_\mu(\mathbf y)
= \E_\mu[\mathbf X\mid\mathbf Y=\mathbf y]$, signal-energy functional $M(\mu) :=
\int_{\R^n}\frac{\norm{\mathbf m_\mu(\mathbf y)}_2^2}{p_\mu(\mathbf y)}\,d\mathbf y$,
and trace distortion $\mmse_{\mathrm{vec}}(\mu) := \tr(R_{\mathbf X}) - M(\mu)$,
with $D_{\mathrm{vec}}(f) = \mmse_{\mathrm{vec}}(\mu_f)$.

Appendix~\ref{app:sec2_1} shows that $\cM_{m:n}(P_T)$ is a metrizable compact
convex set on which $M$ is continuous (Lemma~\ref{lem:weak_star_compact}; cf.\
\cite{WuVerdu2012} for related functional properties of the MMSE), and that
deterministic Borel graphs are weakly dense in it, so that relaxing to randomized
couplings costs nothing (Theorem~\ref{thm:zero_gap}):
$D_{\mathrm{vec}}^\star(P_T) = \min_{\mu\in\cM_{m:n}(P_T)}\mmse_{\mathrm{vec}}(\mu)$.
Atomlessness of $\gamma_{\mathbf X}$ moreover rules out the two-graph splitting
that a single power constraint usually permits, so every extreme point of
$\cM_{m:n}(P_T)$ is a deterministic graph (Lemma~\ref{lem:ext_boundary}).

The key observation is that minimizing $\mmse_{\mathrm{vec}}(\mu)$ means
maximizing $M(\mu)$, and the quadratic-over-linear perspective
$\frac{\norm{\mathbf m}_2^2}{p}$ makes $M$ \emph{convex} on $\cM_{m:n}(P_T)$. A
countable face-refinement form of Bauer's maximum principle on the metrizable
compact convex set $\cM_{m:n}(P_T)$, which needs neither Zorn's lemma nor regularity
assumptions, shows that $M$ attains its maximum at an extreme point, hence at a
deterministic Borel graph. More is true: combining the exact convexity deficit of
the perspective with real-analytic Fourier deconvolution and Picard's theorem (for
$m=1$) shows that \emph{no} randomized coupling can even tie
$D_{\mathrm{vec}}^\star(P_T)$ (\texttt{Cert~BE1}).

\begin{theorem}[Deterministic Attainment]
\label{thm:borel_attainment}
Let $(m,n)\in\N^2$, $R_{\mathbf X}\succ 0$, and $P_T > 0$.
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Exact perspective convexity of $M$:}
    For $\mu_0,\mu_1 \in \cM_{m:n}(P_T)$, $\theta \in (0,1)$, and $\mu_\theta :=
    (1-\theta)\mu_0 + \theta\mu_1$,
    \begin{equation}\label{eq:perspective_deficit}
      (1-\theta)M(\mu_0) + \theta M(\mu_1) - M(\mu_\theta)
      \;=\; (1-\theta)\theta\int_{\R^n}\frac{p_{\mu_0}(\mathbf y)\,p_{\mu_1}(\mathbf y)}
            {p_{\mu_\theta}(\mathbf y)}\,\norm{\mathbf g_{\mu_0}(\mathbf y) -
            \mathbf g_{\mu_1}(\mathbf y)}_2^2\,d\mathbf y \;\ge\; 0.
    \end{equation}
  \item[\textup{(b)}] \textbf{Deterministic attainment:}
    There is a deterministic Borel encoder $f^\star:\R^m\to\R^n$ with
    $\E\norm{f^\star(\mathbf X)}_2^2 \le P_T$ such that $D_{\mathrm{vec}}(f^\star) =
    D_{\mathrm{vec}}^\star(P_T) = \min_{\mu\in\cM_{m:n}(P_T)}\mmse_{\mathrm{vec}}(\mu)$.
  \item[\textup{(c)}] \textbf{Strict suboptimality of all randomized encoders:}
    Every $\mu \in \cM_{m:n}(P_T)\setminus\cG_{m:n}(P_T)$ satisfies
    $\mmse_{\mathrm{vec}}(\mu) > D_{\mathrm{vec}}^\star(P_T)$ strictly.
  \item[\textup{(d)}] \textbf{Strong $L^2(\gamma_{\mathbf X};\R^n)$ precompactness:}
    Every minimizing sequence $\{f_k\}$ in $\cG_{m:n}(P_T)$ with
    $D_{\mathrm{vec}}(f_k)\to D_{\mathrm{vec}}^\star(P_T)$ admits a subsequence
    converging strongly in $L^2(\gamma_{\mathbf X};\R^n)$ and $\gamma_{\mathbf X}$-a.e.\
    to an optimal deterministic Borel encoder $f^\star$.
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec2_2}.)}
\end{theorem}

Optimal encoders are also regular. Every optimal $f^\star$ uses its full power and
has zero mean; its Lagrange multiplier equals the Fisher--energy ratio
$\lambda^\star = \frac{1}{P_T}\E\norm{D\mathbf g^\star(\mathbf Y)}_F^2 > 0$; and, after
modification on a null set, $f^\star$ has sub-Gaussian (linear) growth
$\norm{f^\star(\mathbf x)}_2 = O(1+\norm{\mathbf x}_2)$
(Theorem~\ref{thm:fisher_regularity} in Appendix~\ref{app:sec2_3}).

\subsection{Strict Separation from OPTA for \texorpdfstring{$m \ne n$}{m != n}}

Specializing to an isotropic source $\mathbf X \sim \gamma_m = \mathcal N(0, I_m)$
with per-symbol distortion $\mmse_{m:n}(\mu) := \frac{1}{m}\mmse_{\mathrm{vec}}(\mu)$,
decomposing the joint log-likelihood ratio against an isotropic Gaussian output
prior $\mathcal N(0, (1+P)I_n)$ and an isotropic Gaussian posterior
$\mathcal N(\hat{\mathbf X}(\mathbf Y), D I_m)$ isolates four exact nonnegative
mechanisms separating any code from $D_{\mathrm{OPTA},m:n}(P) = (1+P)^{-n/m}$
(Lemma~\ref{lem:four_deficit} in Appendix~\ref{app:sec2_4}): the output's
divergence from $\mathcal N(0,(1+P)I_n)$, the encoder randomization $I(\mathbf V;
\mathbf Y\mid\mathbf X)$, the posterior's divergence from $\mathcal N(\hat{\mathbf X},
DI_m)$, and unused power.

If $\mmse_{m:n}(\mu^\star) = (1+P)^{-n/m}$, vanishing of all four deficits forces
$\mathbf V = f(\mathbf X)$ a.s., $\mathbf V \sim \mathcal N(0, P I_n)$, and an
exact Gaussian posterior identity whose log-differences across $n+1$ affinely
independent outputs force $f(\mathbf x) = A\mathbf x + \mathbf b$ a.e.: when
$m < n$, $\rank(\Cov(\mathbf V)) \le m < n$ contradicts $\Cov(\mathbf V) = P I_n$;
when $m > n$, $\Cov(\mathbf X\mid\mathbf Y) = (I_m + A^\top A)^{-1}$ retains
eigenvalue $1$ with multiplicity at least $m - n \ge 1$, contradicting $D I_m$ with
$D < 1$. Combined with Theorem~\ref{thm:borel_attainment}, this yields a single
rigidity theorem across all dimension mismatches.

\begin{theorem}[Strict Separation from OPTA]
\label{thm:qual_converse}
For every $(m,n)\in\N^2$ with $m \ne n$ and every $P > 0$,
\begin{equation}\label{eq:qual_strict}
  D_{m:n}^\star(P)
  \;=\; \min_{\mu_f\in\cG_{m:n}(nP)} D_{m:n}(f)
  \;=\; \min_{\mu\in\cM_{m:n}(nP)}\mmse_{m:n}(\mu)
  \;>\; \frac{1}{(1+P)^{n/m}} \;=\; D_{\mathrm{OPTA},m:n}(P).
\end{equation}
\textup{(Proof in Appendix~\ref{app:sec2_4}.)}
\end{theorem}

\begin{remark}[Matched Dimensions; No Explicit Margin]
At $m = n$, orthogonal linear scaling $f(\mathbf x) = \sqrt{P}\,Q\mathbf x$ ($Q \in
O(m)$) satisfies all four zero-deficit conditions simultaneously and achieves
$D_{m:m}^\star(P) = (1+P)^{-1}$. Because Theorem~\ref{thm:qual_converse} argues by
compactness and contradiction, it provides no explicit quantitative margin above
OPTA; obtaining explicit moderate-SNR lower bounds requires non-asymptotic dualities.
\end{remark}

\section{Affine Optimality and the Exact Low-SNR Law}
\label{sec:affine_lowsnr}

\subsection{Tail Bursts: Linear Coding Is Never Optimal When \texorpdfstring{$m \ne n$}{m != n}}

At low SNR the second variation at the linear code is positive along the
nontrivial transverse Hermite modes of Section~\ref{sec:spectral_cap}.
Tail pulses give a different conclusion in the $L^2$ topology. For each fixed
$P>0$, they give strictly better encoders arbitrarily close to the affine
optimum. In $1{:}2$ expansion, divert the exponentially small power $s_t = K_t^2 Q(t)$
from channel~$1$ and send the pulse $K_t\one\{X > t\}$ on the idle channel~$2$
(Fig.~\ref{fig:mechanisms}(a)). The pulse exploits the side information in $Y_1$,
which already reduces the conditional variance of $X$ from $1$ to
$(1+\Pi_t)^{-1}$; this raises the marginal MSE gain per unit power to
$(1+2P)^{-1}$, compared with $(1+2P)^{-2}$ for linear coding.

\begin{theorem}[Tail Bursts Beat Linear Coding in $1{:}2$]
\label{thm:tail_burst}
Fix any $P > 0$ and $\kappa \in \bigl(\frac{1}{1+2P},\, 1\bigr)$. For $t > 1$
sufficiently large that $s_t := \kappa t^2 Q(t) < 2P$, set $K_t := \sqrt{\kappa}\,t$,
$\Pi_t := 2P - s_t$, and define the Borel encoder
\begin{equation}\label{eq:burst_encoder}
  f_t(x) \;:=\; \bigl(\sqrt{\Pi_t}\,x,\;\; K_t\,\one\{x > t\}\bigr),
  \qquad \frac{1}{2}\E\!\left[\norm{f_t(X)}_2^2\right] \;=\; P.
\end{equation}
Since $s_t\to0$, $\|f_t-f_{\mathrm{lin}}\|_{L^2}^2
=(\sqrt{\Pi_t}-\sqrt{2P})^2+s_t\to0$, where
$f_{\mathrm{lin}}(x)=(\sqrt{2P}\,x,0)$.
Moreover, $D(f_t) < \frac{1}{1+2P} = D_{\mathrm{lin},1:2}(P)$ for all sufficiently large
$t$. Consequently, $(1+P)^{-2} < D_{1:2}^\star(P) < (1+2P)^{-1}$ for \emph{every}
$P > 0$. \textup{(Proof in Appendix~\ref{app:sec3_1}.)}
\end{theorem}

Approximating $\one\{x > t\}$ in $L^2(\gamma_1)$ by Hermite partial sums against a
fixed linearly-bounded threshold decoder preserves strict improvement without
overshooting power, showing that jump discontinuities are not required. Moreover,
optimizing the conditional step-decoder amplitude pointwise in $Y_1$ yields a
cancellation-free nonnegative $1\mathrm{D}$ integral bound suitable for
arbitrary-exponent $256$-bit ball certification (\texttt{Cert~ZD2},
\texttt{Cert~LS3}).

\begin{corollary}[Polynomial Encoders Suffice]
\label{cor:poly_subopt}
For every $P > 0$, there exists a real polynomial encoder $f_{\mathrm{poly}}:
\R\to\R^2$ (hence $C^\infty$ on $\R$ and entire on $\C$) satisfying
$\frac{1}{2}\E[\norm{f_{\mathrm{poly}}(X)}_2^2] \le P$ and
$D(f_{\mathrm{poly}}) < \frac{1}{1+2P}$.
\textup{(Proof in Appendix~\ref{app:sec3_1}.)}
\end{corollary}

\begin{proposition}[One-Dimensional Step-Decoder Bound]
\label{prop:step_cert}
For $f_t(x) = (\sqrt{\Pi}\,x, K\one\{x>t\})$ with $\Pi = 2P - K^2 Q(t) > 0$, write
$Y_1 = \sqrt{1+\Pi}\,W$ ($W\sim\mathcal N(0,1)$), $\rho := \sqrt{\frac{\Pi}{1+\Pi}}$,
$\sigma := \frac{1}{\sqrt{1+\Pi}}$, and $\tau(w) := \frac{t - \rho w}{\sigma}$.
For \emph{any} Borel threshold $\theta:\R\to\R$ and compact interval $[w_0,w_1]
\subset\R$, $D(f_t) \le \frac{1}{1+\Pi} - G_{\mathrm{step}}(t,K)$, where
\begin{equation}\label{eq:step_1d_lb}
  G_{\mathrm{step}}(t,K)
  \;:=\;
  \int_{w_0}^{w_1}
  \frac{\sigma^2\,\varphi(\tau(w))^2\,\bigl[Q(\theta(w) - K) - Q(\theta(w))\bigr]^2}
       {Q(\tau(w))\,Q(\theta(w) - K) + \Phi(\tau(w))\,Q(\theta(w))}\,
  \varphi(w)\,dw.
\end{equation}
\textup{(Proof in Appendix~\ref{app:sec3_1}.)}
\end{proposition}

In compression ($m > n \ge 1$, $\mathbf X \sim \gamma_m$) there is no idle channel.
Instead, we multiplex the rare event $\{|X_{n+1}| > a\}$ of a discarded source
coordinate onto amplitude outliers $\pm R_a$ ($R_a > \sqrt{1+P}\,a$) of channel~$1$
(Fig.~\ref{fig:mechanisms}(b)). The receiver decodes $X_1$ linearly, with clipping,
on the inner zone $|Y_1| \le \tau_a$, and decodes the sign of $X_{n+1}$ on the outer
zone $|Y_1| > \tau_a$ (\texttt{Cert~ZD3}, \texttt{Cert~LS4}).

\begin{figure}[t]
\centering
\begin{minipage}[b]{0.47\linewidth}
\centering
\begin{tikzpicture}[x=0.82cm, y=0.82cm, >=Stealth]
  \draw[->, black!60] (-3.1,0) -- (4.1,0) node[below left, font=\footnotesize] {$v_1$};
  \draw[->, black!60] (0,-1.15) -- (0,2.75) node[below left, font=\footnotesize] {$v_2$};
  \fill[black!7] (-1.6,0) circle (0.5);
  \draw[black!35, densely dotted] (-1.6,0) circle (0.5);
  \fill[black!7] (2.6,1.9) circle (0.5);
  \draw[black!35, densely dotted] (2.6,1.9) circle (0.5);
  \draw[very thick, itblue, <-] (-3.0,0) -- (1.5,0);
  \fill[itblue] (1.5,0) circle (1.6pt);
  \draw[thick, densely dashed, black!70, ->] (1.5,0.08) -- (1.5,1.82);
  \node[font=\scriptsize, right] at (1.5,0.95) {$K_t = \sqrt{\kappa}\,t$};
  \draw[very thick, cbOrange, ->] (1.5,1.9) -- (3.9,1.9);
  \node[font=\scriptsize, below, align=center] at (-1.6,-0.55)
    {$x \le t$:\\ $(\sqrt{\Pi_t}\,x,\,0)$};
  \node[font=\scriptsize, above, align=center] at (2.45,2.45)
    {$x > t$ (prob.\ $Q(t)$):\\ $(\sqrt{\Pi_t}\,x,\,K_t)$};
  \node[font=\scriptsize, black!55] at (-1.6,0.78) {noise};
\end{tikzpicture}

\small (a) $1{:}2$: tail burst on the idle channel
\end{minipage}\hfill
\begin{minipage}[b]{0.5\linewidth}
\centering
\begin{tikzpicture}[x=0.78cm, y=1.25cm, >=Stealth]
  \fill[itblue!8] (-2.55,0) rectangle (2.55,1.45);
  \draw[densely dashed, black!50] (-2.55,0) -- (-2.55,1.45);
  \draw[densely dashed, black!50] (2.55,0) -- (2.55,1.45);
  \node[font=\scriptsize, black!70, below] at (-2.55,0) {$-\tau_a$};
  \node[font=\scriptsize, black!70, below] at (2.55,0) {$\tau_a$};
  \draw[very thick, itblue, smooth, samples=90, domain=-4.4:4.4]
    plot (\x, {1.15*exp(-(\x)*(\x)/3.6)});
  \fill[cbOrange!35, smooth, samples=40, domain=2.75:4.45]
    plot (\x, {0.42*exp(-(\x-3.6)*(\x-3.6)/0.18)}) -- (4.45,0) -- (2.75,0) -- cycle;
  \draw[very thick, cbOrange, smooth, samples=40, domain=2.75:4.45]
    plot (\x, {0.42*exp(-(\x-3.6)*(\x-3.6)/0.18)});
  \fill[cbOrange!35, smooth, samples=40, domain=-4.45:-2.75]
    plot (\x, {0.42*exp(-(\x+3.6)*(\x+3.6)/0.18)}) -- (-2.75,0) -- (-4.45,0) -- cycle;
  \draw[very thick, cbOrange, smooth, samples=40, domain=-4.45:-2.75]
    plot (\x, {0.42*exp(-(\x+3.6)*(\x+3.6)/0.18)});
  \draw[->, black!60] (-4.6,0) -- (4.75,0) node[below, font=\footnotesize] {$y_1$};
  \node[font=\scriptsize, black!70, below] at (3.6,0) {$R_a$};
  \node[font=\scriptsize, black!70, below] at (-3.6,0) {$-R_a$};
  \node[font=\scriptsize, align=center] at (0,1.72)
    {$|x_2| \le a$: send $\alpha_a x_1$, decode $X_1$};
  \node[font=\scriptsize, above] at (3.6,0.5) {$x_2 > a$};
  \node[font=\scriptsize, above] at (-3.6,0.5) {$x_2 < -a$};
\end{tikzpicture}

\small (b) $2{:}1$: nullspace pulse on the occupied channel
\end{minipage}
\caption{The two tail mechanisms behind
Theorems~\ref{thm:tail_burst}--\ref{thm:comp_upper} (schematic, not to scale).
(a) In $1{:}2$ expansion, the encoder transmits $X$ linearly on channel~$1$ and
switches on a pulse of height $K_t$ on the idle channel~$2$ when $X > t$.
(b) In $2{:}1$ compression, the encoder transmits $X_1$ linearly while
$|X_2| \le a$ and sends the far outlier $R_a\sgn(X_2)$ otherwise; the receiver
decodes $X_1$ inside $[-\tau_a, \tau_a]$ and $\sgn(X_2)$ outside. The outlier mass
$2Q(a)$ is magnified for visibility. Both pulses cost exponentially small power but
buy MSE at a marginal rate strictly above that of linear coding.}
\label{fig:mechanisms}
\end{figure}

\begin{theorem}[Strict Two-Sided Bounds for Compression]
\label{thm:comp_upper}
For every $m > n \ge 1$ and every $P > 0$,
\begin{equation}\label{eq:comp_sandwich}
  \frac{1}{(1+P)^{n/m}}
  \;<\; \min_{\mu\in\cM_{m:n}(nP)}\mmse_{m:n}(\mu)
  \;=\; D_{m:n}^\star(P)
  \;<\; 1 - \frac{n}{m}\frac{P}{1+P} \;=\; D_{\mathrm{lin},m:n}(P),
\end{equation}
and there exists a multivariate real polynomial $f_{\mathrm{poly}}:\R^m\to\R^n$
(hence $C^\infty$ on $\R^m$ and entire on $\C^m$) with $\frac{1}{n}
\E\norm{f_{\mathrm{poly}}(\mathbf X)}_2^2 \le P$ and $D_{m:n}(f_{\mathrm{poly}}) <
D_{\mathrm{lin},m:n}(P)$. \textup{(Proof in Appendix~\ref{app:sec3_1}.)}
\end{theorem}

Combined with Theorem~\ref{thm:borel_attainment}, Theorems~\ref{thm:tail_burst}
and~\ref{thm:comp_upper} force every optimal deterministic encoder to be
non-degenerate at every SNR (\texttt{Cert~BE4}).

\begin{corollary}[Geometry of Optimal Encoders]
\label{cor:opt_geometry}
For every $P > 0$: (i) every optimal deterministic encoder $f^\star:\R\to\R^2$ for
$1{:}2$ expansion has full-rank output covariance $\Cov(f^\star(X)) \succ 0$; and
(ii) every optimal deterministic encoder $f^\star:\R^2\to\R$ for isotropic $2{:}1$
compression breaks reflection symmetry across \emph{every} line through the origin
in $\R^2$ (whereas every reflection-even Borel map $f(x_1,-x_2) = f(x_1,x_2)$
satisfies $D_{2:1}(f) \ge D_{\mathrm{lin},2:1}(P)$ globally).
\textup{(Proof in Appendix~\ref{app:sec3_1}.)}
\end{corollary}

\subsection{Characterization of Affine Optimality}

For arbitrary dimensions $(m,n)$ and source covariances $R_{\mathbf X} \succ 0$,
the reverse water-filling condition is exactly the boundary of affine optimality.
Whenever it fails, one of three tail mechanisms beats every affine code:
idle-channel tail bursts ($m < n$), successive-interference-cancellation (SIC) tail
bursts ($m \ge n$ with $\sigma_1 > \sigma_n$), or amplitude-multiplexed nullspace
pulses ($m > n$ above the water level).

\begin{theorem}[Characterization of Affine Optimality]
\label{thm:vector_iff}
Let $(m, n) \in \N^2$, $\mathbf X \sim \mathcal N(0, R_{\mathbf X})$ with
eigenvalues $\sigma_1^2 \ge \dots \ge \sigma_m^2 > 0$, $\mathbf Z \sim
\mathcal N(0, I_n)$ independent of $\mathbf X$, and $P_T > 0$. There exists an affine encoder attaining $D_{\mathrm{vec}}^\star(P_T)$ if and only if
\begin{equation}\label{eq:vector_iff_cond}
  m \;\ge\; n,
  \qquad
  \sigma_1 = \sigma_2 = \dots = \sigma_n =: \sigma,
  \qquad\text{and (whenever $m > n$)}\qquad
  \sigma_{n+1}^2 \;\le\; \frac{\sigma^2}{1 + P_T/n}.
\end{equation}
In particular:
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Isotropic sources:} When
    $R_{\mathbf X} = \sigma^2 I_m$, affine coding is globally optimal at some
    (equivalently, every) $P_T > 0$ \textbf{if and only if $m = n$}.
  \item[\textup{(b)}] \textbf{Matched dimensions ($m = n \ge 2$):}
    Affine coding is globally optimal iff $R_{\mathbf X} = \sigma^2 I_m$,
    giving a counterexample to \cite[Corollary~8]{AkyolViswanathaRoseRamstad2014} for anisotropic sources. At $m = n = 2$,
    $R_{\mathbf X} = \diag(1, \frac{1}{1000})$, and $P_T = 2$, every affine
    encoder has $D_{\mathrm{vec}} \ge \frac{1003}{3000} = 0.334333\dots$, whereas
    an explicit smooth entire encoder achieves $\le 0.32529903$ (\texttt{Cert~ZD3}).
  \item[\textup{(c)}] \textbf{Anisotropic compression threshold
    ($m > n$, $\sigma_1=\dots=\sigma_n=\sigma>\sigma_{n+1}$):} Affine coding is
    globally optimal for $0 < P_T \le P_T^\star := n\bigl(\frac{\sigma^2}
    {\sigma_{n+1}^2} - 1\bigr)$ and strictly suboptimal for all $P_T > P_T^\star$,
    including powers below the first negative second variation. For
    $m=2$, $n=1$, and $R_{\mathbf X}=\diag(\frac32,1)$, the global threshold is
    $P_T^\star=\frac12$ and the Hermite instability threshold is
    $P_c^{\mathrm{loc}}=1+\sqrt2$. At $P_T=1$ an explicit witness beats
    every affine encoder by $\ge 4.57\times 10^{-267}$ (\texttt{Cert~ZD3}).
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec3_2}.)}
\end{theorem}

\paragraph{A quadratic counterexample in matched dimensions.}
In the setting of part~(b), the best affine code spends all its energy on $X_1$.
By the affine allocation formula in Appendix~\ref{app:sec3_2}, its minimum
trace distortion is the minimum over $0\le u\le2$ of $(3-u)^{-1}+[1000(1+u)]^{-1}$, an increasing function of $u$.
Write $a=\sqrt{15/8}$ and transmit
$f(x_1,x_2)=(a x_1,(x_1^2-1)/4)$. Its energy is $15/8+2/16=2$.
Use the two decoder features $H=(Y_1,Y_1Y_2)^\top$ to estimate $X_1$ and
estimate $X_2$ by zero. The Gaussian moments give
\[
  G=\E[HH^\top]=\begin{pmatrix}23/8&15/16\\15/16&267/64\end{pmatrix},
  \qquad h=\E[H X_1]=a\begin{pmatrix}1\\1/2\end{pmatrix}.
\]
The decoder $h^\top G^{-1}H$ has MSE $1-h^\top G^{-1}h=632/1897$ for $X_1$.
The trace distortion is therefore $632/1897+1/1000$, beating the affine optimum
$1/3+1/1000$ by exactly $1/5691$. This explicit two-dimensional code is a
counterexample to Corollary~8 of Akyol et al.\
\cite{AkyolViswanathaRoseRamstad2014}, which asserts that linear mappings are
optimal whenever the source and channel dimensions match, for every Gaussian
source covariance, noise covariance, and power budget; here $m=n=2$ and the
noise is white. The sharper bound in part~(b) uses the
Fourier--polynomial encoder of Table~\ref{tab:p1_hierarchy}.

\paragraph{Proof idea for Theorem~\ref{thm:vector_iff}.}
\emph{Sufficiency} is reverse water-filling. Under \eqref{eq:vector_iff_cond}, the
top-$n$ projection attains OPTA, because $I(\mathbf X;\mathbf Y) \le
\frac{n}{2}\ln(1+P_T/n)$ and the Gaussian rate--distortion bound applies to each
independent coordinate. \emph{Necessity}: if \eqref{eq:vector_iff_cond} fails, the
best affine code has slack of one of three kinds.
\begin{itemize}
  \item $m < n$: it leaves a channel idle.
  \item $\sigma_1 > \sigma_n$: it allocates unequal powers to two channels.
  \item $m > n$ and $\sigma_{n+1}^2 > \sigma^2/(1+P_T/n)$: it discards a component
    lying above the water level.
\end{itemize}
In each case the receiver can detect a rare source event from a pulse. The
resulting reduction in MSE exceeds the cost of taking the pulse energy from
the linear transmission. Theorem~\ref{thm:tail_burst}
is the prototype of this mechanism.

\begin{remark}[Colored Noise; Consistency with Prior Work]
For $\mathbf Z \sim \mathcal N(0, R_{\mathbf Z})$ ($R_{\mathbf Z}\succ 0$), noise
whitening $\tilde{\mathbf Y} = R_{\mathbf Z}^{-1/2}\mathbf Y$ reduces the whitened
budget $\E\norm{R_{\mathbf Z}^{-1/2}f(\mathbf X)}_2^2 \le P_T$ directly to
Theorem~\ref{thm:vector_iff}, whereas an unweighted physical budget becomes the ellipsoidal constraint
$\E[\tilde f(\mathbf X)^\top R_{\mathbf Z}\tilde f(\mathbf X)]\le P_T$ on the
whitened encoder $\tilde f=R_{\mathbf Z}^{-1/2}f$. The matched-dimensional
counterexample above already uses white noise. Theorems~\ref{thm:tail_burst}--\ref{thm:vector_iff} remain fully compatible
with asymptotic linearity as $P \downarrow 0$ \cite{AkyolRose2012,
AkyolViswanathaRoseRamstad2014} (since burst $L^2$ norm $\to 0$) and with numerical
annealing \cite{MehmetogluAkyolRose2015} (since bounded quadrature grids miss tail
events below $e^{-\Theta(\ln(1/P)/P^2)}$).
\end{remark}

\subsection{The Exact \texorpdfstring{$\frac{\ln(1/P)}{P^2}$}{ln(1/P)/P2} Law}

Why does the true low-SNR gain scale as $\exp(-c^\star\frac{\ln(1/P)}{P^2})$ rather
than $\exp(-c/P)$ or a power of $P$? In the posterior log-odds of a tail pulse at
threshold $t$, the deterministic signal drift grows as $\Theta(P t^2)$ while the
Gaussian channel-noise fluctuation $\sqrt{\kappa}\,t Z$ has standard deviation
$\Theta(t)$; keeping the miss probability smaller than the $O(P)$ efficiency window
therefore forces $P t \gtrsim \sqrt{2\ln(1/P)}$, i.e., $\frac{1}{2}t^2 \gtrsim
\frac{\ln(1/P)}{P^2}$. The following two theorems show that this heuristic is
sharp in both directions, over \emph{all} Borel and randomized encoders and without
moment or smoothness assumptions.

\begin{theorem}[Low-SNR Converse]
\label{thm:ls_converse}
Fix $0<\varepsilon<1/4$. A common sufficient threshold for expansion and
compression is
\[
 P_0(\varepsilon)=\exp\!\left[-\max\{10^{15},(10^4/\varepsilon)^2\}\right].
\]
For every $0<P\le P_0(\varepsilon)$ the following bounds hold over all Borel
encoders and all randomized couplings.
\begin{align}\label{eq:ls_converse}
  D_{\mathrm{lin},1:2}(P) - D_{1:2}^\star(P)
  &\;\le\; \exp\!\left(-(1 - \varepsilon)\frac{\ln(1/P)}{P^2}\right), \nonumber\\
  D_{\mathrm{lin},2:1}(P) - D_{2:1}^\star(P)
  &\;\le\; \exp\!\left(-(4 - \varepsilon)\frac{\ln(1/P)}{P^2}\right).
\end{align}
\textup{(Proof in Appendices~\ref{app:ls_converse}--\ref{app:2to1}.)}

\end{theorem}

\paragraph{Proof idea for Theorem~\ref{thm:ls_converse}.}
After centering and an $O(2)$ alignment, $D_{\mathrm{lin}} - \mmse(\mu)$ equals an
exact difference $\int N_\beta^2/p_\mu - \mathrm{Pen}$
(Lemma~\ref{lem:ls_global_id}). In it, every point $(x,v)$ of the coupling pays a
penalty and can earn at most its \emph{oracle} share $(x-\beta v_1)^2$. The two
differ by exactly $\mathrm{Sur}(x,v) = \frac{(1+a_1^2)x^2 - \norm{v}_2^2}{(1+a_1^2)^2}$.
A point therefore gains only if $\norm{v}_2$ lies in a window of relative width
$O(P)$ below $\sqrt{1+a_1^2}\,|x|$, and only when its output $v+Z$ escapes the
Gaussian bulk of the linear code. A downward noise excursion of size
$(1-\frac{\varepsilon}{5})\sqrt{2\ln(1/P)}$ along $v$ pulls the output back into the
bulk with probability $\gtrsim P^{(1-\varepsilon/5)^2}$. This exceeds the $O(P)$
surplus unless $P|x| \gtrsim \sqrt{2\ln(1/P)}$, so only $|x| \gtrsim r_\star :=
(1-\frac{\varepsilon}{2})\sqrt{2\ln(1/P)}/P$ can contribute, at total cost
$e^{-r_\star^2/2}$.

Making this rigorous needs two further ingredients. A three-stage bootstrap first
shows that the nonlinear energy $\kappa = E - a_1^2$ is super-exponentially small, so
the bulk density is intact out to radius $4r_\star$. Mehler--Hermite bounds then
control small perturbations of the linear code. In compression the corresponding drift is half as large. The critical
source radius doubles, multiplying the Gaussian tail exponent by four
(Appendix~\ref{app:2to1}).

\begin{theorem}[Matching Achievability and the Total-Energy Law]
\label{thm:ls_constructive}
Fix any $\varepsilon > 0$. Setting $c_P := \frac{1}{\ln(1/P)}$, in $1{:}2$ expansion
the tail-burst encoder \eqref{eq:burst_encoder} with $\kappa_P = 1 - c_P P$ and
$t_P = \frac{\sqrt{2(1+\varepsilon/2)\ln(1/P)}}{P}$ achieves $D_{\mathrm{lin},1:2}(P) -
D_{1:2}(f_P) \ge \exp(-(1+\varepsilon)\frac{\ln(1/P)}{P^2})$ for small $P > 0$; in
$2{:}1$ compression the nullspace-multiplexed encoder with $a_P =
\frac{2\sqrt{2(1+\varepsilon/6)\ln(1/P)}}{P}$, $\tau_P = \sqrt{(1+P)(a_P^2+4\ln(1/P))}$,
and $R_P = (1+P)\sqrt{1-c_P P}\,a_P$ achieves $D_{\mathrm{lin},2:1}(P) - D_{2:1}(f_P)
\ge \exp(-(4+\varepsilon)\frac{\ln(1/P)}{P^2})$ (and likewise over real polynomials).
Combined with Theorem~\ref{thm:ls_converse},
\begin{equation}\label{eq:ls_exact_limits}
  \lim_{P\downarrow 0}\frac{P^2}{\ln(1/P)}\ln\frac{1}{D_{\mathrm{lin},1:2}(P) - D_{1:2}^\star(P)}
  \;=\; 1,
  \qquad
  \lim_{P\downarrow 0}\frac{P^2}{\ln(1/P)}\ln\frac{1}{D_{\mathrm{lin},2:1}(P) - D_{2:1}^\star(P)}
  \;=\; 4,
\end{equation}
so in total linear transmit energy $E$ ($E = 2P$ in $1{:}2$; $E = P$ in $2{:}1$) both
obey the same limit $\lim_{E\downarrow 0}\frac{E^2}{\ln(1/E)}\ln
\frac{1}{D_{\mathrm{lin}} - D^\star} = 4$.
\textup{(Proof in Appendix~\ref{app:sec3_5}.)}
\end{theorem}

\begin{corollary}[Tangency to All Orders]
\label{cor:ls_tangency}
As $P \downarrow 0$, for \emph{every} $C > 0$ and \emph{every} integer $N \ge 1$,
$0 < D_{\mathrm{lin}}(P) - D^\star(P) = O(e^{-C/P}) = O(P^N)$ in both $1{:}2$ and
$2{:}1$; in particular, $D_{1:2}^\star(P) = 1 - 2P + 4P^2 - 8P^3 + o(P^3)$ and
$D_{2:1}^\star(P) = 1 - \frac{P}{2} + \frac{P^2}{2} - \frac{P^3}{2} + o(P^3)$.
\textup{(Proof in Appendix~\ref{app:sec3_5}.)}
\end{corollary}

\begin{remark}[Explicit-Threshold Converse versus Certified Ladders]
The common threshold in Theorem~\ref{thm:ls_converse} absorbs the fixed
bootstrap constants and the $\varepsilon$-dependent noise margins in both
converses. Tables~\ref{tab:ls_1to2}--\ref{tab:ls_2to1} certify concrete finite-SNR upper-bound
witnesses from $0\ \mathrm{dB}$ down to $-23.98\ \mathrm{dB}$ ($1{:}2$) and
$-40\ \mathrm{dB}$ ($2{:}1$) in $256$-bit \texttt{flint.arb}. Across the tabulated SNRs, the upper bounds on the normalized
exponents decrease to $1.166$ and $4.775$, respectively, rounded upward (Fig.~\ref{fig:lowsnr}).
The threshold $P_0(\varepsilon)\le e^{-10^{15}}$ lies far below every tabulated SNR,
so the theorem and the tables cover disjoint SNR ranges; the tables certify
upper-bound witnesses and do not use the converse.
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{groupplot}[
  paperstyle,
  group style={group size=2 by 1, horizontal sep=1.55cm},
  scale only axis, width=0.375\linewidth, height=4.4cm,
  xmode=log, log basis x=10,
  legend cell align=left,
]
\nextgroupplot[
  title={(a) per-channel SNR $P$},
  xlabel={$1/P$}, ylabel={$\frac{P^2}{\ln(1/P)}\ln\frac{1}{\Delta D}$},
  xmin=6, xmax=1.6e4, ymin=0, ymax=9.5, ytick={0,1,4,6,8},
  legend pos=north east,
]
\addplot[black!50, densely dashed, domain=6:1.6e4, samples=2, forget plot] {1};
\addplot[black!50, densely dashed, domain=6:1.6e4, samples=2, forget plot] {4};
\addplot[itblue, thick, mark=*, mark size=1.9pt] coordinates {
(10,2.242224) (20,1.608700) (40,1.345823) (100,1.204074) (250,1.165806)};
\addlegendentry{$1{:}2$ (Table~\ref{tab:ls_1to2})}
\addplot[cbOrange, thick, mark=square*, mark size=1.8pt] coordinates {
(10,8.634868) (20,6.316099) (40,5.466371) (100,5.259573) (250,5.061227)
(1000,4.930113) (10000,4.774051)};
\addlegendentry{$2{:}1$ (Table~\ref{tab:ls_2to1})}
\node[font=\scriptsize, black!60, anchor=south west] at (axis cs:2e3,1) {$c^\star_{1:2}=1$};
\node[font=\scriptsize, black!60, anchor=north west] at (axis cs:2e3,4) {$c^\star_{2:1}=4$};
\nextgroupplot[
  title={(b) total linear energy $E$},
  xlabel={$1/E$}, ylabel={$\frac{E^2}{\ln(1/E)}\ln\frac{1}{\Delta D}$},
  xmin=3, xmax=1.6e4, ymin=0, ymax=14, ytick={0,4,8,12},
]
\addplot[black!50, densely dashed, domain=3:1.6e4, samples=2] {4};
\addplot[itblue, thick, mark=*, mark size=1.9pt] coordinates {
(5,12.831586) (10,8.371863) (20,6.628868) (50,5.669663) (125,5.332670)};
\addplot[cbOrange, thick, mark=square*, mark size=1.8pt] coordinates {
(10,8.634868) (20,6.316099) (40,5.466371) (100,5.259573) (250,5.061227)
(1000,4.930113) (10000,4.774051)};
\node[font=\scriptsize, black!60, anchor=north west] at (axis cs:1.5e3,4) {$c_E^\star=4$};
\end{groupplot}
\end{tikzpicture}
\caption{Certified approach to the exact low-SNR constants. Each marker is a
certified witness from Tables~\ref{tab:ls_1to2}--\ref{tab:ls_2to1}, with
$\Delta D \le D_{\mathrm{lin}} - D^\star$, so it is an upper bound on the normalized
exponent of $D_{\mathrm{lin}} - D^\star$; by Theorem~\ref{thm:ls_converse}, no
encoder can push this exponent below the dashed limit as $P \downarrow 0$.
(a) Per-channel SNR: the
limits are $1$ for $1{:}2$ and $4$ for $2{:}1$. (b) The same witnesses in terms of
the total linear transmit energy ($E = 2P$ for $1{:}2$, $E = P$ for $2{:}1$): both
problems approach the common constant $4$ of
Theorem~\ref{thm:ls_constructive}.}
\label{fig:lowsnr}
\end{figure}

\begin{table}[t]
\centering
\caption{Certified $1{:}2$ tail-burst witnesses
$f_t(x)=(\sqrt{\Pi}\,x, K\one\{x>t\})$ in $256$-bit ball arithmetic. $\Delta D$ is a
certified lower bound on $D_{\mathrm{lin},1:2}(P) - D_{1:2}(f_t)$.
For the tabulated finite-SNR witnesses, use
$\theta(w)=K/2+[\tau(w)^2/2+\beta_0]/K$ in Proposition~\ref{prop:step_cert}.
Rows with
$P \ge \frac{1}{8}$ use \texttt{Cert~ZD2}; rows with $P \le \frac{1}{10}$ form the
exponent-calibrated ladder \texttt{Cert~LS3}, whose final column bounds the normalized exponent from above
(Fig.~\ref{fig:lowsnr}). At $P=\frac{1}{20}$, \texttt{Cert~ZD2} also certifies the
conservative choice $(t,K,\beta_0) = (85,\frac{416}{5},\frac{9}{2})$ with
$\Delta D \ge 6.26\times 10^{-1570}$.}
\label{tab:ls_1to2}
\scriptsize\setlength{\tabcolsep}{4.5pt}\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}ccccccc@{}}
\toprule
$P$ & CSNR (dB) & $(t,\, K,\, \beta_0) \in \Q^3$ & $[w_0, w_1]$ & $G_{\mathrm{step}}/G_{\mathrm{need}}$ & Certified $\Delta D$ & $\frac{P^2}{\ln(1/P)}\ln\frac{1}{\Delta D}$ \\
\midrule
$1$             & $0.00$   & $(7,\, \frac{29}{5},\, 2)$                  & $[-2, 16]$ & $\ge 1.1629340$ & $\ge 7.79\times 10^{-13}$        & --- \\
$\frac{1}{2}$   & $-3.01$  & $(10,\, \frac{44}{5},\, \frac{5}{2})$       & $[0, 18]$  & $\ge 1.0807210$ & $\ge 1.19\times 10^{-23}$        & --- \\
$\frac{1}{4}$   & $-6.02$  & $(16,\, \frac{74}{5},\, 3)$                 & $[2, 20]$  & $\ge 1.0313800$ & $\ge 1.95\times 10^{-57}$        & --- \\
$\frac{1}{8}$   & $-9.03$  & $(32,\, \frac{154}{5},\, \frac{7}{2})$      & $[7, 25]$  & $\ge 1.0394510$ & $\ge 1.30\times 10^{-223}$       & --- \\
\midrule
$\frac{1}{10}$  & $-10.00$ & $(32,\, \frac{317}{10},\, 4)$               & $[8, 19]$  & $\ge 1.0015751$ & $\ge 5.9931\times 10^{-225}$     & $\le 2.242224$ \\
$\frac{1}{20}$  & $-13.01$ & $(62,\, \frac{617}{10},\, 4)$               & $[14, 25]$ & $\ge 1.0001665$ & $\ge 6.5118\times 10^{-838}$     & $\le 1.608700$ \\
$\frac{1}{40}$  & $-16.02$ & $(126,\, \frac{1257}{10},\, 5)$             & $[22, 33]$ & $\ge 1.0001072$ & $\ge 1.8102\times 10^{-3450}$    & $\le 1.345823$ \\
$\frac{1}{100}$ & $-20.00$ & $(333,\, \frac{6653}{20},\, \frac{13}{2})$  & $[42, 53]$ & $\ge 1.0000465$ & $\ge 3.4072\times 10^{-24082}$   & $\le 1.204074$ \\
$\frac{1}{250}$ & $-23.98$ & $(897,\, \frac{4484}{5},\, 6)$              & $[75, 86]$ & $\ge 1.0000204$ & $\ge 1.7101\times 10^{-174721}$  & $\le \mathbf{1.165806}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Certified $2{:}1$ nullspace-pulse witnesses
$f_a(w_1,w_2) = \alpha_a w_1\one\{|w_2|\le a\} + R_a\sgn(w_2)\one\{|w_2|>a\}$ in
$256$-bit ball arithmetic. $\Delta D$ is a certified lower bound, per source symbol,
on the gain over the best affine code. The upper rows (\texttt{Cert~ZD3}) cover an
anisotropic source and SNRs below the directional second-variation instability threshold; the last column bounds the normalized exponent down to $-40$~dB
(\texttt{Cert~LS4}, Fig.~\ref{fig:lowsnr}). At $P=\frac{1}{20}$, \texttt{Cert~ZD3} also certifies the
conservative choice $a=420$ with $\Delta D \ge 5.33\times 10^{-38307}$.}
\label{tab:ls_2to1}
\scriptsize\setlength{\tabcolsep}{2.6pt}\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lcccccc@{}}
\toprule
$(\sigma_1^2,\sigma_2^2)$ & $P$ & CSNR (dB) & Witness parameters & $\omega_a = R_a - \tau_a$ & Certified $\Delta D$ & $\frac{P^2}{\ln(1/P)}\ln\frac{1}{\Delta D}$ \\
\midrule
$(\frac{3}{2}, 1)$ & $1$           & $0.00$   & $(a,\gamma^2)=(35,\, \frac{9}{4})$                        & $\sqrt{5\ln 35}$  & $\ge 2.28\times 10^{-267}$           & --- \\
$(1, 1)$           & $\frac{4}{5}$ & $-0.97$  & $(a,\gamma^2)=(12,\, \frac{11}{5})$                       & $\sqrt{5\ln 12}$  & $\ge 9.58\times 10^{-33}$            & --- \\
$(1, 1)$           & $\frac{1}{2}$ & $-3.01$  & $(a,\gamma^2)=(24,\, \frac{7}{4})$                        & $\sqrt{5\ln 24}$  & $\ge 1.43\times 10^{-126}$           & --- \\
$(1, 1)$           & $\frac{1}{4}$ & $-6.02$  & $(a,\gamma^2)=(75,\, \frac{11}{8})$                       & $\sqrt{5\ln 75}$  & $\ge 2.62\times 10^{-1222}$          & --- \\
$(1, 1)$           & $\frac{1}{8}$ & $-9.03$  & $(a,\gamma^2)=(190,\, \frac{19}{16})$                     & $\sqrt{5\ln 190}$ & $\ge 1.08\times 10^{-7839}$          & --- \\
\midrule
$(1, 1)$           & $\frac{1}{10}$    & $-10.00$ & $(a,\tau_a,R_a)=(63,\, \frac{1323}{20},\, \frac{343}{5})$          & $\frac{49}{20}$ & $\ge 3.2601\times 10^{-864}$        & $\le 8.634868$ \\
$(1, 1)$           & $\frac{1}{20}$    & $-13.01$ & $(a,\tau_a,R_a)=(123,\, \frac{1261}{10},\, \frac{2579}{20})$       & $\frac{57}{20}$ & $\ge 1.0634\times 10^{-3287}$       & $\le 6.316099$ \\
$(1, 1)$           & $\frac{1}{40}$    & $-16.02$ & $(a,\tau_a,R_a)=(254,\, \frac{1286}{5},\, \frac{5199}{20})$        & $\frac{11}{4}$  & $\ge 1.1881\times 10^{-14012}$      & $\le 5.466371$ \\
$(1, 1)$           & $\frac{1}{100}$   & $-20.00$ & $(a,\tau_a,R_a)=(696,\, \frac{1399}{2},\, \frac{7027}{10})$        & $\frac{16}{5}$  & $\ge 3.4885\times 10^{-105192}$     & $\le 5.259573$ \\
$(1, 1)$           & $\frac{1}{250}$   & $-23.98$ & $(a,\tau_a,R_a)=(1869,\, \frac{7491}{4},\, \frac{9381}{5})$        & $\frac{69}{20}$ & $\ge 5.2883\times 10^{-758533}$     & $\le 5.061227$ \\
$(1, 1)$           & $\frac{1}{1000}$  & $-30.00$ & $(a,\tau_a,R_a)=(8253,\, \frac{165143}{20},\, \frac{165219}{20})$  & $\frac{19}{5}$  & $\ge 4.6855\times 10^{-14790338}$   & $\le 4.930113$ \\
$(1, 1)$           & $\frac{1}{10000}$ & $-40.00$ & $(a,\tau_a,R_a)=(93777,\, \frac{937817}{10},\, \frac{375145}{4})$  & $\frac{91}{20}$ & $\ge 3.5511\times 10^{-1909620142}$ & $\le \mathbf{4.774051}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Local Theory: Spectral Duality, Pitchfork Reversal, and Capacity Saturation}
\label{sec:spectral_cap}

\subsection{Second Variation and the Total-Energy Isomorphism}

Let $h_k(x) := \He_k(x)/\sqrt{k!}$ ($k \ge 0$) denote the orthonormal probabilists'
Hermite basis of $L^2(\gamma_1)$. Diagonalizing the second variation of the MSE
around $f_{\mathrm{lin}}$ in this basis reveals an exact spectral isomorphism between
$1{:}2$ expansion and $2{:}1$ compression in terms of total energy, together with a
parity split: the threshold for a negative second variation along a $\Z_2$-odd
mode is strictly higher than that along a parity-breaking mode \cite{HeklandFloorRamstad2009} (Fig.~\ref{fig:spectrum}(a);
\texttt{Cert~ZD1}, \texttt{Cert~ZD3}).

The expansions below are stated along fixed polynomial directions; by
Lemma~\ref{lem:path_smooth} in Appendix~\ref{app:sec4_0}, they are Taylor expansions
of the distortion with the stated remainders. Their
diagonal quadratic forms extend continuously to the indicated $L^2$ spaces
because the eigenvalues are bounded for each fixed $P$.
These extensions are quadratic forms, not assertions of a uniform second-order
Taylor expansion in $L^2$. In particular, a nonnegative second variation does
not imply $L^2$-local minimality; the tail perturbations of
Theorems~\ref{thm:tail_burst} and~\ref{thm:comp_upper} give strict improvements
arbitrarily close to the linear encoder in the respective $1{:}2$ and $2{:}1$
problems.

\begin{theorem}[Second Variation and Spectral Isomorphism]
\label{thm:hermite_duality}
\leavevmode
\begin{enumerate}
  \item[\textup{(a)}] \textbf{$1{:}2$ expansion Hessian and parity split:}
    Around $f_{\mathrm{lin}}(x) = (\sqrt{2P}\,x, 0)$ along $f_{\varepsilon,1}(x) =
    (2P - \varepsilon^2\norm{\eta}_{L^2(\gamma_1)}^2)^{1/2}x$ and $f_{\varepsilon,2}(x)
    = \varepsilon\eta(x)$ ($\eta=\sum_{k\ge1}c_k h_k$ a finite sum),
    \begin{equation}\label{eq:hermite_hess}
    \begin{aligned}
      D_{1:2}(f_\varepsilon) - D_{\mathrm{lin},1:2}(P)
      &\;=\; \frac{\varepsilon^2}{2}\sum_{k=1}^\infty \lambda_k^{(1:2)}(P)\,c_k^2 + O(\varepsilon^4), \\
      \lambda_k^{(1:2)}(P)
      &\;=\; \frac{2}{(1+2P)^2}\left[1 - k\left(\frac{2P}{1+2P}\right)^{k-1}\right].
    \end{aligned}
    \end{equation}
    The linear rotation mode has $\lambda_1^{(1:2)}=0$. Among the remaining
    modes, the first to cross zero is $\lambda_2^{(1:2)}$, at
    $P_c^{\mathrm{even}}(1{:}2) = \frac{1}{2}$ along $h_2(x)$, while
    the second variation along every fixed $\Z_2$-odd polynomial transverse
direction remains nonnegative up to $P_c^{\mathrm{odd}}(1{:}2)
    = \frac{\sqrt{3}+1}{4} \approx 0.683013$, where the $h_3(x)$ mode first vanishes
    among the non-rotation odd modes.
  \item[\textup{(b)}] \textbf{$2{:}1$ compression Hessian and total-energy isomorphism:}
    Around $f_{\mathrm{lin}}(x_1,x_2) = \sqrt{P}\,x_1$ along $f_\varepsilon(x_1,x_2) =
    \sqrt{P-\varepsilon^2}\,x_1 + \varepsilon g(x_1,x_2)$ ($g = \sum_{(m,\ell)\ne(1,0)}
    c_{m,\ell}h_m(x_1)h_\ell(x_2)$ a finite sum, $\sum c_{m,\ell}^2 = 1$),
    \begin{equation}\label{eq:comp_hess}
      D_{2:1}(f_\varepsilon) - D_{\mathrm{lin},2:1}(P)
      \;=\; \frac{\varepsilon^2}{2}\sum_{(m,\ell)\ne(1,0)}
            \lambda_{m,\ell}^{(2:1)}(P)\,c_{m,\ell}^2 + O(\varepsilon^3),
    \end{equation}
    where $\lambda_{m,\ell}^{(2:1)}(P) = \frac{1}{1+P} > 0$ ($\ell \ge 2$),
    $\lambda_{m,0}^{(2:1)}(P) = \frac{1}{1+P}[1 - (\frac{P}{1+P})^{m-1}
    (\frac{m-P}{1+P})^2] > 0$ ($m \ne 1$), and along the linear-in-$x_2$ modes
    $\ell = 1$ ($g = h_m(x_1)x_2$, $m \ge 0$),
    \begin{equation}\label{eq:spectral_iso}
      \lambda_{m,1}^{(2:1)}(P)
      \;=\; \frac{1}{1+P}\left[1 - (m+1)\left(\frac{P}{1+P}\right)^m\right],
      \qquad
      \lambda_{m+1}^{(1:2)}(E/2)
      = \frac{2}{1+E}\,\lambda_{m,1}^{(2:1)}(E)
      \quad (E > 0).
    \end{equation}
    Thus in total linear transmit energy $E := \E\norm{f_{\mathrm{lin}}}_2^2$
    ($E = 2P$ in $1{:}2$; $E = P$ in $2{:}1$), both problems share the identical
    stability factor $1 - (m+1)(\frac{E}{1+E})^m$ and identical critical energies
    $E_c^{\mathrm{even}} = 1$ ($P_c^{\mathrm{loc}}(2{:}1) = 1$ along $x_1 x_2$) and
    $E_c^{\mathrm{odd}} = \frac{\sqrt{3}+1}{2}$ ($P_c^{\mathrm{odd}}(2{:}1) =
    \frac{\sqrt{3}+1}{2} \approx 1.366025$ along $h_2(x_1)x_2$).
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec4_1}.)}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{groupplot}[
  paperstyle,
  group style={group size=2 by 1, horizontal sep=1.7cm},
  scale only axis, width=0.375\linewidth, height=4.4cm,
  legend cell align=left,
]
\nextgroupplot[
  title={(a) second-variation spectrum},
  xlabel={total linear energy $E$},
  ylabel={$1-(k+1)\bigl(\frac{E}{1+E}\bigr)^{k}$},
  xmin=0, xmax=3, ymin=-0.95, ymax=1.08,
  xtick={0,0.5,1,1.5,2,2.5,3}, ytick={-0.5,0,0.5,1},
  legend pos=north east,
]
\addplot[black!60, domain=0:3, samples=2, forget plot] {0};
\addplot[itblue, very thick, domain=0:3, samples=121] {1-2*(x/(1+x))};
\addlegendentry{$k=1$}
\addplot[cbOrange, very thick, domain=0:3, samples=121] {1-3*(x/(1+x))^2};
\addlegendentry{$k=2$}
\addplot[cbGreen, thick, dashed, domain=0:3, samples=121] {1-4*(x/(1+x))^3};
\addlegendentry{$k=3$}
\addplot[cbPurple, thick, densely dotted, domain=0:3, samples=121] {1-5*(x/(1+x))^4};
\addlegendentry{$k=4$}
\addplot[only marks, mark=*, mark size=1.8pt, black, forget plot]
  coordinates {(1,0) (1.36603,0)};
\draw[black!70, -{Stealth[length=4pt]}] (axis cs:0.55,-0.42) -- (axis cs:0.97,-0.04);
\node[font=\scriptsize, anchor=north] at (axis cs:0.55,-0.42) {$E_c^{\mathrm{even}}=1$};
\draw[black!70, -{Stealth[length=4pt]}] (axis cs:1.9,-0.64) -- (axis cs:1.39,-0.04);
\node[font=\scriptsize, anchor=north] at (axis cs:1.9,-0.64)
  {$E_c^{\mathrm{odd}}=(\sqrt{3}+1)/2$};
\nextgroupplot[
  title={(b) normal forms at $E = 1$},
  xlabel={amplitude ($\varepsilon$ or $s$)},
  ylabel={$D - D_{\mathrm{lin}}$ (leading term)},
  xmin=-1.25, xmax=1.25, ymin=-0.15, ymax=0.15,
  ytick={-0.1,0,0.1}, scaled y ticks=false,
  yticklabel style={/pgf/number format/fixed},
  legend style={at={(axis cs:0,-0.142)}, anchor=south},
]
\addplot[black!60, domain=-1.25:1.25, samples=2, forget plot] {0};
\addplot[itblue, very thick, domain=-1.25:1.25, samples=121] {x*x*x*x/8};
\addlegendentry{$1{:}2$ at $P=\frac{1}{2}$: $+\frac{1}{8}\varepsilon^4$}
\addplot[cbOrange, very thick, domain=-1.25:1.25, samples=121] {-(x*x*x*x*x*x)/12};
\addlegendentry{$2{:}1$ at $P=1$: $-\frac{1}{12}s^6$}
\end{groupplot}
\end{tikzpicture}
\caption{Local theory around linear coding. (a) In total linear energy $E$
($E = 2P$ for $1{:}2$, $E = P$ for $2{:}1$), the second-variation eigenvalues
$\lambda_{k+1}^{(1:2)}(E/2)$ and $\lambda_{k,1}^{(2:1)}(E)$ are positive multiples of
the same factor $1-(k+1)(\frac{E}{1+E})^k$, where $k$ is the Hermite index ($m$ in
Theorem~\ref{thm:hermite_duality}(b)). The parity-breaking mode $k=1$ ($h_2$ in
$1{:}2$, $x_1x_2$ in $2{:}1$) loses stability first, at $E=1$; the $\Z_2$-odd mode
$k=2$ ($h_3$ in $1{:}2$, $h_2(x_1)x_2$ in $2{:}1$) follows at
$E=\frac{\sqrt3+1}{2}$. (b) At $E = 1$
the two problems reverse: after optimal slaving of the remaining modes, the leading
term is $+\frac{1}{8}\varepsilon^4$ (supercritical) for $1{:}2$ and
$-\frac{1}{12}s^6$ (subcritical) for $2{:}1$
(Theorem~\ref{thm:critical_pitchfork}).}
\label{fig:spectrum}
\end{figure}

Two global obstructions caution against naive extensions of second-order theory.
First, truncating the Wiener-chaos expansion $\Var_{\mathbf Z}(\psi(\mathbf u+\mathbf Z))
= \sum_{k=1}^\infty \frac{1}{k!}\norm{\nabla^k P_1\psi(\mathbf u)}_{\mathrm{HS}}^2$
at \emph{any} finite jet order $K$ collapses the dualized Lagrangian
$T_K(\mu,\lambda) := \E_X[\inf_{\mathbf u}\{(X-\mu(\mathbf u))^2 + \sum_{k=1}^K
\frac{1}{k!}\norm{\nabla^k\mu(\mathbf u)}_{\mathrm{HS}}^2 + \lambda\norm{\mathbf u}_2^2\}]$
to zero via flat-plateau trigonometric sums. Second, in $2{:}1$ compression, naive
Archimedean polar-twist spirals never beat $D_{\mathrm{lin},2:1}(P)$ at \emph{any}
SNR.

\begin{theorem}[Failure of Finite-Order Chaos Truncations]
\label{thm:chaos_fail}
For every integer $K \ge 1$, $\lambda > 0$, and $\varepsilon > 0$, there exists
$\psi \in L^2(\gamma_1)$ ($d = 1$) such that $T_K(P_1\psi, \lambda) < \varepsilon$.
At $K = 2$ and $\lambda = \frac{1}{4}$, an explicit witness gives
$T_2(P_1\psi, \frac{1}{4}) \le 0.00085836 < \frac{3}{4} = 2\sqrt{\lambda}-\lambda$
(\texttt{Cert~ZD1}). \textup{(Proof in Appendix~\ref{app:sec4_1}.)}
\end{theorem}

\begin{proposition}[Polar-Twist Spirals Never Beat Linear Coding]
\label{prop:polar_twist}
For every $P > 0$ and Borel $\alpha:[0,\infty)\to\R$, $f_\alpha(x_1,x_2) :=
\sqrt{P}(x_1\cos\alpha(\norm{\mathbf x}_2^2) - x_2\sin\alpha(\norm{\mathbf x}_2^2))$
satisfies $f_\alpha(\mathbf X) \sim \mathcal N(0,P)$ yet $D_{2:1}(f_\alpha) \ge
D_{\mathrm{lin},2:1}(P)$, with equality iff $e^{i\alpha(r^2)}$ is a.e.\ constant.
\textup{(Proof in Appendix~\ref{app:sec4_1}.)}
\end{proposition}

\subsection{Normal Forms at Criticality}

At total energy $E=1$, the quadratic term vanishes along the first critical
mode in each problem. The first nonzero higher-order terms along the curves
below have opposite signs (Fig.~\ref{fig:spectrum}(b);
\texttt{Cert~ZD1}, \texttt{Cert~U1}). In $1{:}2$, slaving the tangential mode $h_3$
softens the quartic coefficient from $+\frac{3}{16}$ to $+\frac{1}{8} > 0$, so the distortion increases along this critical family. In $2{:}1$, slaving the modes
$(1,2)$ and $(3,0)$ at order $s^2$ cancels the quartic term $+\frac{5}{8}s^4$
\emph{exactly}, and slaving $(1,3)$ and $(3,1)$ at order $s^3$ makes the sextic
term negative, $-\frac{1}{12}s^6$. This gives a higher-order descent path at criticality. An explicit rational polynomial of degree~$5$ beats
$\frac{3}{4}$.

\begin{theorem}[Pitchfork Reversal at Criticality]
\label{thm:critical_pitchfork}
\leavevmode
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Supercritical $+\frac{1}{8}\varepsilon^4 > 0$ pitchfork
    in $1{:}2$ at $P = \frac{1}{2}$:} Along $f_\varepsilon(x) = \bigl(\sqrt{1 -
    \varepsilon^2 - c^2\varepsilon^4}\,x + c\varepsilon^2 h_3(x),\; \varepsilon
    h_2(x)\bigr)$,
    \begin{equation}\label{eq:quartic_nf}
      D_{1:2}(f_\varepsilon) - \frac{1}{2}
      \;=\; \left[\frac{1}{8} + \frac{3}{8}\left(c + \frac{1}{\sqrt{6}}\right)^2\right]\varepsilon^4
            + O(\varepsilon^6)
      \;>\; 0 \qquad (0<|\varepsilon|\text{ sufficiently small}).
    \end{equation}
  \item[\textup{(b)}] \textbf{Exact quartic cancellation and subcritical $-\frac{1}{12}s^6 < 0$
    pitchfork in $2{:}1$ at $P = 1$:} Along unit-power curves $f_s(x_1,x_2) =
    \sqrt{1-\norm{w_s}_2^2}\,x_1 + w_s$ with $w_s = s x_1 x_2 + s^2 g_2 + s^3 g_3 +
    s^4\varrho_s \in \{x_1,x_2\}^\perp$ (for some $s_0>0$,
    $\varrho_s(\mathbf x)$ is Borel in $\mathbf x$ and smooth in $s$ for $|s|<s_0$, each
    $\partial_s^j\varrho_s$ is polynomially bounded in $\mathbf x$ uniformly in $|s|<s_0$,
    and each $\partial_s^j\varrho_s|_{s=0}$ is a polynomial;
    $g_r = \sum\tilde c_{m,\ell}^{(r)}\He_m(x_1)
    \He_\ell(x_2)$ a finite sum, $\mu_{m,\ell} := \tfrac12\lambda_{m,\ell}^{(2:1)}(1) \ge 0$, with
    equality only for $(m,\ell)\in\{(0,1),(1,1)\}$,
    $S_2 := \{(1,0),\allowbreak (0,1),\allowbreak (1,1),\allowbreak (1,2),\allowbreak (3,0)\}$),
    \[
      D_{2:1}(f_s) - \frac{3}{4}
      \;=\; \left[\frac{1}{2}\bigl(\tilde c_{1,2}^{(2)} - 1\bigr)^2
      + \frac{9}{8}\left(\tilde c_{3,0}^{(2)} + \frac{1}{3}\right)^2
      + \sum_{(m,\ell)\notin S_2} m!\,\ell!\,\mu_{m,\ell}\bigl(\tilde c_{m,\ell}^{(2)}\bigr)^2\right]s^4
      + O(s^5),
    \]
    vanishing identically at $g_2^\star = x_1(x_2^2-1) - \frac{1}{3}(x_1^3-3x_1)$
    (whereas restricting to capacity-saturating curves $f_s(\mathbf X)\sim\gamma_1$
    pins $\tilde c_{3,0}^{(2)} = -\frac{1}{2}$ and flips the normal form to
    $+\frac{1}{32}s^4 > 0$). Setting $g_2 = g_2^\star$ ($S_3 := \{(1,0),(0,1),(1,1),
    (1,3),(3,1)\}$) gives
    \[
      D_{2:1}(f_s) - \frac{3}{4}
      \;=\; \left[-\frac{1}{12}
      + \frac{3}{2}\bigl(\tilde c_{1,3}^{(3)} - 1\bigr)^2
      + \frac{3}{4}\left(\tilde c_{3,1}^{(3)} + \frac{5}{6}\right)^2
      + \sum_{(m,\ell)\notin S_3} m!\,\ell!\,\mu_{m,\ell}\bigl(\tilde c_{m,\ell}^{(3)}\bigr)^2\right]s^6
      + O(s^7),
    \]
    minimized at $g_3^\star = x_1(x_2^3-3x_2) - \frac{5}{6}(x_1^3-3x_1)x_2$, and
    an explicit rational degree-$5$ polynomial $f_{P=1}\in\Q[x_1,x_2]$ ($\E[f_{P=1}^2]
    \le 1$) achieves $D_{2:1}(f_{P=1}) \le 0.749998448522 < \frac{3}{4}$ in exact
    \texttt{Fraction} (alongside an entire $\erfc$-mollified witness with gain
    $\ge 3.966\times 10^{-44}$).
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec4_2}.)}
\end{theorem}

\subsection{Capacity-Saturating Borel Maps}

By Kuratowski's Borel isomorphism theorem \cite{Kuratowski1966}, standard atomless
Gaussian spaces $(\R^m, \gamma_m)$ and $(\R^n, \mathcal N(0, P I_n))$ are Borel
isomorphic, so the class of zero-delay capacity-saturating encoders
$\mathfrak G_{\mathrm{cap},m:n}(P) := \{f:\R^m\to\R^n\text{ Borel} : \frac{1}{n}
\E\norm{f(\mathbf X)}_2^2 \le P,\ I(\mathbf X; f(\mathbf X)+\mathbf Z) =
\frac{n}{2}\ln(1+P)\} = \{f : f(\mathbf X) \sim \mathcal N(0, P I_n)\}$ is non-empty
at every $P > 0$. Saturating the channel capacity has opposite effects in
expansion and compression (\texttt{Cert~U3}, \texttt{Cert~C21\_3}).

\begin{theorem}[Capacity Saturation Is Costly in $1{:}2$]
\label{thm:cap_catastrophe}
For every $P > 0$,
\begin{equation}\label{eq:cap_catastrophe}
  \inf_{f \in \mathfrak G_{\mathrm{cap},1:2}(P)} D_{1:2}(f)
  \;=\; \frac{1}{1+P}
  \;>\; \frac{1}{1+2P} \;=\; D_{\mathrm{lin},1:2}(P)
  \;>\; \frac{1}{(1+P)^2} \;=\; D_{\mathrm{OPTA},1:2}(P),
\end{equation}
and every $f \in \mathfrak G_{\mathrm{cap},1:2}(P)$ incurs posterior non-Gaussianity
deficit $\Delta_{\mathrm{post}}(f) \ge \frac{1}{2}\ln(1+P) > 0$.
\textup{(Proof in Appendix~\ref{app:sec4_3}.)}
\end{theorem}

\begin{theorem}[Capacity-Saturating Maps in $2{:}1$]
\label{thm:uc_cap_dual}
Let $\mathfrak G_{\mathrm{iso},2:1}(P) \subset \mathfrak G_{\mathrm{cap},2:1}(P)$ be
the subset of a.e.\ Borel bijections, $D_{\mathrm{cap},2:1}^\star(P) :=
\inf_{\mathfrak G_{\mathrm{cap},2:1}(P)} D_{2:1}(f)$, $\Pi(\gamma_2,\gamma_1)$ the
Borel couplings of $(\gamma_2,\gamma_1)$, and $T_\rho$ ($\rho = \sqrt{\frac{P}{1+P}}$)
the Ornstein--Uhlenbeck semigroup.
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Zero bijection gap and Monge--Kantorovich--OU dual:}
    For every $P > 0$, writing $\mathbf v_\pi(\tilde u) := \E_\pi[\mathbf X\mid\tilde U=\tilde u]$,
    \[
      D_{\mathrm{cap},2:1}^\star(P)
      \;=\; \inf_{f\in\mathfrak G_{\mathrm{iso},2:1}(P)} D_{2:1}(f)
      \;=\; \min_{\pi\in\Pi(\gamma_2,\gamma_1)}\left\{1 - \frac{1}{2}\norm{T_\rho
      \mathbf v_\pi}_{L^2(\gamma_1;\R^2)}^2\right\},
    \]
    with $D_{2:1}^\star(P)\le D_{\mathrm{cap},2:1}^\star(P)\le D_{\mathrm{lin},2:1}(P)$
    and $D_{\mathrm{cap},2:1}^\star(P)>(2+3P)/(2(1+P)^2)$.
  \item[\textup{(b)}] \textbf{Exact low-SNR linear rigidity ($0 < P \le \frac{1}{12}$
    and $P = \frac{1}{10}$):} For every $P \in (0, \frac{1}{12}]$ and at $P = \frac{1}{10}$,
    \[
      D_{\mathrm{cap},2:1}^\star(P)
      \;=\; \frac{2+P}{2(1+P)}
      \;=\; D_{\mathrm{lin},2:1}(P)
      \;>\; D_{2:1}^\star(P),
    \]
    attained uniquely up to source rotations and $\gamma_2$-null modifications by $f(\mathbf x) = \sqrt{P}\ip{\bm\theta}{\mathbf x}$
    ($\bm\theta \in \mathbb S^1$); thus every low-SNR encoder beating linear coding
    must strictly under-saturate channel capacity.
  \item[\textup{(c)}] \textbf{Supercritical superiority ($P > 1$) and quantile couplings:} For \emph{every} $P > 1$, the $\gamma_2$-preserving Hamiltonian
    flow of $v(\mathbf x) = (-x_1 x_2, x_1^2-1)^\top$ achieves
    $D_{2:1}(\sqrt{P}(\Phi_\varepsilon(\mathbf X))_1) = D_{\mathrm{lin},2:1}(P) -
    \frac{P(P-1)}{2(1+P)^2}\varepsilon^2 + O(\varepsilon^4) < D_{\mathrm{lin},2:1}(P)$
    for all sufficiently small nonzero $\varepsilon$. Block-independent quantile couplings give certified upper bounds on
    $D_{\mathrm{cap},2:1}^\star(P)$, reaching $0.38098603$ ($-30.15\%$ relative to
    $D_{\mathrm{lin},2:1}$) at $P = 10$ (\texttt{Cert~U3}). By part~(a), their
    distortions can be approached arbitrarily closely by deterministic
    measure-preserving Borel bijections.
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec4_3}.)}
\end{theorem}

\section{Certified Bounds at Moderate SNR: \texorpdfstring{$1{:}2$}{1:2} Expansion}
\label{sec:mod_1to2}

This section certifies $D_{1:2}^\star(P) > (1+P)^{-2}$ on an SNR interval around
$0$~dB. Section~\ref{sec:mod12_fail} explains why standard converses cannot do this
and identifies four-point constellations as the smallest ones that detect the
planarity of the channel. Section~\ref{sec:mod12_dual} turns this observation into a
Lagrangian lower bound over all Borel encoders, Section~\ref{sec:mod12_cert}
evaluates it in exact arithmetic, and Section~\ref{sec:mod12_ub} gives certified
upper bounds.

\subsection{Why Classical and Single-Comb Bounds Fail; the Critical Arity \texorpdfstring{$M^\star = 4$}{M* = 4}}
\label{sec:mod12_fail}

For a discrete prior $\rho = \sum_{m=0}^{M-1}\pi_m\delta_{x_m}$ on $\R$ and
multiplier $\lambda > 0$, define the $d$-dimensional constellation--power functional
($Z_d \sim \mathcal N(0,I_d)$ independent of $X \sim \rho$, $\bar u_\rho :=
\sum_{m=0}^{M-1}\pi_m u_m$):
\begin{equation}\label{eq:V_func}
  \cV_{\lambda,d}(\rho)
  \;:=\;
  \inf_{U=(u_0,\dots,u_{M-1})\in(\R^d)^M}
  \left\{
    \MMSE_\rho(X \mid u_X + Z_d)
    + \lambda\sum_{m=0}^{M-1}\pi_m\norm{u_m - \bar u_\rho}_2^2
  \right\}.
\end{equation}
Let $\rho_{M,\delta} := \frac{1}{M}\sum_{m=0}^{M-1}\delta_{(m-\frac{M-1}{2})\delta}$
denote the uniform $M$-comb of variance $V_M(\delta) = \frac{M^2-1}{12}\delta^2$.
At $P = 1$ ($D_{\mathrm{OPTA},1:2}(1) = \frac{1}{4}$), isotropic single-shot
meta-converses, pairwise bounds, and even bounds based on a single uniform $4$-comb
all stay strictly below $\frac{1}{4}$, and constellations with $M \le 3$ points
cannot distinguish $\R^2$ from $\R^\infty$ (\texttt{Cert~SG1}--\texttt{SG2},
\texttt{Cert~ZD4}--\texttt{ZD5}).

\begin{theorem}[Classical and Single-Comb Bounds at $P = 1$]
\label{thm:obstructions}
At $P = 1$ ($D_{\mathrm{OPTA},1:2}(1) = \frac{1}{4}$, \texttt{Cert~SG1}/\texttt{ZD4}):
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Pairwise Chazan--Zakai--Ziv collapse ($M = 2$):}
    Monotonicity of $u \mapsto u\,Q(\sqrt{2/u})$ on $(0,1]$ makes valley-filling
    the identity, giving $D_{\mathrm{CZZ}}(1) = \int_0^\infty \Delta\cdot
    2Q(\frac{\Delta}{2})Q\bigl(\sqrt{1/Q(\Delta/2)}\bigr)\,d\Delta \in
    [0.03245428072,\, 0.03245428080] < \frac{1}{4}$.
  \item[\textup{(b)}] \textbf{Exact Laplace information density and isotropic
    Kostina--Verd\'u collapse:} On any Borel bijection $f_{\mathrm{iso}}:\R\to\R^2$
    pushing $\gamma_1$ to $U \sim \gamma_2$ ($Y = U+Z \sim \mathcal N(0, 2I_2) =:
    Q_Y$),
    \begin{equation}\label{eq:laplace_id}
      \iota_{X;Y}(X;Y)
      \;:=\; \ln\frac{dP_{Y\mid X}(Y\mid X)}{dQ_Y(Y)}
      \;\stackrel{d}{=}\; \ln 2 + \frac{1}{\sqrt{2}}\,L,
      \qquad L \sim \mathrm{Laplace}(0,1)\quad\bigl(p_L(t)=\tfrac{1}{2}e^{-|t|}\bigr),
    \end{equation}
    capping Kostina and Verd\'u's single-shot converse \cite[Thm.~2]{KostinaVerdu2012}
    at $D_{\mathrm{KV,Borel}}(1) \in [0.02386137014145,\allowbreak\, 0.02386137014147]
    < \frac{1}{4}$ (and $\le 0.126433 < \frac{1}{4}$ on constant-norm shells
    $\norm{f(X)}_2^2 \equiv 2$).
  \item[\textup{(c)}] \textbf{Global ceiling of uniform single-comb bounds ($M \in
    \{2,3,4\}$):} For every $M \in \{2,3,4\}$, $\delta > 0$, $\lambda > 0$, and
    measurable $w:\R\to[0,\infty)$ with $(w * \rho_{M,\delta})(z) \le \varphi(z)$ a.e.\
    and $\Lambda := \int_\R w(t)\,dt > 0$, setting $L_M(\delta) := \min\{1,\,
    V_M(\delta)^{-1},\, M\erfc(\frac{(M-1)\delta}{2\sqrt{2}})\}$,
    \[
      \Lambda\,\cV_{\lambda,2}(\rho_{M,\delta}) - 2\lambda
      \;\le\; \frac{L_M(\delta)^2 V_M(\delta)}{2 + L_M(\delta)}
      \;\le\; 0.246432 \;<\; \frac{1}{4}.
    \]
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec5_1}.)}
\end{theorem}

\begin{proposition}[Gram-Rank Stabilization]
\label{prop:gram_rank}
\leavevmode
\begin{enumerate}
  \item[\textup{(a)}] For every $M$-point prior $\rho$ and $\lambda > 0$,
    $\cV_{\lambda,d}(\rho) = \cV_{\lambda,\infty}(\rho)$ for all $d \ge M - 1$;
    hence $\cV_{\lambda,2}(\rho) = \cV_{\lambda,d}(\rho)$ for all $M \le 3$ and
    $d \ge 2$.
  \item[\textup{(b)}] For symmetric $\rho$ under $\Z_2$-odd constellations
    $u_{M-1-m} = -u_m$, $\dim\Span\{u_0,\dots,u_{M-1}\} \le \lfloor M/2\rfloor$,
    so $M=6$ is the smallest cardinality at which a $2\mathrm{D}$-versus-$3\mathrm{D}$
    distinction is possible on rank grounds. This rank bound alone does not
    establish strict separation of the optimized values at $M=6$.
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec5_1}.)}
\end{proposition}

\begin{theorem}[Planar Four-Point Packing]
\label{thm:planar_packing}
Writing $S(U) := \frac{1}{4}\sum_{m=0}^3\norm{u_m - \bar u}_2^2$
(\texttt{Cert~SG2}/\texttt{ZD5}):
\begin{enumerate}
  \item[\textup{(a)}] Every $U = (u_0,u_1,u_2,u_3) \in (\R^2)^4$ satisfies
    $\min_{0\le i<j\le 3}\norm{u_i - u_j}_2^2 \le 2\,S(U)$ (attained at centered
    squares), whereas a regular tetrahedron in $\R^3$ achieves $\frac{8}{3}S(U)$
    (cf.\ Fejes T\'oth \cite{FejesToth1953}).
  \item[\textup{(b)}] At $\Delta = 2$ and $\lambda = 10^{-7}$,
    $\cV_{\lambda,2}(\rho_{4,2}) \ge 5.2712966\times 10^{-6} >
    5.1079432\times 10^{-6} \ge \cV_{\lambda,3}(\rho_{4,2})$ globally over all
    $(\R^2)^4$.
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec5_1}.)}
\end{theorem}

\subsection{Coset-Strip Lagrangian Duality}
\label{sec:mod12_dual}

The converse localizes the source onto four-point constellations. We partition
$(0, \delta/2)$ into $R = 64$ disjoint modulo-$\delta$ coset strips, pair each strip
with its $\Z_2$ reflection, and attach to it the four shifts
$\bm m = (0, -1, 1, -2)$ (in multiples of $\delta$); together these capture more
than $99\%$ of the Gaussian source mass. On each strip the problem reduces to the
four-point functional $\cV_{\lambda,2}$. To evaluate it, we quotient out the rigid
motions $O(2)\ltimes\R^2$, which leaves a five-dimensional cone
$\cK_{\mathrm{quot}}$, and eliminate the mixture density $p_Y(y)$ with zero-sum
Gaussian perspective multipliers. After replacing the quadratic energy
penalty by an affine lower bound, the resulting upper envelope is convex in
the box coordinates and attains its maximum over the box at a vertex
(Proposition~\ref{prop:gauge_bauer}(b); \cite{Bauer1958}).

\begin{theorem}[Coset-Strip Lagrangian Converse]
\label{thm:coset_strip}
Fix $\delta > 0$, $\lambda > 0$, integer $R \ge 1$, strip width $h :=
\frac{\delta}{2R}$, and distinct shifts $\bm m = (m_0,m_1,m_2,m_3) \in \Z^4$. If
rationals $c_{r,k} \in \Q_{>0}$ satisfy $c_{r,k} \le \min_{t \in [rh,(r+1)h]}
\varphi(t + m_k\delta)$ for $0 \le r < R$ and $0 \le k \le 3$, with $C_r :=
\sum_{k=0}^3 c_{r,k}$, $\pi_{r,k} := c_{r,k}/C_r$, and $\rho^{(r)} := \sum_{k=0}^3
\pi_{r,k}\delta_{m_k\delta}$, then for \emph{every} Borel measurable
$f:\R\to\R^2$,
\begin{equation}\label{eq:p_free_lagrangian}
  D(f) + \lambda\,\E\!\left[\norm{f(X)}_2^2\right]
  \;\ge\;
  \sum_{r=0}^{R-1} 2h\,C_r\,\cV_{\lambda,2}\bigl(\rho^{(r)}\bigr).
\end{equation}
\textup{(Proof in Appendix~\ref{app:sec5_2}.)}
\end{theorem}

Each value $\cV_{\lambda,2}(\rho^{(r)})$ in \eqref{eq:p_free_lagrangian} is a
finite-dimensional min--max problem. Proposition~\ref{prop:gauge_bauer}
(Appendix~\ref{app:sec5_2}) quotients out rigid motions to obtain a $5\mathrm{D}$
cone. On that cone, a zero-sum Gaussian dual bound becomes convex in the
configuration, so certifying a box reduces to finitely many exact rational vertex
evaluations.

\subsection{A Certified Converse on \texorpdfstring{$[\frac{3}{4}, \frac{6}{5}]$}{[3/4, 6/5]}}
\label{sec:mod12_cert}

At $\delta = \frac{7}{5}$ and $\lambda = \frac{27}{200}$, certifying the
$445{,}520$ leaves of four binary partition trees (Table~\ref{tab:trees}) yields an
exact rational Lagrangian bound that does not depend on $P$. Its affine envelope
exceeds $(1+P)^{-2}$ strictly on an interval of width more than $2.12$~dB
(\texttt{Cert~SG3}--\texttt{SG4}, \texttt{Cert~ZD6}).

\begin{theorem}[Certified Converse for $1{:}2$]
\label{thm:main_interval}
For \emph{every} Borel measurable encoder $f:\R\to\R^2$,
\begin{equation}\label{eq:L_star_bound}
  D(f) + \frac{27}{200}\,\E\!\left[\norm{f(X)}_2^2\right]
  \;\ge\;
  L_\star
  \;:=\;
  \frac{1\,698\,015\,790\,694\,293}{3\,200\,000\,000\,000\,000}
  \;=\; 0.5306299345919665625,
\end{equation}
so $D^\star(P) \ge \underline D_4(P) := L_\star - \frac{27}{100}P$ for all $P > 0$
(Table~\ref{tab:trees}). In particular:
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Continuous SNR interval:} $\underline D_4(P) >
    (1+P)^{-2}$ holds strictly for all $P \in \bigl[\frac{3}{4},\, \frac{6}{5}\bigr]$
    ($\mathrm{CSNR} \in [-1.25, +0.79]\ \mathrm{dB}$) and on the maximal open root
    interval $(P_-, P_+)$ with
    \begin{align*}
      P_- &\;\in\; [0.735187340215956767,\; 0.735187340215956769], \\
      P_+ &\;\in\; [1.200223410764094808,\; 1.200223410764094810].
    \end{align*}
  \item[\textup{(b)}] \textbf{Canonical unit-SNR benchmark ($P = 1$):}
    $D^\star(1) \ge \underline D_4(1) =
    \frac{834\,015\,790\,694\,293}{3\,200\,000\,000\,000\,000} =
    0.2606299345919665625 > \frac{13}{50} > \frac{1}{4} = D_{\mathrm{OPTA},1:2}(1)$.
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec5_2}.)}
\end{theorem}

\begin{table}[t]
\centering
\caption{The $G = 4$ complete binary partition trees covering
$B_{\mathrm{root}} = [0,4]\times[-4,4]^2\times[0,4]\times[-4,4]$ across all
$R = 64$ coset strips at $\delta = \frac{7}{5}$, $\lambda = \frac{27}{200}$
(\texttt{Cert~SG3}/\texttt{ZD6}).}
\label{tab:trees}
\small\setlength{\tabcolsep}{5.5pt}
\begin{tabular}{@{}cccccccc@{}}
\toprule
Group $g$ & Strips $r$ & Leaves & \texttt{power} & \texttt{core3} ($8$-pt) & \texttt{full4} ($32$-pt) & Max depth & Dyadic volume \\
\midrule
$0$ & $0 \dots 15$  & $92{,}709$  & $806$   & $2{,}635$  & $89{,}268$  & $33$ & $1$ \\
$1$ & $16 \dots 31$ & $100{,}377$ & $1{,}982$ & $4{,}039$  & $94{,}356$  & $35$ & $1$ \\
$2$ & $32 \dots 47$ & $123{,}602$ & $742$   & $7{,}972$  & $114{,}888$ & $33$ & $1$ \\
$3$ & $48 \dots 63$ & $128{,}832$ & $3{,}993$ & $12{,}650$ & $112{,}189$ & $34$ & $1$ \\
\midrule
\textbf{Total} & $0 \dots 63$ & $\mathbf{445{,}520}$ & $\mathbf{7{,}523}$ & $\mathbf{27{,}296}$ & $\mathbf{410{,}701}$ & $35$ & $4 \times 1$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Certified Upper Bounds and Benchmarks for \texorpdfstring{$1{:}2$}{1:2}}
\label{sec:mod12_ub}

For upper bounds, we pair entire Fourier--polynomial curves, which avoid the
non-analytic cusp at the origin of fractional-power spirals
\cite{HeklandFloorRamstad2009}, with Cartesian Gaussian radial-basis-function (RBF)
decoders. The two-dimensional noise expectation then factors into one-dimensional
analytic products, which yields certified upper bounds for
$P \in [\frac{3}{5}, 10]$ (\texttt{Cert~ZD7}).

\begin{theorem}[Entire Fourier--Polynomial Upper Bounds]
\label{thm:upper_frontier}
Consider the rational entire encoder $u = (u_1,u_2):\C\to\C^2$ and rational
$n\times n$ Cartesian Gaussian RBF decoder $g:\R^2\to\R$:
\begin{align*}
  u_a(z) &\;=\; r_{0,a} + \left(\sum_{k=0}^3 p_{a,k} z^k\right)\cos(\omega z)
                + \left(\sum_{k=0}^3 q_{a,k} z^k\right)\sin(\omega z)
                \qquad (a \in \{1,2\}), \\
  g(y_1,y_2) &\;=\; w_1 y_1 + w_2 y_2
                + \sum_{i,j=0}^{n-1} v_{i,j}\exp\!\Bigl(-\gamma\bigl[(y_1-g_i)^2
                + (y_2-g_j)^2\bigr]\Bigr),
\end{align*}
with exact rational parameters ($\gamma > 0$).
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Closed-form Gaussian power triple:}
    $\frac{1}{2}\E[\norm{u(X)}_2^2] = A_0 + A_1 e^{-\omega^2/2} + A_2 e^{-2\omega^2}$
    for exact $(A_0, A_1, A_2) \in \Q^3$; setting $r_{0,a} = p_{a,0} = p_{a,2} =
    q_{a,1} = q_{a,3} = 0$ yields strictly $\Z_2$-odd entire double spirals.
  \item[\textup{(b)}] \textbf{$1\mathrm{D}$ Cartesian noise elimination and sixth-moment
    tail bound:} With $s_1 := 1 + 2\gamma$ and $s_2 := 1 + 4\gamma$, $\psi(z) :=
    \E_{Z}[(z - g(u(z)+Z))^2]$ factors into $1\mathrm{D}$ products along $\{g_i\}$,
    while for $|X| > R = 10$ ($|u_a(x)| \le C_a|x|^3$, $B_{\mathrm{tail}} := R^{-2} +
    |w_1|C_1 + |w_2|C_2 + R^{-3}\sum_{i,j}|v_{i,j}|$),
    \begin{align*}
      \E\bigl[(X - g(u(X)+Z))^2\one\{|X|>R\}\bigr]
      &\;\le\; 2 B_{\mathrm{tail}}^2\!\left[\sqrt{\frac{2}{\pi}}(R^5+5R^3+15R)
      e^{-R^2/2} + 15\erfc\!\left(\frac{R}{\sqrt{2}}\right)\right] \\
      &\quad\;+\; 2(w_1^2+w_2^2)\erfc\!\left(\frac{R}{\sqrt{2}}\right).
    \end{align*}
  \item[\textup{(c)}] \textbf{$256$-bit certified supercritical frontier:}
    Evaluating $\int_{-10}^{10}\psi(x)\varphi(x)\,dx$ in $256$-bit
    \texttt{flint.acb.integral} (\texttt{Cert~ZD7}) certifies all seven $\Z_2$-odd
    and parity-breaking upper bounds in Tables~\ref{tab:p1_hierarchy}--\ref{tab:master_snr},
    reaching an MSE reduction of $39.92\%$ relative to $D_{\mathrm{lin}}$ at $P = 10$.
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec5_3}.)}
\end{theorem}

\begin{table}[t]
\centering
\caption{Hierarchy of bounds for $1{:}2$ expansion at $P = 1$ ($0$~dB), from the
weakest classical converse to linear coding (\texttt{Cert~SG1}--\texttt{SG4},
\texttt{ZD2}, \texttt{ZD7}). Rows~5 and~6 bracket $D_{1:2}^\star(1)$.}
\label{tab:p1_hierarchy}
\scriptsize
\begin{tabularx}{\textwidth}{@{}c l c Y@{}}
\toprule
\# & Quantity at $P = 1$ & Certified value & Meaning \\
\midrule
1 & $D_{\mathrm{KV,Borel}}(1)$ & $\le 0.02386138$ & Unconstrained isotropic Kostina--Verd\'u ceiling (Laplace density, Thm.~\ref{thm:obstructions}(b)) \\
2 & $D_{\mathrm{CZZ}}(1)$ & $\le 0.03245429$ & Unconstrained pairwise Chazan--Zakai--Ziv bound ($M=2$, Thm.~\ref{thm:obstructions}(a)) \\
3 & $\overline D_{\mathrm{comb},4}(1)$ & $\le 0.24643160$ & Global ceiling of any single uniform $4$-comb $(w*\rho_{4,\delta})\le\varphi$ (Thm.~\ref{thm:obstructions}(c)) \\
4 & $D_{\mathrm{OPTA},1:2}(1)$ & $\frac{1}{4} = 0.25000000$ & Shannon (1949) infinite-blocklength separation limit \\
\textbf{5} & $\mathbf{D_{1:2}^\star(1)}$ \textbf{(Thm.~\ref{thm:main_interval})} & $\mathbf{\ge 0.26062993}$ & \textbf{Exact-arithmetic converse over all Borel $f:\R\to\R^2$ ($\frac{834\,015\,790\,694\,293}{3\,200\,000\,000\,000\,000}$)} \\
6 & $\overline D_{\mathrm{PB}}(1)$ (Thm.~\ref{thm:upper_frontier}) & $\le 0.32429903$ & Certified smooth entire parity-breaking upper bound ($\omega=\frac{589}{1000}$) \\
7 & $\overline D_{\mathrm{odd}}(1)$ (Thm.~\ref{thm:upper_frontier}) & $\le 0.33070183$ & Certified smooth entire $\Z_2$-odd double-spiral upper bound ($\omega=\frac{543}{1000}$) \\
8 & $D_{\mathrm{lin},1:2}(1)$ / $D_{\mathrm{cap},1:2}^\star(1)$ & $\frac{1}{3}$ / $\frac{1}{2}$ & Optimal linear encoder ($\frac{1}{3}$) vs.\ capacity-saturating Borel bijection infimum ($\frac{1}{2}$, Thm.~\ref{thm:cap_catastrophe}) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[t]
\centering
\caption{Certified benchmarks for $1{:}2$ expansion over $P \in [\frac{1}{20}, 10]$
(\texttt{Cert~ZD2}, \texttt{LS3}, \texttt{ZD6}, \texttt{ZD7}); bold entries are the
best certified bounds. ``$> D_{\mathrm{OPTA}}$'' holds by
Theorem~\ref{thm:qual_converse}, without an explicit margin; ``(burst)'' refers to
the witnesses of Table~\ref{tab:ls_1to2}; ``$(< P_c^{\mathrm{odd}})$'' means that
the odd Hermite modes have no negative second variation. The last column
is the relative change of the best upper bound with respect to $D_{\mathrm{lin}}$,
or a certified absolute gain for the burst rows.}
\label{tab:master_snr}
\scriptsize\setlength{\tabcolsep}{3.2pt}\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}rrccccccr@{}}
\toprule
$P$ & CSNR (dB) & $D_{\mathrm{OPTA}}$ & Cert.\ LB & Best UB & $\Z_2$-odd UB & $D_{\mathrm{lin}}$ & $D_{\mathrm{cap}}^\star$ & vs.\ $D_{\mathrm{lin}}$ \\
\midrule
$\frac{1}{20}$ & $-13.01$ & $0.90702948$ & $> D_{\mathrm{OPTA}}$ & $< D_{\mathrm{lin}}$ (burst) & --- & $0.90909091$ & $0.95238095$ & $\ge 6.51\times 10^{-838}$ \\
$\frac{1}{8}$  & $-9.03$  & $0.79012346$ & $> D_{\mathrm{OPTA}}$ & $< D_{\mathrm{lin}}$ (burst) & --- & $0.80000000$ & $0.88888889$ & $\ge 1.30\times 10^{-223}$ \\
$\frac{1}{4}$  & $-6.02$  & $0.64000000$ & $> D_{\mathrm{OPTA}}$ & $< D_{\mathrm{lin}}$ (burst) & --- & $0.66666667$ & $0.80000000$ & $\ge 1.95\times 10^{-57}$ \\
$\frac{1}{2}$  & $-3.01$  & $0.44444444$ & $> D_{\mathrm{OPTA}}$ & $< D_{\mathrm{lin}}$ (burst) & --- & $0.50000000$ & $0.66666667$ & $\ge 1.19\times 10^{-23}$ \\
\midrule
$\frac{3}{5}$  & $-2.22$  & $0.39062500$ & $> D_{\mathrm{OPTA}}$ & $\mathbf{0.45405779}$ & $(< P_c^{\mathrm{odd}})$ & $0.45454545$ & $0.62500000$ & $-0.10\%$ \\
$\frac{3}{4}$  & $-1.25$  & $0.32653061$ & $\mathbf{0.32812993}$ & $\mathbf{0.39675565}$ & $0.39990423$ & $0.40000000$ & $0.57142857$ & $-0.81\%$ \\
$1$            & $0.00$   & $0.25000000$ & $\mathbf{0.26062993}$ & $\mathbf{0.32429903}$ & $0.33070183$ & $0.33333333$ & $0.50000000$ & $-2.71\%$ \\
$\frac{6}{5}$  & $+0.79$  & $0.20661157$ & $\mathbf{0.20662993}$ & $\mathbf{0.28075199}$ & $0.28866723$ & $0.29411765$ & $0.45454545$ & $-4.54\%$ \\
$2$            & $+3.01$  & $0.11111111$ & $> D_{\mathrm{OPTA}}$ & $\mathbf{0.17561766}$ & $0.18420354$ & $0.20000000$ & $0.33333333$ & $-12.19\%$ \\
$5$            & $+6.99$  & $0.02777778$ & $> D_{\mathrm{OPTA}}$ & $\mathbf{0.06373950}$ & $0.06623392$ & $0.09090909$ & $0.16666667$ & $-29.88\%$ \\
$10$           & $+10.00$ & $0.00826446$ & $> D_{\mathrm{OPTA}}$ & $\mathbf{0.02860567}$ & $0.02860651$ & $0.04761905$ & $0.09090909$ & $-39.92\%$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Certified Bounds at Moderate SNR: \texorpdfstring{$2{:}1$}{2:1} Compression}
\label{sec:mod_2to1}

This section certifies $D_{2:1}^\star(P) > (1+P)^{-1/2}$ on an SNR interval around
$0$~dB. The margin is much thinner than for $1{:}2$
(Fig.~\ref{fig:brackets}(b)), and the standard tools fail for a structural reason,
explained first.

\subsection{Why Dimension-Blind and Radial-Genie Bounds Fail}

Consider $2{:}1$ compression ($\R^2\to\R$) at $P = 1$, where
$D_{\mathrm{OPTA},2:1}(1) = \frac{1}{\sqrt{2}} \approx 0.70710678$ and
$D_{\mathrm{lin},2:1}(1) = \frac{3}{4}$. Pairwise CZZ bounds and isotropic
Bessel-$K_0$ Kostina--Verd\'u bounds fall below $\frac{1}{\sqrt{2}}$. More
fundamentally, \emph{every} genie that reveals the radius $R = \norm{\mathbf X}_2$,
including every discrete single-ring $C_M(r)$ genie, reduces $\R^2$ to the circle
$S^1(R)$. This turns $2{:}1$ compression into a one-dimensional angular problem,
which half-angle folding $f_{\mathrm{half}}(R,\Theta) = R\sin(\Theta/2)$ solves
strictly below $\frac{1}{\sqrt{2}}$ (\texttt{Cert~C21\_1}). We therefore construct a converse that keeps the radius hidden.

\begin{theorem}[Obstructions for $2{:}1$ at $P = 1$]
\label{thm:c21_obstructions}
At $P = 1$ ($D_{\mathrm{OPTA},2:1}(1) = \frac{1}{\sqrt{2}}$, \texttt{Cert~C21\_1}):
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Dimension-blind ceiling and $M^\star = 3$ simplex
    bottleneck:} Any lower bound that also applies to arbitrary planar channel inputs
    at the same total energy is capped by $D_{2:2}^\star(1/2) = \frac{2}{3}
    < \frac{1}{\sqrt{2}}$. At the critical $1\mathrm{D}$ arity $M^\star = 3$, every
    centered $u = (u_1,u_2,u_3) \in \R^3$ ($S(u) := \frac{1}{3}\sum_{i=1}^3 u_i^2$)
    obeys $\min_{1\le i<j\le 3}(u_i-u_j)^2 \le \frac{3}{2}S(u)$ (vs.\ $3S(U)$ in $\R^2$).
  \item[\textup{(b)}] \textbf{Pairwise CZZ and Bessel-$K_0$ Kostina--Verd\'u
    collapses:} Unconstrained pairwise CZZ satisfies $D_{\mathrm{CZZ},2:1}(1) \le
    0.101097 < \frac{1}{\sqrt{2}}$ (and mixing Borel-bijection vector CZZ satisfies
    $\inf_{\E[f^2]\le 1} B_{\mathrm{CZZ}}(f) \le \frac{1}{2}+\frac{\arcsin(1/3)}{\pi}
    \le 0.608174 < \frac{2}{3}$). On any Borel bijection $f_{\mathrm{iso}}:\R^2\to\R$
    pushing $\gamma_2 \to \gamma_1$ ($Q_Y = \mathcal N(0,2)$),
    $\iota_{\mathbf X;Y}(\mathbf X;Y) \stackrel{d}{=} \frac{1}{2}\ln 2 +
    \frac{G_+^2 - G_-^2}{2\sqrt{2}}$ ($G_\pm\stackrel{\mathrm{i.i.d.}}{\sim}\gamma_1$),
    capping Kostina--Verd\'u's bound at $D_{\mathrm{KV,Borel},2:1}(1) \le 0.242372
    < \frac{1}{\sqrt{2}}$.
  \item[\textup{(c)}] \textbf{Collapse of radial and all-$M$ single-ring
    $C_M(r)$ genies:} For \emph{any} Borel $\sigma$-algebra $\cF_{\mathrm{rad}}$ on
    $\R^2$ under which $R := \norm{\mathbf X}_2$ is measurable (including all
    single-ring $C_M(r)$ orbit disintegrations for every $M \in \{2,3,\dots,\infty\}$),
    \[
      \inf_{\E[f(\mathbf X)^2]\le 1}\frac{1}{2}\,\E\!\left[\norm{\mathbf X -
      \E[\mathbf X \mid f(\mathbf X)+Z,\, \cF_{\mathrm{rad}}]}_2^2\right]
      \;\le\; \overline D_{\mathrm{rad}}(1)
      \;\le\; 0.68383505 \;<\; \frac{1}{\sqrt{2}},
    \]
    while on $C_3(\sqrt{2})$ with $u = (-\sqrt{3/2},0,\sqrt{3/2})$,
    $\frac{1}{2}\MMSE_{C_3(\sqrt{2})} \le 0.69054823 < \frac{1}{\sqrt{2}}$.
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec6_1}.)}
\end{theorem}

\subsection{A Genie-Free R\'enyi--Neyman--Pearson Dual}

To cross $\frac{1}{\sqrt{2}}$ without a genie, we proceed in four steps:
(i)~exponentiate the $2{:}1$ case of the four-deficit log-density identity
(Lemma~\ref{lem:four_deficit}) at R\'enyi tilt $\alpha = \frac{7}{20}$;
(ii)~complete the square in the source variable, which produces the Jacobian factor
$\frac{D}{\alpha D + 1 - \alpha}$; (iii)~slice the channel likelihood with the
layer-cake identity $e^{-\frac{\alpha}{2}(y-u)^2} = \int_0^{e^{-\alpha(y-u)^2/4}}
2t\,dt$; and (iv)~dualize the channel assignment against continuous
polynomial--Gaussian multipliers. The inner supremum over the source then closes,
at each $(y,t)$, into an exact two-dimensional Neyman--Pearson envelope.

\begin{theorem}[R\'enyi--Neyman--Pearson Dual Bound]
\label{thm:c21_renyi_dual}
Fix $\alpha \in (0,1)$ and $P_0 > 0$. Define $\gamma_0 := \sqrt{1+P_0}$,
$D_0 := \gamma_0^{-1}$, $\kappa_0 := \frac{\alpha}{2(1-\alpha)\gamma_0}$, and the
reference weight
$w(y) := \frac{1}{\sqrt{2\pi}(\alpha+(1-\alpha)\gamma_0)}\exp\bigl(-\frac{(1-\alpha)y^2}
{2(1+P_0)}\bigr)$. For $A > 0, \lambda > 0, v \ge 0$, define $g(A,\lambda,0) :=
[A-\lambda]_+$ and $g(A,\lambda,v) := A\Phi(z_\star+v) - \lambda\Phi(z_\star)$ for
$v > 0$, where $z_\star := -\frac{v}{2} - \frac{1}{v}\ln\frac{\lambda}{A}$. For any
positive multiplier $\mu_{\mathrm{dual}}(y,t) = \sum_{\ell=0}^{K_r-1} c_\ell(y) t^{q_\ell}$
with $c_\ell(y) = d_\ell + \sum_{k=0}^{K_c-1} A_{k,\ell}\frac{e^{-b_k(y-c_k)^2} +
e^{-b_k(y+c_k)^2}}{2}$ ($0 = q_0 < \dots < q_{K_r-1}$, $d_0 > 0, d_\ell \ge 0,
A_{k,\ell} \ge 0, b_k > 0, c_k \ge 0$), define $I(y,v) := \int_0^1 g(w(y)e^{-\kappa_0 v^2},
\mu_{\mathrm{dual}}(y,t), v)\,2t\,dt$ and $\Lambda(u) := \int_\R\int_0^{e^{-\frac{\alpha}{4}(y-u)^2}}
\mu_{\mathrm{dual}}(y,t)\,2t\,dt\,dy$. Then:
\begin{enumerate}
  \item[\textup{(a)}] With $\beta_\ell := \frac{\alpha(2+q_\ell)}{4}$,
    \[
      \Lambda(u) \;=\;
      \sum_{\ell=0}^{K_r-1} d_\ell\frac{\alpha\sqrt{\pi}}{2\beta_\ell^{3/2}}
      + \sum_{k,\ell} A_{k,\ell}\frac{\alpha}{4\beta_\ell}\sqrt{\frac{\pi}{b_k+\beta_\ell}}
      \Bigl[e^{-\frac{b_k\beta_\ell}{b_k+\beta_\ell}(u-c_k)^2}
      + e^{-\frac{b_k\beta_\ell}{b_k+\beta_\ell}(u+c_k)^2}\Bigr].
    \]
  \item[\textup{(b)}] Setting $U(\mu_{\mathrm{dual}}; P_0) := \sup_{u\in\R}\Lambda(u)
    + \int_\R \sup_{v\ge 0} I(y,v)\,dy$, every $P \in (0, P_0]$ and $\mu \in
    \cM_{2:1}(P)$ ($D := \mmse_{2:1}(\mu)$) satisfies
    \[
      1 \;\le\; \frac{D\,\bigl(\alpha + (1-\alpha)\gamma_0\bigr)}{\alpha D + 1 - \alpha}
      \,U(\mu_{\mathrm{dual}}; P_0)\,\exp\!\left(\frac{(1-\alpha)(P-P_0)}{2(1+P_0)}\right).
    \]
    Hence for any $U_{\mathrm{ub}} \ge U(\mu_{\mathrm{dual}}; P_0)$ with
    $K_{\mathrm{eff}}(P) := (\alpha+(1-\alpha)\gamma_0)U_{\mathrm{ub}}
    \exp(\frac{(1-\alpha)(P-P_0)}{2(1+P_0)}) > \alpha$, we have
    $D_{2:1}^\star(P) \ge \frac{1-\alpha}{K_{\mathrm{eff}}(P)-\alpha}$, which strictly
    exceeds $(1+P)^{-1/2}$ iff $\Psi_{P_0}(P) := \frac{K_{\mathrm{eff}}(P)}{\alpha +
    (1-\alpha)\sqrt{1+P}} < 1$.
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec6_2}.)}
\end{theorem}

\subsection{A Certified Converse on \texorpdfstring{$(P_-, \frac{51}{50}]$}{(P-, 51/50]}}

\begin{theorem}[Certified Converse for $2{:}1$]
\label{thm:c21_converse_interval}
Across \emph{all} Borel encoders $f:\R^2\to\R$ with $\E[f(\mathbf X)^2] \le P$ and
all $\mu \in \cM_{2:1}(P)$ (\texttt{Cert~C21\_2}, Table~\ref{tab:c21_anchors};
interval enclosures as in Lemma~\ref{lem:c21_enclosure}):
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Unit-SNR benchmark ($P = 1$):} At $\alpha = \frac{7}{20}$,
    $P_0 = 1$, $n_t = 160$, $y_{\max} = 11$, $n_y = 1{,}320$, $256$-bit
    \texttt{flint.arb} certifies $U(\mu_{\mathrm{dual}}^{(1)}; 1) \le
    0.99929289315956451 < 1$, proving
    \begin{align}\label{eq:c21_p1_bound}
      D_{2:1}^\star(1)
      &\;\ge\; 0.7077978308448087
      \;>\; \frac{1769}{2500}
      \;>\; \underline D_{2:1}(1) \;:=\; \frac{17\,689\,537}{25\,000\,000} \nonumber\\
      &\;>\; \frac{1}{\sqrt{2}} + \frac{47\,469}{100\,000\,000}
      \;>\; D_{\mathrm{OPTA},2:1}(1).
    \end{align}
  \item[\textup{(b)}] \textbf{Continuous SNR interval:} Chaining three anchors
    $P_0 \in \{1, \frac{101}{100}, \frac{51}{50}\}$ ($3{,}960$ intervals) with
    strict convexity of $\ln\Psi_{P_0}(P)$ certifies $D_{2:1}^\star(P) > (1+P)^{-1/2}$
    for all $P \in (P_-, \frac{51}{50}] \supset [\frac{122}{125}, \frac{51}{50}]
    \supset [\frac{49}{50}, \frac{51}{50}]$, where
    $P_- \in [0.964559502020877825,\, 0.964559502020877827]$.
\end{enumerate}
\textup{(Proof in Appendix~\ref{app:sec6_2}.)}
\end{theorem}

\begin{table}[t]
\centering
\caption{$256$-bit \texttt{flint.arb} R\'enyi--Neyman--Pearson dual anchors
($\alpha = \frac{7}{20}$, $3 \times 1{,}320 = 3{,}960$ intervals) certifying
$D_{2:1}^\star(P) > (1+P)^{-1/2}$ across $(P_-, \frac{51}{50}]$ (\texttt{Cert~C21\_2}).}
\label{tab:c21_anchors}
\footnotesize\setlength{\tabcolsep}{4.5pt}\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}ccccccc@{}}
\toprule
Anchor $P_0$ & Interval $[P_a, P_b]$ & Terms & $\sup_u\Lambda(u)$ UB & $\int_\R\sup_v I\,dy$ UB & Certified $U_{\mathrm{ub}}(P_0) < 1$ & $\Psi_{P_0}(P_a)$ UB \\
\midrule
$1$ & $[\frac{49}{50}, 1]$ & $135$ & $0.4294490070$ & $0.5698438863$ & $\mathbf{0.9992928932}$ & $0.9996796195$ \\
$\frac{101}{100}$ & $[1, \frac{101}{100}]$ & $130$ & $0.4356494059$ & $0.5639003045$ & $\mathbf{0.9995497103}$ & $0.9997394472$ \\
$\frac{51}{50}$ & $[\frac{101}{100}, \frac{51}{50}]$ & $149$ & $0.4104906126$ & $0.5890065545$ & $\mathbf{0.9994971671}$ & $0.9996871634$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Smooth Upper Bounds and Benchmarks for \texorpdfstring{$2{:}1$}{2:1}}

For smooth upper bounds above the instability threshold, we multiply bivariate
polynomials by anisotropic Gaussian envelopes $e^{-\beta_1 x_1^2 - \beta_2 x_2^2}$
and use polynomial decoders. Every three-dimensional expectation over
$(X_1,X_2,Z)$ then closes into an exact algebraic radical, with no numerical
integration or tail truncation (\texttt{Cert~U2}).
Tables~\ref{tab:p1_2to1_hierarchy}--\ref{tab:master_2to1_snr} collect the
hierarchy of bounds at $P = 1$ and the benchmarks across SNR.

\begin{theorem}[Schwartz--Polynomial Upper Bounds]
\label{thm:uc_schwartz}
Consider encoders with rational coefficients $a_{i,j}$ and polynomial
decoders of degree at most $11$ with rational coefficients,
\[
  f(x_1,x_2) = \Bigl(\sum_{0\le i+j\le 5} a_{i,j} x_1^i x_2^j\Bigr)
  e^{-\beta_1 x_1^2 - \beta_2 x_2^2}
  \quad (\beta_1,\beta_2 \in \Q_{>0}),
  \qquad
  \mathbf g(y) \in \Q[y]^2.
\]
Then every $3\mathrm{D}$
Gaussian moment $\E[X_1^\epsilon X_2^\delta f(\mathbf X)^m Z^{2q}]$ closes into an
exact rational multiple of $((1+2m\beta_1)(1+2m\beta_2))^{-1/2}$ without quadrature or
tail truncation, certifying all smooth parity-breaking and $\Z_2$-odd bounds across
$P \in \{\frac{6}{5}, \frac{3}{2}, 2, 5, 10\}$ in Table~\ref{tab:master_2to1_snr}
(\texttt{Cert~U2}). \textup{(Proof in Appendix~\ref{app:sec6_3}.)}
\end{theorem}

\begin{table}[t]
\centering
\caption{Hierarchy of bounds for $2{:}1$ compression at $P = 1$ ($0$~dB), from the
weakest classical converse to linear coding (\texttt{Cert~C21\_1}--\texttt{C21\_3},
\texttt{U1}). Rows~8 and~9 bracket $D_{2:1}^\star(1)$.}
\label{tab:p1_2to1_hierarchy}
\scriptsize
\begin{tabularx}{\textwidth}{@{}c l c Y@{}}
\toprule
\# & Quantity at $P = 1$ & Certified value & Meaning \\
\midrule
1 & $D_{\mathrm{CZZ},2:1}(1)$ & $\le 0.10109608$ & Unconstrained pairwise Chazan--Zakai--Ziv bound (Thm.~\ref{thm:c21_obstructions}(b)) \\
2 & $D_{\mathrm{KV,Borel},2:1}(1)$ & $\le 0.24237101$ & Isotropic Kostina--Verd\'u ceiling (Bessel-$K_0$, Thm.~\ref{thm:c21_obstructions}(b)) \\
3 & $\inf_f B_{\mathrm{CZZ}}(f)$ & $\le 0.60817345$ & Mixing Borel-bijection vector CZZ ceiling $\frac{1}{2}+\frac{\arcsin(1/3)}{\pi}$ \\
4 & $D_{2:2}^\star(1/2)$ & $\frac{2}{3} = 0.66666667$ & Universal ceiling of dimension-blind Euclidean bounds (Thm.~\ref{thm:c21_obstructions}(a)) \\
5 & $\overline D_{\mathrm{rad}}(1)$ & $\le 0.68383505$ & Universal ceiling of radial \& all-$M$ single-ring $C_M(r)$ genies ($f_{\mathrm{half}}$) \\
6 & $\overline D_{C_3(\sqrt{2})}(1)$ & $\le 0.69054823$ & Discrete $3$-point equilateral ring $C_3(\sqrt{2})$ ceiling \\
7 & $D_{\mathrm{OPTA},2:1}(1)$ & $\frac{1}{\sqrt{2}} \approx 0.70710678$ & Shannon (1949) infinite-blocklength separation limit \\
\textbf{8} & $\mathbf{D_{2:1}^\star(1)}$ \textbf{(Thm.~\ref{thm:c21_converse_interval})} & $\mathbf{\ge 0.70779783}$ & \textbf{Genie-free R\'enyi--NP converse over all Borel $f:\R^2\to\R$ ($>\frac{1769}{2500}>\frac{1}{\sqrt{2}}$)} \\
9 & $\overline D_{\mathrm{poly},2:1}(1)$ (Thm.~\ref{thm:critical_pitchfork}) & $\le 0.74999845$ & Pure-rational degree-$5$ subcritical sextic polynomial witness ($<\frac{3}{4}$) \\
10 & $D_{\mathrm{lin},2:1}(1)$ & $\frac{3}{4} = 0.75000000$ & Optimal uncoded linear projection $f_{\mathrm{lin}}(x_1,x_2) = x_1$ \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[t]
\centering
\caption{Certified benchmarks for $2{:}1$ compression (\texttt{Cert~C21\_2},
\texttt{U1}--\texttt{U3}, \texttt{LS4}); bold entries are the best certified bounds,
and the conventions are as in Table~\ref{tab:master_snr}. ``PB'' stands for
parity-breaking, and $D_{\mathrm{cap}}^\star$ is the optimum over capacity-saturating
encoders (Theorem~\ref{thm:uc_cap_dual}): exact in the first two rows and a
certified upper bound in the others.}
\label{tab:master_2to1_snr}
\scriptsize\setlength{\tabcolsep}{2.2pt}\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}rrccccccr@{}}
\toprule
$P$ & CSNR (dB) & $D_{\mathrm{OPTA}}$ & Cert.\ LB & PB UB & $\Z_2$-odd UB & $D_{\mathrm{cap}}^\star$ & $D_{\mathrm{lin}}$ & vs.\ $D_{\mathrm{lin}}$ \\
\midrule
$\le \frac{1}{12}$ & $\le -10.8$ & $(1+P)^{-1/2}$ & $> D_{\mathrm{OPTA}}$ & $< D_{\mathrm{lin}}$ & $< D_{\mathrm{lin}}$ & $= D_{\mathrm{lin}}(P)$ & $\frac{2+P}{2(1+P)}$ & $> 0$ (non-cap) \\
$\frac{1}{10}$ & $-10.0$ & $0.95346259$ & $> D_{\mathrm{OPTA}}$ & $< D_{\mathrm{lin}}$ & $< D_{\mathrm{lin}}$ & $= \frac{21}{22}$ & $0.95454545$ & $\ge 3.26\times 10^{-864}$ \\
$1$ & $0.0$ & $0.70710678$ & $\mathbf{0.70779783}$ & $\mathbf{0.74999845}$ & $(< P_c^{\mathrm{odd}})$ & $\le 0.75000000$ & $0.75000000$ & $-1.55\times 10^{-6}$ (abs) \\
$\frac{6}{5}$ & $+0.8$ & $0.67419986$ & $> D_{\mathrm{OPTA}}$ & $\mathbf{0.72524409}$ & $(< P_c^{\mathrm{odd}})$ & $0.72696733$ & $0.72727273$ & $-0.27\%$ \\
$\frac{3}{2}$ & $+1.8$ & $0.63245553$ & $> D_{\mathrm{OPTA}}$ & $\mathbf{0.69339667}$ & $0.69950669$ & $0.69343046$ & $0.70000000$ & $-0.94\%$ \\
$2$ & $+3.0$ & $0.57735027$ & $> D_{\mathrm{OPTA}}$ & $0.65132632$ & $0.66274399$ & $\mathbf{0.64549914}$ & $0.66666667$ & $-3.17\%$ \\
$5$ & $+7.0$ & $0.40824829$ & $> D_{\mathrm{OPTA}}$ & $0.52891089$ & $0.55283656$ & $\mathbf{0.48632840}$ & $0.58333333$ & $-16.62\%$ \\
$10$ & $+10.0$ & $0.30151134$ & $> D_{\mathrm{OPTA}}$ & $0.45998426$ & $0.49157024$ & $\mathbf{0.38098603}$ & $0.54545455$ & $-30.15\%$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Concluding Remarks}
\label{sec:synthesis}

\subsection{What determines the gain over affine coding?}

The affine criterion identifies where a tail pulse can pay for itself. In
expansion it uses an idle channel. In compression it uses a rare excursion
on an occupied channel to carry information about a discarded source
coordinate. For $1{:}2$ and $2{:}1$, the converse locates the source events
that can yield a net gain at low SNR. Expressed in total energy, the two
critical radii have the same leading order, and so do their Gaussian tail
exponents.

Several proofs simplify after optimizing over an auxiliary variable, a method
we call \emph{elimination geometry} \cite{HuangWang2026EG}. For example,
fixing an encoder and optimizing the decoder gives the posterior mean
$\mathbf g_f^\star$. The excess distortion of any decoder $\mathbf g$ is then
exactly $\E\|\mathbf g(\mathbf Y)-\mathbf g_f^\star(\mathbf Y)\|_2^2$.
This identity leads to the convex functional $M(\mu)$ in
Theorem~\ref{thm:borel_attainment}. Optimizing the linear slope yields the
pointwise surplus in the low-SNR converse. At moderate SNR, eliminating the
output mixture density leads to the dual bounds in
Sections~\ref{sec:mod_1to2} and~\ref{sec:mod_2to1}.

\subsection{Open Problems}

\begin{enumerate}
  \item \textbf{Smooth optimal encoders or jumps?}
    Theorems~\ref{thm:borel_attainment} and~\ref{thm:fisher_regularity} show that
    $D_{m:n}^\star(P)$ is always attained by a deterministic Borel encoder $f^\star$
    of linear growth, $\norm{f^\star(\mathbf x)}_2 = O(1+\norm{\mathbf x}_2)$. In
    $2{:}1$ compression at high SNR, a continuous encoder $\R^2\to\R$ must identify distinct source
    points. Whether minimization of noisy MSE forces a discontinuity is a
    separate question. One possibility is a jump between competing minimizers
    of the pointwise encoder objective. In $1{:}2$
    expansion with $0 < P \le \frac{1}{2}$, it is open whether
    $f^\star:\R\to\R^2$ is real-analytic on $\R$ or has isolated Maxwell jumps
    between a linear core and a tail lobe.
  \item \textbf{Closing the moderate-SNR brackets.} At $P = 1$ we have certified
    $D_{1:2}^\star(1) \in [0.26062993,\, 0.32429903] \subset (\frac{1}{4},
    \frac{1}{3})$ and $D_{2:1}^\star(1) \in [0.70779783,\, 0.74999845] \subset
    (\frac{1}{\sqrt{2}}, \frac{3}{4})$; Fig.~\ref{fig:brackets} shows how much of
    each bracket remains open. Natural next steps are to tighten them with
    five-point coset fibers in $1{:}2$ and richer bivariate multipliers in $2{:}1$,
    and to connect the moderate-SNR intervals analytically to the low-SNR regime,
    where $D_{\mathrm{lin}} - D_{\mathrm{OPTA}} = P^2 + O(P^3)$ for $1{:}2$ and
    $\frac{1}{8}P^2 + O(P^3)$ for $2{:}1$ (Corollary~\ref{cor:ls_tangency}), and to
    high-SNR sphere-packing exponents \cite{Burnashev1985,TridenskiZamirIngber2015}.
  \item \textbf{Low-SNR constants for general $(m, n)$.}
    Theorem~\ref{thm:ls_constructive} gives the common total-energy constant $4$
    for $1{:}2$ and $2{:}1$. For isotropic sources with $m \ne n$, write
    $e := nP/\min(m,n)$ for the energy that the best linear code spends on each
    transmitted source component. Transmit $\min(m,n)$ components linearly with
    energy $e$ each, and apply to a single component the $1{:}2$ tail burst of
    Theorem~\ref{thm:ls_constructive} on an idle channel (if $m < n$) or its $2{:}1$
    nullspace pulse with a discarded component (if $m > n$). Since the source
    components are independent, this embedding reduces the gain to the
    one-component case and yields
    \[
      \limsup_{P\downarrow 0}\frac{P^2}{\ln(1/P)}
      \ln\frac{1}{D_{\mathrm{lin},m:n}(P) - D_{m:n}^\star(P)}
      \;\le\; 4\left(\frac{\min(m,n)}{n}\right)^{2}.
    \]
    We conjecture that equality holds, that is,
    $\ln\frac{1}{D_{\mathrm{lin}} - D^\star} \sim 4\,\frac{\ln(1/e)}{e^2}$ in terms
    of the per-component energy $e$. Theorems~\ref{thm:ls_converse}
    and~\ref{thm:ls_constructive} establish this equality for $(m,n)=(1,2)$ and
    $(2,1)$. The matching converse, and the constants for
    anisotropic sources above the threshold $P_T^\star$ of
    Theorem~\ref{thm:vector_iff}(c), remain open.
\end{enumerate}

\subsection{Reproducibility}

All certificates are generated with exact rational arithmetic (Python's
\texttt{fractions}) and $256$-bit Arb ball arithmetic~\cite{Arb} through
\texttt{python-flint}. No floating-point value enters any certificate; an
automated syntax check in each test suite rejects floating-point calls and
numerical libraries in the verifiers. The labels \texttt{Cert~SG}, \texttt{ZD},
\texttt{BE}, \texttt{C21}, \texttt{U}, and \texttt{LS} in the text refer to six
verifier scripts, each paired with a unit-test suite. The tests check the
archived certificates and recompute a sample of them. A full replay of the
$445{,}520$ leaves of the four partition trees behind the $1{:}2$ converse and
of the $3{,}960$ integration intervals behind the $2{:}1$ converse is also
provided. The complete
code, together with all certificate data, is publicly available at
\url{https://doi.org/10.5281/zenodo.24334283}.

\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}
The authors thank Yanxiao Liu for a careful review of this work and for helpful
feedback. They also thank three AI models: Gemini~4 Carbon, for its assistance with
the proofs in this paper; and Claude Opus~5.5 and GPT~6.2 Astra, for checking and
refining these proofs, for their help with the exposition and figures, and for
polishing the manuscript.

\appendix
\section{Proofs for Section~\ref{sec:foundations}: Existence and Strict Separation}
\label{app:sec2}

\subsection{Weak-\texorpdfstring{$*$}{*} Compactness and Zero Relaxation Gap}
\label{app:sec2_1}

\begin{lemma}[Metrizable Weak-$*$ Compactness and Weak Continuity]
\label{lem:weak_star_compact}
Let $X_0 := C_0(\R^m\times\R^n)$ with dual $X_0^* \cong
\cM_{\mathrm{radon}}(\R^m\times\R^n)$ and weak-$*$ topology $\tau_* :=
\sigma(X_0^*, X_0)$. For every $(m,n)\in\N^2$, $R_{\mathbf X}\succ 0$, and
$P_T \ge 0$, $\cM_{m:n}(P_T)$ is a non-empty, convex, metrizable, $\tau_*$-compact
subset of $(X_0^*, \tau_*)$ on which $\tau_*$ coincides with the narrow ($C_b$)
weak topology, and $M, \mmse_{\mathrm{vec}} : \cM_{m:n}(P_T) \to
[0, \tr(R_{\mathbf X})]$ are continuous.
\end{lemma}

\noindent Because $\gamma_{\mathbf X}$ is atomless, partitioning $[-k,k)^m$ into dyadic cubes
and pushing the first whitened coordinate's conditional uniform CDF on each cube
onto the cell's exact $\mathbf v$-marginal under $\mu$ (while setting $f_k =
\mathbf 0$ outside $[-k,k)^m$ so transmit energy never overshoots $P_T$) approximates
any randomized coupling weakly by deterministic Borel graphs.

\begin{theorem}[Weak Density of Deterministic Borel Graphs and Zero Relaxation Gap]
\label{thm:zero_gap}
For every $(m,n)\in\N^2$, $R_{\mathbf X}\succ 0$, and $P_T \ge 0$,
$\overline{\cG_{m:n}(P_T)}^{\,w} = \cM_{m:n}(P_T)$, and hence
\begin{equation}\label{eq:zero_gap}
  D_{\mathrm{vec}}^\star(P_T)
  \;=\; \inf_{\mu_f\in\cG_{m:n}(P_T)} D_{\mathrm{vec}}(f)
  \;=\; \min_{\mu\in\cM_{m:n}(P_T)}\mmse_{\mathrm{vec}}(\mu).
\end{equation}
\end{theorem}

\begin{proof}[Proof of Lemma~\ref{lem:weak_star_compact}]
Separability of $X_0 = C_0(\R^m\times\R^n)$ and the Banach--Alaoglu theorem make the
closed dual unit ball $B_{X_0^*} \supseteq \cM_{m:n}(P_T)$ metrizable and
$\tau_*$-compact, and $\cM_{m:n}(P_T)$ is non-empty (containing $\mu_{\mathbf 0} =
\gamma_{\mathbf X}\otimes\delta_{\mathbf 0}$) and convex. If $\{\mu_k\} \subset
\cM_{m:n}(P_T)$ converges in $\tau_*$ to $\mu \in B_{X_0^*}$, testing $\phi \ge 0$
gives $\mu \ge 0$ with $\mu(\R^m\times\R^n) \le 1$. With radial tent cutoffs
$\chi_R \in X_0$ ($0 \le \chi_R \le 1$, $\chi_R = 1$ on $\{\norm{\mathbf x}_2 \le R,
\norm{\mathbf v}_2 \le R\}$), Markov's inequality gives
\[
  \int\chi_R\,d\mu
  \;=\; \lim_{k\to\infty}\int\chi_R\,d\mu_k
  \;\ge\; 1 - \gamma_{\mathbf X}(\norm{\mathbf X}_2 > R) - \frac{P_T}{R^2}
  \;\longrightarrow\; 1 \quad (R\to\infty),
\]
so $\mu \in \cP(\R^m\times\R^n)$. For any $h \in C_b(\R^m\times\R^n)$, $|h - h\chi_R|
\le \norm{h}_\infty(1-\chi_R)$ implies $\limsup_{k\to\infty}|\int h\,d\mu_k -
\int h\,d\mu| \le 2\norm{h}_\infty(1 - \int\chi_R\,d\mu) \to 0$ as $R\to\infty$,
proving narrow ($C_b$) convergence $\mu_k \Rightarrow \mu$. Continuity of coordinate
projection preserves $\mu_{\mathbf X} = \gamma_{\mathbf X}$, and for every $M > 0$,
$\int\min(\norm{\mathbf v}_2^2, M)\,d\mu = \lim_{k\to\infty}\int\min(\norm{\mathbf v}_2^2,
M)\,d\mu_k \le P_T$; letting $M\uparrow\infty$ by monotone convergence gives
$\mu \in \cM_{m:n}(P_T)$, so $\cM_{m:n}(P_T)$ is $\tau_*$-compact.

For weak continuity of $M(\nu) = \int_{\R^n}\frac{\norm{\mathbf m_\nu(\mathbf y)}_2^2}
{p_\nu(\mathbf y)}\,d\mathbf y$, suppose $\mu_k \Rightarrow \mu$ in $\cM_{m:n}(P_T)$.
For each fixed $\mathbf y \in \R^n$, $(\mathbf x,\mathbf v)\mapsto\varphi_n(\mathbf y
-\mathbf v)$ is bounded and continuous, so $p_{\mu_k}(\mathbf y)\to p_\mu(\mathbf y) > 0$.
Truncating each coordinate $x_i$ to $x_{i,A} := \max(-A,\min(A,x_i))$ gives
$\norm{(\mathbf x - \mathbf x_A)\varphi_n(\mathbf y-\mathbf v)}_2 \le
(2\pi)^{-n/2}\norm{\mathbf x}_2\one\{\norm{\mathbf x}_\infty > A\}$, whose
$\nu$-integral equals $(2\pi)^{-n/2}\E_{\gamma_{\mathbf X}}[\norm{\mathbf X}_2
\one\{\norm{\mathbf X}_\infty > A\}] \to 0$ uniformly over all $\nu \in \cM_{m:n}(P_T)$
as $A\to\infty$; hence $\mathbf m_{\mu_k}(\mathbf y)\to\mathbf m_\mu(\mathbf y)$ and
$\norm{\mathbf m_{\mu_k}(\mathbf y)}_2^2/p_{\mu_k}(\mathbf y) \to
\norm{\mathbf m_\mu(\mathbf y)}_2^2/p_\mu(\mathbf y)$ pointwise on $\R^n$. By
Cauchy--Schwarz on $\int(\cdot)\varphi_n(\mathbf y-\mathbf v)\,d\nu$,
\begin{align*}
  0 \;\le\; \frac{\norm{\mathbf m_\nu(\mathbf y)}_2^2}{p_\nu(\mathbf y)}
  &\;\le\; q_\nu(\mathbf y) \;:=\; \int_{\R^m\times\R^n}\norm{\mathbf x}_2^2\,
  \varphi_n(\mathbf y-\mathbf v)\,d\nu(\mathbf x,\mathbf v) \\
  &\;\le\; (2\pi)^{-n/2}\E\bigl[\norm{\mathbf X}_2^2\bigr]
  \;=\; (2\pi)^{-n/2}\tr(R_{\mathbf X}).
\end{align*}
On every compact ball $\{\norm{\mathbf y}_2 \le R\}$, Lebesgue's dominated convergence
theorem yields $\lim_{k\to\infty}\int_{\norm{\mathbf y}_2\le R}
\frac{\norm{\mathbf m_{\mu_k}}_2^2}{p_{\mu_k}}\,d\mathbf y = \int_{\norm{\mathbf y}_2\le R}
\frac{\norm{\mathbf m_\mu}_2^2}{p_\mu}\,d\mathbf y$. On $\{\norm{\mathbf y}_2 > R\}$,
Tonelli's theorem gives, for any $A > 0$,
\begin{align*}
  \int_{\norm{\mathbf y}_2 > R}\frac{\norm{\mathbf m_\nu(\mathbf y)}_2^2}{p_\nu(\mathbf y)}\,d\mathbf y
  &\;\le\; \int_{\norm{\mathbf y}_2 > R} q_\nu(\mathbf y)\,d\mathbf y
  \;=\; \E_\nu\bigl[\norm{\mathbf X}_2^2\one\{\norm{\mathbf V+\mathbf Z}_2 > R\}\bigr] \\
  &\;\le\; \E\bigl[\norm{\mathbf X}_2^2\one\{\norm{\mathbf X}_2 > A\}\bigr]
          + \frac{A^2(P_T + n)}{R^2},
\end{align*}
which tends to $0$ uniformly in $\nu \in \cM_{m:n}(P_T)$ by choosing $A$ large and
then $R$ large. Hence $M$ and $\mmse_{\mathrm{vec}} = \tr(R_{\mathbf X}) - M$ are
continuous on $\cM_{m:n}(P_T)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zero_gap}]
First, for any $\nu \in \cP(\R^n)$, let $\tau:(0,1)^n\to\R^n$,
$\tau(u_1,\dots,u_n) := (\tan(\pi(u_1-\frac{1}{2})),\dots,\tan(\pi(u_n-\frac{1}{2})))$,
and $\tilde\nu := (\tau^{-1})_\#\nu$. Using canonical binary bits $b_r(t) :=
\lfloor 2^r t\rfloor - 2\lfloor 2^{r-1}t\rfloor \in \{0,1\}$ (never eventually all
$1$'s on $[0,1)$), the bit-interleaving map $\psi(t_1,\dots,t_n) :=
\sum_{\ell=1}^\infty\sum_{s=1}^n b_\ell(t_s)2^{-((\ell-1)n+s)}$ is injective on
$(0,1)^n$ onto a Borel ($G_{\delta\sigma}$) set $S_n \subset (0,1)$ with explicit
Borel inverse $\psi^{-1}$ on $S_n$. Letting $F_\eta^{-1}:(0,1)\to[0,1]$ be the
left-continuous quantile function of $\eta := \psi_\#\tilde\nu$, setting
$H_\nu(u) := \tau(\psi^{-1}(F_\eta^{-1}(u)))$ on $(F_\eta^{-1})^{-1}(S_n)$ (full
$\mathrm{Leb}_{(0,1)}$ measure) and $\mathbf 0$ otherwise yields a Borel map with
$(H_\nu)_\#\mathrm{Leb}_{(0,1)} = \nu$.

Given $\mu \in \cM_{m:n}(P_T)$, whiten $\mathbf W := R_{\mathbf X}^{-1/2}\mathbf X
\sim \gamma_m = \mathcal N(0,I_m)$ and set $\tilde\mu := (R_{\mathbf X}^{-1/2}\times
\mathrm{id})_\#\mu$. For $k \ge 1$, partition $[-k,k)^m$ into $J_k = (2^{2k})^m$
dyadic cubes $\{Q_{k,j}\}$ of diameter $\delta_k = \sqrt{m}\,k\,2^{1-2k}\to 0$. On
$Q_{k,j} = \prod_{i=1}^m [a_{j,i}, b_{j,i})$, independence of $W_1,\dots,W_m$ gives
$U_{k,j}(\mathbf w) := \frac{\Phi(w_1)-\Phi(a_{j,1})}{\Phi(b_{j,1})-\Phi(a_{j,1})}
\sim \mathrm{Unif}(0,1)$ under $\gamma_m(\cdot\mid Q_{k,j})$. Setting $\nu_{k,j}(B)
:= \tilde\mu(Q_{k,j}\times B)/\gamma_m(Q_{k,j})$, $\tilde f_k(\mathbf w) :=
H_{\nu_{k,j}}(U_{k,j}(\mathbf w))$ on $Q_{k,j}$ ($\mathbf 0$ outside $[-k,k)^m$),
and $f_k(\mathbf x) := \tilde f_k(R_{\mathbf X}^{-1/2}\mathbf x)$ gives a Borel
encoder whose cell marginals match $\tilde\mu$ exactly, so without power overshoot
\[
  \E\bigl[\norm{f_k(\mathbf X)}_2^2\bigr]
  \;=\; \sum_{j=1}^{J_k}\int_{Q_{k,j}\times\R^n}\norm{\mathbf v}_2^2\,d\tilde\mu
  \;=\; \int_{[-k,k)^m\times\R^n}\norm{\mathbf v}_2^2\,d\tilde\mu
  \;\le\; \Lambda(\mu) \;\le\; P_T.
\]
For any bounded Lipschitz $\phi$ ($|\phi|\le M_\phi$, Lip $\le L_\phi$), matching
$\mathbf v$-marginals at cube centers $\mathbf x_{k,j}^\star = R_{\mathbf X}^{1/2}
\mathbf w_{k,j}^\star$ yields $|\int\phi\,d\mu_{f_k} - \int\phi\,d\mu| \le
2 L_\phi\sigma_1\delta_k + 2 M_\phi\gamma_m(\R^m\setminus[-k,k)^m) \to 0$, so
$\mu_{f_k}\Rightarrow\mu$. Lemma~\ref{lem:weak_star_compact} then gives
\eqref{eq:zero_gap}.
\end{proof}

\subsection{Deterministic Extreme Boundary and Proof of Theorem~\ref{thm:borel_attainment}}
\label{app:sec2_2}

In general constrained Young-measure problems, imposing a single linear inequality
$\Lambda(\mu) \le P_T$ can create extreme points that are convex combinations of two
deterministic graphs of unequal power (Dubins--Winkler splitting). Here, however,
atomlessness of $\gamma_{\mathbf X}$ defeats two-graph splitting: on any
positive-measure set where the disintegration $K_{\mathbf x}$ charges two disjoint
balls, the Intermediate Value Theorem splits that set into equal-measure Borel
halves carrying opposite-signed zero-net-energy perturbations (\texttt{Cert~BE2}),
forcing every extreme point of $\cM_{m:n}(P_T)$ to be purely deterministic.

\begin{lemma}[Extreme Points of $\cM_{m:n}(P_T)$ Are Deterministic]
\label{lem:ext_boundary}
For every $(m,n)\in\N^2$, $R_{\mathbf X}\succ 0$, and $P_T \ge 0$,
$\operatorname{ext}\bigl(\cM_{m:n}(P_T)\bigr) = \cG_{m:n}(P_T)$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:ext_boundary}]
If $\mu_f = \frac{1}{2}\mu_1 + \frac{1}{2}\mu_2$ with $\mu_1,\mu_2 \in
\cM_{m:n}(P_T)$, the Borel graph $\Gamma_f = \{(\mathbf x,f(\mathbf x))\}$ has
$\mu_f(\Gamma_f) = 1$, forcing $\mu_i(\Gamma_f) = 1$ and $\mu_i(A\times B) =
\mu_i(((A\cap f^{-1}(B))\times\R^n)\cap\Gamma_f) = \gamma_{\mathbf X}(A\cap
f^{-1}(B)) = \mu_f(A\times B)$, so $\cG_{m:n}(P_T) \subseteq
\operatorname{ext}(\cM_{m:n}(P_T))$.

Conversely, let $\mu \in \operatorname{ext}(\cM_{m:n}(P_T))$ with Borel
disintegration $\mu(d\mathbf x,d\mathbf v) = \gamma_{\mathbf X}(d\mathbf x)\,
K_{\mathbf x}(d\mathbf v)$. Enumerate all pairs of open rational balls
$B_{1,\ell} = B(\mathbf q_1,r_1)$, $B_{2,\ell} = B(\mathbf q_2,r_2)$ with
$\norm{\mathbf q_1-\mathbf q_2}_2 > r_1+r_2$ ($\overline{B_{1,\ell}}\cap
\overline{B_{2,\ell}}=\emptyset$). Any $\nu\in\cP(\R^n)$ is non-Dirac iff
$\min(\nu(B_{1,\ell}),\nu(B_{2,\ell})) \ge \frac{1}{k}$ for some $\ell\ge 1,
k\ge 2$ (otherwise $\{0,1\}$-valued rational balls of radius $2^{-s}$ nest to a
point mass, and if $0<\nu(B(\mathbf q_0,r_0))<1$, shrinking $r_1<r_0$ and covering
$\{\norm{\mathbf v-\mathbf q_0}_2 > \frac{r_0+r_1}{2}\}$ by rational balls yields a
disjoint pair). Hence $S_{\mathrm{rand}} := \{\mathbf x : K_{\mathbf x}\text{ not
Dirac}\} = \bigcup_{\ell,k} E_{\ell,k}$ ($E_{\ell,k} := \{K_{\mathbf x}(B_{1,\ell}),
K_{\mathbf x}(B_{2,\ell}) \ge \frac{1}{k}\}$) is Borel. If $\gamma_{\mathbf X}
(S_{\mathrm{rand}}) > 0$, fix $E = E_{\ell,k}$ with $\gamma_{\mathbf X}(E) > 0$,
set $p_i(\mathbf x) := K_{\mathbf x}(B_i) \ge \frac{1}{k}$, $K_{\mathbf x}^{(i)}(C)
:= K_{\mathbf x}(C\cap B_i)/p_i(\mathbf x)$, and bounded $\Delta(\mathbf x) :=
\int_{B_1}\norm{\mathbf v}_2^2 K_{\mathbf x}^{(1)}(d\mathbf v) -
\int_{B_2}\norm{\mathbf v}_2^2 K_{\mathbf x}^{(2)}(d\mathbf v) \in
L^\infty(E,\gamma_{\mathbf X})$. By the Intermediate Value Theorem on continuous
$t\mapsto\gamma_{\mathbf X}(E\cap\{x_1\le t\})$, split $E = E_1\sqcup E_2$ into
equal-measure Borel halves (\texttt{Cert~BE2}), choose $(c_1,c_2)\ne(0,0)$ with
$\max(|c_1|,|c_2|)=\frac{1}{k}$ and $c_1\int_{E_1}\Delta\,d\gamma_{\mathbf X} +
c_2\int_{E_2}\Delta\,d\gamma_{\mathbf X} = 0$, and set $\alpha := c_1\one_{E_1} +
c_2\one_{E_2}$ ($|\alpha|\le\frac{1}{k}\le\min(p_1,p_2)$ on $E$). Then
$K_{\mathbf x}^\pm := K_{\mathbf x} \pm \alpha(\mathbf x)(K_{\mathbf x}^{(1)} -
K_{\mathbf x}^{(2)}) \in \cP(\R^n)$ defines distinct $\mu^+\ne\mu^-$ in
$\cM_{m:n}(P_T)$ with $\Lambda(\mu^\pm) = \Lambda(\mu) \le P_T$ and $\frac{1}{2}
(\mu^++\mu^-)=\mu$, a contradiction. Thus $\gamma_{\mathbf X}(S_{\mathrm{rand}})=0$,
and $f_r^\star(\mathbf x) := \tan(\one_{\R^m\setminus S_{\mathrm{rand}}}(\mathbf x)
\int_{\R^n}\arctan(v_r)\,K_{\mathbf x}(d\mathbf v))$ ($1\le r\le n$) is a
Borel map with $\mu = \mu_{f^\star} \in \cG_{m:n}(P_T)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:borel_attainment}]
\textbf{(a)} Pointwise expansion of $p_\theta((1-\theta)\frac{\norm{\mathbf m_0}_2^2}
{p_0} + \theta\frac{\norm{\mathbf m_1}_2^2}{p_1}) - \norm{\mathbf m_\theta}_2^2 =
(1-\theta)\theta p_0 p_1\norm{\mathbf g_0 - \mathbf g_1}_2^2$ and integration over
$\R^n$ give \eqref{eq:perspective_deficit} (\texttt{Cert~BE1}).

\textbf{(b)} On $K := \cM_{m:n}(P_T) \subset (X_0^*,\tau_*)$, $\cF_0 :=
\arg\max_{\mu\in K} M(\mu)$ is a non-empty $\tau_*$-compact extreme subset by convexity and
continuity of $M$ (cf.\ Bauer \cite{Bauer1958}). Choosing a countable norm-dense
sequence $\{\phi_j\}_{j=1}^\infty \subset X_0$ and setting $\cF_j :=
\arg\max_{\mu\in\cF_{j-1}}\int\phi_j\,d\mu$ inductively yields nested non-empty
compact extreme subsets whose intersection $\bigcap_{j=0}^\infty\cF_j = \{\mu^\star\}$ is a
singleton (since $\{\phi_j\}$ separates $X_0^*$), hence $\mu^\star \in
\operatorname{ext}(K) = \cG_{m:n}(P_T)$ by Lemma~\ref{lem:ext_boundary}.

\textbf{(c)} Suppose some $\mu^\star \in \arg\max_{\cM_{m:n}(P_T)} M$ had
$\gamma_{\mathbf X}(S_{\mathrm{rand}}(\mu^\star)) > 0$, with $E, B_1, B_2,
K_{\mathbf x}^{(i)}, \Delta$ as in Lemma~\ref{lem:ext_boundary}. For any $\alpha \in
L^\infty(E,\gamma_{\mathbf X})$ with $\int_E \alpha\Delta\,d\gamma_{\mathbf X} = 0$
($\norm{\alpha}_\infty > 0$), setting $\tilde\alpha := (k\norm{\alpha}_\infty)^{-1}
\alpha$ gives $\mu_{\tilde\alpha}^\pm \in \cM_{m:n}(P_T)$ with $\frac{1}{2}
(\mu_{\tilde\alpha}^+ + \mu_{\tilde\alpha}^-) = \mu^\star$. Optimality and
\eqref{eq:perspective_deficit} force $\mathbf g_{\mu_{\tilde\alpha}^\pm}(\mathbf y)
\equiv \mathbf g^\star(\mathbf y) := \mathbf g_{\mu^\star}(\mathbf y)$ on $\R^n$, i.e.,
$\int_E \alpha(\mathbf x)(\mathbf x - \mathbf g^\star(\mathbf y))q(\mathbf x,\mathbf y)
\,d\gamma_{\mathbf X} = \mathbf 0$ for all $\mathbf y\in\R^n$, where $q(\mathbf x,
\mathbf y) := \int_{\R^n}\varphi_n(\mathbf y-\mathbf v)(K_{\mathbf x}^{(1)} -
K_{\mathbf x}^{(2)})(d\mathbf v)$ is non-zero real-analytic on $\R^n$
($\widehat{q(\mathbf x,\cdot)}(\bm\xi) = e^{-\norm{\bm\xi}_2^2/2}(\widehat{
K_{\mathbf x}^{(1)}} - \widehat{K_{\mathbf x}^{(2)}})(\bm\xi) \not\equiv 0$). If
$E_0 := \{\mathbf x\in E : \Delta(\mathbf x)=0\}$ has $\gamma_{\mathbf X}(E_0) > 0$,
testing $\alpha$ supported on $E_0$ forces $(\mathbf x - \mathbf g^\star(\mathbf y))
q(\mathbf x,\mathbf y) = \mathbf 0$ on $E_0'\times\R^n$ ($\gamma_{\mathbf X}(E_0')>0$);
picking $\mathbf x_1\ne\mathbf x_2$ in $E_0'$ and $\mathbf y$ with $q(\mathbf x_r,
\mathbf y)\ne 0$ gives $\mathbf g^\star(\mathbf y) = \mathbf x_1 = \mathbf x_2$,
impossible. Otherwise $\Delta \ne 0$ a.e.\ on $E$; projecting $\beta \in L^\infty(E)$
to $\alpha := \beta - (\int_E \beta\Delta\,d\gamma_{\mathbf X})\bar\alpha_0$
($\bar\alpha_0 := \sgn(\Delta)/\int_E |\Delta|\,d\gamma_{\mathbf X}$) yields a Borel
set $E''\subseteq E$ ($\gamma_{\mathbf X}(E'')>0$) and continuous $\mathbf c:\R^n\to\R^m$
such that $(\mathbf x - \mathbf g^\star(\mathbf y))h_{\mathbf x}(\mathbf y) =
\mathbf c(\mathbf y)$ on $E''\times\R^n$, where $h_{\mathbf x} :=
\Delta(\mathbf x)^{-1}q(\mathbf x,\cdot)$. When $m \ge 2$, picking three non-collinear
$\mathbf x_1,\mathbf x_2,\mathbf x_3 \in E''$ and $\mathbf y$ with $\prod_{r=1}^3
h_{\mathbf x_r}(\mathbf y)\ne 0$ forces $\mathbf x_r - \mathbf g^\star(\mathbf y) \in
\R\mathbf c(\mathbf y)$, a contradiction. When $m = 1$, $g^\star$ cannot be constant
(else $g^\star \equiv \E[X] = 0$ and $\mmse_{\mathrm{vec}}(\mu^\star) = \sigma_1^2 >
\frac{\sigma_1^2}{1+P_T}$); pick $x_1 < x_2$ in $E''$ and $\mathbf y_0,\mathbf y_1\in\R^n$
($\mathbf d := \mathbf y_1-\mathbf y_0 \ne \mathbf 0$) with $g^\star(\mathbf y_0)\ne
g^\star(\mathbf y_1)$ and $h_{x_r}(\mathbf y_s)\ne 0$ ($r\in\{1,2\}, s\in\{0,1\}$).
By Morera's theorem ($|\varphi_n(\mathbf y_0+\zeta\mathbf d -\mathbf v)| \le
(2\pi)^{-n/2}e^{\frac{1}{2}(\operatorname{Im}\zeta)^2\norm{\mathbf d}_2^2}$),
$f_x(\zeta) := h_x(\mathbf y_0+\zeta\mathbf d)$ is entire on $\C$ for every $x\in E''$,
and eliminating $g^\star(\mathbf y_0+t\mathbf d)$ on $t\in\R$ extends by the Identity
Theorem to $((x-x_1)f_{x_1}(\zeta) - (x-x_2)f_{x_2}(\zeta))f_x(\zeta) = (x_2-x_1)
f_{x_1}(\zeta)f_{x_2}(\zeta)$ on $\C$ for all $x\in E''\setminus\{x_1,x_2\}$. Thus
the non-constant meromorphic ratio $R := f_{x_1}/f_{x_2} : \C\to\widehat\C$
($R(0)\ne R(1)$) omits the uncountable set $\{w(x) = \frac{x-x_2}{x-x_1} : x\in E''
\setminus\{x_1,x_2\}\} \setminus R(\{f_{x_1}=f_{x_2}=0\}) \subset \C$, contradicting
Picard's theorem \cite{Ahlfors1979}.

\textbf{(d)} First observe that every optimal $f^\star$ uses full energy
$\E\norm{f^\star(\mathbf X)}_2^2 = P_T$: if $0 < \tilde P_0 :=
\E\norm{f^\star(\mathbf X)}_2^2 < P_T$ (note $\tilde P_0 > 0$ since $f^\star =
\mathbf 0$ gives $\tr(R_{\mathbf X}) > D_{\mathrm{vec}}^\star(P_T)$), setting
$\alpha := \sqrt{P_T/\tilde P_0} > 1$ and decomposing $\mathbf Z \stackrel{d}{=}
\alpha^{-1}\mathbf Z_1 + \sqrt{1-\alpha^{-2}}\,\mathbf Z_2$ gives the Markov chain
$\mathbf X - \mathbf Y_{\mathrm{strong}} - \mathbf Y_{\mathrm{weak}}$
($\mathbf Y_{\mathrm{strong}} := f^\star(\mathbf X)+\alpha^{-1}\mathbf Z_1$,
$\mathbf Y_{\mathrm{weak}} := f^\star(\mathbf X)+\mathbf Z$), so
$D_{\mathrm{vec}}(f^\star) - D_{\mathrm{vec}}(\alpha f^\star) =
\E\norm{\mathbf g_{\mathrm{strong}}(\mathbf Y_{\mathrm{strong}}) -
\mathbf g_{\mathrm{weak}}(\mathbf Y_{\mathrm{weak}})}_2^2 > 0$ (equality would force
$\mathbf g_{\mathrm{weak}}$ constant, giving $D_{\mathrm{vec}}(f^\star) = \tr(R_{\mathbf X}) >
D_{\mathrm{vec}}^\star(P_T)$), impossible. Along a narrow-convergent subsequence
$\mu_{f_k}\Rightarrow\mu^\star$, part~(c) forces $\mu^\star = \mu_{f^\star} \in
\cG_{m:n}(P_T)$. Approximating $f^\star$ on compact $K_\delta \subset \R^m$
($\gamma_{\mathbf X}(K_\delta^c) < \delta$) by $\tilde{\mathbf f}_\delta \in
C_b(\R^m;\R^n)$ via Lusin--Tietze and testing $\min(1,\varepsilon^{-1}
\norm{\mathbf v-\tilde{\mathbf f}_\delta(\mathbf x)}_2)$ gives $f_k\to f^\star$ in
$\gamma_{\mathbf X}$-measure; Fatou's lemma along an a.e.-convergent subsequence then
gives $\E\norm{f_k(\mathbf X)}_2^2 \to P_T$ and $\E\norm{f_k(\mathbf X) -
f^\star(\mathbf X)}_2^2 \to 0$.
\end{proof}

\subsection{Power Saturation, Fisher--Energy Multiplier, and Sub-Gaussian Growth}
\label{app:sec2_3}

Fixing the optimal Bayes decoder $\mathbf g^\star = \mathbf g_{\mu_{f^\star}}$
linearizes the encoder variational problem in $\mu$, enabling exact two-dimensional
Lagrange duality with Slater witness $\mu_{\mathbf 0}$. Integrating the resulting
first-order condition by parts against Gaussian channel noise (justified via
$L^2$--$L^4$--$L^4$ H\"older bounds without assuming higher moments of $f^\star$)
identifies the Lagrange multiplier in closed form and forces linear pointwise
envelope growth (\texttt{Cert~BE3}).

\begin{theorem}[Fisher--Energy Lagrange Multiplier and Sub-Gaussian Regularity]
\label{thm:fisher_regularity}
Let $(m,n)\in\N^2$, $R_{\mathbf X}\succ 0$, and $P_T > 0$, and let $f^\star:\R^m\to\R^n$
be any optimal deterministic Borel encoder with $\mathbf g^\star :=
\mathbf g_{\mu_{f^\star}}$.
\begin{enumerate}
  \item[\textup{(a)}] $P_T \mapsto D_{\mathrm{vec}}^\star(P_T)$ is continuous and
    strictly decreasing on $[0,\infty)$, and every optimal $f^\star$ satisfies
    $\E\norm{f^\star(\mathbf X)}_2^2 = P_T$ and $\E[f^\star(\mathbf X)] = \mathbf 0$.
  \item[\textup{(b)}] $\mathbf g^\star$ is real-analytic on $\R^n$ with
    $\norm{\mathbf g^\star(\mathbf y)}_2 \le C_0(1+\norm{\mathbf y}_2)$ and
    $\norm{D\mathbf g^\star(\mathbf y)}_F \le C_D(1+\norm{\mathbf y}_2^2)$, so
    $\mathbf A(\mathbf v) := \E_{\mathbf Z}[\mathbf g^\star(\mathbf v+\mathbf Z)]$ and
    $B(\mathbf v) := \E_{\mathbf Z}[\norm{\mathbf g^\star(\mathbf v+\mathbf Z)}_2^2]$
    are real-analytic on $\R^n$ and extend to entire functions on $\C^n$.
  \item[\textup{(c)}] Let $\Psi(\mathbf x,\mathbf v) :=
    \E_{\mathbf Z}\norm{\mathbf x-\mathbf g^\star(\mathbf v+\mathbf Z)}_2^2
    = \norm{\mathbf x}_2^2 - 2\ip{\mathbf x}{\mathbf A(\mathbf v)} + B(\mathbf v)$.
    The Fisher--energy multiplier
    \begin{equation}\label{eq:fisher_multiplier}
      \lambda^\star
      \;:=\; \frac{1}{P_T}\,\E\!\left[\norm{D\mathbf g^\star\bigl(f^\star(\mathbf X)
      + \mathbf Z\bigr)}_F^2\right] \;>\; 0
    \end{equation}
    is strictly positive, and $f^\star(\mathbf x)$ minimizes
    $\Psi(\mathbf x,\mathbf v) + \lambda^\star\norm{\mathbf v}_2^2$ over
    $\mathbf v\in\R^n$ for $\gamma_{\mathbf X}$-a.e.\ $\mathbf x\in\R^m$. It is
    the only $\lambda\in\R$ for which $f^\star(\mathbf x)$ is a stationary point of
    $\Psi(\mathbf x,\cdot)+\lambda\norm{\cdot}_2^2$ for $\gamma_{\mathbf X}$-a.e.\ $\mathbf x$.
    Modifying $f^\star$ on a $\gamma_{\mathbf X}$-null Borel set by a Borel
    selection of minimizers ensures
    pointwise optimality everywhere on $\R^m$ and the sub-Gaussian linear growth bound
    \begin{equation}\label{eq:subgaussian_growth}
      \norm{f^\star(\mathbf x)}_2
      \;\le\; \sqrt{\frac{2\norm{\mathbf x}_2^2 + 2 B(\mathbf 0)}{\lambda^\star}}
      \qquad (\forall\,\mathbf x \in \R^m).
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:fisher_regularity}]

\textbf{(a)} At $P_0=0$ the distortion is $\tr(R_{\mathbf X})$,
which is strictly reduced at any positive energy by transmitting one Gaussian
source coordinate linearly. Thus it suffices for strict monotonicity to consider
$0<P_0<P_T$. Let $f_0$ be optimal at budget $P_0 < P_T$ (Theorem~\ref{thm:borel_attainment}). For $0 < \tilde P_0 := \E\norm{f_0(\mathbf X)}_2^2 \le P_0$ and
$\alpha := \sqrt{P_T/\tilde P_0} > 1$, decomposing $\mathbf Z \stackrel{d}{=}
\alpha^{-1}\mathbf Z_1 + \sqrt{1-\alpha^{-2}}\,\mathbf Z_2$ yields the Markov chain
$\mathbf X - \mathbf Y_{\mathrm{strong}} - \mathbf Y_{\mathrm{weak}}$
($\mathbf Y_{\mathrm{strong}} = f_0(\mathbf X)+\alpha^{-1}\mathbf Z_1$), so
$D_{\mathrm{vec}}(f_0) - D_{\mathrm{vec}}(\alpha f_0) = \E\norm{\mathbf g_{\mathrm{strong}}
(\mathbf Y_{\mathrm{strong}}) - \mathbf g_{\mathrm{weak}}(\mathbf Y_{\mathrm{weak}})}_2^2
> 0$ (equality would give $\mathbf g_{\mathrm{strong}}(\mathbf Y_{\mathrm{strong}})
=\mathbf g_{\mathrm{weak}}(\mathbf Y_{\mathrm{strong}}+\sqrt{1-\alpha^{-2}}\,\mathbf Z_2)$
a.s.\ with $\mathbf Z_2$ independent of $\mathbf Y_{\mathrm{strong}}$, so the continuous
map $\mathbf g_{\mathrm{weak}}$ would be constant and
$D_{\mathrm{vec}}(f_0)=\tr(R_{\mathbf X})>D_{\mathrm{vec}}^\star(P_0)$). This proves strict monotonicity, $\E\norm{f^\star(\mathbf X)}_2^2 = P_T$,
$\E[f^\star(\mathbf X)] = \mathbf 0$ (by noise translation invariance), and
continuity of $D_{\mathrm{vec}}^\star$ (via weak compactness as $P_k\downarrow P_T$
and rescaling $\sqrt{P_k/P_T}\,f^\star$ as $P_k\uparrow P_T$).

\textbf{(b)} Markov's inequality $\Pp(\norm{f^\star(\mathbf X)}_2 \le \sqrt{2P_T}) \ge
\frac{1}{2}$ gives $p_{\mu_{f^\star}}(\mathbf y) \ge \frac{1}{2}(2\pi)^{-n/2}
e^{-\norm{\mathbf y}_2^2 - 2P_T}$. Splitting $\{\norm{\mathbf X}_2 \le r_1(\mathbf y)\}$
at $r_1(\mathbf y) = \sqrt{8}\,\sigma_1\sqrt{\norm{\mathbf y}_2^2+2P_T}$ and
$\{\norm{\mathbf y-f^\star(\mathbf X)}_2 \le r_2(\mathbf y)\}$ at $r_2(\mathbf y) =
\sqrt{2\norm{\mathbf y}_2^2+4P_T+2}$ bounds $\E[\norm{\mathbf X}_2^2\mid\mathbf Y=\mathbf y]$
and $\E[\norm{\mathbf Z}_2^2\mid\mathbf Y=\mathbf y]$ by $O(1+\norm{\mathbf y}_2^2)$,
yielding the stated bounds via $D\mathbf g^\star(\mathbf y) = -\E[(\mathbf X -
\mathbf g^\star(\mathbf y))\mathbf Z^\top\mid\mathbf Y=\mathbf y]$ (differentiate
the posterior numerator and $p_{\mu_{f^\star}}$ under the integral sign; the
$\mathbf y$-derivative of $\varphi_n(\mathbf y-f^\star(\mathbf x))$ is
$-(\mathbf y-f^\star(\mathbf x))\varphi_n(\mathbf y-f^\star(\mathbf x))$, dominated by a
constant times $1+\norm{\mathbf x}_2$ after multiplication by $\mathbf x$, since
$\sup_{t\ge0}te^{-t^2/2}<\infty$).

\textbf{(c)} \emph{Finite risk.} For a coupling $\mu$ with
$\mu_{\mathbf X}=\gamma_{\mathbf X}$ and $\Lambda(\mu):=\int\norm{\mathbf v}_2^2\,d\mu<\infty$,
write $\int\Psi\,d\mu$ for the risk of the fixed decoder $\mathbf g^\star$ under $\mu$.
Since $\norm{\mathbf a-\mathbf b}_2^2\le2\norm{\mathbf a}_2^2+2\norm{\mathbf b}_2^2$, we have
$0\le\Psi(\mathbf x,\mathbf v)\le2\norm{\mathbf x}_2^2+2B(\mathbf v)$, and the linear growth
in~(b) gives $B(\mathbf v)\le2C_0^2\,\E(1+\norm{\mathbf v+\mathbf Z}_2^2)
=2C_0^2(1+n+\norm{\mathbf v}_2^2)$, so $\int\Psi\,d\mu<\infty$. Moreover
$\int\Psi\,d\mu\ge\mmse_{\mathrm{vec}}(\mu)$, with equality at $\mu_{f^\star}$.

\emph{Lagrangian separation.} Both coordinates of $(\Lambda(\mu),\int\Psi\,d\mu)$ are
affine in $\mu$, so the set $\mathcal K$ of these points is convex. It does not meet the
open convex set $\mathcal O:=(-\infty,P_T)\times(-\infty,D_{\mathrm{vec}}^\star(P_T))$:
if $\Lambda(\mu)<P_T$, then $\int\Psi\,d\mu\ge\mmse_{\mathrm{vec}}(\mu)\ge
D_{\mathrm{vec}}^\star(\Lambda(\mu))\ge D_{\mathrm{vec}}^\star(P_T)$ by
Theorem~\ref{thm:borel_attainment}(b) at budget $\Lambda(\mu)>0$ and because the
feasible sets increase with the budget. (If $\Lambda(\mu)=0$, then
$\mathbf V=\mathbf 0$ a.s.\ and $\mmse_{\mathrm{vec}}(\mu)=\tr(R_{\mathbf X})
=D_{\mathrm{vec}}^\star(0)$ directly.) The separating hyperplane theorem gives
$(a,b)\ne(0,0)$ with $a\Lambda(\mu)+b\int\Psi\,d\mu\ge as+bt$ for every such $\mu$ and
every $(s,t)\in\mathcal O$. Letting $s\to-\infty$ or $t\to-\infty$ forces $a,b\ge0$, and
letting $(s,t)\uparrow(P_T,D_{\mathrm{vec}}^\star(P_T))$ gives
$a\Lambda(\mu)+b\int\Psi\,d\mu\ge aP_T+bD_{\mathrm{vec}}^\star(P_T)$. If $b=0$, then $a>0$, and the zero encoder ($\Lambda=0<P_T$) violates the
inequality; this is the Slater condition. Normalizing $b=1$ and writing
$\tilde\lambda:=a\ge0$, the coupling $\mu_{f^\star}$, for which
$\Lambda(\mu_{f^\star})=P_T$ by~(a) and $\int\Psi\,d\mu_{f^\star}=D_{\mathrm{vec}}^\star(P_T)$,
minimizes $L(\mu):=\int[\Psi(\mathbf x,\mathbf v)+\tilde\lambda\norm{\mathbf v}_2^2]\,d\mu$
over all such couplings.

\emph{Almost-everywhere pointwise minimization.} Write
$J_\lambda(\mathbf x,\mathbf v):=\Psi(\mathbf x,\mathbf v)+\lambda\norm{\mathbf v}_2^2$.
Since $\mathbf A$ and $B$ are continuous by~(b), the expansion
$\Psi(\mathbf x,\mathbf v)=\norm{\mathbf x}_2^2-2\ip{\mathbf x}{\mathbf A(\mathbf v)}+B(\mathbf v)$
shows that $J_\lambda$ is jointly continuous, so
$\underline J(\mathbf x):=\inf_{\mathbf v}J_{\tilde\lambda}(\mathbf x,\mathbf v)$ is an
infimum over $\Q^n$ and is Borel. Suppose that for some
$\delta>0$ the set $E_\delta$ on which
$J_{\tilde\lambda}(\mathbf x,f^\star(\mathbf x))>\underline J(\mathbf x)+\delta$ has
positive measure. Enumerate
$\Q^n=\{\mathbf q_1,\mathbf q_2,\dots\}$ and let $k(\mathbf x)$ be the least $k$ with
$J_{\tilde\lambda}(\mathbf x,\mathbf q_k)<\underline J(\mathbf x)+\delta/2$; it is
Borel and finite everywhere. For large $N$ the set $E:=E_\delta\cap\{k\le N\}$ has
positive measure. The encoder equal to $\mathbf q_{k(\mathbf x)}$ on $E$ and to $f^\star$
elsewhere has finite power (possibly above $P_T$, which is allowed because $L$ is
minimized over all finite-power couplings), and it lowers $L$ by more than
$\frac{\delta}{2}\gamma_{\mathbf X}(E)>0$, a contradiction. Taking $\delta=1/j$,
$j\in\N$, shows that for
$\gamma_{\mathbf X}$-a.e.\ $\mathbf x$, $f^\star(\mathbf x)$ minimizes
$J_{\tilde\lambda}(\mathbf x,\cdot)$ over $\R^n$.

\emph{Differentiation under the Gaussian integral.} Write
$\mathbf A(\mathbf v)=\int\mathbf g^\star(\mathbf u)\varphi_n(\mathbf u-\mathbf v)\,d\mathbf u$ and
$B(\mathbf v)=\int\norm{\mathbf g^\star(\mathbf u)}_2^2\varphi_n(\mathbf u-\mathbf v)\,d\mathbf u$.
For $\norm{\mathbf v}_2\le\rho$ we have
$\varphi_n(\mathbf u-\mathbf v)\le(2\pi)^{-n/2}e^{\rho^2/2}e^{-\norm{\mathbf u}_2^2/4}$, so
the $\mathbf v$-derivatives of both integrands are bounded by
$C_\rho(1+\norm{\mathbf u}_2)^3e^{-\norm{\mathbf u}_2^2/4}$, which is integrable. Hence
$\Psi(\mathbf x,\cdot)$ is $C^1$ and may be differentiated under the integral sign, which
gives $\nabla_{\mathbf v}\Psi(\mathbf x,\mathbf v)=\E_{\mathbf Z}[\norm{\mathbf x-\mathbf g^\star
(\mathbf v+\mathbf Z)}_2^2\,\mathbf Z]$. Gaussian integration by parts, justified by the
growth bounds on $\mathbf g^\star$ and $D\mathbf g^\star$ in~(b), turns this into
$\nabla_{\mathbf v}\Psi(\mathbf x,\mathbf v)=-2\E_{\mathbf Z}[D\mathbf g^\star(\mathbf v+\mathbf Z)^\top
(\mathbf x-\mathbf g^\star(\mathbf v+\mathbf Z))]$. At an unconstrained minimizer this gives
$\nabla_{\mathbf v}\Psi(\mathbf x,f^\star(\mathbf x))+2\tilde\lambda f^\star(\mathbf x)=\mathbf 0$
for $\gamma_{\mathbf X}$-a.e.\ $\mathbf x$.

\emph{Identification of the multiplier.} Since
\[
  \E\norm{D\mathbf g^\star(\mathbf Y)}_F^4 \le 16\sqrt{\E\norm{\mathbf X}_2^8
  \E\norm{\mathbf Z}_2^8} < \infty,
  \qquad
  \E\norm{\mathbf X-\mathbf g^\star(\mathbf Y)}_2^4 \le 16\E\norm{\mathbf X}_2^4 < \infty
\]
(with no higher-moment assumption on
$f^\star(\mathbf X)$), $L^2$--$L^4$--$L^4$ H\"older justifies substituting
$f^\star(\mathbf X) = \mathbf Y - \mathbf Z$ into
\begin{align*}
  2\tilde\lambda P_T
  &= -\E\ip{f^\star(\mathbf X)}{\nabla_{\mathbf v}\Psi(\mathbf X,f^\star(\mathbf X))}\\
  &= 2\E\ip{D\mathbf g^\star(\mathbf Y)\mathbf Y}{\mathbf X-\mathbf g^\star(\mathbf Y)}
     - 2\E\ip{D\mathbf g^\star(\mathbf Y)}{(\mathbf X-\mathbf g^\star(\mathbf Y))\mathbf Z^\top}_F\\
  &= 2\E\norm{D\mathbf g^\star(\mathbf Y)}_F^2 > 0,
\end{align*}
proving $\tilde\lambda = \lambda^\star$
(\texttt{Cert~BE3}). In the second line, the first term vanishes because
$\E[\mathbf X-\mathbf g^\star(\mathbf Y)\mid\mathbf Y]=\mathbf 0$, and the second equals
$2\E\norm{D\mathbf g^\star(\mathbf Y)}_F^2$ by the representation
$D\mathbf g^\star(\mathbf y)=-\E[(\mathbf X-\mathbf g^\star(\mathbf y))\mathbf Z^\top\mid\mathbf Y=\mathbf y]$
from~(b). This expectation is positive: otherwise $D\mathbf g^\star=0$ $p_{\mathbf Y}$-a.e.,
hence everywhere since $p_{\mathbf Y}>0$ and $D\mathbf g^\star$ is continuous, so
$\mathbf g^\star\equiv\E[\mathbf g^\star(\mathbf Y)]=\E\mathbf X=\mathbf 0$ and
$D_{\mathrm{vec}}^\star(P_T)=\tr(R_{\mathbf X})=D_{\mathrm{vec}}^\star(0)$, contradicting
the strict monotonicity in~(a). The identity uses only a.e.\ stationarity, so every
$\lambda\in\R$ for which $f^\star(\mathbf x)$ is a.e.\ a stationary point of
$J_\lambda(\mathbf x,\cdot)$ equals $\lambda^\star$; this is the uniqueness asserted in~(c).
Since $\lambda^\star>0$ and $\Psi\ge0$, the minimizers of $J_{\lambda^\star}(\mathbf x,\cdot)$
exist by coercivity and lie in the closed ball of radius
$r(\mathbf x):=(\Psi(\mathbf x,\mathbf 0)/\lambda^\star)^{1/2}$, which is continuous in
$\mathbf x$. The argmin correspondence therefore has nonempty compact values in a locally
bounded set, and it has a closed graph: if $\mathbf x_k\to\mathbf x$, $\mathbf v_k\to\mathbf v$
and $J_{\lambda^\star}(\mathbf x_k,\mathbf v_k)\le J_{\lambda^\star}(\mathbf x_k,\mathbf w)$ for
all $\mathbf w$, joint continuity gives $J_{\lambda^\star}(\mathbf x,\mathbf v)\le
J_{\lambda^\star}(\mathbf x,\mathbf w)$. Hence it is compact-valued and upper
hemicontinuous, therefore measurable, and it admits a Borel selector by the
Kuratowski--Ryll-Nardzewski selection theorem~\cite{AliprantisBorder2006}.
On the $\gamma_{\mathbf X}$-null Borel set where
$f^\star(\mathbf x)$ is not a minimizer, redefine $f^\star(\mathbf x)$ by this selector.
This changes $f^\star$ only on a null set, so $\mu_{f^\star}$, $\mathbf g^\star$,
$\mathbf A$, $B$ and $\lambda^\star$ are unchanged and $f^\star$ remains an optimal
encoder with power $P_T$. Comparing $\mathbf v=f^\star(\mathbf x)$ with $\mathbf v=\mathbf 0$ gives
$\lambda^\star\norm{f^\star(\mathbf x)}_2^2\le\Psi(\mathbf x,\mathbf 0)\le2\norm{\mathbf x}_2^2+2B(\mathbf 0)$,
which is \eqref{eq:subgaussian_growth}.
\end{proof}

\subsection{Four-Deficit Identity and Proof of Theorem~\ref{thm:qual_converse}}
\label{app:sec2_4}

\begin{lemma}[Four-Deficit Identity for $m{:}n$ Coding]
\label{lem:four_deficit}
For every $(m,n)\in\N^2$, $P > 0$, and $\mu \in \cM_{m:n}(nP)$ ($\mu_{\mathbf X} =
\gamma_m$), the joint law of $(\mathbf X, \mathbf Y)$ admits an everywhere-positive
Lebesgue density $p_{\mathbf X,\mathbf Y}(\mathbf x,\mathbf y) > 0$ on
$\R^m\times\R^n$, $D := \mmse_{m:n}(\mu) \in (0, 1]$, and
\begin{align}\label{eq:four_deficit}
  \frac{m}{2}\ln\frac{\mmse_{m:n}(\mu)}{(1+P)^{-n/m}}
  &\;=\;
  \underbrace{\KL\bigl(P_{\mathbf Y} \,\big\|\, \mathcal N(0, (1+P)I_n)\bigr)}_{\Delta_{\mathrm{ch}}(\mu) \ge 0}
  \;+\;
  \underbrace{I(\mathbf V; \mathbf Y \mid \mathbf X)}_{\Delta_{\mathrm{rand}}(\mu) \ge 0} \nonumber\\
  &\quad\;+\;
  \underbrace{\E_{\mathbf Y}\!\left[\KL\bigl(P_{\mathbf X\mid\mathbf Y}(\cdot\mid\mathbf Y)
  \,\big\|\, \mathcal N(\hat{\mathbf X}(\mathbf Y), D I_m)\bigr)\right]}_{\Delta_{\mathrm{post}}(\mu) \ge 0}
  \;+\;
  \underbrace{\frac{nP - \E_\mu[\norm{\mathbf V}_2^2]}{2(1+P)}}_{\Delta_{\mathrm{pwr}}(\mu) \ge 0}.
\end{align}
For a deterministic Borel encoder $\mu_f$ ($\mathbf V = f(\mathbf X)$),
$\Delta_{\mathrm{rand}}(\mu_f) = 0$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:four_deficit}]
Disintegrating $\mu(d\mathbf x, d\mathbf v) = \varphi_m(\mathbf x)\,d\mathbf x\,
\mu_{\mathbf V\mid\mathbf X=\mathbf x}(d\mathbf v)$ and convolving with
$P_{\mathbf Y\mid\mathbf V=\mathbf v} = \varphi_n(\mathbf y-\mathbf v)\,d\mathbf y$
gives the joint Lebesgue density $p_{\mathbf X,\mathbf Y}(\mathbf x,\mathbf y) =
\varphi_m(\mathbf x)\int_{\R^n}\varphi_n(\mathbf y-\mathbf v)\,
d\mu_{\mathbf V\mid\mathbf X=\mathbf x}(\mathbf v) > 0$ and marginal density
$p_{\mathbf Y}(\mathbf y) = \int_{\R^m\times\R^n}\varphi_n(\mathbf y-\mathbf v)\,d\mu
\in (0, (2\pi)^{-n/2}]$. Because $\E_\mu[\norm{\mathbf Y}_2^2] =
\E_\mu[\norm{\mathbf V}_2^2] + n \le n(1+P) < \infty$, the differential entropy
$h(\mathbf Y)$ is finite and direct expansion of $-\int p_{\mathbf Y}(\mathbf y)
\ln\varphi_{n,(1+P)I_n}(\mathbf y)\,d\mathbf y = \frac{n}{2}\ln(2\pi(1+P)) +
\frac{\E[\norm{\mathbf Y}_2^2]}{2(1+P)}$ yields
\[
  I(\mathbf V;\mathbf Y) \;=\; h(\mathbf Y) - h(\mathbf Z)
  \;=\; \frac{n}{2}\ln(1+P) - \Delta_{\mathrm{ch}}(\mu) - \Delta_{\mathrm{pwr}}(\mu)
  \;<\; \infty.
\]
Since $\mathbf Z \perp (\mathbf X,\mathbf V)$, $(\mathbf X,\mathbf V) - \mathbf V -
\mathbf Y$ is a Markov chain, so $I(\mathbf V;\mathbf Y) = I(\mathbf X,\mathbf V;
\mathbf Y) = I(\mathbf X;\mathbf Y) + I(\mathbf V;\mathbf Y\mid\mathbf X)$. In
particular $I(\mathbf X;\mathbf Y) \le \frac{n}{2}\ln(1+P) < \infty$, forcing $D > 0$
(otherwise $\mathbf X = \hat{\mathbf X}(\mathbf Y)$ a.s.\ would make
$I(\mathbf X;\mathbf Y) = \infty$). Finally, expanding $-\int p_{\mathbf X,\mathbf Y}
(\mathbf x,\mathbf y)\ln\bigl((2\pi D)^{-m/2}e^{-\norm{\mathbf x -
\hat{\mathbf X}(\mathbf y)}_2^2/(2D)}\bigr)\,d\mathbf x\,d\mathbf y = \frac{m}{2}
\ln(2\pi D) + \frac{m D}{2D} = \frac{m}{2}\ln(2\pi e D)$ gives
$\Delta_{\mathrm{post}}(\mu) = -h(\mathbf X\mid\mathbf Y) + \frac{m}{2}\ln(2\pi e) +
\frac{m}{2}\ln D = I(\mathbf X;\mathbf Y) + \frac{m}{2}\ln D$. Substituting
$I(\mathbf X;\mathbf Y) = I(\mathbf V;\mathbf Y) - I(\mathbf V;\mathbf Y\mid\mathbf X)$
yields \eqref{eq:four_deficit}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:qual_converse}]
Deterministic attainment of $D_{m:n}^\star(P) = \min_{\mu\in\cM_{m:n}(nP)}
\mmse_{m:n}(\mu)$ follows from Theorems~\ref{thm:zero_gap} and~\ref{thm:borel_attainment},
and Lemma~\ref{lem:four_deficit} gives $D := D_{m:n}^\star(P) \ge (1+P)^{-n/m}$.
Suppose toward a contradiction that $m \ne n$ and $\mmse_{m:n}(\mu^\star) =
(1+P)^{-n/m}$ at a minimizer $\mu^\star \in \cM_{m:n}(nP)$. By
Lemma~\ref{lem:four_deficit}, all four nonnegative deficits in \eqref{eq:four_deficit}
must vanish:
\begin{enumerate}
  \item[(a)] $\Delta_{\mathrm{ch}}(\mu^\star) = 0 \implies \mathbf Y \sim \mathcal N(0,
    (1+P)I_n)$. Dividing characteristic functions $\chi_{\mathbf Y}(\bm\xi) =
    \chi_{\mathbf V}(\bm\xi)e^{-\norm{\bm\xi}_2^2/2} = e^{-(1+P)\norm{\bm\xi}_2^2/2}$
    uniquely forces $\mathbf V \sim \mathcal N(0, P I_n)$, with full-rank covariance
    $\Cov(\mathbf V) = P I_n$.
  \item[(b)] $\Delta_{\mathrm{rand}}(\mu^\star) = I(\mathbf V; \mathbf V+\mathbf Z \mid
    \mathbf X) = 0$: for $\gamma_m$-a.e.\ $\mathbf x \in \R^m$, under $\mathbf V_{\mathbf x}
    \sim \mu^\star_{\mathbf V\mid\mathbf X=\mathbf x} \perp \mathbf Z$,
    $\mathbf V_{\mathbf x}$ is also independent of $\mathbf V_{\mathbf x} + \mathbf Z$,
    so for every $\bm\xi \in \R^n$,
    \[
      e^{-\norm{\bm\xi}_2^2/2}
      \;=\; \E\bigl[e^{i\ip{\bm\xi}{\mathbf Z}}\bigr]
      \;=\; \E\bigl[e^{-i\ip{\bm\xi}{\mathbf V_{\mathbf x}}}\bigr]\,
            \E\bigl[e^{i\ip{\bm\xi}{\mathbf V_{\mathbf x}+\mathbf Z}}\bigr]
      \;=\; \bigl|\chi_{\mathbf V_{\mathbf x}}(\bm\xi)\bigr|^2\,e^{-\norm{\bm\xi}_2^2/2},
    \]
    forcing $|\chi_{\mathbf V_{\mathbf x}}(\bm\xi)| \equiv 1$ and $\mathbf V =
    f(\mathbf X)$ a.s.\ for $f(\mathbf x) := \E_{\mu^\star}[\mathbf V\mid\mathbf X=\mathbf x]$.
  \item[(c)] $\Delta_{\mathrm{post}}(\mu^\star) = 0 \implies P_{\mathbf X\mid\mathbf Y=\mathbf y}
    = \mathcal N(\hat{\mathbf X}(\mathbf y), D I_m)$ for $\mathrm{Leb}_n$-a.e.\
    $\mathbf y \in \R^n$.
\end{enumerate}
By (b) and (c), there exists a Borel set $\mathcal G \subseteq \R^m\times\R^n$ of full
$(m+n)$-dimensional Lebesgue measure on which
\[
  \varphi_m(\mathbf x)\,\varphi_n\bigl(\mathbf y - f(\mathbf x)\bigr)
  \;=\; p_{\mathbf Y}(\mathbf y)\,(2\pi D)^{-m/2}
        \exp\!\left(-\frac{\norm{\mathbf x - \hat{\mathbf X}(\mathbf y)}_2^2}{2D}\right).
\]
By Fubini's theorem, $\mathcal Y_0 := \{\mathbf y\in\R^n : \mathrm{Leb}_m(\R^m\setminus
\mathcal G_{\mathbf y}) = 0\}$ has full $n$-dimensional Lebesgue measure in $\R^n$ and
therefore contains $n+1$ points $\mathbf y^{(0)}, \mathbf y^{(1)}, \dots, \mathbf y^{(n)}$
whose differences $\mathbf w^{(j)} := \mathbf y^{(j)} - \mathbf y^{(0)}$ ($1 \le j \le n$)
form a linear basis of $\R^n$. On the full-measure intersection $S := \bigcap_{j=0}^n
\mathcal G_{\mathbf y^{(j)}} \subseteq \R^m$, taking logarithms at $\mathbf y^{(j)}$
and subtracting at $\mathbf y^{(0)}$ cancels $-\frac{1}{2}\norm{\mathbf x}_2^2 -
\frac{1}{2}\norm{f(\mathbf x)}_2^2$ on the left and $-\frac{1}{2D}\norm{\mathbf x}_2^2$
on the right, yielding
\[
  \ip{\mathbf w^{(j)}}{f(\mathbf x)}
  \;=\; \frac{1}{D}\ip{\hat{\mathbf X}(\mathbf y^{(j)}) -
  \hat{\mathbf X}(\mathbf y^{(0)})}{\mathbf x} + c_j
  \qquad (\forall\,\mathbf x \in S,\ j = 1,\dots,n).
\]
Inverting $W = [\mathbf w^{(1)},\dots,\mathbf w^{(n)}]^\top \in \R^{n\times n}$ shows
$f(\mathbf x) = A\mathbf x + \mathbf b$ for $\mathrm{Leb}_m$-a.e.\ $\mathbf x \in \R^m$
($A \in \R^{n\times m}$). If $m < n$, $\Cov(\mathbf V) = A A^\top$ has rank at most
$m < n$, contradicting $\Cov(\mathbf V) = P I_n$ from~(a). If $m > n$,
$\Cov(\mathbf X \mid \mathbf Y) = (I_m + A^\top A)^{-1}$ has eigenvalue $1$ with
multiplicity at least $m - n \ge 1$, contradicting $\Cov(\mathbf X \mid \mathbf Y) =
D I_m$ with $D = (1+P)^{-n/m} < 1$.
\end{proof}

\section{Proofs for Section~\ref{sec:affine_lowsnr}: Affine Optimality and the Low-SNR Law}
\label{app:sec3}

\subsection{Proofs of Theorem~\ref{thm:tail_burst}, Corollary~\ref{cor:poly_subopt}, Proposition~\ref{prop:step_cert}, Theorem~\ref{thm:comp_upper}, and Corollary~\ref{cor:opt_geometry}}
\label{app:sec3_1}

\begin{proof}[Proof of Theorem~\ref{thm:tail_burst}]
Let $Y_1 = \sqrt{\Pi_t}X + Z_1$ and $Y_2 = K_t\one_B + Z_2$, where $B := \{X > t\}$.
Set $\mu := \E[X \mid Y_1] = \frac{\sqrt{\Pi_t}}{1+\Pi_t}Y_1$, $\sigma^2 :=
\Var(X \mid Y_1) = \frac{1}{1+\Pi_t}$, and $\hat X := \E[X \mid Y_1, Y_2]$.
Because $X - \hat X \perp L^2(\sigma(Y_1,Y_2))$ and $\mu \in L^2(\sigma(Y_1))$,
\[
  D(f_t) \;=\; \E[(X - \mu)^2] - \E[(\hat X - \mu)^2]
  \;=\; \frac{1}{1+\Pi_t} - G_t,
  \qquad G_t \;:=\; \E[(\hat X - \mu)^2].
\]
Since $\frac{1}{1+\Pi_t} - \frac{1}{1+2P} = \frac{s_t}{(1+\Pi_t)(1+2P)}$, we have
$D(f_t) < \frac{1}{1+2P}$ if and only if $\frac{G_t}{s_t} >
\frac{1}{(1+\Pi_t)(1+2P)}$. For any $h \in L^2(\sigma(Y_1,Y_2))$, $L^2$
orthogonality of $X - \hat X$ gives $G_t \ge 2\E[(X-\mu)h] - \E[h^2]$.

Conditionally on $Y_1$, $X \sim \mathcal N(\mu, \sigma^2)$ is independent of
$Z_2$, so $\Pp(B \mid Y_1) = Q(\tau)$ and $\Pp(B^c \mid Y_1) = \Phi(\tau)$ with
$\tau := \frac{t-\mu}{\sigma}$. By Bayes' rule on $Y_2 = K_t\one_B + Z_2$, the
posterior log-odds of $B$ given $Y = (Y_1,Y_2)$ equals
\[
  \Lambda \;:=\; \ln\frac{\Pp(B \mid Y)}{\Pp(B^c \mid Y)}
  \;=\; K_t Y_2 - \frac{K_t^2}{2} + \ln\frac{Q(\tau)}{\Phi(\tau)}.
\]
Define the detection event $E := \{\Lambda \ge \ln t\} \in \sigma(Y)$ and test
$h := \one_E\,(t - \mu)$. Using the algebraic identity $2(X-\mu)(t-\mu) -
(t-\mu)^2 = (t-\mu)^2 + 2(X-t)(t-\mu) = (X-\mu)^2 - (X-t)^2$, split $1 = \one_B +
\one_{B^c}$:

\textbf{1. False-alarm control on $B^c$.}
On $B^c = \{X \le t\}$, $Y_2 = Z_2$ is independent of $(X, Y_1)$, so
conditionally on $(Y, B^c)$, $X$ follows $\mathcal N(\mu,\sigma^2)$ truncated to
$(-\infty, t]$, i.e., $t - X \stackrel{d}{=} \sigma(\tau - W)$ given $W \le \tau$
($W \sim \mathcal N(0,1)$). Integration by parts gives $\int_{-\infty}^\tau
(\tau-w)^2\varphi(w)\,dw = (\tau^2+1)\Phi(\tau) + \tau\varphi(\tau)$, and since
$\tau\varphi(\tau) \le 0$ for $\tau \le 0$ while $\frac{\tau\varphi(\tau)}{\Phi(\tau)}
\le 2\varphi(1) < \frac{1}{2}$ for $\tau > 0$, we have $\E[(X-t)^2 \mid Y, B^c]
\le (t-\mu)^2 + \frac{3}{2}\sigma^2$ everywhere. On $E$, $\Pp(B^c\mid Y) \le
\frac{1}{t}\Pp(B\mid Y)$, so
\begin{align*}
  \E\bigl[\one_E\one_{B^c}\bigl((X-\mu)^2 - (X-t)^2\bigr)\bigr]
  &\;\ge\; -\E\Bigl[\one_E\Pp(B^c\mid Y)\bigl((t-\mu)^2 + \tfrac{3}{2}\sigma^2\bigr)\Bigr] \\
  &\;\ge\; -\frac{1}{t}\E\Bigl[\Pp(B\mid Y)\bigl((t-\mu)^2 + \tfrac{3}{2}\sigma^2\bigr)\Bigr] \\
  &\;=\; -\frac{1}{t}\E\bigl[\one_B(t-\mu)^2\bigr] - \frac{3\sigma^2}{2t}Q(t).
\end{align*}

\textbf{2. Hit moments on $B$.}
On $B$, write $X = t + \xi$ ($\xi > 0$). Using $Q(t+x) \le \frac{\varphi(t)}{t}
e^{-tx}$ ($x \ge 0$) and the Mills-ratio lower bound $Q(t) > \frac{t}{t^2+1}\varphi(t)$,
$\Pp(\xi > x \mid B) \le 2e^{-tx}$ for $t \ge 1$, so $\E[\xi^k \mid B] = O(t^{-k})$.
Since $t - \mu = \frac{t - \Pi_t\xi - \sqrt{\Pi_t}Z_1}{1+\Pi_t}$ with $Z_1 \perp
B$, we obtain $\E[(t-\mu)^2 \mid B] = \frac{t^2}{(1+\Pi_t)^2} + O(1)$,
$\E[(t-\mu)^4 \mid B] = O(t^4)$, and $\E[\xi|t-\mu| \mid B] = O(1)$.

\textbf{3. Miss probability on $B$.}
Using $Q(u) > \frac{u}{u^2+1}\varphi(u)$ for $u > 1$ and $Q(u) \ge Q(1) > e^{-2}$
for $u \le 1$, $\ln\frac{Q(\tau)}{\Phi(\tau)} \ge -\frac{\tau_+^2}{2} -
\ln(1+\tau_+) - 2$ for all $\tau \in \R$ ($\tau_+ := \max(\tau,0)$). On $B$,
$\xi > 0$ gives $\tau_+ \le \frac{t + \sqrt{2P}|Z_1|}{\sqrt{1+\Pi_t}}$ and
$Y_2 = K_t + Z_2$. Since $\kappa > \frac{1}{1+2P}$ and $\Pi_t \to 2P$, pick
$\delta > 0$ small enough that $\eta := \frac{\kappa}{2} -
\frac{1+\delta}{2(1+2P)} > 0$. For large $t$, $(a+b)^2 \le (1+\delta)a^2 +
(1+\delta^{-1})b^2$ yields on $B$:
\[
  \Lambda - \ln t
  \;\ge\; \frac{\eta}{2}t^2 + \sqrt{\kappa}\,t Z_2 - C_\delta Z_1^2
          - \ln\bigl(1 + t + \sqrt{2P}|Z_1|\bigr) - 2 - \ln t,
\]
where $(Z_1,Z_2) \sim \mathcal N(0,I_2)$ is independent of $B$. Hence
$\Pp(E^c \mid B) \to 0$ as $t \to \infty$, and Cauchy--Schwarz gives
$\E[\one_{E^c}\one_B(t-\mu)^2] \le Q(t)\sqrt{\E[(t-\mu)^4\mid B]\Pp(E^c\mid B)}
= Q(t)\,o(t^2)$.

\textbf{4. Conclusion.}
Combining Steps~1--3 gives $G_t \ge Q(t)t^2\bigl[\frac{1}{(1+2P)^2} - o(1)\bigr]$.
Dividing by $s_t = \kappa t^2 Q(t)$ and using $0 < \kappa < 1$,
\[
  \liminf_{t\to\infty}\frac{G_t}{s_t}
  \;\ge\; \frac{1}{\kappa(1+2P)^2}
  \;>\; \frac{1}{(1+2P)^2}
  \;=\; \lim_{t\to\infty}\frac{1}{(1+\Pi_t)(1+2P)},
\]
so $D(f_t) < \frac{1}{1+2P}$ for all sufficiently large $t$; combined with
Theorem~\ref{thm:qual_converse}, $(1+P)^{-2} < D_{1:2}^\star(P) < (1+2P)^{-1}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:poly_subopt}]
Fix $P > 0$, choose $t > 1$ in Theorem~\ref{thm:tail_burst} so that the fixed
suboptimal decoder $\tilde g(y_1,y_2) := \mu(y_1) + \one_E(y_1,y_2)(t - \mu(y_1))$
satisfies $J(f_t, \tilde g) := \E[(X - \tilde g(f_t(X)+Z))^2] = \frac{1}{1+\Pi_t}
- \bigl(2\E[(X-\mu)h] - \E[h^2]\bigr) < \frac{1}{1+2P}$. Let $p_m(x) :=
\sum_{k=0}^m \ip{\one\{\cdot > t\}}{h_k}_{L^2(\gamma_1)} h_k(x)$ be the degree-$m$
Hermite partial sum of $\one\{x > t\}$, and set $f_t^{(m)}(x) := (\sqrt{\Pi_t}\,x,
K_t p_m(x))$. By Bessel's inequality, $\E[p_m(X)^2] \le Q(t)$, so
$\frac{1}{2}\E\norm{f_t^{(m)}(X)}_2^2 \le P$ for every $m \ge 1$. Moreover,
$|\tilde g(y_1,y_2)| \le t + |y_1|$ everywhere on $\R^2$, so for each $x \in \R$,
$u \mapsto \Psi_x(u) := \int_{\R^2}(x - \tilde g(y))^2\varphi_2(y-u)\,dy$ is
continuous on $\R^2$ and satisfies $0 \le \Psi_x(\sqrt{\Pi_t}\,x, u_2) \le
2x^2 + 4t^2 + 4(\Pi_t x^2 + 1) \in L^1(\gamma_1)$ uniformly in $u_2 \in \R$.
Since $p_m(X) \to \one\{X > t\}$ in $L^2(\gamma_1)$ as $m\to\infty$, every
subsequence has a further a.s.-convergent subsequence, so Lebesgue's dominated
convergence theorem gives $\lim_{m\to\infty} J(f_t^{(m)}, \tilde g) =
J(f_t, \tilde g) < \frac{1}{1+2P}$. Taking $m$ sufficiently large yields
$D(f_t^{(m)}) \le J(f_t^{(m)}, \tilde g) < \frac{1}{1+2P}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:step_cert}]
Test $h(Y_1, Y_2) = c(W)\one\{Y_2 \ge \theta(W)\}$. Given $W = w$, $X \sim
\mathcal N(\rho w, \sigma^2)$ is independent of $Z_2 \sim \mathcal N(0,1)$.
Since $\E[X - \rho w \mid W=w, X>t] = +\frac{\sigma\varphi(\tau(w))}{Q(\tau(w))}$
and $\E[X - \rho w \mid W=w, X\le t] = -\frac{\sigma\varphi(\tau(w))}{\Phi(\tau(w))}$,
the denominators $Q(\tau)$ and $\Phi(\tau)$ cancel identically in
\[
  \E\bigl[(X - \mu)\one\{Y_2 \ge \theta(W)\} \;\big|\; W = w\bigr]
  \;=\; \sigma\,\varphi(\tau(w))\bigl[Q(\theta(w) - K) - Q(\theta(w))\bigr]
  \;=:\; N(w),
\]
while $\Pp(Y_2 \ge \theta(W) \mid W=w) = Q(\tau(w))Q(\theta(w)-K) + \Phi(\tau(w))
Q(\theta(w)) =: \mathcal Q(w) > 0$. Optimizing $2 c N(w) - c^2 \mathcal Q(w)$ pointwise at
$c^\star(w) = N(w)/\mathcal Q(w)$ yields the nonnegative integrand $N(w)^2/\mathcal Q(w) \ge 0$ on
$\R$; restricting to $[w_0, w_1]$ only decreases the integral, giving
\eqref{eq:step_1d_lb} without tail truncation error. Dividing the integrand by
$G_{\mathrm{need}} = \frac{K^2 Q(t)}{(1+\Pi)(1+2P)}$ keeps the integral $O(1)$
while arbitrary-exponent $256$-bit \texttt{flint.arb} prevents underflow
(\texttt{Cert~ZD2}, \texttt{Cert~LS3}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:comp_upper} and Corollary~\ref{cor:opt_geometry}]
In Theorem~\ref{thm:comp_upper}, $(1+P)^{-n/m} < \min_{\mu\in\cM_{m:n}(nP)}\allowbreak
\mmse_{m:n}(\mu) = D_{m:n}^\star(P)$ holds by Theorem~\ref{thm:qual_converse}. For
upper strictness and polynomial suboptimality, Case~III of the proof of
Theorem~\ref{thm:vector_iff} below chooses $a > 2$ large enough that $f_a$ in
\eqref{eq:comp_multiplex} paired with the bounded channel-$1$ decoders
$\tilde g_1(y_1) := c_1 y_1\one\{|y_1|\le\tau_a\}$ and $\tilde g_{n+1}(y_1) :=
c_2\sgn(y_1)\one\{|y_1|>\tau_a\}$ (where $c_1 := \E[W_1\ell_1(Y_1)]/\E[\ell_1(Y_1)^2]$ and
$c_2 := \E[W_{n+1}\ell_2(Y_1)]/\E[\ell_2(Y_1)^2]$ for
$\ell_1(y) := y\one\{|y|\le\tau_a\}$ and $\ell_2(y) := \sgn(y)\one\{|y|>\tau_a\}$) achieves joint MSE $J(f_a, \tilde g) < m D_{\mathrm{lin},m:n}(P)$.
Let $p_N(x_1, x_{n+1})$ be the degree-$N$ bivariate Hermite partial sum of
$f_{a,1}$ in $L^2(\gamma_2)$ and set $f_a^{(N)}(\mathbf x) := (p_N(x_1,x_{n+1}),
\allowbreak \sqrt{P}\,x_2,\allowbreak \dots,\allowbreak \sqrt{P}\,x_n)$. By Bessel's inequality, $\frac{1}{n}
\E\norm{f_a^{(N)}(\mathbf X)}_2^2 \le P$. Since $|\tilde g_1(y_1)| \le |c_1|\tau_a$
and $|\tilde g_{n+1}(y_1)| \le |c_2|$ are globally bounded on $\R$, the conditional
risk given $\mathbf X = \mathbf x$ is continuous in $p_N$ and dominated by
$2(x_1^2 + x_{n+1}^2 + c_1^2\tau_a^2 + c_2^2) \in L^1(\gamma_2)$ uniformly in $N$;
dominated convergence along an a.s.-convergent subsequence gives
$\lim_{N\to\infty} J(f_a^{(N)}, \tilde g) = J(f_a, \tilde g) < m
D_{\mathrm{lin},m:n}(P)$.

For Corollary~\ref{cor:opt_geometry}, in $1{:}2$ any $f$ with $\rank(\Cov(f(X))) \le 1$
lies a.s.\ on an affine line $\mathbf b + \R\mathbf u$ and reduces to a $1{:}1$ AWGN
code of power $\le 2P$, giving $D(f) \ge (1+2P)^{-1} > D_{1:2}^\star(P)$. In $2{:}1$,
rotating coordinates aligns any reflection axis with $x_1$; if $f(x_1,-x_2) =
f(x_1,x_2)$, symmetry gives $\E[X_2\mid Y] = 0$ a.s.\ while $X_1 \to f(X_1,X_2) \to Y$
is a randomized $1{:}1$ AWGN code of power $\le P$, so $\E[\E[X_1\mid Y]^2] \le
\frac{P}{1+P}$ and $D_{2:1}(f) \ge \frac{2+P}{2(1+P)} > D_{2:1}^\star(P)$
(\texttt{Cert~BE4}).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:vector_iff}}
\label{app:sec3_2}

\begin{proof}[Proof of Theorem~\ref{thm:vector_iff}]
By orthogonal invariance of trace MSE, diagonalize $R_{\mathbf X} =
\diag(\sigma_1^2,\dots,\sigma_m^2)$ and write $X_i = \sigma_i W_i$ with
$W_1,\dots,W_m \stackrel{\mathrm{i.i.d.}}{\sim} \mathcal N(0,1)$.

\textbf{Step 1: Sufficiency when \eqref{eq:vector_iff_cond} holds.}
Set $\lambda := \frac{\sigma^2}{1 + P_T/n} > 0$. The linear top-$n$ projection
$f_{\mathrm{lin}}(\mathbf X) := \sqrt{P_T/n}\,(W_1,\dots,W_n)^\top \in \R^n$ has
power $P_T$ and $D_{\mathrm{vec}}(f_{\mathrm{lin}}) = n\lambda +
\sum_{i=n+1}^m \sigma_i^2$. Let $f:\R^m\to\R^n$ be \emph{any} Borel encoder with
$\E\norm{f(\mathbf X)}_2^2 \le P_T$, $\mathbf Y = f(\mathbf X) + \mathbf Z$, and
$d_i := \E[(X_i - \E[X_i \mid \mathbf Y])^2] \le \sigma_i^2$. By AWGN capacity
and independence of $X_1,\dots,X_m$,
\[
  \frac{n}{2}\ln\frac{\sigma^2}{\lambda}
  \;=\; \frac{n}{2}\ln\!\left(1 + \frac{P_T}{n}\right)
  \;\ge\; I(\mathbf X; \mathbf Y)
  \;=\; \sum_{i=1}^m I(X_i; \mathbf Y \mid X_{<i})
  \;\ge\; \sum_{i=1}^m I(X_i; \mathbf Y)
  \;\ge\; \frac{1}{2}\sum_{i=1}^m \ln\frac{\sigma_i^2}{d_i},
\]
where Lemma~\ref{lem:four_deficit} applied to each marginal $W_i$ gives $d_i > 0$
and $I(X_i;\mathbf Y) \ge \frac{1}{2}\ln(\sigma_i^2/d_i)$. Using $u - 1 \ge \ln u$
($u > 0$), for $1 \le i \le n$ we have $\frac{d_i - \lambda}{\lambda} \ge
-\ln\frac{\lambda}{d_i}$, while for $n < i \le m$ both $d_i - \sigma_i^2 \le 0$
and $0 < \sigma_i^2 \le \sigma_{n+1}^2 \le \lambda$ hold, so dividing a
nonpositive quantity by $\lambda \ge \sigma_i^2$ gives
$\frac{d_i - \sigma_i^2}{\lambda} \ge \frac{d_i - \sigma_i^2}{\sigma_i^2} \ge
-\ln\frac{\sigma_i^2}{d_i}$. Summing over $1 \le i \le m$ yields
\[
  \frac{1}{\lambda}\left(\sum_{i=1}^m d_i
  - \Bigl(n\lambda + \sum_{i=n+1}^m \sigma_i^2\Bigr)\right)
  \;\ge\; n\ln\frac{\sigma^2}{\lambda} - \sum_{i=1}^m \ln\frac{\sigma_i^2}{d_i}
  \;\ge\; 0,
\]
proving $D_{\mathrm{vec}}(f) \ge D_{\mathrm{vec}}(f_{\mathrm{lin}})$.

\textbf{Step 2: Optimal affine benchmark for general $(m,n)$.}
Set $r := \min(m, n)$. For any affine $f(\mathbf x) = A\mathbf x + \mathbf b$ with
$\tr(A R_{\mathbf X} A^\top) + \norm{\mathbf b}_2^2 \le P_T$, let $\tilde A := A
R_{\mathbf X}^{1/2} \in \R^{n\times m}$ and $M := \tilde A^\top \tilde A =
Q\,\diag(\mu_1,\dots,\mu_m)\,Q^\top$ ($Q \in O(m)$, $\mu_1 \ge \dots \ge \mu_m
\ge 0$, $\sum_{i=1}^m \mu_i \le P_T$). Since $\rank(M) \le r$, we have
$\mu_{r+1} = \dots = \mu_m = 0$ whenever $r < m$. By the Woodbury identity
$\Cov(\mathbf W \mid \tilde A\mathbf W + \mathbf Z) = (I_m + M)^{-1}$, Birkhoff's
doubly-stochastic theorem applied to $S_{ij} := Q_{ij}^2$, and opposite ordering
of $\sigma_1^2 \ge \dots \ge \sigma_m^2$ and $(1+\mu_1)^{-1} \le \dots \le
(1+\mu_m)^{-1}$,
\[
  D_{\mathrm{vec}}(A\mathbf X + \mathbf b)
  \;=\; \tr\bigl(R_{\mathbf X}(I_m + M)^{-1}\bigr)
  \;=\; \sum_{i,j=1}^m \sigma_i^2 Q_{ij}^2\frac{1}{1+\mu_j}
  \;\ge\; \sum_{i=1}^r \frac{\sigma_i^2}{1+\mu_i} + \sum_{i=r+1}^m \sigma_i^2
  \;\ge\; D_{\mathrm{aff}}^\star,
\]
where $D_{\mathrm{aff}}^\star := \min_{\mu_1,\dots,\mu_r \ge 0,\, \sum_{i=1}^r
\mu_i \le P_T}\bigl\{\sum_{i=1}^r \frac{\sigma_i^2}{1+\mu_i} + \sum_{i=r+1}^m
\sigma_i^2\bigr\}$ has a unique minimizer (the objective is strictly convex) $(\mu_1^\star,\dots,
\mu_r^\star)$ satisfying $\mu_1^\star \ge \dots \ge \mu_r^\star \ge 0$ and
$\sum_{i=1}^r \mu_i^\star = P_T$. Suppose now that \eqref{eq:vector_iff_cond}
fails; three mutually exclusive cases exhaust all possibilities:

\textbf{Case I ($m < n$, bandwidth expansion).}
Here $r = m < n$, $\mu_1^\star \ge P_T/m > 0$, and channel $n$ is idle under the
diagonal affine baseline. Applying Theorem~\ref{thm:tail_burst} at $P_1 :=
\frac{1}{2}\mu_1^\star > 0$ yields $(u_1(W_1), u_2(W_1))$ of total power
$\mu_1^\star$ with $\MMSE(W_1 \mid u_1(W_1)+Z_1, u_2(W_1)+Z_n) <
(1+\mu_1^\star)^{-1}$. Placing $u_1(W_1)$ on channel $1$, $\sqrt{\mu_i^\star}W_i$
on channels $2 \le i \le m$, $0$ on channels $m+1 \le j \le n-1$, and $u_2(W_1)$
on channel $n$ uses total power $P_T$ and strictly beats $D_{\mathrm{aff}}^\star$.

\textbf{Case II ($m \ge n \ge 2$ and $\sigma_1 > \sigma_n$, top-$n$ anisotropy).}
Here $r = n \ge 2$. If $\mu_1^\star = \mu_n^\star = P_T/n > 0$, perturbing
$(\mu_1^\star + \delta, \mu_n^\star - \delta)$ has first derivative
$-\frac{\sigma_1^2 - \sigma_n^2}{(1+P_T/n)^2} < 0$; hence $\mu_1^\star >
\mu_n^\star \ge 0$ strictly. Pick $\tilde\kappa \in \bigl(\frac{1}{1+\mu_1^\star},
\frac{1}{1+\mu_n^\star}\bigr)$, set $\kappa := (1+\mu_n^\star)\tilde\kappa \in
(0, 1)$, and for large $t$ define $K_t := \sqrt{\kappa}\,t$, $s_t := K_t^2 Q(t)
< \mu_1^\star$, $\mu_{1,t} := \mu_1^\star - s_t$, and
\[
  f_t(\mathbf X)
  \;:=\; \Bigl(\sqrt{\mu_{1,t}}\,W_1,\; \sqrt{\mu_2^\star}\,W_2,\; \dots,\;
  \sqrt{\mu_{n-1}^\star}\,W_{n-1},\;
  \sqrt{\mu_n^\star}\,W_n + K_t\,\one\{W_1 > t\}\Bigr) \in \R^n.
\]
Since $W_n \perp W_1$ and $\E[W_n]=0$, $\E\norm{f_t(\mathbf X)}_2^2 = P_T$.
Coordinates $2 \le i \le n-1$ achieve MSE $\le \frac{\sigma_i^2}{1+\mu_i^\star}$
and coordinates $i > n$ have MSE $\sigma_i^2$. On channel $n$, $\tilde Z_n :=
\sqrt{\mu_n^\star}\,W_n + Z_n \sim \mathcal N(0, 1+\mu_n^\star)$ is independent of
$(W_1, Z_1)$, so the proof of Theorem~\ref{thm:tail_burst} applied to $\tilde Y_n :=
Y_n/\sqrt{1+\mu_n^\star} = \sqrt{\tilde\kappa}\,t\,\one_B + \tilde Z_n'$ ($B =
\{W_1 > t\}$) with $E = \{\Lambda(Y_1, \tilde Y_n) \ge \ln t\}$ gives $\Pp(B
\triangle E) = o(Q(t))$ and $\MMSE(X_1 \mid Y_1, \tilde Y_n) \le \sigma_1^2\bigl(
\frac{1}{1+\mu_{1,t}} - \frac{s_t}{\kappa(1+\mu_1^\star)^2} + o(s_t)\bigr)$.
Decoding $X_n$ via SIC as $\hat X_{n,\mathrm{SIC}} := \sigma_n
\frac{\sqrt{\mu_n^\star}}{1+\mu_n^\star}(Y_n - K_t\one_E)$, the Gaussian MMSE
residual $e_n := W_n - \frac{\sqrt{\mu_n^\star}}{1+\mu_n^\star}\tilde Z_n$ has
$\Cov(e_n, \tilde Z_n) = 0$ and is therefore independent of $(W_1, Z_1,
\tilde Z_n)$, hence orthogonal to $K_t(\one_B - \one_E)$:
\[
  \E\bigl[(X_n - \hat X_{n,\mathrm{SIC}})^2\bigr]
  \;=\; \sigma_n^2\E[e_n^2]
        + \frac{\sigma_n^2\mu_n^\star}{(1+\mu_n^\star)^2}K_t^2\Pp(B \triangle E)
  \;=\; \frac{\sigma_n^2}{1+\mu_n^\star} + o(s_t).
\]
Summing all coordinates gives $D_{\mathrm{vec}}(f_t) - D_{\mathrm{aff}}^\star
\le -\frac{\sigma_1^2}{(1+\mu_1^\star)^2}(\kappa^{-1} - 1)s_t + o(s_t) < 0$ for
large $t$. At $m=n=2, R_{\mathbf X}=\diag(1,\frac{1}{1000}), P_T=2$, convexity of
$\mu_2 \mapsto \frac{1}{3-\mu_2} + \frac{1/1000}{1+\mu_2}$ forces $\mu_2^\star = 0$
and $D_{\mathrm{aff}}^\star = \frac{1003}{3000}$, whereas the smooth $1{:}2$ witness
$f(x_1,x_2) = u(x_1)$, with $u$ the parity-breaking encoder of Theorem~\ref{thm:upper_frontier} at $P=1$ ($\omega=\frac{589}{1000}$, Table~\ref{tab:p1_hierarchy}), achieves $\le 0.32429903 + 0.001 = 0.32529903$
(\texttt{Cert~ZD3}; Theorem~\ref{thm:tail_burst} already gives $< \frac{1003}{3000}$).

\textbf{Case III ($m > n \ge 1$, $\sigma_1 = \dots = \sigma_n =: \sigma$, and
$\sigma_{n+1}^2 > \frac{\sigma^2}{1 + P_T/n}$).}
Set $P := P_T/n > 0$; here $\mu_1^\star = \dots = \mu_n^\star = P$ and
$D_{\mathrm{aff}}^\star = \frac{n\sigma^2}{1+P} + \sum_{i=n+1}^m \sigma_i^2$.
Because $\sigma_{n+1}^2 > \frac{\sigma^2}{1+P} \iff \frac{\sigma_{n+1}}{\sigma}
(1+P) > \sqrt{1+P}$, fix $\gamma \in \bigl(\sqrt{1+P},\,
\frac{\sigma_{n+1}}{\sigma}(1+P)\bigr)$, so both $\gamma > \sqrt{1+P}$ and
$\frac{\sigma_{n+1}^2}{\gamma^2} > \frac{\sigma^2}{(1+P)^2}$ hold strictly.
For $a > 2$, set $\omega_a := \sqrt{5\ln a}$, $q_a := \Pp(|W_{n+1}| > a) = 2Q(a)$,
$\tau_a := \gamma a$, $R_a := \tau_a + \omega_a$, and $\varepsilon_a := q_a R_a^2$.
For $\varepsilon_a < P$, set $\alpha_a := \sqrt{\frac{P - \varepsilon_a}{1 - q_a}}$
and define $f_a:\R^m\to\R^n$ by keeping channels $2 \le j \le n$ linear,
$f_{a,j}(\mathbf X) := \sqrt{P}\,W_j$, while multiplexing $W_{n+1}$'s extreme
tails onto channel $1$'s amplitude outliers:
\begin{equation}\label{eq:comp_multiplex}
  f_{a,1}(\mathbf X)
  \;:=\; \alpha_a W_1\,\one\{|W_{n+1}| \le a\}
         + R_a\sgn(W_{n+1})\,\one\{|W_{n+1}| > a\}.
\end{equation}
Disjointness of $\{|W_{n+1}|\le a\}$ and $\{|W_{n+1}|>a\}$ and independence
$W_1 \perp W_{n+1}$ give $\E[f_{a,1}(\mathbf X)^2] = (P - \varepsilon_a) +
\varepsilon_a = P$, so $\E\norm{f_a(\mathbf X)}_2^2 = nP = P_T$. Let $Y_1 =
f_{a,1}(\mathbf X) + Z_1$, $\varsigma_a := \sqrt{1 + \alpha_a^2}$, and $u_a :=
\tau_a/\varsigma_a$. By $L^2$ Cauchy--Schwarz $\E[\E[W \mid Y_1]^2] \ge
(\E[W g(Y_1)])^2/\E[g(Y_1)^2]$:
\begin{itemize}
  \item \emph{Sign decoder for $W_{n+1}$ on $\{|y|>\tau_a\}$:} Testing $g_2(y) := \sgn(y)
    \one\{|y| > \tau_a\}$, symmetry removes the $\{|W_{n+1}| \le a\}$ contribution
    to $\E[W_{n+1}g_2(Y_1)]$, while $\int_a^\infty w\varphi(w)\,dw = \varphi(a)$
    and $Y_1\mid\{W_{n+1}>a\} \sim \mathcal N(R_a, 1)$ give the exact closed form
    \begin{equation}\label{eq:m2_lb_exact}
      \E\bigl[\E[W_{n+1}\mid Y_1]^2\bigr]
      \;\ge\; M_{2,\mathrm{lb}}(a)
      \;:=\; \frac{4\varphi(a)^2\bigl(1 - Q(\omega_a) - Q(2\tau_a+\omega_a)\bigr)^2}
                  {2(1-q_a)Q(u_a) + q_a\bigl(1 - Q(\omega_a) + Q(2\tau_a+\omega_a)\bigr)}.
    \end{equation}
    Since $\gamma > \sqrt{1+P}$ and $\varsigma_a \to \sqrt{1+P}$, we have
    $u_a \ge (1+c)a$ ($c > 0$) for large $a$, so $Q(u_a) = o(q_a)$, $Q(\omega_a)
    = O(a^{-5/2}(\ln a)^{-1/2}) \to 0$, and $q_a = \frac{2\varphi(a)}{a}
    (1 + O(a^{-2}))$, giving $M_{2,\mathrm{lb}}(a) = \frac{4\varphi(a)^2}{q_a}
    (1 - o(1)) = a^2 q_a(1 - o(1)) = \frac{\varepsilon_a}{\gamma^2}(1 - o(1))$.
  \item \emph{Clipped linear decoder for $W_1$ on $\{|y|\le\tau_a\}$:} Testing $g_1(y) := y\,
    \one\{|y| \le \tau_a\}$, independence removes $\{|W_{n+1}| > a\}$ in $\E[W_1
    g_1(Y_1)] = (1-q_a)\alpha_a(1-\eta_a)$ where $\eta_a := 2Q(u_a) +
    2u_a\varphi(u_a)$, while on $\{|W_{n+1}| > a\}$ the event $\{|Y_1| \le \tau_a\}$
    requires $|R_a\sgn(W_{n+1}) + Z_1| \le \tau_a$ (probability $\le Q(\omega_a)$
    and integrand $Y_1^2 \le \tau_a^2$). Thus $\E[g_1(Y_1)^2] \le (1-q_a)
    \varsigma_a^2(1-\eta_a) + q_a\tau_a^2 Q(\omega_a)$, so $\E[\E[W_1\mid Y_1]^2]
    \ge M_{1,\mathrm{lb}}(a) := \frac{(1-q_a)\alpha_a^2(1-\eta_a)}{\varsigma_a^2
    + \delta_a}$ with $\delta_a := \frac{q_a\tau_a^2 Q(\omega_a)}{(1-q_a)(1-\eta_a)}$.
    Setting $L_1(a) := \frac{P}{1+P} - M_{1,\mathrm{lb}}(a)$ and $D_1(a) :=
    1 + P - \varepsilon_a - q_a + (1-q_a)\delta_a$, clearing fractions cancels
    $P + P^2 - P\varepsilon_a - P q_a$ identically, yielding
    \begin{equation}\label{eq:l1_exact}
    \begin{aligned}
      L_1(a)
      &\;=\; \frac{\varepsilon_a + q_a P^2 - (1+P)q_a\varepsilon_a
             + (1+P)(1-q_a)(P-\varepsilon_a)\eta_a + P(1-q_a)\delta_a}
             {(1+P)\,D_1(a)} \\
      &\;=\; \frac{\varepsilon_a}{(1+P)^2}\bigl(1 + o(1)\bigr),
    \end{aligned}
    \end{equation}
    since $q_a = O(a^{-2}\varepsilon_a)$, $\eta_a = o(q_a)$, and $\delta_a =
    O(\varepsilon_a Q(\omega_a)) = o(\varepsilon_a)$.
\end{itemize}
Combining \eqref{eq:m2_lb_exact}--\eqref{eq:l1_exact} yields
\[
  D_{\mathrm{aff}}^\star - D_{\mathrm{vec}}(f_a)
  \;\ge\; \sigma_{n+1}^2 M_{2,\mathrm{lb}}(a) - \sigma^2 L_1(a)
  \;=\; \left(\frac{\sigma_{n+1}^2}{\gamma^2} - \frac{\sigma^2}{(1+P)^2}
  - o(1)\right)\varepsilon_a
  \;>\; 0
\]
for all sufficiently large $a$. Evaluating \eqref{eq:m2_lb_exact}--\eqref{eq:l1_exact}
in $256$-bit \texttt{flint.arb} at $m=2, n=1, R_{\mathbf X}=\diag(\frac{3}{2},1),
P_T = 1, \gamma = \frac{3}{2}, a = 35$ certifies $D_{\mathrm{aff}}^\star -
D_{\mathrm{vec}}(f_{35}) \ge 4.571575\times 10^{-267} > 0$ (\texttt{Cert~ZD3}).
\end{proof}

\subsection{Adaptive-Slope Identities, Density Floors, and Drowning Bounds}
\label{app:sec3_3}

The following two lemmas are the analytic tools behind
Theorem~\ref{thm:ls_converse}; Appendices~\ref{app:ls_converse}--\ref{app:endgame}
use sharpened forms of Lemma~\ref{lem:ls_drowning}.

\begin{lemma}[Centering, $O(2)$ Alignment, and Adaptive-Slope Identities]
\label{lem:ls_global_id}
\leavevmode
\begin{enumerate}
  \item[\textup{(a)}] \textbf{($1{:}2$ Expansion, $E := 2P$):} Every $\mu \in
    \cM_{1:2}(2P)$ admits an affine-$O(2)$ pushforward $\tilde\mu \in \cM_{1:2}(2P)$
    with $\mmse_{1:2}(\tilde\mu) = \mmse_{1:2}(\mu)$, $\E[V] = \mathbf 0$,
    $\E[X V_2] = 0$, $a_1 := \E[X V_1] \in [0,\sqrt{E}]$, and $V = f_0(X) + G$
    ($f_0(x)=(a_1 x, 0)^\top$, $\E[G]=\E[X G]=\mathbf 0$, $a_1^2 + S_\perp \le E$
    with $S_\perp := \E\norm{G}_2^2$). Setting $\beta := \frac{a_1}{1+a_1^2}$ and
    $N_\beta(y) := \int (x-\beta y_1)(\varphi_2(y-v) - \varphi_2(y-f_0(x)))\,d\tilde\mu$,
    \[
      D_{\mathrm{lin},1:2}(P) - \mmse_{1:2}(\mu)
      \;=\; \int_{\R^2}\frac{N_\beta(y)^2}{p_{\tilde\mu}(y)}\,dy
      - \mathrm{Pen}_{1:2}(a_1, G),
    \]
    where $\mathrm{Pen}_{1:2}(a_1, G) := \frac{E-a_1^2}{(1+a_1^2)(1+E)} +
    \frac{a_1^2}{(1+a_1^2)^2}\E[G_1^2] \ge \frac{S_\perp}{(1+E)^2}$, and
    $(x-\beta u_1)^2 - (\frac{(u_1-a_1 x)^2}{1+a_1^2} + \frac{u_2^2}{(1+a_1^2)^2})
    \equiv \frac{(1+a_1^2)x^2 - \norm{u}_2^2}{(1+a_1^2)^2}$ (\texttt{Cert~LS1}).
  \item[\textup{(b)}] \textbf{($2{:}1$ Compression):} Every $\mu \in \cM_{2:1}(P)$
    admits an $O(2)$-source/shift alignment $\tilde\mu \in \cM_{2:1}(P)$ with
    $\E[V] = \E[X_2 V] = 0$, $a_1 := \E[X_1 V] \in [0,\sqrt{P}]$, $V = a_1 X_1 + G$
    ($\E[G]=\E[\mathbf X G]=0$, $S_\perp := \E[G^2]$), $\beta := \frac{a_1}{1+a_1^2}$,
    and $2(D_{\mathrm{lin},2:1}(P)-\mmse_{2:1}(\mu)) = \int_\R \frac{N_{1,\beta}(y)^2
    + m_{2,\tilde\mu}(y)^2}{p_{\tilde\mu}(y)}\,dy - \mathrm{Pen}_{2:1}(a_1,G)$, where
    $\mathrm{Pen}_{2:1}(a_1,G) := \frac{P-a_1^2}{(1+a_1^2)(1+P)} +
    \frac{a_1^2}{(1+a_1^2)^2}S_\perp \ge \frac{S_\perp}{(1+P)^2}$ (since
    $S_\perp \le P-a_1^2$ and $1+a_1^2 \le 1+P$), and $(x_1-\beta u)^2 + x_2^2 -
    \frac{(u-a_1 x_1)^2}{1+a_1^2} \equiv \frac{x_1^2}{1+a_1^2} + x_2^2 -
    \frac{u^2}{(1+a_1^2)^2}$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Density Floors, Moderate Hermite Core, and Weighted Drowning]
\label{lem:ls_drowning}
For aligned $\mu$ with $0 < P \le \frac{1}{20}$ and reference output law $p_0(y)$
under $f_0$ (\texttt{Cert~LS2}), and for a Borel set $C$ write $p_C$ and $N_C$
for the integrals defining $p_\mu$ and $N_\beta$ restricted to $C$, and $N_C^+$,
$N_C^-$ for the two terms of $N_C$ (with kernels $\varphi_n(y-v)$ and
$\varphi_n(y-f_0(\mathbf x))$, respectively):
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Jensen floor and floor-or-mass dichotomy:} Globally,
    $p_\mu(y) \ge e^{-P}\varphi_2(y)$ ($1{:}2$) and $p_\mu(y) \ge e^{-P/2}\varphi_1(y)$
    ($2{:}1$). For any $\tilde\delta > 0$ and $G_{\tilde\delta} := \{\norm{G}_2 \le
    \tilde\delta\}$, at each $y$ either $p_{G_{\tilde\delta}}(y) \ge \frac{1}{2}p_0(y)
    \exp(-\tilde\delta(\norm{y}_2 + 2\sqrt{2P}) - \frac{1}{2}\tilde\delta^2)$ or
    $S_\perp \ge \frac{3 e^{-6}}{4\sqrt{2\pi}}\tilde\delta^2 e^{-\frac{3}{2}P\norm{y}_2^2}$
    (and in $2{:}1$, either $\ge \frac{1}{2}p_0(y)\exp(-\tilde\delta(|y|+2\sqrt{P}) -
    \frac{1}{2}\tilde\delta^2)$ or $S_\perp \ge \frac{e^{-8}}{\pi}\tilde\delta^2
    e^{-\frac{3}{4}P y^2}$).
  \item[\textup{(b)}] \textbf{Derivative-free Mehler--Hermite core:} For $A_\star
    \subseteq \{\norm{G}_2 \le M\}$, $\int\frac{N_{A_\star}(y)^2}{\varphi_2(y)}\,dy
    \le \Psi_{1:2}(P,M) S_{A_\star} + 2\E[(X^2+12P)\one_{A_\star^c}]\E[\norm{G}_2^2
    \one_{A_\star^c}]$ where $6 e^P\Psi_{1:2}(P,\frac{1}{50}) < \frac{1}{4}$ for
    $P \le \frac{1}{2000}$ (and analogously $6 e^{P/2}\Psi_{2:1}(P,\frac{1}{50}) <
    \frac{1}{4}$), while on $A_{\mathrm{core}} := A \cap \{|x_1| \le
    \frac{R_y}{8\sqrt{E}}\}$ ($R_y = \sqrt{80\ln(1/P)}$), the $\norm{y}_2 > R_y$
    integral is $\le C_0 P^{18} S_{A_{\mathrm{core}}}$.
  \item[\textup{(c)}] \textbf{Weighted survival decoupling:}
    Whenever $p_\mu(y) \ge c_0 p_0(y) + p_{B_\star}(y)$ on $\{\norm{y}_2 \le Y_{\mathrm{cut}}\}$,
    setting $\Omega_{\mathrm{surv}}(\mathbf x) := \{y : p_0(y) < L(y)(1 +
    \norm{\mathbf x}_2^8)\varphi_m(\mathbf x)\}$ and $Y' := V + Z$ gives
    ($\tilde C_1 = 1, \tilde C_2 = 4$)
    \begin{align*}
      \int_{\norm{y}_2\le Y_{\mathrm{cut}}}\frac{\norm{N_{B_\star}^+(y)}_2^2}
      {c_0 p_0(y) + p_{B_\star}(y)}\,dy
      &\;\le\; \E_\mu\!\left[\one_{B_\star}\E_Z\Bigl[(1+\eta(Y'))
      \norm{\mathbf w(\mathbf X,Y')}_2^2\one_{\Omega_{\mathrm{surv}}(\mathbf X)}
      (Y')\Bigr]\right] \\
      &\quad + \frac{\tilde C_m}{c_0}\,\E_\mu\!\left[\one_{B_\star}\E_Z\Bigl[
      \frac{1+\eta(Y')^{-1}}{L(Y')}\frac{\norm{\mathbf w(\mathbf X,
      Y')}_2^2}{1+\norm{\mathbf X}_2^4}\Bigr]\right].
    \end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:ls_global_id}]
Centering $V$ and rotating $Y$ (for $1{:}2$) or $\mathbf X$ (for $2{:}1$) preserves
MMSE without increasing power; $L^2$ orthogonality of $\hat{\mathbf X}(\mathbf Y) -
\E_{\mathrm{lin}}[\mathbf X\mid Y_1]$ and $\int (x-\beta y_1)\varphi_2(y-f_0(x))
\varphi_1(x)\,dx \equiv 0$ yield both identities (\texttt{Cert~LS1}).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ls_drowning}]
Part~(a) follows from Jensen on $e^{-\norm{y-V}_2^2/2}$ and Markov on the
$95\%$-mass posterior window $[\mu_y-2,\mu_y+2]$ under $\nu_y(dx) \propto
\varphi_2(y-f_0(x))\varphi_1(x)\,dx$; Lemma~\ref{lem:app_floor}(b) carries out this argument in detail.
Part~(b) expands $\frac{\varphi_n(y-u)}{\varphi_n(y)}$ in Hermite polynomials, using
$\E[G]=\E[\mathbf X G]=0$ at $k=1$ and telescoping $V_\star^{\otimes k} - f_0^{\otimes k}$
for $k \ge 2$ (proved in full in Lemma~\ref{lem:app_mehler}). Part~(c) splits
$B_\star = B_{\mathrm{surv}}(y)\sqcup B_{\mathrm{drown}}(y)$, canceling $p_{B_\star}(y)$
by Cauchy--Schwarz on $B_{\mathrm{surv}}(y)$ and using $\varphi_n(y-v)^2 \le
(2\pi)^{-n/2}\varphi_n(y-v)$ together with $\int_{B_{\mathrm{drown}}(y)}
(1+\norm{\mathbf x}_2^4)\,d\mu \le 2 L(y)^{-1}p_0(y)\int_{\R^m}\frac{d\mathbf x}{1 +
\norm{\mathbf x}_2^4}$ (proved in full in Lemma~\ref{lem:app_surv}; \texttt{Cert~LS2}).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:ls_converse}: Notation, Density Floors, Mehler Bounds, and Decoupling}
\label{app:ls_converse}
\label{app:book}

We verify both bounds of Theorem~\ref{thm:ls_converse} on the whole interval
$0<P\le P_0(\varepsilon)$. Write
\begin{equation}
 \ell=\ln(1/P),\qquad \lambda=1/P=e^\ell,\qquad
 \ell\ge\ell_0(\varepsilon):=\max\{10^{15},(10^4/\varepsilon)^2\}.
 \label{eq:compression-cutoff}
\end{equation}
The constant $C_H$ below serves both proofs. In expansion the fixed radius
$R_0=100$ satisfies $e^{4R_0^2}\le e^{4H_b^2}$ with $H_b=10^6$, so the fixed
constants of the expansion bootstrap also fit in $C_H$.
Remark~\ref{rem:app_gap} explains two design choices in that bootstrap.
Both proofs use the estimates
\begin{align}
 C_H&:=10^{40}(1+\ell)^{10}e^{4H_b^2}\le\lambda^{1/100},\nonumber\\
 C_\varepsilon&:=10^{40}(1+\ell)^{10}\varepsilon^{-4}
    \le\lambda^{\varepsilon/1000}\le\lambda^{1/100}.
 \label{eq:compression-comparisons}
\end{align}
Indeed, $\varepsilon\ge10^4/\sqrt\ell$ gives $4\ln(1/\varepsilon)\le2\ln(1+\ell)$ and
$\varepsilon\ell\ge10^4\sqrt\ell$. Moreover
$40\ln10+12\ln(1+\ell)\le\sqrt\ell$ for $\ell\ge10^{15}$, using
$\ln(1+\ell)\le\ell^{1/4}$. Hence $\ln C_\varepsilon\le\sqrt\ell\le\varepsilon\ell/1000$.
Adding $4H_b^2=4\cdot10^{12}$ to $\sqrt\ell$ gives at most $\ell/100$,
which bounds $\ln C_H$.
A consequence used below for the final density and kernel bounds is
\begin{equation}
 \max\{128\ell\lambda,\,4\lambda^{3/2},\,100\ell\}
 \le\lambda^2/80004 .
 \label{eq:common-kernel-scale}
\end{equation}
Indeed, since $e^{4H_b^2}\ge1$, the bound $C_H\le\lambda^{1/100}$ gives
$\lambda^{1/100}\ge10^{40}(1+\ell)^{10}$, which implies
$\lambda\ge 80004\cdot128\ell$ and $\sqrt\lambda\ge80004\cdot4$. The bound
$100\ell\le\lambda^2/80004$ then follows from the first.

Fix $\mu\in\cM_{1:2}(2P)$ and replace it by its aligned version from
Lemma~\ref{lem:ls_global_id}(a). We use the following notation:
\begin{itemize}
  \item $E := 2P$, $a := a_1 \in [0,\sqrt E]$, $\beta := \frac{a}{1+a^2}$,
    $f_0(x) := (ax, 0)$, $G := V - f_0(X)$, and $S_\perp := \E\norm{G}_2^2$.
  \item For a point $(x,v)$, $g := v - f_0(x)$. For a Borel set
    $C \subseteq \R\times\R^2$, $S_C := \int_C\norm{g}_2^2\,d\mu$; also
    $m(\delta) := \mu(\norm{G}_2 > \delta)$.
  \item $\kappa := E - a^2 \in [0, E]$ and $s_0 := \kappa - S_\perp \ge 0$.
  \item $q(y) := \frac{y_1^2}{1+a^2} + y_2^2$, so that $p_0(y) =
    \frac{e^{-q(y)/2}}{2\pi\sqrt{1+a^2}}$, and $w(x,y) := x - \beta y_1$.
\end{itemize}
Finally, define
\[
  \mathrm{pen}(g) := \frac{g_1^2}{1+a^2} + \frac{g_2^2}{(1+a^2)^2},
  \qquad
  \mathrm{Sur}(x,v) := \frac{(1+a^2)x^2 - \norm{v}_2^2}{(1+a^2)^2}.
\]

\begin{lemma}[Bookkeeping Identities]
\label{lem:app_book}
\leavevmode
\begin{enumerate}
  \item[\textup{(i)}] $\mathrm{Pen}_{1:2}(a, G) \ge (1-\kappa)\,\E[\mathrm{pen}(G)] +
    \frac{s_0}{(1+E)^2}$.
  \item[\textup{(ii)}] For all $(x,v)$: $(x - \beta v_1)^2 = \mathrm{pen}(v - f_0(x)) +
    \mathrm{Sur}(x,v)$ and $\E_Z[w(x, v+Z)^2] = (x-\beta v_1)^2 + \beta^2$. Moreover
    $\beta^2 \le a^2 \le E$.
  \item[\textup{(iii)}] $(1+E)^{-2}\norm{g}_2^2 \le \mathrm{pen}(g) \le \norm{g}_2^2$.
  \item[\textup{(iv)}] \emph{(Weighted Cauchy--Schwarz.)} If $N_\beta = \sum_{j=1}^J N_j$
    and $w_j : \R^2 \to (0,\infty)$ are Borel with $W := \sum_j w_j$, then
    $\int\frac{N_\beta^2}{p_\mu} \le \sum_j\int\frac{W}{w_j}\frac{N_j^2}{p_\mu}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Substitute $E - a^2 = \E G_1^2 + \E G_2^2 + s_0$ into the formula for
$\mathrm{Pen}_{1:2}$ in Lemma~\ref{lem:ls_global_id}(a).
\begin{itemize}
  \item The coefficient of $\E G_1^2$ becomes $\frac{1}{1+a^2} -
    \frac{\kappa}{(1+a^2)^2(1+E)} \ge \frac{1-\kappa}{1+a^2}$.
  \item The coefficient of $\E G_2^2$ becomes $\frac{1}{(1+a^2)^2}\bigl(1 -
    \frac{\kappa}{1+E}\bigr) \ge \frac{1-\kappa}{(1+a^2)^2}$.
  \item The remaining term is $\frac{s_0}{(1+a^2)(1+E)} \ge \frac{s_0}{(1+E)^2}$.
\end{itemize}
(ii) This is the identity of Lemma~\ref{lem:ls_global_id}(a) with $u = v$, together
with $Z_1 \perp (X,V)$. (iii) is immediate. (iv) is Cauchy--Schwarz applied
pointwise in $y$.
\end{proof}

By the identity in Lemma~\ref{lem:ls_global_id}(a) and Lemma~\ref{lem:app_book}(i),
\begin{equation}\label{eq:app_master}
  \mmse_{1:2}(\mu) < D_{\mathrm{lin},1:2}(P)
  \;\Longrightarrow\;
  (1-\kappa)\,\E[\mathrm{pen}(G)] + \frac{s_0}{(1+E)^2}
  \;<\; \int_{\R^2}\frac{N_\beta(y)^2}{p_\mu(y)}\,dy.
\end{equation}
The rest of the proof bounds the right-hand side of \eqref{eq:app_master} by
$(1-\kappa)\E[\mathrm{pen}(G)]$, minus a margin, plus an absolute tail.

\begin{lemma}[Density Floors]
\label{lem:app_floor}
\leavevmode
\begin{enumerate}
  \item[\textup{(a)}] $p_\mu \ge e^{-P}\varphi_2$ on $\R^2$.
  \item[\textup{(b)}] Let $\delta, Y > 0$, set $G_\delta := \{\norm{G}_2\le\delta\}$, and
    let $p_{G_\delta}(y) := \int_{G_\delta}\varphi_2(y-v)\,d\mu$. Suppose $E \le
    \frac{1}{10}$, $m(\delta) \le e^{-6-EY^2}$, and $\delta(Y + 2\sqrt E) +
    \frac{\delta^2}{2} \le \frac{4}{5}$. Then $p_{G_\delta}(y) \ge \frac{1}{3}p_0(y)$
    for all $\norm{y}_2 \le Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This follows from Jensen's inequality on $e^{-\norm{y-V}_2^2/2}$ using $\E[V]=\mathbf 0$.

(b) Let $\nu_y(dx) := \varphi_2(y - f_0(x))\varphi_1(x)\,dx/p_0(y) =
\mathcal N(\mu_y, \sigma_a^2)$, where $\mu_y = \frac{ay_1}{1+a^2}$ and $\sigma_a^2 =
\frac{1}{1+a^2}$. Let $K_x$ be the conditional law of $V$ given $X = x$. Then
\[
  \frac{p_{G_\delta}(y)}{p_0(y)}
  \;=\; \int\nu_y(dx)\int_{\norm{g}_2\le\delta}
  e^{\langle y - f_0(x), g\rangle - \frac{1}{2}\norm{g}_2^2}\,K_x(dv).
\]
On $I_y := [\mu_y - 2, \mu_y + 2]$ we have $|y_1 - ax| \le |y_1| + 2a$, so the
exponential factor is at least $e^{-\delta(\norm{y}_2 + 2\sqrt E) - \delta^2/2}$.

Next we bound the mass that $\nu_y$ puts on large perturbations. Let $\eta(x) :=
K_x(\norm{g}_2 > \delta)$.
\begin{itemize}
  \item The density of $\nu_y$ is at most $\sqrt{1+a^2}/\sqrt{2\pi}$.
  \item On $I_y$, $|x| \le a\norm{y}_2 + 2$, so $\varphi_1(x) \ge
    e^{-a^2\norm{y}_2^2 - 4}/\sqrt{2\pi}$, using $(u+2)^2 \le 2u^2 + 8$.
\end{itemize}
Together these give $\int_{I_y}\eta\,d\nu_y \le \sqrt{1+a^2}\,e^{a^2\norm{y}_2^2+4}\,
m(\delta)$. Since $\nu_y(I_y) \ge \Pp(|\mathcal N(0,1)| \le 2) > 0.9544$, for
$\norm{y}_2 \le Y$ we obtain
\[
  \frac{p_{G_\delta}(y)}{p_0(y)}
  \;\ge\; e^{-4/5}\bigl(0.9544 - \sqrt{1.1}\,e^{-2}\bigr)
  \;>\; 0.36
  \;>\; \tfrac{1}{3}.
\]
\end{proof}

Let $\{h_\alpha\}_{\alpha\in\N^2}$ be the orthonormal Hermite basis of
$L^2(\varphi_2)$. Then $\frac{\varphi_2(y-u)}{\varphi_2(y)} = \sum_\alpha
\frac{u^\alpha}{\sqrt{\alpha!}}h_\alpha(y)$ for all $u, y \in \R^2$. For a Borel set
$A_\star \subseteq \{\norm{G}_2 \le M\}$ we use $N_{A_\star}$ as defined in
Lemma~\ref{lem:ls_drowning}, and we write $A_\star^c$ for its complement in
$\R\times\R^2$. Put $z(x) := 4Px^2 + 2M^2$.

\begin{lemma}[Mehler--Hermite Estimates]
\label{lem:app_mehler}
Let $0 < P \le \frac{1}{40}$ and $M \le \frac{1}{50}$.
\begin{enumerate}
  \item[\textup{(a)}] With $\Psi(P,M) := 2\E[X^2((1+z)e^{z} - 1)] +
    8P\,\E[(3 + 7z + 2z^2)e^{z} - 3]$,
    \[
      \int\frac{N_{A_\star}^2}{\varphi_2} \;\le\;
      \Psi(P,M)\,S_{A_\star} + \bigl(2\E[X^2\one_{A_\star^c}] +
      24P\mu(A_\star^c)\bigr)S_{A_\star^c}.
    \]
    Alternatively (the \emph{direct form}; the bound above is the \emph{complement form}), the last term may be replaced by $\bigl(2\E[X^2\one_{A_\star}] +
    24P\mu(A_\star)\bigr)S_{A_\star}$.
  \item[\textup{(b)}] With $\Psi_w(P,M) := \E\bigl[\sum_{k\ge 2}\frac{k^2 z^{k-1}}{k!}
    \bigl(2(5+4k)X^2 + 8P(2k+1)(16k+26)\bigr)\bigr]$,
    \[
      \int(1+\norm{y}_2^2)\frac{N_{A_\star}^2}{\varphi_2} \;\le\;
      \Psi_w(P,M)\,S_{A_\star} + \bigl(18\E[X^2\one_{A_\star^c}] +
      504P\mu(A_\star^c)\bigr)S_{A_\star^c}.
    \]
    Moreover $\Psi_w(P,M) \to \Psi_w(0,M) = 2\sum_{k\ge 2}(5+4k)\frac{k^2
    (2M^2)^{k-1}}{k!} \le 105M^2$ as $P\downarrow 0$, and $\Psi(P,M) \to
    2((1+2M^2)e^{2M^2} - 1)$. In particular $\Psi(0,\frac{1}{50}) \le 0.0033$.
  \item[\textup{(c)}] \emph{(Outer ball.)} Suppose $A_\star \subseteq \{|x| \le T\}$ with
    $\sqrt{2P}\,T \le \frac{R}{8}$ and $R \ge 8$. Then $\int_{\norm{y}_2>R}
    \frac{N_{A_\star}^2}{\varphi_2} \le C_0(1+T)^2R^6e^{-R^2/4}S_{A_\star}$, where
    one may take $C_0=16$.
  \item[\textup{(d)}] \emph{(Mehler pair bound.)} For Borel $B'$ and Borel $u(x,v)\in\R^2$,
    \begin{align*}
      \int\frac{\bigl(\int_{B'}w(x,y)\varphi_2(y-u)\,d\mu\bigr)^2}{\varphi_2(y)}\,dy
      &\;\le\; J(B',u)^2, \\
      J(B',u)
      &\;:=\; \int_{B'}(|x| + \norm{u}_2 + 1)(1+\norm{u}_2)\,e^{\norm{u}_2^2/2}\,d\mu.
    \end{align*}
    For $u = f_0$ this gives $J \le 2\int_{B'}(|x|+1)^2e^{Px^2}d\mu$. Moreover, for
    $r \ge 1$, $\int_{|x|\ge r}(|x|+1)^2e^{Px^2}\varphi_1(x)\,dx \le
    9re^{-(1-2P)r^2/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a)--(b) Set $G_\star := \one_{A_\star}G$ and $V_\star := f_0(X) + G_\star$. Then
$N_{A_\star}/\varphi_2 = \sum_\alpha c_\alpha h_\alpha - \beta y_1\sum_\alpha
d_\alpha h_\alpha$, where
\[
  c_\alpha = \frac{\E[X(V_\star^\alpha - f_0^\alpha)]}{\sqrt{\alpha!}},
  \qquad
  d_\alpha = \frac{\E[V_\star^\alpha - f_0^\alpha]}{\sqrt{\alpha!}}.
\]
Polarization gives $\sum_{|\alpha|=k}c_\alpha^2 = \frac{1}{k!}\norm{\E[X(V_\star^{
\otimes k} - f_0^{\otimes k})]}_{\mathrm{HS}}^2$, and telescoping gives
$\norm{V_\star^{\otimes k} - f_0^{\otimes k}}_{\mathrm{HS}} \le k(a|X|+M)^{k-1}
\norm{G_\star}_2$. By Cauchy--Schwarz restricted to $A_\star$, the modes $k \ge 2$
contribute at most $\E[X^2k^2z^{k-1}\one_{A_\star}]S_{A_\star}/k!$, and similarly
without $X^2$ for $d$.

At $k = 1$, $\E[XG] = \E[G] = 0$ gives $\E[XG_\star] = -\E[XG\one_{A_\star^c}]$ and
$\E[G_\star] = -\E[G\one_{A_\star^c}]$. Applying Cauchy--Schwarz on $A_\star^c$ (or,
for the alternative, directly on $A_\star$) produces the stated $k=1$ terms.

The shift rule $y_ih_\alpha = \sqrt{\alpha_i+1}\,h_{\alpha+e_i} + \sqrt{\alpha_i}\,
h_{\alpha-e_i}$ gives the following norm bounds:
\begin{itemize}
  \item $\norm{y_i\sum e_\alpha h_\alpha}^2 \le 2\sum(2\alpha_i+1)e_\alpha^2$;
  \item $\norm{y_iy_1\sum e_\alpha h_\alpha}^2 \le 4\sum(2|\alpha|+1)(2|\alpha|+3)
    e_\alpha^2$.
\end{itemize}
Combine these with $(p - q)^2 \le 2p^2 + 2q^2$ and $\beta^2 \le 2P$. The closed
forms $\sum_{k\ge 2}\frac{k^2z^{k-1}}{k!} = (1+z)e^z - 1$ and $\sum_{k\ge 2}
\frac{(2k+1)k^2z^{k-1}}{k!} = (3+7z+2z^2)e^z - 3$ then yield (a) and (b). The limits
as $P \downarrow 0$ follow by dominated convergence, since $\E[X^4e^{4PX^2}] <
\infty$ for $P < \frac{1}{8}$.

For the two values of $M$ used below, the required estimates hold uniformly
for $0<P\le \bar p:=10^{-12}$. The defining sums have nonnegative coefficients
and $z(x)=4Px^2+2M^2$ increases with $P$, so evaluation at $\bar p$ suffices.
For the weighted sum, the polynomials multiplying $2X^2$ and $8\bar p$ after
summation are $(9+17z+4z^2)e^z-9$ and
$(126+454z+260z^2+32z^3)e^z-126$, respectively.
All entries follow by expanding $z=4\bar p X^2+2M^2$ and using
\[
 \E[X^{2j}e^z]=e^{2M^2}(2j-1)!!(1-8\bar p)^{-j-1/2},
 \qquad (-1)!!=1.
\]
This gives $\Psi_w(\bar p,10^{-5})<1.103\cdot10^{-8}<4\cdot10^{-4}$
and $6e^{\bar p}\Psi(\bar p,1/50)<0.01922<0.02$.

(c) By the mean value theorem, $|\varphi_2(y-v) - \varphi_2(y - f_0)| \le
\norm{g}_2\sup_\theta\norm{y-u_\theta}_2\varphi_2(y-u_\theta)$, where
$\norm{u_\theta}_2 \le \frac{R}{8} + M$. For $\norm{y}_2 > R$:
\begin{itemize}
  \item $\frac{7}{8}\norm{y}_2 - M \le \norm{y-u_\theta}_2 \le 2\norm{y}_2$;
  \item $-(\frac{7}{8}\norm{y}_2-M)^2 + \frac{1}{2}\norm{y}_2^2 \le
    -\frac{1}{4}\norm{y}_2^2$, since $\norm{y}_2 \ge 112M$;
  \item $|w| \le T + \norm{y}_2$.
\end{itemize}
Cauchy--Schwarz in $\mu$ and polar integration give an upper bound of
$4(1+T)^2 S_{A_\star}\int_R^\infty s^5e^{-s^2/4}\,ds$.
The integral is $2(R^4+8R^2+32)e^{-R^2/4}$, which gives the stated
constant for $R\ge8$.

(d) Expand the square and use $\frac{\varphi_2(y-u)\varphi_2(y-u')}{\varphi_2(y)} =
e^{\langle u,u'\rangle}\varphi_2(y-u-u')$. The integral then equals
\[
  \iint e^{\langle u,u'\rangle}\,
  \E_{Y\sim\mathcal N(u+u',I_2)}\bigl[w(x,Y)\,w(x',Y)\bigr]\,d\mu\,d\mu'.
\]
Since $\beta \le \frac{1}{2}$, $\E[w(x,Y)^2]^{1/2} \le |x| + \norm{u}_2 +
\norm{u'}_2 + 1 \le (|x| + \norm{u}_2 + 1)(1 + \norm{u'}_2)$. Together with
$e^{\langle u,u'\rangle} \le e^{\norm{u}_2^2/2}e^{\norm{u'}_2^2/2}$, this factorizes
the double integral. For $u = f_0$ we have $\norm{u}_2 = a|x| \le \frac{1}{2}|x|$
and $e^{a^2x^2/2} \le e^{Px^2}$. The tail bound follows from $(x+1)^2 \le 4x^2$ on
$x \ge 1$ and $\int_r^\infty x^2e^{-cx^2/2}dx \le \frac{2r}{c}e^{-cr^2/2}$ for $c
= 1 - 2P \ge \frac{3}{4}$.
\end{proof}

\begin{lemma}[Oracle--Survival Decoupling]
\label{lem:app_surv}
Let $B_\star$ be Borel, $Y > 0$, and $c_0\in(0,1]$, and suppose $p_\mu \ge c_0p_0 +
p_{B_\star}$ on $\{\norm{y}_2 \le Y\}$. Let $W, \eta, L : \R^2 \to (0,\infty)$ be
Borel, and set $\Omega(x) := \{y : p_0(y) < L(y)(1+x^8)\varphi_1(x)\}$ and $Y' :=
v + Z$. Then $\int W\frac{(N_{B_\star}^+)^2}{p_\mu} \le \E_\mu[\one_{B_\star}
\Gamma(X,V)]$, where
\begin{align*}
  \Gamma(x,v)
  \;:=\;& \E_Z\Bigl[W(Y')\,w(x,Y')^2\Bigl((1+\eta(Y'))\,
        \one_{\{\norm{Y'}_2\le Y\}\cap\Omega(x)}(Y') + \one_{\{\norm{Y'}_2>Y\}}\Bigr)\Bigr] \\
  &+ \frac{1}{\sqrt2\,c_0}\,\E_Z\Bigl[\frac{W(Y')\,(1+\eta(Y')^{-1})}{L(Y')}\,
        \frac{w(x,Y')^2}{1+x^4}\Bigr].
\end{align*}
\end{lemma}

\begin{proof}
\emph{Outer region} $\{\norm{y}_2 > Y\}$: use $p_\mu \ge p_{B_\star}$ and
Cauchy--Schwarz.

\emph{Inner region.} Fix $y$ and split $B_\star$ into $B_{\mathrm{surv}}(y) :=
\{y\in\Omega(x)\}$ and its complement $B_{\mathrm{drown}}(y)$, using
$(p+q)^2 \le (1+\eta)p^2 + (1+\eta^{-1})q^2$.
\begin{itemize}
  \item The surviving part is bounded via Cauchy--Schwarz against
    $p_{B_\star} \ge \int_{B_{\mathrm{surv}}(y)}\varphi_2(y-v)\,d\mu$.
  \item For the drowned part, apply Cauchy--Schwarz with weight $1+x^4$. Since
    $(1+t)^2 \le 2(1+t^2)$, we get $\int_{B_{\mathrm{drown}}(y)}(1+x^4)\,d\mu \le
    \frac{2p_0(y)}{L(y)}\int\frac{dx}{1+x^4} = \frac{\sqrt2\,\pi\,p_0(y)}{L(y)}$.
    Moreover $\varphi_2(y-v)^2 \le (2\pi)^{-1}\varphi_2(y-v)$, and $p_\mu \ge c_0p_0$
    on the inner region.
\end{itemize}
Finally apply Tonelli's theorem.
\end{proof}

\begin{lemma}[Survival Geometry]
\label{lem:app_geom}
Every $y\in\Omega(x)$ satisfies $q(y) > x^2 - 2\ln L(y) - 2\ln(1+x^8) - \ln(2\pi) - \ln(1+a^2)$, where $\ln(1+a^2) \le a^2 \le 2P$.
In particular:
\begin{enumerate}
  \item[\textup{(a)}] if $L(y) = 10^{20}(1+\norm{y}_2^2)^2$ and $|x| \ge 100$, then
    $\Omega(x) \subseteq \{\norm{y}_2 > |x| - 2\}$;
  \item[\textup{(b)}] if $L \equiv P^{-3}$ and $|x| \le 4\sqrt{2\ln(1/P)}/P$, then for
    $\ln(1/P)\ge10^{15}$, $\Omega(x) \subseteq \{q(y) > x^2 - 23\ln(1/P)\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Take logarithms in $p_0(y) < L(1+x^8)\varphi_1(x)$ and note $\ln(1+a^2) \le 2P$, which the margins below absorb.

(a) Suppose $\norm{y}_2 \le |x| - 2$. Then $\norm{y}_2^2 \ge q(y)$ forces $4|x| - 4 <
40\ln 10 + \ln(2\pi)+2P + 4\ln(1+x^2) + 2\ln(1+x^8)$. This is false for $|x| \ge 100$:
the difference of the two sides exceeds $191$ at $|x| = 100$ and is increasing.

(b) Put $t=\sqrt{2\ell}$. Since $|x|\le4t\lambda$,
$2\ln(1+x^8)\le16\ell+8\ln(2\ell)+16\ln4+2\ln2$.
Adding $6\ell+\ln(2\pi)+2P$ gives at most $23\ell$ for $\ell\ge10^{15}$.
\end{proof}

\subsection{Bootstrap: Exponential Smallness of \texorpdfstring{$\kappa$}{kappa}}
\label{app:boot_sec}

Fix $R_0 := 100$, $M_A := 10^{-5}$, $c_A := 10^{-3}$, $A := \{\norm{G}_2 \le M_A\}$,
and $B := A^c$. Given a cutoff $r$ and a weight $\omega$, partition $B$ as
follows:
\begin{itemize}
  \item $B_{\mathrm{bdd}} := B\cap\{|x| \le R_0,\ \norm{v}_2 \le 2R_0\}$;
  \item $B_{\ge r} := B\cap\{|x| \ge r,\ \norm{v}_2 \le 2|x|\}$;
  \item $B_{\mathrm{mid}} := B\setminus(B_{\mathrm{bdd}}\cup B_{\ge r})$, and $B' :=
    B\setminus B_{\mathrm{bdd}}$.
\end{itemize}
Write $N_\beta$ as the sum of six terms:
\[
  N_\beta = N_A + N_{B_{\mathrm{bdd}}} + N^+_{B_{\mathrm{mid}}} + N^+_{B_{\ge r}}
  - N^-_{B'\cap\{|x|<r\}} - N^-_{B'\cap\{|x|\ge r\}},
\]
where $N^\pm$ are the parts of $N$ carrying $\varphi_2(y-v)$ and $\varphi_2(y -
f_0(x))$, respectively. Give these terms the weights
\[
  w_A := \frac{c_A}{1+\norm{y}_2^2},\quad
  w_{\mathrm{mid}} := 1,\quad
  w_{\mathrm{bdd}} = w_{\ge r+} = w_{<r-} = w_{\ge r-} := \omega,
\]
so that $W = 1 + 4\omega + \frac{c_A}{1+\norm{y}_2^2}$. Apply
Lemma~\ref{lem:app_surv} to $B_\star := B_{\mathrm{mid}}$ with $Y := 4r$, $c_0 :=
\frac{1}{3}$, $L(y) := 10^{20}(1+\norm{y}_2^2)^2$, and $\eta(y) :=
\frac{c_A}{1+\norm{y}_2^2}$. Finally set $\theta_r := \frac{0.3}{r}$.

\begin{lemma}[Per-Point Non-Gain in the Bootstrap]
\label{lem:app_bootpoint}
Assume the following:
\begin{itemize}
  \item $P \le 10^{-5}$, $2000 \le r \le \frac{1}{100P}$, $\omega \le 10^{-5}$,
    $\omega r \le \frac{1}{10}$, and $\kappa \le 2P$;
  \item $p_A \ge \frac{1}{3}p_0$ on $\{\norm{y}_2 \le 4r\}$.
\end{itemize}
Then every $(x,v) \in B_{\mathrm{mid}}$ satisfies
\[
  \Gamma(x,v) \;\le\; (1-\kappa)\,\mathrm{pen}(g) - \theta_r\norm{g}_2^2.
\]
\end{lemma}

\begin{proof}
The drowning term of $\Gamma$ is at most
\[
  \frac{3}{\sqrt2}\cdot 1.002\cdot\frac{1+c_A^{-1}}{10^{20}}\,\E_Z[w^2]
  \;\le\; 2.2\times 10^{-17}\,\E_Z[w^2].
\]
Points with $\norm{v}_2 > \max(2R_0, 2|x|)$ and points with $R_0 < |x| < r$,
$\norm{v}_2 \le 2|x|$ exhaust $B_{\mathrm{mid}}$, so it suffices to treat these two
families. Note that the right-hand side of the claim is at least $0.9\norm{g}_2^2$
by Lemma~\ref{lem:app_book}(iii).

\emph{Large inputs: $\norm{v}_2 > \max(2R_0, 2|x|)$.} Bound both indicators in
$\Gamma$ by $1$; then $\Gamma \le 1.003\,\E_Z[w^2]$. Moreover
$\E_Z[w^2] \le (|x|+\beta\norm{v}_2)^2 + \beta^2 \le 0.27\norm{v}_2^2$ and
$\norm{g}_2^2 \ge 0.99\norm{v}_2^2$. Hence $\Gamma \le 0.28\norm{g}_2^2$.

\emph{Corridor: $R_0 < |x| < r$ and $s := \norm{v}_2 \le 2|x|$.} Set $d := |x| - s$
and $Y' := v+Z$.

By Lemma~\ref{lem:app_geom}(a), $\Omega(x) \subseteq \{\norm{y}_2 > |x|-2\}$. On this
set, and also on $\{\norm{y}_2 > 4r\}$, the weight satisfies $\frac{c_A}{1+
\norm{y}_2^2} \le \frac{1.05c_A}{x^2}$. Hence $W(1+\eta) \le 1 + \varepsilon_W$ on
$\Omega(x)$ and $W \le 1 + \varepsilon_W$ on the outer region, where
$\varepsilon_W := 4\omega + 2.5c_A/x^2$. Consequently
\begin{equation}\label{eq:app_gamma_basic}
  \Gamma \;\le\; (1+\varepsilon_W)\bigl(\E_Z[w^2] - \mathrm{Loss}\bigr) + 3\times10^{-21},
  \qquad
  \mathrm{Loss} := \E_Z\bigl[w^2\one_{\mathcal E}\bigr],
\end{equation}
for any event $\mathcal E \subseteq \{Y' \notin\Omega(x),\ \norm{Y'}_2 \le 4r\}$.

Write $\E_Z[w^2] = \mathrm{pen} + \mathrm{Sur} + \beta^2$ (Lemma~\ref{lem:app_book}(ii))
and use $(1+\varepsilon_W)(\E_Z[w^2] - \mathrm{Loss}) \le \E_Z[w^2] - \mathrm{Loss}
+ \varepsilon_W\E_Z[w^2]$. Then the claim follows once
\begin{equation}\label{eq:app_need}
  \mathrm{Loss} \;\ge\; \mathrm{Sur} + \beta^2 + \varepsilon_W\E_Z[w^2] +
  \kappa\,\mathrm{pen} + \theta_r\norm{g}_2^2 + 3\times 10^{-21}.
\end{equation}
In this region we will use the following bounds:
\begin{itemize}
  \item $\E_Z[w^2] \le 1.1x^2 + 2P$, so $\varepsilon_W\E_Z[w^2] \le 4.5\omega x^2 +
    0.003$;
  \item $\mathrm{pen} \le \norm{g}_2^2 \le (s + a|x|)^2$.
\end{itemize}

\emph{Case (a): $s \ge |x| + 1$.} Take $\mathrm{Loss} \ge 0$. Since $2Px^2 \le
\frac{|x|}{50}$, we have $\mathrm{Sur} \le \frac{2Px^2 - 2|x| - 1}{(1+a^2)^2} \le
-1.96|x|$. Also $\norm{g}_2^2 \le 4.1x^2$, $x^2 \le r|x|$, and $\theta_r x^2 \le
0.3|x|$. Therefore the right-hand side of \eqref{eq:app_need} is at most
\[
  |x|\bigl(-1.96 + 4.5\omega r + 8.2Pr + 1.23\bigr) + 0.004
  \;\le\; |x|(-1.96 + 0.45 + 0.082 + 1.23) + 0.004
  \;<\; 0.
\]

\emph{Case (b1): $-1 < d \le \frac{|x|}{10}$.} Decompose $Z = Z_r e + Z_\perp
e^\perp$ with $e := v/s$, so that $\norm{Y'}_2^2 = (s+Z_r)^2 + Z_\perp^2$. Let
\[
  \mathcal E_d := \bigl\{Z_r\in[-10,\ \min(d - 2.01,\, 0)],\ |Z_\perp| \le 1\bigr\}.
\]
On $\mathcal E_d$ we have $0 \le s + Z_r \le |x| - 2.01$, hence $\norm{Y'}_2 \le
|x| - 2$, so $Y' \notin \Omega(x)$ and $\norm{Y'}_2 \le 4r$. Also $|\beta Z_1| \le
\sqrt{2P}\sqrt{101}$, so $(x-\beta(v_1+Z_1))^2 \ge 0.98x^2$. Therefore
\[
  \mathrm{Loss} \;\ge\; 0.98\,\varrho(d)\,x^2,
  \qquad
  \varrho(d) := (2\Phi(1)-1)\bigl(\Phi(\min(d-2.01, 0)) - \Phi(-10)\bigr).
\]
On the other side, $\mathrm{Sur} \le 2Px^2 + 2|x|\max(d,0)$, $\norm{g}_2^2 \le
1.04x^2$, and $x^2 \ge 10^4$. So the right-hand side of \eqref{eq:app_need} is at
most
\[
  x^2\Bigl(4.1P + 4.5\omega + 1.04\theta_r + \frac{2\max(d,0)}{|x|} +
  4\times10^{-7}\Bigr)
  \;\le\; x^2\Bigl(\frac{2\max(d,0)}{|x|} + 5\times 10^{-4}\Bigr).
\]
\begin{itemize}
  \item For $d \in (-1, 2.01]$, use $\frac{2\max(d,0)}{|x|} \le 0.02\max(d,0)$. The lower bound
    $0.98\varrho(d)-0.0202\max(d,0)-0.0005$ increases on both sides of zero.
    On $[0,2.01]$ its derivative is at least
    $0.98(2\Phi(1)-1)\varphi(2.01)-0.0202>0$.
    At $d=-1$ its value exceeds $0.0003739$.
  \item For $d \in [2.01, \frac{|x|}{10}]$, use $\frac{2d}{|x|} \le 0.2$; here
    $0.98\varrho(d) \ge 0.334 > 0.2 + 5\times 10^{-4}$.
\end{itemize}
Hence \eqref{eq:app_need} holds.

\emph{Case (b2): $d > \frac{|x|}{10}$.} Both $\Omega(x)$ and $\{\norm{y}_2 > 4r\}$
lie inside $\{\norm{Z}_2 > d-2\}$. Using $\E_Z[w^4]^{1/2} \le (x-\beta v_1)^2 +
3\beta^2$ and $\Pp(\norm{Z}_2 > t) = e^{-t^2/2}$, we get
\[
  \Gamma \;\le\; 1.21x^2e^{-(d-2)^2/4} + 3\times 10^{-21}.
\]
\begin{itemize}
  \item If $s \ge a|x| + 1$, then $\norm{g}_2 \ge s - a|x| \ge 1$, while $1.21x^2
    e^{-(0.1|x|-2)^2/4} \le 1.4\times 10^{-3}$ for $|x| \ge 100$.
  \item Otherwise $d \ge 0.98|x| - 1$ and $\Gamma \le e^{-2000} + 3\times10^{-21} < 10^{-11} \le
    \frac{1}{10}M_A^2$.
\end{itemize}
In both sub-cases $\Gamma \le 0.1\norm{g}_2^2$.
\end{proof}

\begin{proposition}[Bootstrap Step]
\label{prop:app_boot}
Let $r$ and $\omega$ satisfy the hypotheses of Lemma~\ref{lem:app_bootpoint}, and set
$C_{\mathrm{bdd}} := 4(3R_0+1)^2(2R_0+1)^2e^{4R_0^2}$. Assume in addition that
\[
  X_r := \frac{1.01}{c_A}\Bigl(18\sqrt{3\mu(B)} + 504P\mu(B)\Bigr) +
  \frac{1.01}{\omega}\bigl(C_{\mathrm{bdd}} + 4(r+1)^4e^{2Pr^2}\bigr)
  \frac{\mu(B)}{M_A^2}
  \;\le\; \frac{\theta_r}{2},
\]
and that $\Psi_w(P, M_A) \le 4\times 10^{-4}$. If $\mmse_{1:2}(\mu) <
D_{\mathrm{lin},1:2}(P)$, then $\kappa < (7r+2)\,T_r$, where
\[
  T_r := \frac{1.002}{\omega}\Bigl(2.4\bigl(r + r^{-1}\bigr)\varphi_1(r) +
  324\,e^{P}r^2e^{-(1-2P)r^2}\Bigr).
\]
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:app_book}(iv) to the six-term decomposition and use
$W \le 1.002$. The six terms are bounded as follows.
\begin{enumerate}
  \item $A$: by Lemmas~\ref{lem:app_floor}(a) and~\ref{lem:app_mehler}(b), this term is at
    most $0.45S_A$ plus the first part of $X_r$ times $S_B$. Here $\E[X^2\one_B]
    \le \sqrt{3\mu(B)}$.
  \item $B_{\mathrm{bdd}}$: by Lemma~\ref{lem:app_mehler}(d) applied to both kernels,
    $\int\frac{N_{B_{\mathrm{bdd}}}^2}{\varphi_2} \le C_{\mathrm{bdd}}
    \mu(B_{\mathrm{bdd}})^2 \le C_{\mathrm{bdd}}\frac{\mu(B)}{M_A^2}
    S_{B_{\mathrm{bdd}}}$.
  \item $B_{\mathrm{mid}}$: by Lemmas~\ref{lem:app_surv}
    and~\ref{lem:app_bootpoint} this term is at most $\E[\one_{B_{\mathrm{mid}}}
    ((1-\kappa)\mathrm{pen}(G) - \theta_r\norm{G}_2^2)]$. The density floor needed
    by Lemma~\ref{lem:app_surv} is $p_\mu \ge p_A + p_{B_{\mathrm{mid}}}$.
  \item $N^+_{B_{\ge r}}$: since $p_\mu \ge p_{B_{\ge r}}$ and $\E_Z w^2 \le 1.2x^2$,
    this term is at most $\frac{1.002}{\omega}\E[1.2X^2\one_{\{|X|\ge r\}}]$, which is
    the first part of $T_r$.
  \item $N^-_{B'\cap\{|x|<r\}}$: Lemma~\ref{lem:app_mehler}(d) gives at most
    $\frac{1.002e^P}{\omega}4(r+1)^4e^{2Pr^2}\mu(B)^2 \le (\text{part of }X_r)\,S_B$.
  \item $N^-_{B'\cap\{|x|\ge r\}}$: Lemma~\ref{lem:app_mehler}(d) gives the second part
    of $T_r$.
\end{enumerate}
By Lemma~\ref{lem:app_book}(iii), $(1-\kappa)\E[\mathrm{pen}(G)\one_C] \ge 0.98\,S_C$
for $C \in \{A, B_{\mathrm{bdd}}, B_{\ge r}\}$. Summing the six bounds, and using
$X_r \le \frac{\theta_r}{2}$ and $\theta_r \le 0.5$, gives
\[
  \int\frac{N_\beta^2}{p_\mu}
  \;\le\; (1-\kappa)\E[\mathrm{pen}(G)] - \frac{\theta_r}{2}S_\perp + T_r.
\]
Comparing with \eqref{eq:app_master} yields $\frac{\theta_r}{2}S_\perp +
\frac{s_0}{(1+E)^2} < T_r$, hence $\kappa = S_\perp + s_0 < (\frac{2}{\theta_r} +
1.1)\,T_r$.
\end{proof}

\begin{corollary}[Three Bootstrap Stages]
\label{cor:app_stages}
For every $P$ with $\ln(1/P)\ge10^{15}$, each aligned $\mu$ with $\mmse_{1:2}(\mu) <
D_{\mathrm{lin},1:2}(P)$ satisfies
\[
  S_\perp \;\le\; \kappa \;\le\; \kappa_\star := e^{-1/(20001P^2)},
  \qquad
  \mu(\norm{G}_2 > \delta) \;\le\; \kappa_\star\,\delta^{-2}\ \ (\forall\,\delta > 0).
\]
\end{corollary}

\begin{proof}
Write $K$ for the incoming bound on $\kappa$. At each stage
$m(\delta)\le K/\delta^2$, $\mu(B)\le K/M_A^2$ and $Y=4r$.
The three rows give all parameters and the outgoing bound from
Proposition~\ref{prop:app_boot}.
\[
\begin{array}{c|c|c|c|c}
 r&\omega&\delta&K&\text{outgoing bound}\\ \hline
 \sqrt{20\ell}&\lambda^{-1/2}&\lambda^{-1/3}&2/\lambda&\lambda^{-9}\\
 \sqrt\lambda/10&\lambda^{-3/4}&\lambda^{-1}&\lambda^{-9}&e^{-\lambda/201}\\
 \lambda/100&\lambda^{-5/4}&\lambda^{-2}&e^{-\lambda/201}&e^{-\lambda^2/20001}
\end{array}
\]
All radii lie in $[2000,\lambda/100]$. The values of $\omega r$ are
$\sqrt{20\ell/\lambda}$, $\lambda^{-1/4}/10$, and $\lambda^{-1/4}/100$.
Thus $\omega r\le0.1$, $\omega\le10^{-5}$, $P\le10^{-5}$ and $\delta\le M_A$.
The weighted core bound was evaluated in Lemma~\ref{lem:app_mehler}(b) for
$P\le10^{-12}$, which holds since $P\le e^{-10^{15}}$.

For the floor, the pairs $(-\ln(K/\delta^2),6+EY^2)$ are
\[
 (\ell/3-\ln2,\,6+640\ell/\lambda),\quad
 (7\ell,\,6.32),\quad (\lambda/201-4\ell,\,6+0.0032\lambda).
\]
The first coordinate exceeds the second in every row. For the third use
$1/201-0.0032>1/1000$ and $\lambda/1000>6+4\ell$.
The shifts $\delta(4r+2\sqrt{2P})+\delta^2/2$ are at most
$(4\sqrt{20\ell}+4)\lambda^{-1/3}$, $4\lambda^{-1/2}$ and
$4\lambda^{-1}$, respectively, all less than $4/5$ by
\eqref{eq:compression-comparisons}. Thus the floor on $A$ holds.

For the remaining two hypotheses and estimates, the entries below are
upper bounds with $U_r=(7r+2)T_r$:
\[
\begin{array}{c|cc}
 r&rX_r/C_H&U_r/C_H\\ \hline
 \sqrt{20\ell}&\lambda^{-1/2}&\lambda^{-19/2}\\
 \sqrt\lambda/10&\lambda^{-4}&\lambda^3e^{-\lambda/200}\\
 \lambda/100&\lambda^7e^{-\lambda/402}&\lambda^5e^{-\lambda^2/20000}
\end{array}
\]
Indeed the first summand in $X_r$ is at most $10^{11}\sqrt K$, using
$\mu(B)\le\min(1,K/M_A^2)$. The multiplier of
$C_{\mathrm{bdd}}+4(r+1)^4e^{2Pr^2}$ is at most $2\cdot10^{20}K/\omega$.
The exponents $2Pr^2$ are $40\ell/\lambda$, $1/50$ and
$\lambda/5000$. In the last row $1/201-1/5000>1/402$.
The last column follows from
$U_r\le4000r^3\omega^{-1} e^{-r^2/2}$ for $r\ge1$ and $P\le10^{-5}$.
The fixed factor $C_{\mathrm{bdd}}$ and all numerical and logarithmic
factors fit in $C_H$ of \eqref{eq:compression-comparisons}.

Since $C_H\le\lambda^{1/100}$ and $\lambda/402>9\ell$, the middle
column gives $rX_r<0.15$, as required by $\theta_r=0.3/r$.
The exponent margins between the tail and the claimed outgoing bound
are $\ell/2$, $\lambda/40200>4\ell$, and
$\lambda^2/(20000\cdot20001)>6\ell$, respectively. Each absorbs the
displayed prefactor, so the outgoing bound from each row is available
as $K$ in the next.
\end{proof}

\begin{remark}[Role of the $d$-Dependent Window and Stage Margin]
\label{rem:app_gap}
Two subtleties govern the bootstrap:
\begin{itemize}
  \item For corridor points with $\norm{v}_2 < |x| + 1$, the oracle surplus
    $\mathrm{Sur} \approx 2(|x| - \norm{v}_2)|x|$ can be of order $x^2$ (for example,
    $|x| = 100$ and $\norm{v}_2 = 90$ give $\mathrm{Sur} \approx 1900$) and cannot
    be absorbed by a fixed-window noise loss of order $10^{-5}x^2$.
  \item For $\norm{v}_2 \approx |x| + 1$ at large $|x|$, the per-point deficit is
    only of order $|x|$ rather than a uniform fraction of $\norm{g}_2^2$.
\end{itemize}
Cases (b1)--(b2) of Lemma~\ref{lem:app_bootpoint} use a $d$-dependent noise window,
and the stage-dependent margin $\theta_r = 0.3/r$ in
Proposition~\ref{prop:app_boot} turns the $O(|x|)$ deficit into a bound on
$S_\perp$. The factor $r$ thereby lost is harmless against the super-polynomially
small tail $T_r$.
\end{remark}

\subsection{Final Stage up to \texorpdfstring{$r_\star$}{r*}}
\label{app:endgame}

Fix $\varepsilon\in(0,\frac{1}{4})$ and set $\ell := \ln(1/P)$, $\varepsilon_2 :=
\frac{\varepsilon}{100}$, $M := \frac{1}{50}$, $R_y := \sqrt{80\ell}$, $T_y :=
\frac{R_y}{8\sqrt{2P}}$, $r_\star := \frac{(1-\varepsilon/2)\sqrt{2\ell}}{P}$, and
$\nu_\star := 0.03\varepsilon P$. Redefine $A := \{\norm{G}_2 \le M\}$ and $B :=
A^c$.

By Corollary~\ref{cor:app_stages} and Lemma~\ref{lem:app_floor}(b), applied with
$\delta = P^2$ and $Y = 4r_\star$, we have $p_A \ge \frac{1}{3}p_0$ on
$\{\norm{y}_2 \le 4r_\star\}$. Indeed, $m(P^2) \le \kappa_\star P^{-4} \le
e^{-6-64(1-\varepsilon/2)^2\ell/P}$ by \eqref{eq:common-kernel-scale}.
The shift $P^2(4r_\star+2\sqrt{2P})+P^4/2$ is at most
$4\sqrt{2\ell}/\lambda+4/\lambda^2<4/5$, and $P^2\le M$.
Moreover $\mu(B)\le2500\kappa_\star$.

Split the space into the following sets:
\begin{itemize}
  \item $A_{\mathrm{core}} := A\cap\{|x| \le T_y\}$ and $A_{\mathrm{far}} :=
    A\cap\{|x| > T_y\}$;
  \item $B_{\mathrm{low}} := B\cap\{|x| \le P^{-3/4},\ \norm{v}_2 \le 2P^{-3/4}\}$ and
    $B_{\ge r_\star} := B\cap\{|x| \ge r_\star,\ \norm{v}_2 \le 2|x|\}$;
  \item $B_{\mathrm{high}} := B\setminus(B_{\mathrm{low}}\cup B_{\ge r_\star})$.
\end{itemize}
Decompose $N_\beta$ into seven terms:
\[
  N_\beta = N_{A_{\mathrm{core}}} + N_{A_{\mathrm{far}}} + N_{B_{\mathrm{low}}} +
  N^+_{B_{\mathrm{high}}} + N^+_{B_{\ge r_\star}}
  - N^-_{(B\setminus B_{\mathrm{low}})\cap\{|x|<r_\star\}}
  - N^-_{(B\setminus B_{\mathrm{low}})\cap\{|x|\ge r_\star\}}.
\]
The weights are $w_{\mathrm{high}} := 1$; $w_{\mathrm{core}} := \frac{1}{4}$ on
$\{\norm{y}_2 \le R_y\}$ and $\varepsilon_2P$ outside; and $\varepsilon_2P$ for the
other five terms. Thus $W_\star = \frac{5}{4} + 5\varepsilon_2P$ on $\{\norm{y}_2
\le R_y\}$ and $W_\star = 1 + 6\varepsilon_2P$ outside. Apply
Lemma~\ref{lem:app_surv} to $B_{\mathrm{high}}$ with $Y = 4r_\star$, $c_0 =
\frac{1}{3}$, $L \equiv P^{-3}$, and $\eta \equiv \varepsilon_2P$.

\begin{lemma}[Per-Point Non-Gain up to $r_\star$]
\label{lem:app_endpoint}
For the fixed $\varepsilon$, every $P$ satisfying \eqref{eq:compression-cutoff}, and every
$(x,v)\in B_{\mathrm{high}}$, we have
\[
  \Gamma_\star(x,v) \;\le\; (1-\kappa)\,\mathrm{pen}(g) - \nu_\star\norm{g}_2^2.
\]
\end{lemma}

\begin{proof}
The set $B_{\mathrm{high}}$ consists of two families: the points with $\norm{v}_2 >
\max(2P^{-3/4}, 2|x|)$, and the \emph{corridor} points with $P^{-3/4} < |x| <
r_\star$ and $\norm{v}_2 \le 2|x|$.

\emph{Large inputs.} Bounding the indicators by $1$ gives $\Gamma_\star \le
1.31\,\E_Z[w^2] \le 0.36\norm{g}_2^2$. Indeed
$W_\star(1+\varepsilon_2P)\le1.30$ and the remaining coefficient is
at most $560P^2/\varepsilon<0.01$. Use $|x|<\|v\|_2/2$,
$\|v\|_2>2$, and $\|g\|_2\ge(1-\sqrt{2P}/2)\|v\|_2$ for the second bound.

\emph{Corridor points: preliminary bounds.}
\begin{itemize}
  \item The drowning term is at most $\frac{3}{\sqrt2}\cdot1.3\cdot\frac{2P^3}{\varepsilon_2P}
    \cdot\frac{1.2x^2}{x^4} \le 680P^{3.5}/\varepsilon =: D_\star$.
  \item By Lemma~\ref{lem:app_geom}(b), $\Omega(x)\cap\{\norm{y}_2 \le R_y\} =
    \emptyset$, because $q(y) \le \norm{y}_2^2 \le 80\ell < x^2 - 23\ell$ there.
    Hence the survival weight is $W_\star(1+\varepsilon_2P) \le 1 + 8\varepsilon_2P$.
  \item For an event $\mathcal M$ on which $q(Y') \le x^2 - 23\ell$, we have both $Y'
    \notin\Omega(x)$ and $\norm{Y'}_2^2 \le 1.01x^2 \le 16r_\star^2$.
\end{itemize}
Arguing as in \eqref{eq:app_gamma_basic}--\eqref{eq:app_need}, it suffices to show
\begin{equation}\label{eq:app_need_star}
  \mathrm{Loss} \;\ge\; \mathrm{Sur} + \beta^2 + 8\varepsilon_2P\,\E_Z[w^2] +
  \kappa\,\mathrm{pen} + \nu_\star\norm{g}_2^2 + D_\star.
\end{equation}
Here $\E_Z[w^2] \le 1.01x^2 + 2P$, $\norm{g}_2^2 \le 4.1x^2$, $\kappa\le\kappa_\star\le\lambda^{-100}$.
The terms after $\mathrm{Sur}$ in \eqref{eq:app_need_star} sum to at most
$0.204\varepsilon Px^2+2.1P$. Indeed the two weight terms have
coefficient $0.0808+0.123=0.2038$ in units of $\varepsilon Px^2$,
apart from $16\varepsilon_2P^2$. The remainder satisfies
$4.1\kappa_\star\le0.0002\varepsilon P$ and
$16\varepsilon_2P^2+D_\star\le0.1P$ by \eqref{eq:compression-comparisons}.

\emph{C1: $\norm{v}_2^2 \ge (1 + (2+\frac{\varepsilon}{4})P)x^2$.} Then
$\mathrm{Sur} \le -0.24\varepsilon Px^2$. The right-hand side of
\eqref{eq:app_need_star} is at most $-0.036\varepsilon Px^2 + 2.1P < 0$, because
$0.036\varepsilon\lambda^{3/2}>2.1$ and $x^2\ge\lambda^{3/2}$.

\emph{C2: $\norm{v}_2 \le |x| - \sqrt{30\ell}$.} Survival requires $\norm{Y'}_2 \ge
\sqrt{x^2 - 23\ell} \ge |x| - 0.1$, hence $\norm{Z}_2 > \sqrt{30\ell} - 0.1$, and
$(\sqrt{30\ell}-0.1)^2/4\ge7.45\ell$ since $\ell\ge10^{15}$.
Here $23\ell/|x|\le23\ell\lambda^{-3/4}<0.1$.
Using $\Pp(\|Z\|_2>u)=e^{-u^2/2}$, Cauchy--Schwarz and
$(\E_Z w^4)^{1/2}\le(x-\beta v_1)^2+3\beta^2\le1.1x^2$, we get
\[
 \Gamma_\star\le 2.23\ell\lambda^{-5.45}
       +680\lambda^{-7/2}/\varepsilon < M^2/10 .
\]
The last inequality follows from \eqref{eq:compression-comparisons} and
$M=1/50$. On $B_{\mathrm{high}}$ this is at most $0.1\norm{g}_2^2$.

\emph{C3: $|x| - \sqrt{30\ell} < \norm{v}_2 < \sqrt{1+(2+\frac{\varepsilon}{4})P}\,|x|$.}
Here $\mathrm{Sur} \le 2Px^2 + 2|x|\sqrt{30\ell}$, so the right-hand side of
\eqref{eq:app_need_star} is at most $x^2(2.06P + 2\sqrt{30\ell}/|x|) + 2.1P$.

Let $e := (\frac{v_1}{1+a^2}, v_2)/s_v$ with $s_v := \norm{(\frac{v_1}{1+a^2},
v_2)}_2 \ge \frac{|x| - \sqrt{30\ell}}{1+2P}$, and decompose $Z = Z_\parallel e +
Z_\perp e^\perp$. Then
\[
  q(v+Z) \;\le\; \norm{v}_2^2 + 2s_vZ_\parallel + \norm{Z}_2^2.
\]

\emph{C3a: $P^{-3/4} < |x| \le P^{-(1-\varepsilon/8)}$.} Take $\mathcal M_1 :=
\{Z_\parallel\in[-2,-1],\ |Z_\perp| \le 1\}$, which has probability $> 0.0927$. On
$\mathcal M_1$,
\[
  q(v+Z) \;\le\; x^2 - |x|\bigl(1.96 - 3P^{\varepsilon/8}\bigr) + 5
  \;\le\; x^2 - 1.9|x|
  \;\le\; x^2 - 23\ell.
\]
For these inequalities use $s_v\ge0.98|x|$ from its displayed lower
bound, $3\lambda^{-\varepsilon/8}+5\lambda^{-3/4}<0.06$, and
$23\ell\lambda^{-3/4}<1.9$. On either noise window for which
$q(Y')\le x^2-23\ell$, one has $w^2\ge
(1-\sqrt{2P(1+2P)})^2x^2\ge0.98x^2$.
The rectangle probability is $(\Phi(-1)-\Phi(-2))(2\Phi(1)-1)>0.0927$.
Hence $\mathrm{Loss}>0.09x^2$. The required loss divided by $x^2$ is at
most $4.16/\lambda+2\sqrt{30\ell}\,\lambda^{-3/4}<0.01$.

\emph{C3b: $P^{-(1-\varepsilon/8)} < |x| < r_\star$.} Take
\[
  \mathcal M_2 := \bigl\{Z_\parallel\in[-2\sqrt{2\ell},\
  -(1-\tfrac{\varepsilon}{5})\sqrt{2\ell}],\ |Z_\perp|\le 1\bigr\}.
\]
On $\mathcal M_2$, using $P|x| < (1-\frac{\varepsilon}{2})\sqrt{2\ell}$ and
$(1+\frac{\varepsilon}{8})(1-\frac{\varepsilon}{2}) \le 1 - \frac{3\varepsilon}{8}$,
\[
  q(v+Z) - x^2 + 23\ell
  \;\le\; 2|x|\sqrt{2\ell}\Bigl(-\frac{3\varepsilon}{8} + \frac{\varepsilon}{5} +
  2P\Bigr) + 46.5\ell + 1
  \;<\; 0.
\]
To check the strict sign, put $t=\sqrt{2\ell}$ and
$\alpha=1-\varepsilon/5$. By \eqref{eq:compression-comparisons},
$2/\lambda+(46.5\ell+1)/(2\lambda^{3/4}t)<\varepsilon/20$,
while $3\varepsilon/8-\varepsilon/5=7\varepsilon/40$.
For the probability, $[\alpha t,\alpha t+1/t]\subset[\alpha t,2t]$.
Independence and the Gaussian density give
\[
 \Pp(\mathcal M_2)\ge(2\Phi(1)-1)\frac{\varphi(\alpha t+1/t)}{t}
 =\frac{(2\Phi(1)-1)e^{-\alpha-1/(2t^2)}}{2\sqrt\pi}
       \frac{P^{\alpha^2}}{\sqrt\ell}
 \ge0.04\frac{P^{\alpha^2}}{\sqrt\ell},
\]
using $t\ge1$ and $2\Phi(1)-1>0.68$. Hence
$\mathrm{Loss}\ge0.039x^2P^{\alpha^2}/\sqrt\ell$. Set
$d=1-\varepsilon/8-\alpha^2=11\varepsilon/40-\varepsilon^2/25
\ge\varepsilon/4$. Since $|x|>\lambda^{1-\varepsilon/8}$, the required
loss divided by this lower bound is at most
\[
 \frac{(4.16+2\sqrt{30\ell})\sqrt\ell}{0.039}\lambda^{-d}
 \le 500(1+\ell)\lambda^{-\varepsilon/4}
 \le \lambda^{\varepsilon/1000-\varepsilon/4}<1.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ls_converse} ($1{:}2$)]
Let $\mu$ be aligned with $\mmse_{1:2}(\mu) < D_{\mathrm{lin},1:2}(P)$; otherwise
there is nothing to prove. Bound the seven terms as follows.
\begin{enumerate}
  \item $A_{\mathrm{core}}$: by Lemma~\ref{lem:app_mehler}(a) with the complement form
    and (c) with $(T,R) = (T_y, R_y)$, this term is at most
    \[
      6e^P\Psi(P,M)S_{A_{\mathrm{core}}} + Y_{\mathrm{core}}S_{A_{\mathrm{core}}^c}
      + \lambda^{-17}S_{A_{\mathrm{core}}},
    \]
    where $Y_{\mathrm{core}} := 6e^P\bigl(2\E[X^2\one_{A_{\mathrm{core}}^c}] +
    24P\mu(A_{\mathrm{core}}^c)\bigr)$ and $6e^P\Psi(P,\frac{1}{50}) \le 0.02$. For the outer integral,
    the coefficient from (c) is at most
    $16(1.3e^P)/(\varepsilon_2P)\,(1+T_y)^2 R_y^6 e^{-R_y^2/4}
    \le C_\varepsilon\lambda^{-18}\le\lambda^{-17}$,
    since $T_y^2=5\ell\lambda/8$ and $R_y^2=80\ell$.
  \item $A_{\mathrm{far}}$: by (a) with the direct form, this term is at most
    $\frac{1.3e^P}{\varepsilon_2P}\Psi_{\mathrm{far}}S_{A_{\mathrm{far}}}$, where
    \[
      \Psi_{\mathrm{far}} := 2\E\bigl[X^2(1+z)e^z\one_{\{|X|>T_y\}}\bigr] +
      8P\,\E\bigl[(3+7z+2z^2)e^z\one_{\{|X|>T_y\}}\bigr]
      \;\le\; e^{-\ell/(4P)}.
    \]
    To see the tail bound, retain the indicator on $|X|>T_y$ in the
    coefficient estimates in the proof of (a). The two integrands together
    are bounded by $100(1+X^4)e^{2M^2+4PX^2}$.
    Multiplication by $e^{0.42(X^2-T_y^2)}$ on this set gives
    $\Psi_{\mathrm{far}}\le10^5e^{-0.42T_y^2}$, using
    $0.42+4P\le0.425$ and the Gaussian moments above. Since
    $0.42T_y^2=(1/4+1/80)\ell\lambda$ and $\ell\lambda/80>\ln 10^5$,
    this proves the displayed estimate. The same bound $e^{-\ell\lambda/4}$
    holds for $\E[X^2\one_{\{|X|>T_y\}}]$ and $\Pp(|X|>T_y)$.
  \item $B_{\mathrm{low}}$: by (d), this term is at most
    $\frac{1.3e^P}{\varepsilon_2P}\cdot196P^{-3}e^{4P^{-3/2}}\frac{\mu(B)}{M^2}
    S_{B_{\mathrm{low}}}$.
  \item $B_{\mathrm{high}}$: by Lemma~\ref{lem:app_endpoint}, at most
    $\E[\one_{B_{\mathrm{high}}}((1-\kappa)\mathrm{pen} - \nu_\star\norm{G}_2^2)]$.
  \item The two $N^-$ terms are bounded by (d).
  \item The $N^+_{B_{\ge r_\star}}$ term is bounded as in
    Proposition~\ref{prop:app_boot}.
\end{enumerate}
For the core complement, $A_{\mathrm{core}}^c\subset
B\cup\{|x|>T_y\}$ and $\E[X^2\one_B]\le\sqrt{3\mu(B)}$ give
$Y_{\mathrm{core}}\le10^5(\sqrt{\kappa_\star}+e^{-\ell\lambda/4})$.
The coefficients that must be absorbed, including the reference kernel
restricted to $|x|<r_\star$, have the following upper bounds:
\[
\begin{array}{c|l}
 \text{term}&\text{coefficient}\rule{0pt}{2.2ex}\\ \hline
 S_{A_{\mathrm{core}}^c}
     &10^5(\sqrt{\kappa_\star}+e^{-\ell\lambda/4})\\
 S_{A_{\mathrm{far}}}&C_\varepsilon\lambda e^{-\ell\lambda/4}\\
 S_{B_{\mathrm{low}}}&C_\varepsilon\lambda^4\kappa_\star e^{4\lambda^{3/2}}\\
 S_B\quad (N^-,\ |x|<r_\star)&C_\varepsilon\lambda^5\kappa_\star e^{4\ell\lambda}
\end{array}
\]
For the last row use $4(r_\star+1)^4e^{2Pr_\star^2}\mu(B)/M^2$
from Lemma~\ref{lem:app_mehler}(d), multiplied by $1.3e^P/(\varepsilon_2P)$.
By \eqref{eq:common-kernel-scale} and $\ell\lambda/4\ge100\ell$,
every row is bounded by $\lambda^{-10}$. Their sum per unit of energy
is at most $4\lambda^{-10}<\nu_\star/2$. The core coefficient
$0.02+\lambda^{-17}$ is below $(1-\kappa)/(1+2P)^2$.
The same lower bound on the penalty coefficient exceeds $0.98$ on the
other sets, and $B_{\mathrm{high}}$ has the explicit margin $\nu_\star$.
Summing therefore gives
\[
  \int\frac{N_\beta^2}{p_\mu} \;\le\; (1-\kappa)\E[\mathrm{pen}(G)] + T_\star,
  \qquad
  T_\star := \frac{1.3}{\varepsilon_2P}\Bigl(2.4\bigl(r_\star + r_\star^{-1}\bigr)
  \varphi_1(r_\star) + 324e^Pr_\star^2e^{-(1-2P)r_\star^2}\Bigr).
\]
By the identity of Lemma~\ref{lem:ls_global_id}(a) and
Lemma~\ref{lem:app_book}(i), $D_{\mathrm{lin},1:2}(P) - \mmse_{1:2}(\mu) \le T_\star$.

Finally $1\le r_\star\le\sqrt{2\ell}\,\lambda$ and $1-2P\ge1/2$,
so $T_\star\le C_\varepsilon\lambda^3 e^{-r_\star^2/2}
\le\lambda^4 e^{-r_\star^2/2}$. Now
$r_\star^2/2=(1-\varepsilon+\varepsilon^2/4)\ell\lambda^2$ and
$\varepsilon^2\ell\lambda^2/4\ge4\ell$ by \eqref{eq:compression-comparisons}.
Thus $T_\star\le e^{-(1-\varepsilon)\ell/P^2}$ throughout the interval
in Theorem~\ref{thm:ls_converse}. Taking the supremum of the gain over $\mu$ proves the $1{:}2$
half of \eqref{eq:ls_converse}.
\end{proof}

\subsection{The \texorpdfstring{$2{:}1$}{2:1} Compression Converse and the Matching Constructions}
\label{app:2to1}
\label{app:sec3_5}

\begin{proof}[Proof of Theorem~\ref{thm:ls_converse} for $2{:}1$ compression]

Use the common threshold \eqref{eq:compression-cutoff} and the constants in
\eqref{eq:compression-comparisons}. In this proof $\lambda=1/P$ as in \eqref{eq:compression-cutoff},
and we reserve $H_b=10^6$ for the preliminary estimates. All bounds are
uniform over encoder couplings. When a numerical inequality below is
attributed to \eqref{eq:compression-comparisons}, it may also use the elementary
consequences $\lambda\ge e^{10^{15}}$ and $\varepsilon\ell\ge10^4\sqrt\ell$ of
\eqref{eq:compression-cutoff}.

\paragraph{1. The two radii.}
Apply the centering and source rotation of Lemma~\ref{lem:ls_global_id}(b).
Write $U=aX_1+G$, $a=\E[X_1U]\ge0$, $h=1+a^2$, $\beta=a/h$,
$S=\E G^2$, $\kappa=P-a^2$, and $s_0=\kappa-S\ge0$. Thus
$\E G=0$, $\E[\mathbf XG]=0$, and $\beta\le\sqrt P$.
For a source--input pair write $r=\|\mathbf x\|_2$, $s=|u|$, $g=u-ax_1$,
and $\mathbf w(\mathbf x,y)=\mathbf x-\beta y\mathbf e_1$. Put
$p(y)=\E\varphi(y-U)$ and $p_0(y)=(2\pi h)^{-1/2}e^{-y^2/(2h)}$.
Use $\mu$ for the aligned joint law and $N$ for the unrestricted difference below.
For a set $C$ of source--input pairs, let $S_C=\E[G^2\one_C]$ and define
\[
 N_C^+(y)=\int_C\mathbf w(\mathbf x,y)\varphi(y-u)\,d\mu,\qquad
 N_C^-(y)=\int_C\mathbf w(\mathbf x,y)\varphi(y-ax_1)\,d\mu,\qquad
 N_C=N_C^+-N_C^- .
\]
The unrestricted $N^-$ vanishes because $\beta y\mathbf e_1$ is the reference
posterior mean. The affine benchmark has trace distortion $1+1/(1+P)$.
The reference decoder has trace risk $1+1/h+\beta^2S$ under $\mu$, by
orthogonality of $G$ to $\mathbf X$ and independence of the channel noise.
Subtract the posterior-mean risk from the benchmark and use the projection
identity for the reference decoder to obtain
\begin{align}
 2\Delta_\mu
 &=\int_{\R}\frac{\|N(y)\|_2^2}{p(y)}\,dy-\mathcal P,\qquad
 \Delta_\mu=D_{\mathrm{lin},2:1}(P)-\mmse_{2:1}(\mu), \nonumber\\
 \mathcal P
 &=\frac{\kappa}{h(1+P)}+\beta^2 S
  =\left(\frac1h-\frac{\kappa}{h^2(1+P)}\right)S+
       \frac{s_0}{h(1+P)}
  \ \ge\ (1-\kappa)\frac S h+\frac{s_0}{(1+P)^2}.
 \label{eq:compression-master}
\end{align}
At each source--input pair the squared residual before adding noise has the
exact surplus
\begin{equation}
 \|\mathbf w(\mathbf x,u)\|_2^2-\frac{g^2}{h}
 =\frac{x_1^2}{h}+x_2^2-\frac{u^2}{h^2}
 =:\mathcal S(\mathbf x,u)\le r^2-\frac{s^2}{h^2}.
 \label{eq:compression-surplus}
\end{equation}
Averaging the squared residual at $u+Z$ adds $\beta^2$.
Thus $s=hr$ is the outermost possible zero-surplus amplitude, attained when
$x_1=0$. Comparing the Gaussian exponents in $p_0(y)$ and $\varphi_2(\mathbf x)$
places the output boundary at $|y|\simeq\sqrt h\,r$. The distance from $hr$ to
this boundary is
\[
 (h-\sqrt h)\,r=\bigl(a^2/2+O(a^4)\bigr)r .
\]
Step~4 shows that every encoder improving on the affine benchmark has
$a^2\in[P-\kappa_\star,P]$ with $\kappa_\star=e^{-1/(20001P^2)}$; the rigorous
drift bound \eqref{eq:compression-distance} in Step~5 uses only $a^2\le P$.
In expansion the zero-surplus amplitude is $\sqrt{1+a^2}\,r$ and the
reference output has unit variance along the idle channel. Along that axis
the gap is $(\sqrt{1+a^2}-1)r=(P+O(P^2))r$, since
$a^2=2P+O(e^{-1/(20001P^2)})$ by Corollary~\ref{cor:app_stages}.
To see the role of the gap, consider a pulse near the critical radius.
A noise excursion back into the reference bulk costs order $r^2$ on an
event whose probability must therefore be compared with the relative
surplus of order $P$. A unit Gaussian excursion of size $\sqrt{2\ell}$
has probability $P^{1+o(1)}$. Equating this noise scale with $Pr/2$ in
compression and $Pr$ in expansion gives the two leading radii
$2\sqrt{2\ell}/P$ and $\sqrt{2\ell}/P$. Step~5 proves the required
one-sided comparison with uniform error bounds.

\paragraph{2. Bounds on the output density and the small perturbations.}
Jensen applied to $\exp(yU-U^2/2)$ gives $p\ge e^{-P/2}\varphi$.
Write $p_C=\int_C\varphi(y-u)\,d\mu$ and $m(\delta)=\mu(|g|>\delta)$.
We also need the local bound
\begin{equation}
 \left.
 \begin{aligned}
 P&\le 1/10,\qquad m(\delta)\le e^{-6-PY^2},\\
 \delta(Y+2\sqrt P)+\delta^2/2&\le 4/5
 \end{aligned}
 \right\}\quad\Longrightarrow\quad
 p_{\{|g|\le\delta\}}(y)\ge p_0(y)/3\quad (|y|\le Y).
 \label{eq:compression-floor}
\end{equation}
Under the reference posterior $X_1$ is $N(\beta y,1/h)$ and $X_2$ retains
its independent standard Gaussian law. The strip $|x_1-\beta y|\le2$ has
posterior mass greater than $0.9544$. On this strip the posterior-to-prior
density ratio is at most $\sqrt h\,e^{P y^2+4}$, since
$x_1^2/2\le a^2y^2+4$. This bound also holds after appending the conditional
kernel of $U$ given $\mathbf X$. For $|g|\le\delta$ on the strip,
$\varphi(y-ax_1-g)/\varphi(y-ax_1)\ge e^{-4/5}$ because
$|y-ax_1|\le |y|/h+2a$. The retained fraction is at least
$e^{-4/5}(0.9544-\sqrt{1.1}\,e^{-2})>0.36>1/3$.

Fix $M=10^{-8}$, $c_A=10^{-3}$, $A=\{|g|\le M\}$, $B=A^c$, and $b=\mu(B)$.
A single weighted estimate for $N_A$ works at all four radii below.
Let $J_y(v)=\varphi(y-v)/\varphi(y)$, $\tau=\sqrt P|X_1|+M$, and
let $Y_0$ be an independent standard Gaussian. The derivative $J_y'(0)=y$
and the formula for $J_y''$ give on $A$
\[
 |J_y(u)-J_y(ax_1)-gy|
 \le |g|\tau\bigl((|y|+\tau)^2+1\bigr)e^{\tau|y|}.
\]
There are two linear terms in $N_A/\varphi$, namely
$y\E[\mathbf XG\one_A]$ and $-\beta y^2\mathbf e_1\E[G\one_A]$.
Each expectation is the negative of its counterpart on $B$. Using
$\E r^4=8$, Cauchy--Schwarz on $B$ for these two terms, and on $A$ for
the remainder, gives
\begin{align}
 \int(1+y^2)\frac{\|N_A\|_2^2}{\varphi}\,dy
 &\le 3F(P) S_A+(12\sqrt{8b}+54Pb)S_B, \label{eq:compression-core}\\
 F(P)&=\E\!\left[(1+Y_0^2)(\|\mathbf X\|_2+\sqrt P|Y_0|)^2
 \tau^2\bigl((|Y_0|+\tau)^2+1\bigr)^2e^{2\tau|Y_0|}\right]. \nonumber
\end{align}
Here $12=3\E[(1+Y_0^2)Y_0^2]$ and $54=3\E[(1+Y_0^2)Y_0^4]$.
Here is an explicit estimate of $F(P)$. Set $q=\sqrt P\le M^2$ and
$\xi=\|\mathbf X\|_2^2+Y_0^2\sim\chi^2_3$. Cauchy--Schwarz gives
$(\|\mathbf X\|_2+q|Y_0|)^2\le2\xi$. Further,
$\tau^2\le2M^2(1+M^2\xi)$, $(|Y_0|+\tau)^2+1\le3(1+\xi)$, and
$2\tau|Y_0|\le M+(q+M)\xi$. Using $1+M^2\xi\le e^{M^2\xi}$ and
$q+M+M^2\le1/100$ gives
\[
 F(P)\le36e^M M^2\E[\xi(1+\xi)^3e^{\xi/100}]
 \le36e^M M^2(3+45+315+945)(50/49)^{11/2}<10^{-11}.
\]
The last estimate uses the first four moments of $\chi^2_3$.
Exponential tilting multiplies its $k$th moment by
$(50/49)^{3/2+k}$ for $1\le k\le4$. This controls both source
coordinates for every coupling at the stated cutoff.

\paragraph{3. A common decomposition for the four radii.}
Choose $1\le H<R$ and $0<\omega\le10^{-3}$. Set
\[
 B_0=B\cap\{r\le H,\ s\le2H\},\quad
 B_T=B\cap\{r\ge R,\ s\le2r\},\quad B_1=B\setminus(B_0\cup B_T).
\]
Split $N$ into $N_A,N_{B_0},N_{B_1}^+,N_{B_T}^+$ and the two negative
reference terms on $B\setminus B_0$, split at $r=R$. Give these terms weights
$c_A/(1+y^2),\omega,1,\omega,\omega,\omega$, respectively. Their sum is
$W(y)=1+4\omega+c_A/(1+y^2)\le1.01$. Weighted Cauchy--Schwarz bounds the
integral of $\|N\|_2^2/p$ by the sum of the six integrals with factors
$W/w_j$ as in Lemma~\ref{lem:app_book}(iv); its pointwise
Cauchy--Schwarz argument applies verbatim to the $\R^2$-valued $N$. Suppose that on $B_1$
the contribution of $N_{B_1}^+$ is bounded, after integration, by
$\int_{B_1}[(1-\kappa)g^2/h-\theta g^2]\,d\mu$. Then
\begin{align}
 \int\frac{\|N\|_2^2}{p}\,dy
 &\le \tfrac1{10}S_A+X_R S_B+
       \int_{B_1}\left[(1-\kappa)g^2/h-\theta g^2\right]d\mu+T_R,
 \label{eq:compression-sum}\\
 X_R&=10^6\sqrt b+
 \frac{100b}{M^2\omega}\left[(H+1)^2 e^{4H^2}+
                                  (R+1)^2e^{PR^2}\right],\qquad
 T_R=\frac{200}{\omega}(R^2+2)^2e^{-R^2/2}. \nonumber
\end{align}
To check the constants, use $W e^{P/2}\le1.02$ since $P\le10^{-6}$.
For $N_A$, multiply \eqref{eq:compression-core} by $1.02/c_A$.
For either remaining kernel with shift $v$ use Minkowski's inequality and
the exact identity
\[
 \int\|\mathbf w(\mathbf x,y)\|_2^2 J_y(v)^2\varphi(y)\,dy
 =e^{v^2}\bigl(\|\mathbf x-2\beta v\mathbf e_1\|_2^2+\beta^2\bigr).
\]
On $B_0$ each kernel norm is at most $(2H+2)e^{2H^2}$ per unit mass, so
the squared norm of the difference is at most $16(H+1)^2e^{4H^2}\mu(B_0)^2$.
For the reference kernel on $r<R$ the corresponding norm per unit mass is
at most $(2R+1)e^{PR^2/2}$. For $C\subset B$ one has
$\mu(C)^2\le b S_C/M^2$. For the reference kernel on $r\ge R$, integrate
$(2r+1)e^{Pr^2/2}$ against the radial density $r e^{-r^2/2}$. Using
$2r+1\le3r^2$ for $r\ge1$ bounds the norm by
$10(R^2+2)e^{-(1-P)R^2/2}$, by direct integration. Its square times
$1.02/\omega$ fits in $T_R$ since $P<1/2$. Finally $p\ge p_{B_T}$ and
Cauchy--Schwarz bound the positive tail by
$(1.01/\omega)\E[2r^2\one_{\{r\ge R\}}]$ since $s\le2r$ on $B_T$.
Here $\E[r^2\one_{\{r\ge R\}}]=(R^2+2)e^{-R^2/2}$, leaving room for
both tail terms in the displayed $T_R$.

It remains to control the term with weight one. Assume $p_A\ge p_0/3$ on
$|y|\le4R$. For positive $L(y),\eta(y)$ set
\[
 \Omega(\mathbf x)=\{y:p_0(y)<L(y)(1+r^8)\varphi_2(\mathbf x)\},\qquad
 \mathcal V(\mathbf x)=\{y:|y|>4R\}\cup\Omega(\mathbf x).
\]
Write $y'=u+Z$ and $V_{y'}=\{y'\in\mathcal V(\mathbf x)\}$.
The contribution of $N_{B_1}^+$
is at most $\int_{B_1}\Gamma\,d\mu$, where
\begin{align}
 \Gamma &=
 \E_Z\!\left[ W(y')(1+\eta(y'))\|\mathbf w(\mathbf x,y')\|_2^2\one_{V_{y'}}\right]+\mathcal D,
 \label{eq:compression-decouple}\\
 \mathcal D&=12\,\E_Z\!\left[
 \frac{W(y')(1+\eta(y')^{-1})}{L(y')(1+r^4)}\|\mathbf w(\mathbf x,y')\|_2^2
 \right]. \nonumber
\end{align}
Indeed, on the outer region use $p\ge p_{B_1}$. On the inner region separate
the two parts for $y\in\Omega(\mathbf x)$ and $y\notin\Omega(\mathbf x)$
with weights $1+\eta$ and $1+\eta^{-1}$. The former uses $p\ge p_{B_1}$.
For the latter use $p\ge p_0/3$, $\varphi(y-u)^2\le\varphi(y-u)/\sqrt{2\pi}$
and Cauchy--Schwarz with weight $1+r^4$. On the latter set,
$\varphi_2(\mathbf x)\le p_0(y)/[L(y)(1+r^8)]$ and
$(1+r^4)^2\le2(1+r^8)$. Hence
\[
 \int_{\{(\mathbf x,u):y\notin\Omega(\mathbf x)\}}(1+r^4)\,d\mu
 \le\frac{2p_0(y)}{L(y)}\int_{\R^2}\frac{d\mathbf x}{1+r^4}
 =\frac{\pi^2 p_0(y)}{L(y)} .
\]
The coefficient is $3\pi^2/\sqrt{2\pi}<12$. This argument uses only the
source marginal and thus permits a randomized conditional input.

\paragraph{4. The three preliminary bounds on $\kappa$.}
Take $H=H_b=10^6$, $P\le10^{-6}$, $PR\le1/100$, $\omega R\le1/100$ and
$\theta=1/(100R)$. Use $L(y)=10^{30}(1+y^2)^2$ and
$\eta(y)=c_A/(1+y^2)$. On $y\in\Omega(\mathbf x)$, taking logarithms gives
\begin{equation}
 \frac{y^2}{h}>r^2-2\ln L(y)-2\ln(1+r^8)+\ln(2\pi/h).
 \label{eq:compression-geometry}
\end{equation}
For $r\ge H$ this implies $|y|>r-1$. Indeed if $|y|\le r-1$ then
$2r-1<60\ln10+4\ln(1+r^2)+2\ln(1+r^8)$, which fails at $10^6$ and
continues to fail since the derivative of the right side is at most $24/r$.
Put $J=\E_Z\|\mathbf w(\mathbf x,u+Z)\|_2^2$. Then
$\mathcal D\le2\cdot10^{-26}J/(1+r^4)$ by \eqref{eq:compression-decouple}.

We verify $\Gamma\le(1-\kappa)g^2/h-\theta g^2$ on $B_1$. First,
if $s>2\max(H,r)$, then $|g|\ge(1-\sqrt P/2)s$ and
$J\le(1/2+\sqrt P)^2s^2+P$. The global coefficient on $J$ in
\eqref{eq:compression-decouple} is less than $1.03$, so $\Gamma<0.3g^2$.
The remaining points have $H<r<R$, $s\le2r$. There
$J\le1.01r^2$ and $g^2\le4.01r^2$. On $V_{y'}$ the coefficient
$W(1+\eta)$ is at most $1+5\omega+0.01/r^2$, since $|y'|>r-1$.
If $\mathcal E$ is any event within $V_{y'}^c$, set
$\mathcal L=\E_Z[\|\mathbf w(\mathbf x,y')\|_2^2\one_{\mathcal E}]$.
Using $J=g^2/h+\mathcal S+\beta^2$, a sufficient condition is
\begin{equation}
 \mathcal L\ge \mathcal S+\beta^2+(5\omega+0.01/r^2)J+
                        \kappa g^2/h+\theta g^2+\mathcal D .
 \label{eq:compression-boot-loss}
\end{equation}
Three ranges exhaust this corridor.
\begin{itemize}
 \item If $s\ge r+1$, then
 $\mathcal S\le r^2-(1-2P)(r+1)^2\le-1.97r$ since $Pr\le0.01$.
 The terms in \eqref{eq:compression-boot-loss} after $\mathcal S$ are at most
 $5.05\omega r^2+4.01(P+\theta)r^2+0.02<0.14r$. Take $\mathcal L=0$.
 \item If $(1-10^{-4})r\le s<r+1$, then
 $\mathcal S\le(2\cdot10^{-4}+2P)r^2$. The right side of
 \eqref{eq:compression-boot-loss} is less than $0.00022r^2$, using
 $\omega,\theta\le0.01/R$ and $R>10^6$.
 On $\sgn(u)Z\in[-3.2,-3]$ one has $0<s+\sgn(u)Z\le r-2$, so this
 event lies in $V_{y'}^c$. Its probability is at least
 $0.2\varphi(3.2)>0.00047$ and the squared residual there is at least
 $(r-\sqrt P(2r+4))^2>0.99r^2$. This supplies the required loss.
 \item If $s<(1-10^{-4})r$, then $V_{y'}$ requires $|Z|>10^{-4}r-1$.
 The fourth-moment bound
 $(\E_Z\|\mathbf w\|_2^4)^{1/4}\le r+\sqrt P(s+3^{1/4})$ and
 $\Pp(|Z|>\zeta)\le2e^{-\zeta^2/2}$ give
 $\Gamma\le3r^2 e^{-(10^{-4}r-1)^2/4}+\mathcal D$.
 The first term decreases for $r\ge10^6$ and at $10^6$ is less than
 $M^2/20$. The second is also less than $M^2/20$, so $\Gamma<0.1g^2$.
\end{itemize}
The direct bounds $0.3g^2$ and $0.1g^2$ both suffice because
$(1-\kappa)/h-\theta>0.98$ for these parameters.

If $X_R\le\theta/2$, \eqref{eq:compression-sum} now yields an upper bound
$(1-\kappa)S/h-(\theta/2)S+T_R$. Indeed, $S_A,S_{B_0},S_{B_T}$ have
at least this much unused penalty since $(1-\kappa)/h>0.99$.
For $\Delta_\mu>0$, \eqref{eq:compression-master} therefore gives
\begin{equation}
 \tfrac12\theta S+s_0/(1+P)^2<T_R,\qquad
 \kappa=S+s_0\le(2/\theta+2)T_R . \label{eq:compression-bootstrap}
\end{equation}
Use the following three choices successively. Here $K$ is the incoming upper
bound on $\kappa$, so $b\le K/M^2$ and $m(\delta)\le K/\delta^2$.
\[
\begin{array}{c|c|c|c|c}
 R & \omega &\delta& K&\text{bound from \eqref{eq:compression-bootstrap}}\\ \hline
 \sqrt{20\ell}&P^{1/2}&P^{1/3}&P&P^9\\
 1/(10\sqrt P)&P^{3/4}&P&P^9&e^{-1/(201P)}\\
 1/(100P)&P^{5/4}&P^2&e^{-1/(201P)}&e^{-1/(20001P^2)}
\end{array}
\]
We check the three rows at \eqref{eq:compression-cutoff}.
The first radius exceeds $H_b$ since $20\ell>10^{12}$. The next two
radii are larger. In the first row $\omega R=\sqrt{20\ell/\lambda}$, in the
second it is $\lambda^{-1/4}/10$, and in the third it is $\lambda^{-1/4}/100$.
All are at most $0.01$ by \eqref{eq:compression-comparisons}.
Likewise $PR$ equals $\sqrt{20\ell}/\lambda$, $\lambda^{-1/2}/10$ and $1/100$.
Each $\omega\le10^{-3}$ and each $\delta\le M$.

For the density floor take $Y=4R$. In row order, the two sides of the
required inequality $-\ln(K/\delta^2)\ge6+PY^2$ are
\[
 (\ell/3,\,6+320\ell/\lambda),\qquad(7\ell,\,6.16),\qquad
 (\lambda/201-4\ell,\,6+0.0016\lambda).
\]
For the last pair use $1/201-0.0016>1/400$ and $\lambda/400>6+4\ell$.
The shift $\delta(4R+2\sqrt P)+\delta^2/2$ is at most
$(4\sqrt{20\ell}+3)\lambda^{-1/3}$, $4\lambda^{-1/2}$ and $4\lambda^{-1}$,
respectively. Each is below $4/5$ by \eqref{eq:compression-comparisons}.

For clarity, the following are upper bounds before the last absorption in
each row. Put $U_R=(2/\theta+2)T_R$.
\[
\begin{array}{c|cc}
 R & RX_R/C_H & U_R/C_H \\ \hline
 \sqrt{20\ell} & \lambda^{-1/2} & \lambda^{-19/2} \\
 \lambda^{1/2}/10 & \lambda^{-4} & \lambda^4 e^{-\lambda/200} \\
 \lambda/100 & \lambda^5 e^{-\lambda/402} & \lambda^7 e^{-\lambda^2/20000}
\end{array}
\]
To obtain the middle column, substitute $b\le K/M^2$ in
\eqref{eq:compression-sum}. The two coefficients become
$10^{14}\sqrt K$ and $10^{34}K/\omega$. The exponent $PR^2$ in the
second kernel is $20\ell/\lambda\le1$, $1/100$, or $\lambda/10000$.
In the last row $1/201-1/10000>1/402$.
The last column follows from
$U_R\le4\cdot10^5 R^5\omega^{-1}e^{-R^2/2}$ for $R\ge1$.
In both columns $C_H$ absorbs $e^{4H_b^2}$ and the numerical and
logarithmic factors; the factor $(H_b+1)^2<10^{13}$ is absorbed by
$(1+\ell)^{10}\ge10^{150}$.

Now $C_H\le \lambda^{1/100}$. In particular $RX_R\le1/200$ in every row
(use $\lambda/402>6\ell$ in the third), giving $X_R\le\theta/2$.
For $U_R$, the exponent slack is $\ell/2$ in the first row,
$\lambda/40200>5\ell$ in the second, and
$\lambda^2/(20000\cdot20001)>8\ell$ in the third.
Thus \eqref{eq:compression-bootstrap} gives successively
$\kappa\le P^9$, $\kappa\le e^{-1/(201P)}$, and
$\kappa\le\kappa_\star:=e^{-1/(20001P^2)}$ for every improving coupling.

\paragraph{5. The final radius and the exponent.}
Set $t=\sqrt{2\ell}$ and take
\[
 H=P^{-3/4},\qquad R=2(1-\varepsilon/8)t/P,\qquad
 \omega=\varepsilon P/400,\quad \nu=\varepsilon P/200,\quad
 \eta(y)=\omega,\quad L(y)=P^{-3}.
\]
Consider a coupling with $\Delta_\mu>0$. Use \eqref{eq:common-kernel-scale}.
For $Y=4R$ and $\delta=P^2$, we have $PY^2\le128\ell \lambda$ and hence
$-\ln(\kappa_\star \lambda^4)=\lambda^2/20001-4\ell\ge6+PY^2$.
Also $\delta(Y+2\sqrt P)+\delta^2/2\le 8\sqrt{2\ell}/\lambda+3/\lambda^2<4/5$.
Thus \eqref{eq:compression-floor} applies. To bound $X_R$,
use $4H^2=4\lambda^{3/2}$, $PR^2\le8\ell \lambda$,
$(H+1)^2\le4\lambda^2$, and $(R+1)^2\le18(1+\ell)\lambda^2$. Substitution in
\eqref{eq:compression-sum} with $b\le\kappa_\star/M^2$ yields
\[
 X_R\le C_\varepsilon \lambda^3 e^{-\lambda^2/40002}\le \lambda^{-90}
       \le\varepsilon/(400\lambda)=\nu/2 .
\]

We prove the bound on $B_1$ with $\theta=\nu$. For $s>2\max(H,r)$ the
large-input estimate of Step~4 applies again: now the coefficient on $J$
is at most $1.01(1+\omega)+25P^3/\omega<1.03$. Hence $\Gamma<0.3g^2$.
It remains to consider $H<r<R$ and $s\le2r$. Here $J\le1.01r^2$ and
$g^2\le4.01r^2$. Since
$2\ln(1+R^8)\le16\ell+8\ln(2\ell)+18\ln2\le17\ell$ and $2\ln L=6\ell$,
\eqref{eq:compression-geometry} gives
\[
 y\in\Omega(\mathbf x)\quad\Longrightarrow\quad y^2/h>r^2-23\ell.
\]
Thus $[-b_r,b_r]$ lies in the complement of $\mathcal V(\mathbf x)$, where
$b_r=\sqrt{h(r^2-23\ell)}\le2r<4R$. In particular $b_r\ge r-23\ell/r
\ge r-0.1$ since $23\ell \lambda^{-3/4}<0.1$. On $V_{y'}$,
$W(1+\omega)\le1+7\omega$ because
$c_A/(1+y'^2)\le4c_A \lambda^{-3/2}\le\omega$ by \eqref{eq:compression-comparisons}. On the whole corridor,
$\mathcal D\le25 P^3 J/[\omega(1+r^4)]$. For any event on which $|u+Z|\le b_r$,
define $\mathcal L$ as in Step~4. A sufficient condition for
$\Gamma\le (1-\kappa)g^2/h-\nu g^2$ is
\begin{equation}
 \mathcal L\ge \mathcal S+\beta^2+7\omega J+\kappa g^2/h+\nu g^2+\mathcal D .
 \label{eq:compression-final-loss}
\end{equation}
In units of $\varepsilon P r^2$, $7\omega J+\nu g^2$ contributes at most
$7(1.01)/400+4.01/200<0.038$. In the same units the sum of
$\beta^2$, $\kappa g^2/h$ and $\mathcal D$ is at most
\[
 \lambda^{-3/2}/\varepsilon+4.01\lambda^{-99}/\varepsilon
       +10400\lambda^{-4}/\varepsilon^2<0.012 .
\]
Here $r>\lambda^{3/4}$, $\kappa_\star\le \lambda^{-100}$, and
$\mathcal D\le10400\lambda^{-2}/(\varepsilon r^2)$. The strict inequality follows
from \eqref{eq:compression-comparisons}. This accounts for the full
allowance of $0.05\varepsilon P r^2$ after $\mathcal S$.

\emph{Large and small amplitudes.}
If $s\ge h\sqrt{1+\varepsilon P/16}\,r$, \eqref{eq:compression-surplus}
gives $\mathcal S\le-\varepsilon P r^2/16$, so zero loss suffices.
If $s\le r-\sqrt{30\ell}$, then $V_{y'}$ requires
$|Z|\ge\sqrt{30\ell}-0.1$. The fourth-moment calculation of Step~4 gives
\[
 \Gamma\le3r^2\exp[-(\sqrt{30\ell}-0.1)^2/4]+\mathcal D
 \le24\ell \lambda^{-5}+10400\lambda^{-7/2}/\varepsilon<M^2/10 .
\]
Here $(\sqrt{30\ell}-0.1)^2/4\ge7\ell$, $R^2\le8\ell \lambda^2$,
and the last inequality follows from \eqref{eq:compression-comparisons}.
Since $|g|>M$ on $B_1$, this gives $\Gamma<0.1g^2$.
Both direct bounds suffice because $(1-\kappa)/h-\nu>0.98$.

\emph{Intermediate amplitudes.}
Now $r-\sqrt{30\ell}<s<h\sqrt{1+\varepsilon P/16}\,r$.
Using $h^{-2}\ge1-2P$ in \eqref{eq:compression-surplus} bounds
$\mathcal S$ by $2Pr^2+2r\sqrt{30\ell}$, so it suffices to supply loss
$3Pr^2+2r\sqrt{30\ell}$. The signed distance to the interval in which
this loss can be counted satisfies
\begin{align}
 s-b_r
 &\le (h\sqrt{1+\varepsilon P/16}-\sqrt h)r+46\ell/r \nonumber\\
 &\le (1/2+\varepsilon/32+2P)Pr+46\ell/r .
 \label{eq:compression-distance}
\end{align}
Indeed, $\sqrt h\,(r-\sqrt{r^2-23\ell})\le46\ell/r$ by rationalization.
Also $h-\sqrt h\le a^2/2+a^4/8$ by Taylor's theorem, and
$\sqrt{1+\varepsilon P/16}\le1+\varepsilon P/32$. This is where the
coefficient $1/2$ in the compression drift enters the converse.

If $r\le P^{-1+\varepsilon/40}$, the right side of
\eqref{eq:compression-distance} is at most
$0.6\lambda^{-\varepsilon/40}+46\ell \lambda^{-3/4}<1/2$ by
\eqref{eq:compression-comparisons}.
On $\sgn(u)Z\in[-2,-1]$ we have $0<s+\sgn(u)Z\le b_r$,
since $s>H-\sqrt{30\ell}>2t+2$. The event has probability at least
$\varphi(2)>0.05$, and $\|\mathbf w\|_2^2\ge(r-2\sqrt P\,r)^2
\ge0.99r^2$ there. This supplies more than $0.049r^2$, whereas the
required loss divided by $r^2$ is at most
$3/\lambda+2\sqrt{30\ell}\,\lambda^{-3/4}<0.049$.

If $P^{-1+\varepsilon/40}<r<R$, divide \eqref{eq:compression-distance}
by $t$ and use the definition of $R$ to obtain
\[
 \frac{s-b_r}{t}\le(1-\varepsilon/8)(1+\varepsilon/16+4P)
 +\frac{46\ell}{rt}\le1-\varepsilon/16+4/\lambda+46\ell \lambda^{-3/4}
 \le\alpha,\qquad \alpha=1-\varepsilon/20.
\]
Indeed $4/\lambda+46\ell \lambda^{-3/4}\le\varepsilon/80$ by
\eqref{eq:compression-comparisons}.
On $\sgn(u)Z\in[-2t,-\alpha t]$ we again have
$0<s+\sgn(u)Z\le b_r$ and $\|\mathbf w\|_2^2\ge0.99r^2$.
The interval $[\alpha t,\alpha t+1/t]$ lies in $[\alpha t,2t]$ since $t\ge1$.
By monotonicity and symmetry of the Gaussian density the event has probability
at least
\[
 \frac{\varphi(\alpha t+1/t)}{t}
 =\frac{e^{-\alpha-1/(2t^2)}}{\sqrt{2\pi}}\,\frac{P^{\alpha^2}}{t}
 \ge0.05\,\frac{P^{\alpha^2}}{t}.
\]
Thus $\mathcal L\ge0.049r^2 P^{\alpha^2}/t$. Set
$d=1-\varepsilon/40-\alpha^2=3\varepsilon/40-\varepsilon^2/400
\ge\varepsilon/16$. The required loss divided by this lower bound is at most
\[
 \frac{(3+2\sqrt{30\ell})\sqrt{2\ell}}{0.049}\,\lambda^{-d}
 \le 500(1+\ell)\lambda^{-\varepsilon/16}
 \le \lambda^{\varepsilon/1000-\varepsilon/16}<1 .
\]
Here $r>\lambda^{1-\varepsilon/40}$ gives
$(3Pr^2+2r\sqrt{30\ell})/r^2\le(3+2\sqrt{30\ell})\lambda^{-1+\varepsilon/40}$.
The last comparison uses
\eqref{eq:compression-comparisons}. This proves
\eqref{eq:compression-final-loss} throughout the remaining range.

By \eqref{eq:compression-sum} with $X_R\le\nu/2$ and
\eqref{eq:compression-master}, $2\Delta_\mu\le T_R$. Therefore
\[
 \Delta_\mu\le\frac{100}{\omega}(R^2+2)^2e^{-R^2/2},\qquad
 \frac{R^2}{2}
 =4(1-\varepsilon/8)^2\frac{\ell}{P^2}
 =\left(4-\varepsilon+\frac{\varepsilon^2}{16}\right)\frac{\ell}{P^2}.
\]
Since $R^2+2\le10(1+\ell)\lambda^2$, the prefactor is at most
$C_\varepsilon \lambda^5\le \lambda^6$. Its logarithm is at most $6\ell$,
which the slack $\varepsilon^2\ell \lambda^2/16$ absorbs because
$\varepsilon \lambda\ge10$. Taking the supremum over
couplings gives the compression bound in \eqref{eq:ls_converse}.
As $\varepsilon\downarrow0$, the converse gives a lower limit of at least
$4$ for the normalized log inverse gain in \eqref{eq:ls_exact_limits}.
The nullspace construction below gives the matching upper limit. Thus the
factor $4$ comes from squaring the doubled radius in the Gaussian source
tail. The conversion from trace distortion to per-symbol distortion
contributes only the prefactor $1/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ls_constructive} and Corollary~\ref{cor:ls_tangency}]
Write $L=\ln(1/P)$ and $c_P=1/L$. For expansion, abbreviate $t=t_P$,
$K=\sqrt{1-c_PP}\,t$ and use the notation of Proposition~\ref{prop:step_cert}.
Choose the threshold that requires posterior log-odds at least $2L$ for the
event $X>t$,
\[
  \theta(w)=\frac K2+\frac{2L+\ln(\Phi(\tau(w))/Q(\tau(w)))}{K}.
\]
On the window $w=\rho t+\sigma z$, $|z|\le\sqrt{6L}$, we have
$\tau=\sigma t-\rho z=\sigma t(1+O(P^{3/2}))$. The Gaussian tail estimate
$\ln(\Phi(\tau)/Q(\tau))=\tau^2/2+O(\ln t)$ and
$\sigma^2=(1+2P-K^2Q(t))^{-1}$ give $K-\theta=(1+o(1))Pt$ uniformly.
Consequently the detection probability $p_1=Q(\theta-K)$ is
$1-o(c_PP)$. For $q=Q(\tau)$ and $p_0=Q(\theta)$ the likelihood ratio
on the detection event gives $(1-q)p_0\le e^{-2L}q p_1$.
Since $q<1/2$ on the window, both the false-alarm term in the denominator
of \eqref{eq:step_1d_lb} and the relative loss $p_0/p_1$ are controlled
by $P^2$. Using $\varphi(\tau)\ge\tau q$, the integrand is therefore at
least $\sigma^4t^2 q\varphi(w)(1-o(c_PP))$ there.

The integral of $q\varphi(w)$ over the window is
$Q(t)(1-o(c_PP))$. Indeed, conditional on $X>t$ we may write
$W=\rho X+\sigma Z'$ with $Z'$ an independent standard Gaussian.
The conditional probability of $X>t+1$ is at most $e^{-t}$, and for
$t<X\le t+1$ the probability of leaving the window is at most
$2Q(\sqrt{6L}-\rho/\sigma)=P^{3+o(1)}$. By Proposition~\ref{prop:step_cert},
$D(f_t)\le\frac{1}{1+\Pi}-G_{\mathrm{step}}$, and
$\frac{1}{1+\Pi}-\frac{1}{1+2P}=G_{\mathrm{need}}:=\frac{K^2Q(t)}{(1+\Pi)(1+2P)}$,
so $D_{\mathrm{lin},1:2}(P)-D(f_t)\ge G_{\mathrm{step}}-G_{\mathrm{need}}$.
Since $\sigma^2\ge 1/(1+2P)$, the linear distortion cost obeys
$G_{\mathrm{need}}\le(1-c_PP)\sigma^4 t^2Q(t)$. Subtraction leaves a
gain of at least $c_PP\sigma^4t^2Q(t)/3$ for small $P$.

For compression let $a=a_P$, $q_a=2Q(a)$, $\varepsilon_P=q_aR_P^2$ and
$\omega_P=R_P-\tau_P$. The chosen parameters give
$\omega_P=(1+o(1))\sqrt{2(1+\varepsilon/6)L}$, hence
$Q(\omega_P)=o(c_PP)$. In the notation of \eqref{eq:m2_lb_exact},
$\alpha_a^2\le P$ and $u_a\ge\sqrt{a^2+4L}$, so
$Q(u_a)=O(q_aP^2)$. Mills' bounds now give
\[
  M_{2,\mathrm{lb}}\ge a^2q_a(1-o(c_PP)),\qquad
  L_1\le \frac{\varepsilon_P}{(1+P)^2}(1+o(c_PP)).
\]
For the second estimate, substitute $\eta_a=O(a^2q_aP^2)$ and
$\delta_a=O(\varepsilon_P Q(\omega_P))$ into \eqref{eq:l1_exact}.
Since $a^2q_a=\varepsilon_P/[(1+P)^2(1-c_PP)]$, the per-symbol gain is
at least $c_PP\varepsilon_P/[4(1+P)^2]$ for small $P$.

The exponents follow from $t^2/2=(1+\varepsilon/2)L/P^2$ and
$a^2/2=(4+2\varepsilon/3)L/P^2$, using the Gaussian tail asymptotics.
For each fixed $P$, Hermite projections converge to the constructed encoder
in $L^2$ and respect the power constraint. Their graph measures converge
weakly, so Lemma~\ref{lem:weak_star_compact} gives convergence of their
distortions. A sufficiently high degree retains at least half of the gain,
which leaves both logarithmic exponents unchanged.
Finally, since $\frac{\ln(1/P)}{P^2} \gg \frac{C}{P} \gg N\ln\frac{1}{P}$ as
$P\downarrow 0$ for every $C > 0$ and $N \ge 1$, Corollary~\ref{cor:ls_tangency}
follows immediately from \eqref{eq:ls_exact_limits}.
\end{proof}

\section{Proofs for Section~\ref{sec:spectral_cap}: Local Theory and Capacity Saturation}
\label{app:sec4}

\subsection{Expansions along Regular Encoder Paths}
\label{app:sec4_0}

The local expansions of Section~\ref{sec:spectral_cap} are computed at a linear
code, where all posterior quantities are Gaussian. The following lemma shows
that these computations give genuine Taylor expansions of the distortion, with
the stated remainders, and that the projections onto finitely many polynomial
modes used in the proofs below lose only higher-order terms.

\begin{lemma}[Expansion of the MMSE along Regular Encoder Paths]
\label{lem:path_smooth}
Let $\mathbf X\sim\mathcal N(0,R_{\mathbf X})$ on $\R^m$ and $\mathbf Z\sim\mathcal
N(0,I_n)$ be independent, let $K\ge1$ and $t_0>0$, and let $f_t:\R^m\to\R^n$
($|t|<t_0$) be Borel maps such that $t\mapsto f_t(\mathbf x)$ is $C^K$ for every
$\mathbf x$ and, for some $C,q\ge0$,
\begin{equation}\label{eq:path_growth}
  \norm{\partial_t^j f_t(\mathbf x)}_2\le C(1+\norm{\mathbf x}_2)^q
  \qquad(0\le j\le K,\ |t|<t_0,\ \mathbf x\in\R^m).
\end{equation}
Write $\mathbf Y_t=f_t(\mathbf X)+\mathbf Z$, $p_t$ for its density,
$\hat{\mathbf X}_t(\mathbf y)=\E[\mathbf X\mid\mathbf Y_t=\mathbf y]$, and
$\mmse(t)=\E\norm{\mathbf X-\hat{\mathbf X}_t(\mathbf Y_t)}_2^2$. Fix $0<t_1<t_0$.
\begin{enumerate}
  \item[\textup{(a)}] There is $C_1$ such that, for $|t|\le t_1$,
  \[
    \Bigl|\mmse(t)-\mmse(0)+\sum_{j=1}^{K-1}\frac{t^j}{j!}\int_{\R^n}
    \partial_t^j\bigl[p_t\norm{\hat{\mathbf X}_t}_2^2\bigr]_{t=0}\,d\mathbf y\Bigr|
    \le C_1|t|^K .
  \]
  If $f_{-t}=Q\circ f_t$ for an orthogonal $Q$ on $\R^n$, or $f_{-t}=f_t\circ S$ for an
  orthogonal $S$ on $\R^m$ with $SR_{\mathbf X}S^\top=R_{\mathbf X}$, then $\mmse$ is
  even and the odd-order terms vanish.
  \item[\textup{(b)}] Suppose in addition that $f_0$ is affine and each
  $\partial_t^jf_t|_{t=0}$ ($j\le K$) is a polynomial. Then
  $\partial_t^i\hat{\mathbf X}_t|_{t=0}$ is a polynomial in $\mathbf y$ for every $i\le K$. If $V$ is a
  finite-dimensional space of polynomial decoders containing these derivatives for
  $0\le i<r$, where $2r\le K$, then
  $D_V(t):=\min_{\mathbf q\in V}\E\norm{\mathbf X-\mathbf q(\mathbf Y_t)}_2^2$ satisfies
  $0\le D_V(t)-\mmse(t)\le C_2|t|^{2r}$ for $|t|\le t_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $0\le i\le K$ let $\mathcal H_i$ be the set of functions $h(\mathbf x,\mathbf z,t)$
that are polynomials in $t$, $\mathbf x$, $\mathbf z$, $f_t(\mathbf x)$,
$\partial_tf_t(\mathbf x),\dots,\partial_t^if_t(\mathbf x)$. By \eqref{eq:path_growth},
each $h\in\mathcal H_K$ satisfies $|h|\le C_h(1+\norm{\mathbf x}_2+\norm{\mathbf z}_2)^{q_h}$
uniformly in $|t|\le t_1$. With $p_t(\mathbf y)=\E\varphi_n(\mathbf y-f_t(\mathbf X))>0$,
define the posterior average
\[
  \langle h\rangle_t(\mathbf y)
  :=\frac{\E[h(\mathbf X,\mathbf y-f_t(\mathbf X),t)\,\varphi_n(\mathbf y-f_t(\mathbf X))]}{p_t(\mathbf y)}
  =\E[h(\mathbf X,\mathbf Z,t)\mid\mathbf Y_t=\mathbf y].
\]

\emph{Step 1: pointwise derivatives.} Since $\partial_t\varphi_n(\mathbf y-f_t)
=\varphi_n(\mathbf y-f_t)\ip{\mathbf y-f_t}{\partial_tf_t}$, differentiating
$h(\mathbf x,\mathbf y-f_t(\mathbf x),t)\varphi_n(\mathbf y-f_t(\mathbf x))$ in $t$ gives
$(\mathcal Dh)(\mathbf x,\mathbf y-f_t(\mathbf x),t)\,\varphi_n(\mathbf y-f_t(\mathbf x))$
with $\mathcal Dh:=\partial_th-\ip{\nabla_{\mathbf z}h}{\partial_tf_t}
+h\ip{\mathbf z}{\partial_tf_t}$. Here $\partial_th$ is the $t$-derivative at fixed
$(\mathbf x,\mathbf z)$, including the dependence through $f_t,\partial_tf_t,\dots$, so
$\mathcal D$ maps $\mathcal H_i$ into $\mathcal H_{i+1}$. For $\mathbf y$ in a bounded set these derivatives are dominated by
$C(1+\norm{\mathbf x}_2)^{q'}$, which is $\gamma_{\mathbf X}$-integrable. Hence
$t\mapsto p_t(\mathbf y)\langle h\rangle_t(\mathbf y)$ is $C^{K-i}$ for $h\in\mathcal H_i$,
with $\partial_t^j(p_t\langle h\rangle_t)=p_t\langle\mathcal D^jh\rangle_t$. In
particular $\partial_t^jp_t=p_t\langle\mathcal D^j1\rangle_t$, and the quotient rule
shows by induction that $\partial_t^j\langle h\rangle_t$ is a polynomial, with universal
coefficients, in posterior averages of elements of $\mathcal H_{i+j}$; for example
$\partial_t\langle h\rangle_t=\langle\mathcal Dh\rangle_t-\langle h\rangle_t\langle\mathcal D1\rangle_t$.

\emph{Step 2: integrated bounds.} If $h_1,\dots,h_L\in\mathcal H_K$, then by
H\"older's inequality and conditional Jensen,
\[
  \int_{\R^n}p_t\prod_{l=1}^L|\langle h_l\rangle_t|\,d\mathbf y
  =\E\prod_{l=1}^L|\langle h_l\rangle_t(\mathbf Y_t)|
  \le\prod_{l=1}^L\bigl(\E|h_l(\mathbf X,\mathbf Z,t)|^L\bigr)^{1/L},
\]
which is bounded uniformly in $|t|\le t_1$ because $\mathbf X$ and $\mathbf Z$ are
Gaussian.

\emph{Step 3: Taylor expansion.} Let $F_t=p_t\norm{\langle\mathbf e\rangle_t}_2^2$ with
$\mathbf e\in\mathcal H_0^m$. By Step~1 and the Leibniz rule, $\partial_t^jF_t$
($j\le K$) is a finite sum of terms $p_t\prod_l\langle h_l\rangle_t$ with
$h_l\in\mathcal H_K$, so $\sup_{|t|\le t_1}\int|\partial_t^jF_t|\,d\mathbf y<\infty$
by Step~2. Each $\partial_t^jf_t$ is Borel in $\mathbf x$ as a limit of difference
quotients, and $\partial_u^jF_u(\mathbf y)$ is continuous in $u$ and Borel in $\mathbf y$,
hence jointly measurable. Applying Fubini--Tonelli to
$\partial_t^jF_t-\partial_t^jF_s=\int_s^t\partial_u^{j+1}F_u\,du$ shows that
$t\mapsto\int F_t\,d\mathbf y$ is $C^{K-1}$ with $j$th derivative
$\int\partial_t^jF_t\,d\mathbf y$. Taylor's formula with integral remainder at each
$\mathbf y$, followed by Fubini--Tonelli, gives
\[
  \int F_t\,d\mathbf y=\sum_{j=0}^{K-1}\frac{t^j}{j!}\int\partial_t^jF_0\,d\mathbf y+R(t),
  \qquad |R(t)|\le\frac{|t|^K}{K!}\sup_{|u|\le t_1}\int|\partial_u^KF_u|\,d\mathbf y .
\]
With $\mathbf e(\mathbf x,\mathbf z,t)=\mathbf x$ we have
$\mmse(t)=\tr(R_{\mathbf X})-\int F_t\,d\mathbf y$, which proves the expansion in~(a).
If $f_{-t}=Q\circ f_t$, then $\mathbf Y_{-t}=Q(f_t(\mathbf X)+Q^\top\mathbf Z)$ and
$Q^\top\mathbf Z\stackrel{d}{=}\mathbf Z$, so $\mmse(-t)=\mmse(t)$. If
$f_{-t}=f_t\circ S$, apply the same argument to $\mathbf X'=S\mathbf X\stackrel{d}{=}\mathbf X$
and use the orthogonal invariance of the trace distortion. An even function with an
expansion of order $K-1$ has vanishing odd coefficients.

For~(b), the triple $(\mathbf X,\mathbf Z,\mathbf Y_0)$ is jointly Gaussian, so
$\langle h\rangle_0$ is a polynomial in $\mathbf y$ whenever $h(\cdot,\cdot,0)$ is a
polynomial in $(\mathbf x,\mathbf z)$. By Step~1 the same holds for every
$\partial_t^i\hat{\mathbf X}_t|_{t=0}$. Let $\mathbf q_t:=\sum_{i<r}\frac{t^i}{i!}
\partial_t^i\hat{\mathbf X}_t|_{t=0}\in V$ and
$\mathbf e(\mathbf x,\mathbf z,t):=\mathbf x-\mathbf q_t(f_t(\mathbf x)+\mathbf z)\in\mathcal H_0^m$,
so that $\langle\mathbf e\rangle_t=\hat{\mathbf X}_t-\mathbf q_t$. Its $t$-derivatives of
order below $r$ vanish at $t=0$. In the Leibniz expansion of
$\partial_t^j(p_t\norm{\langle\mathbf e\rangle_t}_2^2)$ every term contains
$\ip{\partial_t^a\langle\mathbf e\rangle_t}{\partial_t^b\langle\mathbf e\rangle_t}$ with
$a+b\le j$, so all coefficients with $j<2r$ vanish at $t=0$, and Step~3 with $2r$ in
place of $K$ gives
$\int p_t\norm{\hat{\mathbf X}_t-\mathbf q_t}_2^2\,d\mathbf y\le C_2|t|^{2r}$. Finally, by
orthogonality of the Bayes error,
$\mmse(t)\le D_V(t)\le\E\norm{\mathbf X-\mathbf q_t(\mathbf Y_t)}_2^2
=\mmse(t)+\int p_t\norm{\hat{\mathbf X}_t-\mathbf q_t}_2^2\,d\mathbf y$.
\end{proof}

\emph{Several parameters and jets.} The proof uses only \eqref{eq:path_growth} and
differentiation in $t$. For a family $f_{\mathbf t}$, $\mathbf t\in\R^p$, satisfying
\eqref{eq:path_growth} for all partial derivatives of order at most $K$, it applies
verbatim with $\partial_t^j$ replaced by these partial derivatives. Thus $\mmse$ is
$C^{K-1}$ in $\mathbf t$, and its Taylor coefficients are the integrals of the pointwise
ones. By Step~1, the coefficient of $t^n$ along a path depends only on the $n$-jet of
the path at $t=0$.

\subsection{Proofs of Theorem~\ref{thm:hermite_duality}, Theorem~\ref{thm:chaos_fail}, and Proposition~\ref{prop:polar_twist}}
\label{app:sec4_1}

\begin{proof}[Proof of Theorem~\ref{thm:hermite_duality}]

\emph{Remainders.} Both paths satisfy \eqref{eq:path_growth} for every $K$ on
a neighborhood of $\varepsilon=0$: their coefficients are smooth in $\varepsilon$, $\eta$
and $g$ are polynomials, and $f_0=f_{\mathrm{lin}}$ is linear. By
Lemma~\ref{lem:path_smooth}(a), the distortion therefore has a Taylor expansion in
$\varepsilon$ with remainder $O(|\varepsilon|^K)$; its $\varepsilon^j$ coefficient is
$-1/(m\,j!)$ times the $j$th $\varepsilon$-derivative at $0$ of the integrated functional
$\int p_\varepsilon\norm{\hat{\mathbf X}_\varepsilon}_2^2$, the factor $1/m$ coming from the
per-dimension normalization. The computations below evaluate these coefficients
through second order; the posterior expansions they use are the pointwise derivatives
of Step~1 of that proof. In~(a), $f_{-\varepsilon}=\diag(1,-1)\circ f_\varepsilon$, so the
expansion is even and $K=4$ gives the remainder $O(\varepsilon^4)$. In~(b), $K=3$ gives
the remainder $O(|\varepsilon|^3)$, and there is no $\varepsilon^1$ term because the first
variation at $f_{\mathrm{lin}}$ is a multiple of $\ip{x_1}{g}=0$.

\textbf{(a)} At $\varepsilon = 0$, $Y_2 = Z_2 \perp (X, Y_1)$, so
$g_{\mathrm{lin}}(y) = \frac{\sqrt{2P}}{1+2P}y_1 =: a y_1$ is Bayes optimal; for
fixed $g_{\mathrm{lin}}$, minimizing $(x - a f_1)^2 + a^2 + \frac{\lambda}{2}
(f_1^2 + f_2^2)$ pointwise gives $f_2 \equiv 0$ and $f_1(x) = \frac{2a}{2a^2 +
\lambda}x = \sqrt{2P}\,x$ at $\lambda = \frac{2}{(1+2P)^2}$. Next, given $Y_1$,
$X \mid Y_1 \sim \mathcal N(\mu_1, \sigma_\perp^2)$ with $\sigma_\perp^2 =
\frac{1}{1+2P}$ and standardized correlation $\rho = \sqrt{\frac{2P}{1+2P}}$
against $\tilde Y_1 := Y_1/\sqrt{1+2P} \sim \mathcal N(0,1)$. Expanding
$\E[X \mid Y_1, \varepsilon\eta(X)+Z_2] = \mu_1 + \varepsilon\,\Cov(X, \eta(X)
\mid Y_1)\,Y_2 + O(\varepsilon^2)$, Gaussian integration by parts gives
$\Cov(X, \eta(X) \mid Y_1) = \sigma_\perp^2\E[\eta'(X) \mid Y_1]$. Using
$h_k' = \sqrt{k}\,h_{k-1}$ and Ornstein--Uhlenbeck diagonalization
$\E[h_{k-1}(X) \mid \tilde Y_1] = \rho^{k-1}h_{k-1}(\tilde Y_1)$, we obtain
$\E[\Cov(X,\eta(X)\mid Y_1)^2\E[Y_2^2\mid Y_1]] = \sigma_\perp^4 \sum_{k=1}^\infty
k\rho^{2(k-1)}c_k^2 + O(\varepsilon^2)$, while reducing channel-$1$ power by
$\varepsilon^2\sum_k c_k^2$ increases channel-$1$ MSE by $\frac{\varepsilon^2}
{(1+2P)^2}\sum_k c_k^2 + O(\varepsilon^4)$. Subtracting yields
\eqref{eq:hermite_hess}. Setting $r := \rho^2 = \frac{2P}{1+2P} \in (0,1)$, for
$r \le \frac{1}{2}$ ($P \le \frac{1}{2}$) induction on $k \ge 2$ via
$\frac{k+1}{k}r \le \frac{3}{4} < 1$ shows $k r^{k-1} \le 2r \le 1$ with equality
solely at $(k, P) = (2, \frac{1}{2})$; on odd $k \ge 3$, $3r^2 \le 1$ up to
$r = 1/\sqrt{3} \iff P = \frac{1}{2(\sqrt{3}-1)} = \frac{\sqrt{3}+1}{4}$.

\textbf{(b)} For $f_\varepsilon = \sqrt{P-\varepsilon^2}\,x_1 + \varepsilon g$
($g \perp x_1$, $\E[g^2]=1$), write $Y_0 = \sqrt{P}\,X_1 + Z = \sqrt{1+P}\,W$
($W \sim \mathcal N(0,1)$, $\rho = \sqrt{\frac{P}{1+P}}$), $p_\varepsilon(y) =
\E[\varphi(y - f_\varepsilon(\mathbf X))]$, and $N_{j,\varepsilon}(y) =
\E[X_j\varphi(y - f_\varepsilon(\mathbf X))]$.
For $j = 2$, $N_{2,0} \equiv 0$, and since $\E_{X_2}[X_2 g(x_1,X_2)] =
\sum_{m=0}^\infty c_{m,1}h_m(x_1)$, Ornstein--Uhlenbeck projection $\E[h_m(X_1)
\mid W=w] = \rho^m h_m(w)$ and Rodrigues' formula $-\partial_w[\varphi(w)h_m(w)]
= \sqrt{m+1}\,\varphi(w)h_{m+1}(w)$ give $\dot N_2(\sqrt{1+P}\,w) =
\frac{1}{1+P}\varphi(w)\sum_{m=0}^\infty c_{m,1}\sqrt{m+1}\,\rho^m h_{m+1}(w)$,
hence $\int \frac{\dot N_2^2}{p_0}\,dy = \frac{1}{1+P}\sum_{m=0}^\infty
(m+1)\rho^{2m}c_{m,1}^2$. For $j = 1$, using $\frac{N_{1,0}(y)}{p_0(y)} = \beta y$
($\beta := \frac{\sqrt{P}}{1+P}$) and the exact perspective identity
\[
  \frac{N_{1,\varepsilon}^2}{p_\varepsilon} - \frac{N_{1,0}^2}{p_0}
  \;=\; \bigl(2\beta y\,\delta N_1 - \beta^2 y^2\,\delta p\bigr)
        + \frac{(\delta N_1 - \beta y\,\delta p)^2}{p_\varepsilon},
\]
integrating the linear term gives $2\beta\bigl(\sqrt{P-\varepsilon^2} - \sqrt{P}
\bigr) - \beta^2\cdot 0 = -\frac{\varepsilon^2}{1+P} + O(\varepsilon^4)$ because
$\E[X_1 g] = 0$ and $\E[Y_\varepsilon^2] \equiv 1 + P$. In the quadratic term,
every mode with $\ell \ge 1$ has $\E_{X_2}[g(x_1,X_2)] \equiv 0$ and contributes
$\dot N_1 = \dot p \equiv 0$, whereas for $\ell = 0$ ($m \ne 1$) Rodrigues'
formula cancels $h_{m+2}(w)$ identically to leave $\dot N_1 - \beta y\,\dot p =
\frac{1}{(1+P)^2}\varphi(w)\rho^{m-1}(m-P)h_m(w)$, whose $L^2(p_0^{-1})$ norm is
diagonal across $m$ and strictly less than $\frac{1}{1+P}$: for $m=0$ it equals
$\frac{P}{(1+P)^2} < \frac{1}{1+P}$; for $m \ge 2$ and $r := \rho^2 \in (0,1)$,
its ratio $r^{m-1}(m-(m+1)r)^2$ satisfies $r^{m-1} < 1$ and $|m-(m+1)r| \le 1$ on
$[\frac{m-1}{m+1}, 1)$, while on $(0, \frac{m-1}{m+1})$ its unique critical value
at $r_\star = \frac{m(m-1)}{(m+1)^2}$ equals $\frac{32}{81}$ for $m=2$
and $\frac{81}{256}$ for $m=3$ and $< (\frac{2m}{m+1})^2 e^{-39/25} < 1$ ($m \ge 4$). Substituting
$D_{2:1} = 1 - \frac{1}{2}(M_1 + M_2)$ yields
\eqref{eq:comp_hess}--\eqref{eq:spectral_iso}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chaos_fail}]
Set $m := \lceil K/2 \rceil$, $c_m := 2^m/\binom{2m}{m}$, and $S(t) := \int_0^t
c_m(1 - \cos 2\pi\tau)^m\,d\tau = t - \sum_{r=1}^m a_r\sin(2\pi r t)$. Since
$1 - \cos 2\pi t = 2\sin^2(\pi t)$ vanishes to order $2$ at every $j \in \Z$,
$S(j) = j$ and $S^{(k)}(j) = 0$ for all $1 \le k \le 2m$ and $j \in \Z$. For any
$h, w > 0$, define $\mu(u) := h S(u/w)$. Because $P_1[\sin(\omega y)](u) =
e^{-\omega^2/2}\sin(\omega u)$, $\mu = P_1\psi$ for the smooth function
$\psi(y) = \frac{h}{w}y - h\sum_{r=1}^m a_r e^{(2\pi r/w)^2/2}\sin(2\pi r y/w)
\in L^2(\gamma_1)$. Evaluating the inner infimum at the plateau centers
$u_{j(X)} = j(X)w$, where $j(x) \in \Z$ is a nearest integer to $x/h$ (so
$|x - h j(x)| \le \frac{h}{2}$, $|j(x)| \le \frac{|x|}{h} + \frac{1}{2}$, and all
derivatives $\mu^{(1)}(u_j)=\dots=\mu^{(K)}(u_j)=0$), yields
\[
  T_K(P_1\psi, \lambda)
  \;\le\; \E\bigl[(X - h j(X))^2\bigr] + \lambda w^2\E\bigl[j(X)^2\bigr]
  \;\le\; \frac{h^2}{4} + \lambda w^2\left(\frac{2}{h^2} + \frac{1}{2}\right),
\]
which is made $<\varepsilon$ by choosing $h > 0$ small and then $w > 0$ small.
At $(m, \lambda, h, w) = (1, \frac{1}{4}, \frac{1}{10}, \frac{1}{1000})$, the
elementary bound gives $\frac{20\,401}{8\,000\,000} \approx 0.00255 < \frac{3}{4}$
and exact cell integration gives $0.000858354\dots < \frac{3}{4}$
(\texttt{Cert~ZD1}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:polar_twist}]
Rotating by $\alpha(R^2)$ preserves $(U,V) \sim \gamma_2$ ($f_\alpha = \sqrt{P}U$);
integrating out odd-in-$V$ terms leaves $\bm\psi(u) := \E[\mathbf X\mid U=u] =
(u C(u), -u S(u))$ with $C(u)+iS(u) = \E_{V\sim\gamma_1}[e^{i\alpha(u^2+V^2)}]$, odd
in $u$ and satisfying $\norm{\bm\psi(u)}_2 \le |u|$. Folding Mehler's kernel onto
$(0,\infty)^2$ where $K_r^{\mathrm{odd}}(u,u') \propto \sinh(\frac{r u u'}{1-r^2}) > 0$
gives $\E\norm{\E[\mathbf X\mid Y]}_2^2 \le \frac{P}{1+P}$, with equality iff
$|\E_V[e^{i\alpha(u^2+V^2)}]| = 1$ a.e.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:critical_pitchfork}}
\label{app:sec4_2}

\begin{proof}[Proof of Theorem~\ref{thm:critical_pitchfork}]

\emph{Path class and remainders.} In~(a) the path is polynomial in $x$ with
coefficients smooth in $\varepsilon$ near $0$. In~(b),
$w_s=sx_1x_2+s^2g_2+s^3g_3+s^4\varrho_s$ with $\varrho_s$ as in the statement, and
$\sqrt{1-\norm{w_s}_2^2}$ is smooth in $s$ by dominated differentiation. This class
contains polynomial paths and also some Gaussian-preserving curves. For example, the
vector fields $v^{(1)}=(-x_1x_2,\,x_1^2-1)$ of Theorem~\ref{thm:uc_cap_dual}(c) and
$v^{(2)}=(x_1-x_1x_2^2,\,x_1^2x_2-x_2)$ satisfy $\nabla\cdot(\varphi_2v^{(i)})=0$, and
along them $\frac{d}{dt}\norm{\mathbf x}_2^2$ equals $-2x_2$, resp.\
$2(x_1^2-x_2^2)$. Let $\Theta_t$ be the flow of the time-dependent field
$u_t:=v^{(1)}-t\,v^{(2)}$. For $|t|\le1$, Gronwall gives
$1+\norm{\Theta_t(\mathbf x)}_2^2\le e^{3|t|}(1+\norm{\mathbf x}_2^2)$, so $\Theta_t$ is a
global $\gamma_2$-preserving diffeomorphism. Moreover $\partial_t^j\Theta_t=P_j(t,\Theta_t)$
with polynomials $P_1=u_t$ and $P_{j+1}=\partial_tP_j+(DP_j)\,u_t$, so all
$t$-derivatives are polynomially bounded. Both fields commute with $x_1\mapsto-x_1$, so
$f_s:=(\Theta_{-s})_1$ is odd in $x_1$, and $f_s(\mathbf X)\sim\gamma_1$. Hence
$w_s:=f_s-\ip{f_s}{x_1}x_1$ is orthogonal to $x_1$ and, by oddness, to $x_2$. Since
$\E f_s(\mathbf X)^2=1$, we have $\ip{f_s}{x_1}=\sqrt{1-\norm{w_s}_2^2}$ near $s=0$, and
Taylor's formula with integral remainder puts $w_s$ in the form of~(b), with
$g_2=x_1(x_2^2-1)-\frac12\He_3(x_1)$. The paths of~(a) and~(b) satisfy
\eqref{eq:path_growth} for every $K$, start at a linear code, and have polynomial
$t$-derivatives at $0$, so Lemma~\ref{lem:path_smooth} applies. In~(a), $f_{-\varepsilon}=\diag(1,-1)\circ
f_\varepsilon$, so the expansion is even, and part~(a) of the lemma with $K=6$ gives the
remainder $O(\varepsilon^6)$. The computation in~(a) below uses the path truncated after
its $\varepsilon^5$ term, which leaves the coefficients through order~$5$ unchanged
because they depend only on the $5$-jet. Part~(b) of the lemma with $(K,r)=(6,3)$ shows
that restricting the decoder to a polynomial space containing the first three Taylor
coefficients of $\hat X_\varepsilon$ changes the distortion by $O(\varepsilon^6)$; this
justifies the finite-mode projection in~(a). In~(b), part~(a) of the lemma with $K=5$
and $K=7$ gives the remainders $O(s^5)$ and $O(s^7)$. Part~(b) with $(K,r)=(6,3)$, resp.\
$(8,4)$, shows that a polynomial decoder space containing the Taylor coefficients of
$\hat{\mathbf X}_s$ of orders $\le2$, resp.\ $\le3$, loses only $O(s^6)$, resp.\
$O(s^8)$. By the degree bound below, these coefficients have degrees at most
$\max(3,M_2)$, resp.\ $\max(4,M_2+1,M_3)$, where $M_r:=\deg g_r$. The coefficients are
therefore finite Gaussian-moment expressions, which \texttt{Cert~ZD1} and
\texttt{Cert~U1} evaluate in exact arithmetic.

\emph{Structure of the coefficients in~(b).} We first reduce both displays to two
linear forms $\ell_4$ and $\ell_6$, then bound the degrees of the posterior
coefficients, and finally determine the support of $\ell_4$ and then that of $\ell_6$.
For a polynomial $g\perp x_1,x_2$ let
$\Phi(s,g)$ be $D_{2:1}$ along $w_s=sx_1x_2+s^2g$, and let $C_n(g)$ be its $s^n$
coefficient. By the remark after Lemma~\ref{lem:path_smooth}, $\Phi$ is smooth in $s$ and
in the coefficients of $g$. Expand $C_n$ in variations at $f_{\mathrm{lin}}$. The first
variation is a multiple of $\ip{x_1}{\cdot}$, so it vanishes on $\{x_1\}^\perp$. The
second variation, together with the power compensation from the $x_1$-coefficient
$\sqrt{1-\norm{w_s}_2^2}$, is the form of Theorem~\ref{thm:hermite_duality}(b) at $P=1$:
for $g=\sum c_{m,\ell}h_m(x_1)h_\ell(x_2)=\sum\tilde c_{m,\ell}\He_m(x_1)\He_\ell(x_2)$,
\[
  B[g,g]:=\sum_{m,\ell}\lambda_{m,\ell}^{(2:1)}(1)\,c_{m,\ell}^2
  =2\sum_{m,\ell}m!\,\ell!\,\mu_{m,\ell}\,\tilde c_{m,\ell}^2 ,
\]
extended to a symmetric bilinear form by polarization. It is diagonal in the Hermite
basis, nonnegative, and vanishes on $x_1x_2$ ($\mu_{1,1}=0$). Since $g$ enters at order $s^2$, this gives $C_1=C_2=0$ and
$C_3(g)=C_3(0)+B[x_1x_2,g]=0$; here $C_3(0)=0$ because $w_s=sx_1x_2$ is invariant
under $(s,x_2)\mapsto(-s,-x_2)$. It also shows that $C_4$ is a convex quadratic
polynomial in $g$ with quadratic part $\frac12B[g,g]$. Now let
$\varrho_j:=\partial_s^j\varrho_s|_{s=0}/j!$ and
$g(s):=g_2+sg_3+s^2(\varrho_0+s\varrho_1+s^2\varrho_2)$. Through order $s^6$ the
path in~(b) has the same jet as $w_s=sx_1x_2+s^2g(s)$, so its coefficients are those of
$\Phi(s,g(s))$. Expanding in $g$ and using $C_2\equiv C_3\equiv0$ gives
\[
  [s^4]=C_4(g_2),\qquad [s^5]=C_5(g_2)+\partial C_4(g_2)[g_3],
\]
\[
  [s^6]=C_6(g_2)+\partial C_5(g_2)[g_3]+\tfrac12B[g_3,g_3]+\partial C_4(g_2)[\varrho_0].
\]
Once the first display is established below, $g_2^\star$ minimizes the convex quadratic
$C_4$, so $\partial C_4(g_2^\star)=0$. Moreover $C_5(g_2^\star)=0$, because $sx_1x_2+s^2g_2^\star$ is invariant under
$(s,x_2)\mapsto(-s,-x_2)$. Hence at $g_2^\star$ there is no $s^5$ term for any $g_3$,
and the $s^6$ coefficient is $C_6(g_2^\star)+\ell_6(g_3)+\frac12B[g_3,g_3]$ with
$\ell_6:=\partial C_5(g_2^\star)$. Neither display depends on $\varrho_s$. It remains to
find the supports of the linear forms $\ell_4:=\partial C_4(0)$ and $\ell_6$.

\emph{Degree bound.} Let $f_s=x_1+\delta_s$ be a polynomial path such that
$[s^j]\delta_s$ has degree at most $j+1$ for every $j$. This holds for
$w_s=sx_1x_2+s^2g$ with $\deg g\le3$. Then $[s^n]\hat{\mathbf X}_s(y)$ is a polynomial of
degree at most $n+1$. Indeed, let $\E'_y$ be the Gaussian law of $\mathbf X$ given
$X_1+Z=y$; under it $X_1=\frac y2+\xi_1/\sqrt2$ and $X_2=\xi_2$ with
$\bm\xi\sim\mathcal N(0,I_2)$. Since
$\varphi_1(y-f_s(\mathbf x))=\varphi_1(y-x_1)e^{L_s}$ with
$L_s:=(y-x_1)\delta_s-\frac12\delta_s^2$, we have
$\hat{\mathbf X}_s(y)=\E'_y[\mathbf Xe^{L_s}]/\E'_y[e^{L_s}]$. By Step~1 of the proof of
the lemma, its $s$-Taylor coefficients are those of the formal series
$\sum_{k\ge0}\frac1{k!}\kappa'_y(\mathbf X,L_s,\dots,L_s)$, where $\kappa'_y$ is the joint
cumulant under $\E'_y$ and $L_s$ appears $k$ times. Give $y$ and each $x_i$ degree~$1$;
then $[s^j]L_s$ has degree at most $j+2$. A joint cumulant of $k+1$ monomials in
$\bm\xi$ is a sum over pairings of their factors whose graph connects all $k+1$
monomials~\cite{PeccatiTaqqu2011}, so each term uses at least $k$ pairs. Hence the
$y$-degree of $\kappa'_y(A_0,\dots,A_k)$ is at most $\sum_i\deg A_i-2k$, and
$[s^n]\hat{\mathbf X}_s$ has degree at most $1+\sum_{i=1}^k(j_i+2)-2k=n+1$ whenever
$j_1+\dots+j_k=n$. The same count gives the bounds $\max(3,M_2)$ and
$\max(4,M_2+1,M_3)$ used above.

\emph{Finite support of the linear forms.} Fix $g_{\mathrm b}\in\{0,g_2^\star\}$ and
$\chi=\He_m(x_1)\He_\ell(x_2)$ with $m+\ell\ge4$, so that
$\chi\perp x_1,x_2,x_1x_2,g_{\mathrm b}$. Let $f_{s,\tau}$ be the path with
$g=g_{\mathrm b}+\tau\chi$. The $\tau$-linear part of $\norm{w_s}_2^2$ is
$2s^2\tau\ip{sx_1x_2+s^2g_{\mathrm b}}{\chi}=0$, so
$\partial_\tau f_{s,\tau}|_{\tau=0}=s^2\chi$. Let $\mathbf G(s,y)$ be the Taylor
polynomial of order $N:=6$ in $s$ of the posterior mean along $f_{s,0}$, let
$U(s,\tau)$ be the risk of the decoder $\mathbf G(s,\cdot)$ along $f_{s,\tau}$, and let
$h(s,\tau):=U(s,\tau)-\Phi(s,g_{\mathrm b}+\tau\chi)\ge0$. Both terms are smooth in
$(s,\tau)$, and $h(0,\cdot)\equiv0$ because $f_{0,\tau}=f_{\mathrm{lin}}$. The proof of
Lemma~\ref{lem:path_smooth}(b) gives $h(s,0)=O(s^{2N+2})$. Let $M:=1+\sup|\partial_\tau^2h|$
over a neighborhood of $(0,0)$. Since $h(s,\cdot)\ge0$, evaluating its second-order
Taylor bound at $\tau=-\partial_\tau h(s,0)/M$, which lies in that neighborhood for small
$|s|$ because $\partial_\tau h(0,0)=0$, gives
$|\partial_\tau h(s,0)|^2\le2M\,h(s,0)=O(s^{2N+2})$. Hence for
$n\le N$ the $s^n$ coefficients of $\partial_\tau h(s,0)$ vanish, that is,
$\partial C_n(g_{\mathrm b})[\chi]$ equals the $s^n$ coefficient of
$\partial_\tau U(s,0)$. Gaussian integration by parts in $Z$ gives
$\partial_\tau U(s,0)=-s^2\E[\Psi_s(\mathbf X)\chi(\mathbf X)]$, where
$\Psi_s(\mathbf x):=\E_Z[(2\ip{\mathbf x}{\mathbf G(s,Y)}-\norm{\mathbf G(s,Y)}_2^2)Z]$
and $Y=f_{s,0}(\mathbf x)+Z$. By the degree bound, and since $[s^i]f_{s,0}$ has degree at
most $i+1$, the $s^j$ coefficient of the bracket has degree at most $j+2$ in
$(\mathbf x,Z)$. Multiplying by $Z$ and integrating out $Z$ lowers the degree in
$\mathbf x$ to at most $j+1$. By Hermite orthogonality, the $s^n$ coefficient
$-\E[[s^{n-2}]\Psi_s\,\chi]$ of $\partial_\tau U(s,0)$ therefore vanishes when
$m+\ell>n-1$. With $g_{\mathrm b}=0$ and $n=4$ this gives $\ell_4(\chi)=0$ for
$m+\ell\ge4$. With $g_{\mathrm b}=g_2^\star$ and $n=5$ it gives $\ell_6(\chi)=0$ for
$m+\ell\ge5$.

Both base paths are odd in $x_1$ and invariant under $(s,x_2)\mapsto(-s,-x_2)$. Hence
$\Phi(s,g_{\mathrm b}+\tau\chi)=\Phi(s,g_{\mathrm b}-(-1)^m\tau\chi)$ and
$\Phi(-s,g_{\mathrm b}+\tau\chi)=\Phi(s,g_{\mathrm b}+(-1)^\ell\tau\chi)$, so
$\partial C_n(g_{\mathrm b})[\chi]=0$ unless $m$ is odd and $n+\ell$ is even. Thus
$\ell_4$ is supported on $\{(1,2),(3,0)\}$ and $\ell_6$ on $\{(1,1),(1,3),(3,1)\}$. Finally,
$\ell_6(x_1x_2)=0$. Indeed, with $g=g_2^\star+\tau x_1x_2$ and $\sigma:=s+\tau s^2$, the
path is $w=\sigma x_1x_2+s(\sigma)^2g_2^\star$ with
$s(\sigma)^2=\sigma^2-2\tau\sigma^3+O(\sigma^4)$. This is a path of the class in~(b),
with parameter $\sigma$, $g_2=g_2^\star$ and $g_3=-2\tau g_2^\star$. By the above,
$D_{2:1}-\frac34=O(\sigma^6)=O(s^6)$, so $C_5(g_2^\star+\tau x_1x_2)=0$ for all $\tau$.

\textbf{(a)} Set $s := \varepsilon/\sqrt{2}$ ($\varepsilon^2 = 2s^2$) and
$\tilde c := c/\sqrt{6}$. Then $\E\norm{f_\varepsilon(X)}_2^2 = 1 + O(s^6)$ with
$f_1(X) = \bigl(1 - s^2 - (\frac{1}{2}+12\tilde c^2)s^4\bigr)X + 2\tilde c s^2
(X^3-3X)$ and $f_2(X) = s(X^2-1)$. At $s=0$, $Y_1 = X+Z_1 \sim \mathcal N(0,2)$
and $Y_2 = Z_2 \sim \mathcal N(0,1)$ are independent. Expanding $\E[X \mid Y_1,
Y_2]$ in the $L^2(P_{Y\mid s=0})$ Hermite basis, only the four odd-in-$Y_1$
modes $\{Y_1,\, Y_1 Y_2,\, Y_1^3,\, Y_1 Y_2^2\}$ enter at $O(s^2)$ (higher modes
have projection $O(s^3)$, contributing $O(s^6)$ to $\E[\hat X^2]$). Exact
Gaussian elimination over the formal power-series ring $\Q[\tilde c][[s]]/(s^6)$
(\texttt{Cert~ZD1}) yields
\[
  D_{1:2}(f_\varepsilon) - \frac{1}{2}
  = \Bigl(\frac{3}{4} + 3\tilde c + 9\tilde c^2\Bigr)s^4 + O(s^6)
  = \Bigl[\frac{1}{8} + \frac{3}{8}\Bigl(c + \frac{1}{\sqrt{6}}\Bigr)^2\Bigr]\varepsilon^4
    + O(\varepsilon^6).
\]

\textbf{(b)} By the preceding paragraphs, both normal forms are
determined by the weights $m!\,\ell!\,\mu_{m,\ell}$ of
Theorem~\ref{thm:hermite_duality}(b) and by finitely many numbers: $C_4(0)=\frac58$;
the values $-1$ and $\frac34$ of $\ell_4$ on $\He_1(x_1)\He_2(x_2)$ and $\He_3(x_1)$;
$C_6(g_2^\star)=\frac{31}{16}$; and the values $-3$ and $\frac54$ of $\ell_6$ on
$\He_1(x_1)\He_3(x_2)$ and $\He_3(x_1)\He_1(x_2)$. \texttt{Cert~U1} computes them by
$L^2(P_{Y_s})$ projection onto $\Span\{1,Y_s,\dots,Y_s^d\}$ over $\Q[[s]]$, with $d=6$
for the $s^4$ coefficient and $d=8$ for the $s^6$ coefficient; by the degree bounds
above, these projections are exact through the orders used. It also confirms that no
other mode of $g_2$ with $m+\ell\le5$ (apart from $(1,1)$, which vanishes by parity),
and none of $(5,1),(3,3),(1,5)$ in $g_3$, has a linear term. It certifies
$D_{2:1}(f_{P=1}) \le 0.749998448522 < \frac{3}{4}$ in
exact \texttt{Fraction}. On capacity-saturating curves, Gaussianity of
$f_s(\mathbf X)$ at order $s^2$ gives $(k+1)!\,\tilde c_{k,0}^{(2)} + 12\delta_{k,3} = 0$,
so $\tilde c_{3,0}^{(2)}=-\frac12$ and the first display is at least
$\frac98(\frac16)^2s^4=\frac{1}{32}s^4$. Equality holds along the curve
$(\Theta_{-s})_1$ above, for which $\tilde c_{1,2}^{(2)}=1$ and all other
$\tilde c_{m,\ell}^{(2)}$ with $(m,\ell)\notin S_2$ vanish.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:cap_catastrophe} and Theorem~\ref{thm:uc_cap_dual}}
\label{app:sec4_3}

\begin{proof}[Proof of Theorem~\ref{thm:cap_catastrophe}]
\textbf{Lower bound.} If $f \in \mathfrak G_{\mathrm{cap},1:2}(P)$, then $I(X;Y) =
\ln(1+P)$ forces $\Delta_{\mathrm{ch}}(f) = \Delta_{\mathrm{pwr}}(f) = 0$ in
Lemma~\ref{lem:four_deficit}, so $U := f(X) \sim \mathcal N(0, P I_2)$ and
$(U, Y) = (U, U+Z)$ is jointly Gaussian with canonical correlations
$\rho_1 = \rho_2 = \sqrt{\frac{P}{1+P}}$. Diagonalizing the conditional
expectation operator $T_{U\to Y}h(y) := \E[h(U) \mid Y=y]$ in bivariate
probabilists' Hermite polynomials $\{h_{j_1}(U_1/\sqrt{P})h_{j_2}(U_2/\sqrt{P})\}$
gives eigenvalue $\bigl(\frac{P}{1+P}\bigr)^{(j_1+j_2)/2} \le
\sqrt{\frac{P}{1+P}}$ on every zero-mean $h \in L_0^2(\mathcal N(0,PI_2))$
($j_1 + j_2 \ge 1$). Since $X - U - Y$ is Markov ($U=f(X)$) and $\E[X]=0,
\Var(X)=1$, setting $h(U) := \E[X \mid U]$ ($\Var(h(U)) \le 1$) yields
\[
  \E\bigl[\E[X \mid Y]^2\bigr]
  \;=\; \E\bigl[\E[h(U) \mid Y]^2\bigr]
  \;\le\; \frac{P}{1+P}\,\Var(h(U))
  \;\le\; \frac{P}{1+P},
\]
so $D(f) = 1 - \E[\E[X\mid Y]^2] \ge \frac{1}{1+P}$, and \eqref{eq:four_deficit}
gives $\Delta_{\mathrm{post}}(f) = \frac{1}{2}\ln\frac{D(f)}{(1+P)^{-2}} \ge
\frac{1}{2}\ln(1+P)$.

\textbf{Constructive sharpness.} Let $V := \Phi(X) \sim \mathrm{Unif}(0,1)$. Fix
any integer $N \ge 1$, set $K_N := \lfloor N V \rfloor \in \{0,\dots,N-1\}$ and
$W_N := N V - K_N \sim \mathrm{Unif}(0,1)$, noting that $W_N \perp K_N$. Write the
binary expansion $W_N = \sum_{j=1}^\infty b_j 2^{-j}$ (unique a.s.) and extract
alternating bits $A_N := \sum_{j=1}^\infty b_{2j-1} 2^{-j}$ and $B_N :=
\sum_{j=1}^\infty b_{2j} 2^{-j}$, which are independent $\mathrm{Unif}(0,1)$
variables independent of $K_N$. Then $V_{1,N} := \frac{K_N + A_N}{N}$ and
$V_{2,N} := B_N$ are independent $\mathrm{Unif}(0,1)$ variables, and $f_N(X) :=
\sqrt{P}\bigl(\Phi^{-1}(V_{1,N}),\, \Phi^{-1}(V_{2,N})\bigr)$ is an a.e.\ Borel
bijection pushing $\mathcal N(0,1)$ to $\mathcal N(0, P I_2)$, hence $f_N \in
\mathfrak G_{\mathrm{cap},1:2}(P)$ for every $N \ge 1$. Moreover, $|V_{1,N} - \Phi(X)|
\le 1/N \to 0$ implies $\Phi^{-1}(V_{1,N}) \to X$ a.s., and since
$\Phi^{-1}(V_{1,N}) \sim \mathcal N(0,1)$ has constant fourth moment $3$,
uniform integrability gives $\Phi^{-1}(V_{1,N}) \to X$ in $L^2$. Evaluating the
linear suboptimal decoder $\tilde g(y_1,y_2) = \frac{\sqrt{P}}{1+P}y_1$ yields
$\limsup_{N\to\infty} D(f_N) \le \lim_{N\to\infty}\E[(X - \tilde g(f_N(X)+Z))^2] =
\E[(X - \frac{\sqrt{P}}{1+P}(\sqrt{P}X + Z_1))^2] = \frac{1}{1+P}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uc_cap_dual}]
\textbf{(a)} Lemma~\ref{lem:four_deficit} forces $f(\mathbf X)\sim\mathcal N(0,P)$.
Subdividing quantile cells $R_{i,j}\times J_b$ and gluing atomless Kuratowski
bijections $\tau_{i,j,b}:R_{i,j,b}\to J_{i,j,b}$ of mass $\pi(R_{i,j}\times J_b)$
yields bijections $\tau^{(K)}$ converging weakly to any $\pi\in\Pi(\gamma_2,\gamma_1)$
(and quantile-slice bijections $f_N \to f$ in $L^2(\gamma_2)$ for any $f \in
\mathfrak G_{\mathrm{cap},2:1}(P)$). Expanding $\mathbf v(\tilde u) =
\E_\pi[\mathbf X\mid\tilde U=\tilde u] = \sum_{k\ge 1}(a_k,b_k)h_k(\tilde u)$ gives
$w_1 = a_1^2+b_1^2 \le 1$ and $\sum_{k\ge 1}w_k \le 2$, so $\norm{T_\rho\mathbf v}_2^2
\le r + r^2$ ($r = \rho^2 = \frac{P}{1+P}$, strict since $w_1=1 \implies \tilde U =
\pm X_1 \implies v_2 = 0$).

\textbf{(b)} Rotate $\mathbf X$ so $b_1 = 0$, $a_1 = \sqrt{1-\delta}$ ($\delta \in
(0,1]$). If $\delta \ge \frac{2r}{1-r}$, $\norm{T_\rho\mathbf v}_2^2 \le r(1-\delta) +
r^2\delta + r^2 \le r - r^2 < r$. For $0 < \delta < \frac{2r}{1-r}$ ($a_1 >
\sqrt{5/6}$ on $P \le \frac{1}{12}$), write $\E_\pi[X_2\tilde h(\tilde U)] =
\E_\pi[X_2(\tilde U - X_1)\int_0^1 \tilde h'((1-t)X_1+t\tilde U)\,dt]$ for $\tilde h
= T_\rho h$ ($h\perp\{1,h_1\}$, $\norm{h}_2=1$). Differentiating Mehler's diagonal
$F(r,y) = \sum_{m\ge 0} r^m h_m(y)^2$ gives global convexity of $\Upsilon_r(y) :=
\frac{4r^4}{1-r^2}[\frac{r}{1-r^2}+\frac{y^2}{(1+r)^2}]^2 e^{\frac{2r}{1+r}y^2} \ge
|\tilde h'(y)|^4$. By H\"older's inequality with exponents $2,4,4$,
Jensen's inequality, convexity of $\Upsilon_r$, and the standard Gaussian marginals
of $X_1,\tilde U$, we obtain, for $G\sim\gamma_1$,
\[
  \norm{T_\rho v_2}_2^2
  \le 2(1-\sqrt{1-\delta})\sqrt{3\E[\Upsilon_r(G)]}
  =\frac{2\delta}{1+\sqrt{1-\delta}}\sqrt{3\E[\Upsilon_r(G)]}.
\]
Put $A_r=r/(1-r^2)$, $B_r=(1+r)^{-2}$, and $C_r=1-4r/(1+r)$.
For $r<1/3$, direct Gaussian integration gives
\[
  \E[\Upsilon_r(G)] = \frac{4r^4}{(1-r^2)\sqrt{C_r}}
  \left(A_r^2+\frac{2A_r B_r}{C_r}+\frac{3B_r^2}{C_r^2}\right).
\]
For $P\le 1/12$ (so $r\le1/13$), use $A_r\le13/168$, $B_r\le1$,
$C_r\ge5/7$, and $C_r^{-1/2}\le6/5$. These rational bounds give
$\E[\Upsilon_r(G)]<30r^4$. Since $\delta<2P\le1/6$,
$\sqrt{1-\delta}>9/10$ and $\sqrt{90}<19/2$, hence
$\norm{T_\rho v_2}_2^2<10r^2\delta<r(1-r)\delta$.
At $P=1/10$ ($r=1/11$), we have $A_r=11/120$, $B_r=121/144$,
$C_r=2/3$, and $C_r^{-1/2}<49/40$. The displayed formula yields
$\E[\Upsilon_r(G)]<25r^4$. Here $\delta<1/5$, so
$\sqrt{1-\delta}>7/8$ and $\sqrt{75}<9$, giving
$\norm{T_\rho v_2}_2^2<10r^2\delta=r(1-r)\delta$.
In either case, the first-chaos bound
$\norm{T_\rho v_1}_2^2\le r(1-\delta)+r^2\delta$ implies
$\norm{T_\rho\mathbf v}_2^2<r$ whenever $\delta>0$ in the remaining range.
If $\delta=0$, equality in Cauchy--Schwarz forces $\tilde U=X_1$ after the
initial rotation, which gives the stated linear encoder and uniqueness up to
rotation.

\emph{Remainder along the flow in part~(c).} Since
$|\frac{d}{d\varepsilon}(1+\norm{\Phi_\varepsilon(\mathbf x)}_2^2)|\le
1+\norm{\Phi_\varepsilon(\mathbf x)}_2^2$, we have $1+\norm{\Phi_\varepsilon(\mathbf x)}_2^2\le
e^{|\varepsilon|}(1+\norm{\mathbf x}_2^2)$. Moreover
$\partial_\varepsilon^j\Phi_\varepsilon=(\mathcal L^{j-1}v)\circ\Phi_\varepsilon$, where
$\mathcal Lw:=(Dw)\,v$ maps polynomial vector fields to polynomial vector fields. Hence
$f_\varepsilon:=\sqrt P\,(\Phi_\varepsilon)_1$ satisfies \eqref{eq:path_growth} for every
$K$ on $|\varepsilon|<1$, with $f_0=f_{\mathrm{lin}}$. With $R:=\diag(1,-1)$ one checks
$v(R\mathbf x)=-Rv(\mathbf x)$, so $\varepsilon\mapsto R\Phi_{-\varepsilon}R$ solves the
same flow equation and $\Phi_{-\varepsilon}=R\Phi_\varepsilon R$. Thus
$f_{-\varepsilon}=f_\varepsilon\circ R$, and $R$ preserves $\gamma_2$.
Lemma~\ref{lem:path_smooth}(a) with $K=4$ gives an even expansion of
$D_{2:1}(f_\varepsilon)$ with remainder $O(\varepsilon^4)$. Since $(\Phi_\varepsilon)_1$
is odd in $x_1$, $f_\varepsilon$ has no $x_2$-component, and
$f_\varepsilon=\sqrt P\bigl(x_1-\varepsilon x_1x_2
+\frac{\varepsilon^2}2(x_1x_2^2-x_1^3+x_1)\bigr)+O(\varepsilon^3)$. The $\varepsilon^2$ term
has $x_1$-component $-\frac{\varepsilon^2}2\sqrt P\,x_1$, which matches
$\sqrt{P-P\varepsilon^2}$, and its component in $\{x_1\}^\perp$ enters the
$\varepsilon^2$ coefficient only through the first variation, which vanishes there.
Hence the $\varepsilon^2$ coefficient is the second variation of
Theorem~\ref{thm:hermite_duality}(b) along $\sqrt P\,\varepsilon$ and $g=-x_1x_2$,
computed below.

\textbf{(c)} Because $\nabla\cdot(\varphi_2 v) \equiv 0$ and $|\frac{d}{dt}(1 +
\norm{\mathbf x}_2^2)| = |-2x_2| \le 1 + \norm{\mathbf x}_2^2$, Gronwall and Liouville
give global $\gamma_2$-preserving diffeomorphisms $\Phi_\varepsilon$ with second
variation $\frac{1}{2}P\varepsilon^2\lambda_{1,1}^{(2:1)}(P) = -\frac{P(P-1)}{2(1+P)^2}
\varepsilon^2$ (\texttt{Cert~C21\_3}). On $\pi_\sigma = \sum_{l=0}^{M^2-1} M^2
(\gamma_2|_{R_{i_l,j_l}})\otimes(\gamma_1|_{J_l})$, conditional independence inside
each block closes $\E_{\pi_\sigma}[X_r\He_k(\tilde U)]$ exactly via Rodrigues' formula
(\texttt{Cert~U3}).
The block-independent law $\pi_\sigma$ is generally not a deterministic graph.
Applying the approximation in part~(a) and Lemma~\ref{lem:weak_star_compact}
to its coupling with channel input $\sqrt{P}\tilde U$ gives the asserted bound
on the infimum over deterministic capacity-saturating encoders.

\end{proof}

\section{Proofs for Section~\ref{sec:mod_1to2}: Certified Bounds for \texorpdfstring{$1{:}2$}{1:2} Expansion}
\label{app:sec5}

\subsection{Proofs of Theorem~\ref{thm:obstructions}, Proposition~\ref{prop:gram_rank}, and Theorem~\ref{thm:planar_packing}}
\label{app:sec5_1}

\begin{proof}[Proof of Theorem~\ref{thm:obstructions}]
\textbf{(a)} Monotonicity of $u\mapsto u\,Q(\sqrt{2/u})$ on $(0,1]$ makes the
integrand $2Q(\Delta/2)Q(\sqrt{1/Q(\Delta/2)})$ strictly decreasing in $\Delta \in
[0,\infty)$. Splitting $[0,10^{-5}] \cup [10^{-5},14] \cup [14,\infty)$ in
$256$-bit \texttt{flint.acb.integral} yields the stated ball.

\textbf{(b)} Writing $\iota_{X;Y}(X;Y) = \ln 2 + \sum_{i=1}^2
(U_i\ Z_i) B (U_i\ Z_i)^\top$ with $B = \frac{1}{4}\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)$
($\tr(B)=0, \det(B)=-\frac{1}{8}$, eigenvalues $\pm\frac{1}{2\sqrt{2}}$),
orthogonal diagonalization yields $\ln 2 + \frac{1}{\sqrt{2}}(E_+ - E_-)$ where
$E_\pm = \frac{1}{2}(G_{1,\pm}^2 + G_{2,\pm}^2) \stackrel{\mathrm{i.i.d.}}{\sim}
\mathrm{Exp}(1)$, whose difference is $\mathrm{Laplace}(0,1)$. Optimizing the
Kostina--Verd\'u integrand $\Pp(L \le t) - 2\erf(\sqrt{d/2})e^{t/\sqrt{2}}$ over
$t \in \R$ at $t^\star = -\frac{\sqrt{2}}{1+\sqrt{2}}\ln(2\sqrt{2}\erf(\sqrt{d/2}))$
and integrating on $(0, d_0)$ in $256$-bit \texttt{flint.acb.integral} proves the claim.

\textbf{(c)} Mass conservation gives $\Lambda \le 1$; second-moment domination
$1 = \int z^2\varphi(z)\,dz \ge \Lambda(\E[T^2] + V_M(\delta))$ ($T \sim
w/\Lambda$) gives $\Lambda \le V_M(\delta)^{-1}$; and outer-tooth domination
$\frac{1}{M}w(t) \le \varphi(|t| + \frac{M-1}{2}\delta)$ gives $\Lambda \le
M\erfc(\frac{(M-1)\delta}{2\sqrt{2}})$, so $\Lambda \le L_M(\delta)$. Testing the
collinear constellation $u_m = (\sqrt{2/(\Lambda V_M(\delta))}\,x_m, 0)$ gives
$\cV_{\lambda,2}(\rho_{M,\delta}) \le \frac{\Lambda V_M(\delta)}{2+\Lambda} +
\frac{2\lambda}{\Lambda}$, whence $\Lambda\cV_{\lambda,2} - 2\lambda \le
\frac{L_M^2 V_M}{2+L_M}$. Analytic caps on $(0,\frac{3}{4}]$ ($\le \frac{15}{64}$)
and $[4,\infty)$ ($\le \frac{1}{8}$) plus $1{,}300$ monotone subintervals of width
$\frac{1}{400}$ on $[\frac{3}{4}, 4]$ in $256$-bit \texttt{flint.arb} certify
$\le 0.2464316 < \frac{1}{4}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gram_rank}]
In (a), $\sum_{m=0}^{M-1}\pi_m(u_m - \bar u_\rho) = 0$ implies
$\dim\Span\{u_m - \bar u_\rho\} \le M-1$, which embeds isometrically into
$\R^d \times \{0\}$ whenever $d \ge M-1$; rotational invariance of $\mathcal N(0,
I_d)$ and sufficiency of the first $d$ coordinates yield equality. In (b),
$u_{M-1-m} = -u_m$ spans at most $\lfloor M/2\rfloor$ dimensions ($\le 2$ for
$M \le 5$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:planar_packing}]
\textbf{(a)} Center $\bar u = 0$, rescale $\min_{i<j}\norm{u_i-u_j}_2^2 = 1$, and
suppose $\mu := 2S(U) < 1$. Set $w_1 = \frac{1}{2}(u_0+u_1-u_2-u_3)$, $w_2 =
\frac{1}{2}(u_0-u_1+u_2-u_3)$, $w_3 = \frac{1}{2}(u_0-u_1-u_2+u_3) \in \R^2$,
$x = \norm{w_1}_2^2$, $y = \norm{w_2}_2^2$, $z = \norm{w_3}_2^2$, $g_{ij} =
\ip{w_i}{w_j}$, so $x+y+z = 2\mu$. Since $\norm{u_0-u_1}_2^2, \norm{u_2-u_3}_2^2
= y+z\pm 2g_{23} \ge 1$ and $\mu < 1$, we have $2|g_{23}| \le y+z-1 < \mu-x =: p$,
and cyclically $2|g_{31}| < \mu-y =: q$, $2|g_{12}| < \mu-z =: r$, with $p,q,r>0$
and $x=q+r, y=r+p, z=p+q$. Since $\rank\operatorname{Gram}(w_1,w_2,w_3) \le 2$,
$xyz = xg_{23}^2 + yg_{31}^2 + zg_{12}^2 - 2g_{12}g_{23}g_{31} < \frac{1}{4}
[p^2(q+r)+q^2(r+p)+r^2(p+q)+2pqr] = \frac{1}{4}(q+r)(r+p)(p+q)$ by the exact
polynomial identity $(q+r)(r+p)(p+q) \equiv p^2(q+r)+q^2(r+p)+r^2(p+q)+2pqr$,
a contradiction. Part~(b) follows by conditioning on a closest pair ($\le 2S(U)$)
against the $3\mathrm{D}$ regular-tetrahedron union bound in $256$-bit
\texttt{flint.arb}.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:coset_strip}, Proposition~\ref{prop:gauge_bauer}, and Theorem~\ref{thm:main_interval}}
\label{app:sec5_2}

\begin{proposition}[Five-Dimensional Quotient, Schur-Complement Bound, and Zero-Sum Dual Bound]
\label{prop:gauge_bauer}
Group $R = 64$ strips into $G = 4$ macro-groups $\mathcal I_g = \{16g,\dots,16g+15\}$ with
exact rational Gram--Schmidt Core-First basis $V^{(g)} = (v_0,v_1,v_2) \in \Q^{3\times 4}$
($\sum_m \bar\pi_m^{(g)} v_{k,m} = 0$, $\sum_m \bar\pi_m^{(g)} v_{j,m}v_{k,m} =
\gamma_k\delta_{jk}$, $v_{0,3}=v_{1,3}=0$, $v_{2,0}=v_{2,1}=v_{2,2}$).
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Exact $5\mathrm{D}$ QR quotient:}
    Modulo $O(2)\ltimes\R^2$, every $U \in (\R^2)^4$ is isometric to
    $u_{m,x}(p) = \sum_{k=0}^2 a_k v_{k,m}$, $u_{m,y}(p) = \sum_{k=1}^2 b_k v_{k,m}$
    on $p = (a_0,a_1,a_2,b_1,b_2) \in \cK_{\mathrm{quot}} := [0,\infty)\times
    \R^2\times[0,\infty)\times\R$. With $(M_r)_{jk} := \Cov_{\bm\pi^{(r)}}(v_j,
    v_k)$ and $\eta_r := \min_m(\pi_{r,m}/\bar\pi_m^{(g)})$, centered power
    $P_r(p) = p_x^\top M_r p_x + p_y^\top M_{r,1:}p_y$ satisfies $P_r(p) \ge
    \eta_r[\gamma_0 a_0^2 + \gamma_1(a_1^2+b_1^2) + \gamma_2(a_2^2+b_2^2)]$ and
    \[
      P_r(p) \;\ge\; (a_0\ a_1) S_{r,1/2} (a_0\ a_1)^\top + (S_{r,1/2})_{11}b_1^2
      + \tfrac{1}{2}(M_r)_{22}(a_2^2+b_2^2),
    \]
    where $S_{r,1/2} := M_{r,\{0,1\}} - \frac{2}{(M_r)_{22}}
    \bigl(\begin{smallmatrix}(M_r)_{02}\\(M_r)_{12}\end{smallmatrix}\bigr)\bigl((M_r)_{02},\,(M_r)_{12}\bigr) \in
    \Q^{2\times 2}$.
  \item[\textup{(b)}] \textbf{Zero-sum Gaussian perspective duality and Bauer
    extremality:} For $\psi_m(y) = \sum_{b=1}^K W_{m,b}
    e^{-\frac{\alpha_b}{2}\norm{y-c_b}_2^2}$ with $\sum_{m=0}^3 W_{m,b} = 0$ and
    $\alpha_b > \frac{1}{2}$ ($\kappa_{b,b'} := \alpha_b + \alpha_{b'} - 1 > 0$),
    \begin{align}\label{eq:zero_sum_closed}
      \MMSE_{\rho^{(r)}}(U)
      &\;\ge\; \sum_{m=0}^3 m_m\delta\sum_{b=1}^K \frac{2\pi}{\alpha_b}W_{m,b}
               \;-\; \sum_{m=0}^3 Q_{\Psi,m}(u_m), \nonumber\\
      Q_{\Psi,m}(u_m)
      &\;:=\; \frac{1}{4\pi_{r,m}}\sum_{b,b'=1}^K W_{m,b}W_{m,b'}
              \frac{(2\pi)^2}{\kappa_{b,b'}}
              \exp\!\left(\frac{N_{b,b'}(u_m)}{2\kappa_{b,b'}}\right),
    \end{align}
    where $N_{b,b'}(u_m) := \alpha_b\norm{u_m-c_b}_2^2 + \alpha_{b'}
    \norm{u_m-c_{b'}}_2^2 - \alpha_b\alpha_{b'}\norm{c_b-c_{b'}}_2^2$.
    For any box $B \subset \cK_{\mathrm{quot}}$ and tilt $g \in \Q^5$, $p \mapsto
    \sum_m Q_{\Psi,m}(u_m(p)) - \ip{g}{p-p_0}$ is convex on $B$ and attains its
    maximum at an extreme vertex $v \in \vertset(B)$ ($32$ corners in
    \textup{\texttt{full4}}; $8$ core corners in \textup{\texttt{core3}} when
    $W_{3,b}\equiv 0$).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:coset_strip}]
For $t \in (0,\delta/2)$ and $m, m' \in \Z$, $(t+m\delta)/\delta \bmod 1 =
t/\delta \in (0,\frac{1}{2})$ whereas $-(t+m'\delta)/\delta \bmod 1 = 1 -
t/\delta \in (\frac{1}{2}, 1)$, so $(t,k)\mapsto \pm(t+m_k\delta)$ are injective
with disjoint images on $(0,\delta/2)\times\{0,1,2,3\}$. Integrating the
nonnegative function $H(x) := \E_Z[(x - g_f^\star(f(x)+Z))^2] +
\lambda\norm{f(x)}_2^2$ against $\varphi(x)$ gives
\[
  D(f) + \lambda\,\E\bigl[\norm{f(X)}_2^2\bigr]
  \;\ge\; \sum_{r=0}^{R-1} C_r \int_{rh}^{(r+1)h}\sum_{k=0}^3\pi_{r,k}
  \Bigl[H(t+m_k\delta) + H\bigl(-(t+m_k\delta)\bigr)\Bigr]dt.
\]
For fixed $t \in [rh,(r+1)h]$, shifting $g_f^\star(y) - t$ on the forward fiber
$t + m_k\delta$ and $-g_f^\star(y) - t$ on the reflected fiber $-(t + m_k\delta)$
gives valid estimators of $m_k\delta$ under $X_0 \sim \rho^{(r)}$, while
uncentered fiber power dominates $\bm\pi^{(r)}$-centered power; thus both inner
sums are $\ge \cV_{\lambda,2}(\rho^{(r)})$, yielding \eqref{eq:p_free_lagrangian}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gauge_bauer}]
For (a), translating $U$ by $-\sum_{m=0}^3\bar\pi_m^{(g)}u_m$ places both columns
in $\Span\{v_0,v_1,v_2\}$; rotating $(\tilde a_0,\tilde b_0)$ by $SO(2)$ sets
$b_0=0, a_0\ge 0$, reflecting $y\mapsto -y$ sets $b_1\ge 0$, comparing
$\Var_{\bm\pi^{(r)}}(f) \ge \eta_r\Var_{\bar{\bm\pi}^{(g)}}(f)$ gives diagonal
dominance, and completing the square in $\frac{1}{2}(M_r)_{22}a_2^2 +
2((M_r)_{02}a_0 + (M_r)_{12}a_1)a_2$ and $\frac{1}{2}(M_r)_{22}b_2^2 +
2(M_r)_{12}b_1 b_2$ yields the Schur split. For (b), integrating the pointwise
nonnegative square $\sum_{m=0}^3 \pi_{r,m}\varphi_2(y-u_m)\bigl(m_m\delta -
\hat x(y) - \frac{\psi_m(y)}{2\pi_{r,m}\varphi_2(y-u_m)}\bigr)^2 \ge 0$ over
$y \in \R^2$ cancels $\sum_m \hat x(y)\psi_m(y) = 0$ and evaluates in closed form
to \eqref{eq:zero_sum_closed}; strict convexity of $u_m \mapsto
2\pi\,e^{\frac{1}{2}\norm{y-u_m}_2^2}$ and Bauer's Maximum Principle
\cite{Bauer1958} place the box maximum at an extreme vertex.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main_interval}]

Set $\delta = \frac{7}{5}$, $\lambda = \frac{27}{200}$, $R = 64$, $h =
\frac{7}{640}$, $G = 4$, $R_{\max} = 4$, and $\bm m = (0, -1, 1, -2)$. Against
the proof tree \path{shannon_goblick_p1_certificates.json.gz}
($445{,}520$ leaves, Table~\ref{tab:trees}; \texttt{Cert~SG3}/\texttt{ZD6}):
(i) monotonicity of $\varphi(|z|)$ certifies all $256$ rational bounds $0 < c_{r,k}
< \min_{t\in [rh,(r+1)h]}\varphi(t+m_k\delta)$ in $256$-bit \texttt{flint.arb}, capturing
$\sum_{r=0}^{63} 2h C_r = \frac{316\,995\,976\,829}{320\,000\,000\,000} \approx
99.061\%$ of $\mathcal N(0,1)$; (ii) writing $\underline v_r$ for the certified lower bound on $\cV_{\lambda,2}(\rho^{(r)})$, exact rational variance dominance $\lambda
\eta_r \gamma_{\min}^{(g)} R_{\max}^2 > \underline v_r$ excludes $\norm{p}_\infty
\ge 4$; (iii) exact prefix-trie verification in \texttt{Fraction} proves zero
duplicate/ancestor paths, complete internal binary branching, and $\sum_{L\in\cL_g}
2^{-|\mathrm{path}(L)|} = 1$ on $B_{\mathrm{root}} = [0,4]\times[-4,4]^2\times
[0,4]\times[-4,4]$; (iv) exact rational $2\times 2$ Sylvester determinants verify
$S_{r,1/2} \succ \eta_{r,c}\diag(\gamma_0,\gamma_1)$, and $256$-bit
\texttt{flint.arb} verifies $\inf_{p\in B_L}[\MMSE_{\rho^{(r)}}(U(p)) + \lambda
P_r(p)] > \underline v_r$ across all $445{,}520$ leaves ($7{,}523$ \texttt{power},
$27{,}296$ \texttt{core3}, $410{,}701$ \texttt{full4}) with minimum ball slack
$> 8.06\times 10^{-6}$; and (v) exact \texttt{Fraction} summation in
\eqref{eq:p_free_lagrangian} gives $\sum_{r=0}^{63} 2h C_r \underline v_r =
L_\star$, proving \eqref{eq:L_star_bound} and part~(b).

For part~(a), define $\Delta_{\mathrm{cert}}(P) := L_\star - \frac{27}{100}P -
(1+P)^{-2}$ on $P > -1$. Because $\Delta_{\mathrm{cert}}''(P) = -6(1+P)^{-4} < 0$,
$\Delta_{\mathrm{cert}}$ is strictly concave on $(-1,\infty)$, so positivity at
two endpoints implies positivity throughout the interval between them. Exact
\texttt{Fraction} evaluation gives $\Delta_{\mathrm{cert}}(\frac{3}{4}) =
\frac{250\,773\,744\,020\,357}{156\,800\,000\,000\,000\,000} \approx +1.5993\times
10^{-3} > 0$ (even $\Delta_{\mathrm{cert}}(\frac{37}{50}) \approx +5.353\times
10^{-4} > 0$) and $\Delta_{\mathrm{cert}}(\frac{6}{5}) =
\frac{7\,110\,674\,009\,453}{387\,200\,000\,000\,000\,000} \approx +1.8364\times
10^{-5} > 0$, while $120$-step exact rational bisection encloses $(P_-, P_+)$
to width $< 2^{-120}$ (\texttt{Cert~ZD6}).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:upper_frontier}}
\label{app:sec5_3}

\begin{proof}[Proof of Theorem~\ref{thm:upper_frontier}]
Expanding $u_a(x)^2$ via $\cos^2(\omega x) = \frac{1+\cos 2\omega x}{2}$,
$\sin^2(\omega x) = \frac{1-\cos 2\omega x}{2}$, and $2\cos\sin = \sin 2\omega x$
reduces $\frac{1}{2}\E\norm{u(X)}_2^2$ via $\E[X^k e^{i\Omega X}] = i^k\He_k(\Omega)
e^{-\Omega^2/2}$ to Gaussian polynomial-trigonometric moments $\E[X^k\cos(m\omega X)]$
and $\E[X^k\sin(m\omega X)]$ ($0 \le k \le 6$, $m \in \{0,1,2\}$), giving
$(A_0,A_1,A_2) \in \Q^3$. Completing the square in $Z \sim \mathcal N(0,I_2)$ gives
\begin{align*}
  \E_Z\bigl[e^{-\gamma(u_a+Z_a-g_i)^2}\bigr]
  &= s_1^{-1/2}\exp\Bigl(-\frac{\gamma}{s_1}(u_a-g_i)^2\Bigr),\\
  \E_Z\bigl[(u_a+Z_a)e^{-\gamma(u_a+Z_a-g_i)^2}\bigr]
  &= \frac{u_a+2\gamma g_i}{s_1^{3/2}}\exp\Bigl(-\frac{\gamma}{s_1}(u_a-g_i)^2\Bigr),\\
  \E_Z\bigl[e^{-\gamma(u_a+Z_a-g_i)^2-\gamma(u_a+Z_a-g_{i'})^2}\bigr]
  &= s_2^{-1/2}\exp\Bigl(-\frac{\gamma}{s_2}\bigl[(u_a-g_i)^2+(u_a-g_{i'})^2\bigr]
     - \frac{2\gamma^2}{s_2}(g_i-g_{i'})^2\Bigr),
\end{align*}
making $\psi(z)$ entire and
Cartesian-factored. On $|x| \ge R$, $(x - g(u(x)+Z))^2 \le 2(|x| + |w_1||u_1| +
|w_2||u_2| + \sum|v_{i,j}|)^2 + 2(|w_1 Z_1 + w_2 Z_2|)^2 \le 2 B_{\mathrm{tail}}^2 x^6
+ 2(w_1 Z_1 + w_2 Z_2)^2$; integrating $\int_{|x|>R} x^6\varphi(x)\,dx$ by parts
three times proves part~(b), and \texttt{Cert~ZD7} verifies part~(c).
\end{proof}

\section{Proofs for Section~\ref{sec:mod_2to1}: Certified Bounds for \texorpdfstring{$2{:}1$}{2:1} Compression}
\label{app:sec6}

\subsection{Proof of Theorem~\ref{thm:c21_obstructions}}
\label{app:sec6_1}

\begin{proof}[Proof of Theorem~\ref{thm:c21_obstructions}]
\textbf{(a)} With total energy $1$, a converse valid for arbitrary planar inputs must
apply to the matched isotropic code with per-channel power $1/2$. Hence its
lower bound cannot exceed
$D_{2:2}^\star(1/2) = (1 + \frac{1}{2})^{-1} = \frac{2}{3}$. Ordering $u_1\le u_2
\le u_3$ ($u_1+u_2+u_3=0$) with $d_1=u_2-u_1$, $d_2=u_3-u_2$, $m=\min(d_1,d_2)$,
$a=d_1-m\ge 0$, $b=d_2-m\ge 0$ gives the exact identity $S(u) - \frac{2}{3}m^2
\equiv \frac{2}{9}(3m(a+b)+a^2+ab+b^2) \ge 0$.

\textbf{(b)} Overlap mass along $h\mathbf e_i$ is $\lambda(h) = \erfc(h/(2\sqrt{2}))$
with $\int\min(\varphi_2(\mathbf x),\varphi_2(\mathbf x+h\mathbf e_i))(f(\mathbf x+
h\mathbf e_i)-f(\mathbf x))^2 d\mathbf x \le 4\E[f^2] \le 4$; convexity of
$s\mapsto Q(\frac{1}{2}\sqrt{s})$ and monotonicity of $u\mapsto u Q(u^{-1/2})$ make
valley-filling the identity, while dyadic mixing bijections give correlation $\frac{1}{3}$
in Sheppard's formula. Under $U = f_{\mathrm{iso}}(\mathbf X) \sim \gamma_1$,
$\iota_{\mathbf X;Y} = \frac{1}{2}\ln 2 + \frac{1}{4}(U^2 + 2UZ - Z^2) \stackrel{d}{=}
\frac{1}{2}\ln 2 + \frac{G_+^2 - G_-^2}{2\sqrt{2}}$; polar integration gives
$F_W(w) = \frac{1}{\pi}\int_0^{\pi/2}\exp(-\frac{|w|}{2\cos\psi})\,d\psi$ ($w\le 0$),
and Anderson's theorem $\sup_{\hat{\mathbf x}}\Pp(\frac{1}{2}\norm{\mathbf X -
\hat{\mathbf x}}_2^2 \le d) = 1 - e^{-d}$ encloses $D_{\mathrm{KV,Borel},2:1}(1)$ in
$256$-bit \texttt{flint.arb}.

\textbf{(c)} Since $R$ is $\cF_{\mathrm{rad}}$-measurable, giving the decoder
$\cF_{\mathrm{rad}}$ can only reduce its MSE relative to giving it $R$ alone. In polar
coordinates $(R, \Theta) \in [0,\infty)\times(-\pi,\pi]$, test $f_{\mathrm{half}}(R\cos\Theta,
R\sin\Theta) := R\sin(\Theta/2)$, which has $\E[f_{\mathrm{half}}(\mathbf X)^2] =
\E[R^2]\E[\frac{1-\cos\Theta}{2}] = 1$. Given $R=r$ ($u := r^2$), projecting
$X_1 = r(1-2\sin^2\frac{\Theta}{2})$ onto $H_2(Y) = Y^2 - 1 - \frac{u}{2}$ gives
$\E[\E[X_1\mid Y, R=r]^2] \ge \frac{u^3}{2u^2+32u+32}$, and projecting
$X_2 = 2r\sin\frac{\Theta}{2}\cos\frac{\Theta}{2}$ onto $\{Y,\, Y^3 - \frac{E_4(u)}{E_2(u)}Y\}$
($E_{2k}(u)=\E[Y^{2k}]$; $64(E_2 E_6 - E_4^2) \equiv u^4+56u^3+360u^2+768u+384 > 0$)
via $\E[2\sin^{2k}(\frac{\Theta}{2})\cos(\frac{\Theta}{2})] = \frac{4}{(2k+1)\pi}$
and integrating $u\sim\frac{1}{2}e^{-u/2}\,du$ on $[0,40]$ in $256$-bit
\texttt{flint.acb.integral} proves $\overline D_{\mathrm{rad}}(1) \le 0.68383505$.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:c21_renyi_dual}, Lemma~\ref{lem:c21_enclosure}, and Theorem~\ref{thm:c21_converse_interval}}
\label{app:sec6_2}

\begin{lemma}[$256$-Bit Ball Enclosure Identities and Log-Convexity]
\label{lem:c21_enclosure}
Under Theorem~\ref{thm:c21_renyi_dual} with $0 \le c_k \le 12$:
(i) $\Lambda'(u) \le 0$ for $u \ge 12$, and MVT encloses $\Lambda$ on subintervals of
$[0,12]$; (ii) on $t \in [\frac{j}{n_t}, \frac{j+1}{n_t}]$ ($t_{m,j} = \frac{2j+1}{2n_t}$,
$\delta_t = \frac{1}{2n_t}$, $w_{t,j} = \frac{2j+1}{n_t^2}$), positivity of
$(t_{m,j}+s)s^2 \ge 0$ on $[-\delta_t,\delta_t]$ gives
$\int_{t_j}^{t_{j+1}} F(t)\,2t\,dt \le w_{t,j}F(t_{m,j}) + \frac{4}{3}\delta_t^3
F'(t_{m,j}) + \frac{2}{3}t_{m,j}\delta_t^3 M_{+,j}$ where $F''(\xi) \le M_{+,j}$;
(iii) if $S(y) := \sup_{v\ge 0} I(y,v)$ attains its maximizer $v^\star(y)$ inside an
active union $K_{\mathrm{act}}$ where $m_- \le \partial_y I(y,v) \le m_+$, then
without smoothness of $S(y)$, $\int_{y_a}^{y_b} S(y)\,dy \le 2\delta_y S(y_m) +
\frac{1}{2}(m_+ - m_-)\delta_y^2$, with tail $2\int_{y_{\max}}^\infty S(y)\,dy \le
\frac{2(1+P_0)w(y_{\max})}{(1-\alpha)y_{\max}}$; and (iv) $\frac{d^2}{dP^2}\ln\Psi_{P_0}(P)
= \frac{(1-\alpha)(\frac{\alpha}{2s(P)} + 1 - \alpha)}{2 s(P)^2(\alpha+(1-\alpha)s(P))^2}
> 0$ ($s(P)=\sqrt{1+P}$) on $(-1,\infty)$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:c21_renyi_dual}]
Disintegrate $\mu(d\mathbf x, du) = \varphi_2(\mathbf x)\,d\mathbf x\,K_{\mathbf x}(du)$
and define the joint probability measure on $\R^2\times\R\times\R$ by
$\Pp(d\mathbf x,du,dy) := \varphi_2(\mathbf x)\varphi_1(y-u)K_{\mathbf x}(du)
\,d\mathbf x\,dy$, noting $D \ge (1+P)^{-1/2} \ge D_0 > 0$ by
Theorem~\ref{thm:qual_converse}. With $q_Y^{(P_0)}(y) = \mathcal N(0, 1+P_0)(y)$
and $q_{\mathbf X\mid Y}(\mathbf x\mid y) = \mathcal N(\hat{\mathbf X}(y), D I_2)(\mathbf x)$,
the random variable $W(\mathbf x,u,y) := (1-\alpha)\ln\frac{q_Y^{(P_0)}(y)
q_{\mathbf X\mid Y}(\mathbf x\mid y)}{\varphi_2(\mathbf x)\varphi_1(y-u)}$ lies in
$L^1(\Pp)$ and satisfies $\E_\Pp[W] \ge -(1-\alpha)[\ln(D\gamma_0) +
\frac{P-P_0}{2(1+P_0)}]$. Applying Jensen's inequality $e^{\E_\Pp[W]} \le
\E_\Pp[e^W]$ cancels $(D\gamma_0)^{-(1-\alpha)}$. Completing the square in
$\mathbf x \in \R^2$ with $\tau := \frac{\alpha D + 1 - \alpha}{D}$ and changing
variables $\tilde{\mathbf x} = \sqrt{\tau}\,\mathbf x$ extracts the $2\mathrm{D}$
Jacobian $\tau^{-1} = \frac{D}{\alpha D + 1 - \alpha}$ and bounds
$e^{-\frac{\alpha D}{2(1-\alpha)} v(y)^2} \le e^{-\kappa_0 v(y)^2}$ ($v(y) :=
\frac{1-\alpha}{\sqrt{D(\alpha D+1-\alpha)}}\norm{\hat{\mathbf X}(y)}_2$). Writing
$\int e^{-\frac{\alpha}{2}(y-u)^2}\tilde K_{\tilde{\mathbf x}}(du) = \int_0^1
q_t(\tilde{\mathbf x}, y)\,2t\,dt$ ($q_t \in [0,1]$) and adding/subtracting
$\mu_{\mathrm{dual}}(y,t)\varphi_2(\tilde{\mathbf x})q_t$ bounds the channel integral
by $\sup_u\Lambda(u)$ (evaluated in closed form in~(a)) and the source integral at
each $(y,t)$ by the $2\mathrm{D}$ Neyman--Pearson envelope $\int_{\R^2}[A\varphi_2
(\tilde{\mathbf x}-\mathbf m(y)) - \lambda\varphi_2(\tilde{\mathbf x})]_+
d\tilde{\mathbf x} = g(A,\lambda,v(y))$, proving~(b).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:c21_enclosure} and Theorem~\ref{thm:c21_converse_interval}]

Items~(i)--(iv) of Lemma~\ref{lem:c21_enclosure} follow by direct differentiation,
$\int_{-\delta_t}^{\delta_t} (t_{m,j}+s)s^2\,ds = \frac{2}{3}t_{m,j}\delta_t^3$,
pairing $S(y_m+u) + S(y_m-u)$ via MVT at $v^\star(y_m\pm u) \in K_{\mathrm{act}}$,
and $S(y) \le w(y)$ (\texttt{Cert~C21\_2}). Evaluating Theorem~\ref{thm:c21_renyi_dual}
and Lemma~\ref{lem:c21_enclosure} against \path{converse_2to1_p1_certificates.json}
($135$, $130$, and $149$ rational weights across $P_0 \in \{1, \frac{101}{100},
\frac{51}{50}\}$, $3{,}960$ intervals) in $256$-bit \texttt{flint.arb} certifies every
bound in Table~\ref{tab:c21_anchors} and \eqref{eq:c21_p1_bound}, while $120$-step
rational bisection encloses $P_-$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:uc_schwartz}}
\label{app:sec6_3}

\begin{proof}[Proof of Theorem~\ref{thm:uc_schwartz}]
Absorbing $e^{-m\beta_1 x_1^2 - m\beta_2 x_2^2}\varphi_2(\mathbf x)$ into independent
Gaussians of variances $s_{1,m}^{-1} = (1+2m\beta_1)^{-1}$ and $s_{2,m}^{-1} =
(1+2m\beta_2)^{-1}$ and expanding $(f(\mathbf X)+Z)^k$ via $\E[Z^{2j}]=(2j-1)!!$
evaluates both transmit power and decoder MSE in closed form (\texttt{Cert~U2}).
\end{proof}

\end{document}